\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=26mm,top=26mm,bottom=26mm,headheight=14pt]{geometry}
\usepackage{xcolor,booktabs,enumitem,fancyhdr,needspace}
\definecolor{ink}{HTML}{173D58}
\definecolor{teal}{HTML}{146D69}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=teal,urlcolor=teal,
pdftitle={Short relations, common norms and regulators in real quadratic fields},
pdfauthor={Qian Feng},pdflang={en}]{hyperref}
\usepackage{bookmark}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem*{overview}{Theorem A}
\theoremstyle{remark}\newtheorem{rem}[thm]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\F}{\mathbb F}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\OO}{\mathcal O}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\pr}{\operatorname{pr}}

\newcommand{\rk}{\operatorname{rank}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\N}{\mathrm N}
\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}
\newcommand{\LL}{\mathcal L}
\newcommand{\PP}{\mathcal P}
\newcommand{\1}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\ii}{\mathrm i}
\newcommand{\e}{\mathrm e}
\newcommand{\EE}{\mathsf e}
\newcommand{\pp}{\mathfrak p}
\newcommand{\aaa}{\mathfrak a}

\newcommand{\wh}{\widehat}

\newcommand{\atc}[2]{\href{https://github.com/openai/math/blob/a2bbc6fd79ca59f967fa6599169d1e688ca75185/preprints/The-arithmetic-tensor-curve-December-30-2026/#1/paper.tex}{#2}}

\setlist{itemsep=3pt,topsep=4pt}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Poi}{\operatorname{Pois}}
\newcommand{\Gg}{\Gamma}

\newcommand{\tv}{\mathrm{TV}}
\newcommand{\aaI}{\mathfrak a}

\newcommand{\WW}{\mathcal W}
\newcommand{\ee}{\mathrm e}

\newcommand{\rad}{\operatorname{rad}}

\newcommand{\dd}{\mathrm d}

\newcommand{\ProjSpace}{\mathbb P}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\divi}{\operatorname{div}}

\newcommand{\g}{\mathcal G}
\newcommand{\vp}{\mathfrak p}
\newcommand{\Reg}{\mathcal R}

\makeatletter
\renewcommand*\l@section[2]{%
  \vskip 0.19em plus 0.04em
  \@dottedtocline{1}{0.15em}{2.1em}{#1}{#2}}
\makeatother
\newcommand{\parthead}[1]{\fancyhead[L]{\small\color{ink}#1}}
\title{Short relations, common norms and regulators in real quadratic fields}
\author{Qian Feng}
\date{3 January 2027}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Short relations, common norms and\\[3pt]
 regulators in real quadratic fields\par}
\vspace{9pt}
{\large Qian Feng}\qquad
\href{https://orcid.org/0009-0005-8909-5329}{\small ORCID 0009-0005-8909-5329}
\qquad{\small 3 January 2027\enspace$\cdot$\enspace v2}
\end{center}
\begin{abstract}
For real quadratic fields of odd class number and fundamental discriminant
$X<D\le 2X$, we choose a single product $P$ of $\lceil c\log X\rceil$
distinct random primes of size $(\log X)^A$. For $c>3.36670593\ldots$
and $A$ sufficiently large, short representations of $P^2$ recover the
ordinary class groups and totally positive unit periods simultaneously
with probability $1-o(1)$, outside a predetermined set of $O(X^\theta)$
fields for any fixed $0<\theta<1$. The threshold is sharp for simultaneous
arc coverage. We also study random short relations and Poisson laws at
squarefree norms. For fixed distinct primes $p,q$, assume $abc$ with
exponent $5/4$ over $\mathbb{Q}(\sqrt{pq})$. For all large $Z$ we obtain
$\gg\log Z$ distinct fields with $D\le Z$ in which $p,q$ split
principally and $R_D\gg(\log D)^{16/5}$. A separate truncated Vojta
hypothesis gives a rank bound for short norm-one elements.
The frequency of class number one remains open.
\end{abstract}

\section*{One integer for many class groups}
\addcontentsline{toc}{section}{One integer for many class groups}
For a positive fundamental discriminant $D$ let $G_D$ be the ordinary
class group of $\Q(\sqrt D)$, $h_D=|G_D|$ and $R_D$ the ordinary
regulator. The class number formula fixes the product
\[
       h_D R_D=\tfrac12\sqrt D\,L(1,\chi_D),\qquad
       \chi_D=(D/\cdot).
\]
A prime may split in one field and be inert in another. In a square
norm an inert prime can be absorbed by a rational factor, while
a split prime admits three distributions of the exponent two.

Put $I(t)=t\log(2t)+(1-t)\log(2(1-t))$ for $0<t<1$. Define $c_0$
by
\[
 c_0\,I\bigl(1/(2c_0\log 3)\bigr)=1,\qquad
 c_0>1/\log 3,\qquad c_0=3.36670593296\ldots .
\]
\begin{overview}[Common square norm]
Fix $0<\theta<1$ and $c>c_0$. For sufficiently large fixed $A$,
choose $\lceil c\log X\rceil$ distinct primes uniformly from all
primes in $((\log X)^A,2(\log X)^A]$ and let $P$ be their product.
There is a set of $O(X^\theta)$ discriminants fixed before the
choice of $P$ such that, with probability $1-o(1)$ as $X\to\infty$,
the following assertions hold simultaneously for every remaining
$X<D\le 2X$ with $h_D$ odd.

Let $J_D$ be the split primes dividing $P$. For each $j\in J_D$
choose a prime ideal $\pp_j$ above it. For every integral solution
\[
   u(4P+u)=Dy^2,\qquad 0<u<2P(\cosh 1-1),
\]
include both signs of $y$ and form the row
\[
   \alpha=\frac{2P+u+y\sqrt D}{2},\qquad
   v_j=\ord_{\pp_j}(\alpha)-1,\qquad t=\log(\alpha/P).
\]
Then $v_j\in\{-1,0,1\}$ and
\[
  \Z^{J_D}/\langle v\rangle_{\Z}\simeq G_D,\qquad
  \langle(v,t)\rangle_{\Z}\cap (\{0\}\times\R)
                  =\{0\}\times R_D^+\Z ,
\]
where $R_D^+$ is the logarithm of the least totally positive unit
greater than one. In particular the gcd of the absolute values of
the maximal minors of the integer rows is $h_D$.
\end{overview}

\clearpage
\section*{Guide to the proofs}
\addcontentsline{toc}{section}{Guide to the proofs}
\noindent Theorem~A is the case $B=0$ of Theorem~\ref{pois-thm:block},
which takes $w=X^{-B}$ with $B\ge0$. Sharpness concerns simultaneous
arc coverage in the stated narrow classes. Necessity for the gcd
test alone remains open.

\paragraph{Why the constant appears.}
For one field, write $k=|J_D|$. There are $3^k$ ideals of norm
$P^2$. The total length of the relevant circles is
$h_D R_D^+=X^{1/2+o(1)}$ by the class number formula and
Siegel's bound. Covering them at bounded resolution therefore
requires $k\ge(1/(2\log3)+o(1))\log X$. The binomial exponent for too few split primes is
$cI(1/(2c\log3))$. Comparing it with $1$ accounts for the block
size. Section~\ref{pois-sec:common} combines uniform Fourier
estimates with a second moment over prime discriminants.

\paragraph{How the arguments fit together.}
With varying support,
all short principal rows of a suitable odd length generate a lattice
of covolume $h_D R_D$ (Theorem~\ref{paper-thm:main}). Their norms
are at most $D^{1+2B+\eps}$. If a lattice of rank $d$ is sampled
with $d+u$ independent rows as in Section~\ref{rand-sec:intro},
the residual quotient has limiting mass
$c_u/(|H|^u|\Aut H|)$ at a finite abelian group $H$
(Theorem~\ref{rand-thm:main}). This randomness comes from sampling
within the field. With one squarefree norm supported on $k$ split
primes, the signs agree modulo two and the gcd becomes $2^{k-1}h_D$
in the range of Theorem~\ref{pois-thm:presentation}. Allowing a zero
coordinate at each split prime removes the parity restriction.

\paragraph{From a test to a lower bound.}
Theorem~A leaves open how often the gcd is one.
Theorem~\ref{reg-thm:translated} gives $R_D\gg(\log D)^3$
unconditionally in a family with two principal split primes.
For the exponential traces in Part~IV, a fixed-field $abc$ bound
controls the conductor and gives the exponent $16/5$ for maximal
orders (Corollary~\ref{reg-cor:abcfields}). Theorem~\ref{reg-thm:jointsieve}
retains extra local conditions at a cost of $\eps$ in the exponent.
Part~V uses \eqref{rank-eq:V} without a trace condition.
Class number one requires $R_D\gg_\eps D^{1/2-\eps}$ by Siegel's bound.

\paragraph{A finite example.}\label{guide-example}
Take $P=11\cdot13\cdot17\cdot19=46189$ and $w=\log 2$.
Equation~\eqref{pois-eq:commonpell} then requires $0<u<P/2$.
For $D=53$, the split primes in order are $11,13,17$. At each
choose $\pp_j$ by reducing $\sqrt D$ to the negative of the
least positive square root modulo $j$. For $y>0$ the solutions
and the corresponding rows are
\[
 \begin{array}{c@{\qquad}r@{\quad}rrr}
 u & y & v_{11}&v_{13}&v_{17}\\\hline
 3553 & 3553 & 0&1&0\\
 9063 & 5757 &-1&-1&-1\\
 17119& 8075 & 1&-1&0
 \end{array}
\]
The determinant has absolute value one. For $D=69$ the same
primes split and the class number is again one, yet all six rows
with $y>0$ have even $v_{11}+v_{13}$ and their index is two.
For $13\le D\le500$, of the $91$ fields with odd $h_D$ and
$J_D\ne\varnothing$, five give the correct index and $82$ have
deficient rank. This small sample illustrates the risk of failure.

\paragraph{Inputs and conventions.}
Theorem~A is unconditional. We treat \cite{ATCII,Vojta,LiuABC} as
hypotheses where indicated. The Hecke zero hypotheses are (H-all) for all
number fields, (H) for the quadratic setting, (H$^*$) for the
multiquadratic setting and (H-dir) for quadratic Dirichlet characters.
Height assumptions in Parts~IV and~V are stated separately.
In Part~V, $h$ denotes a height.

\clearpage
\parthead{Contents}
\tableofcontents

\clearpage
\parthead{I. Short integral relations and the unit period}
\part{Short integral relations and the unit period}\label{part-paper}
We begin with the full set of rows. The finite quotient records
the ideal classes, and closed paths in the integral relations
detect the primitive unit. The prime estimates in
Sections~\ref{paper-sec:input}--\ref{paper-sec:pack} will also
be used in Parts~II and~III.

\section{What the short relations generate}\label{paper-sec:intro}

Write $K=\Q(\sqrt D)$, let $\OO$ be its maximal order and set
\[
 G=\Cl(K),\qquad h=|G|,\qquad R=\log\epsilon_K,\qquad
 V=hR=\tfrac12\sqrt D\,L(1,\chi_D).
\]
Here $G$ is the ordinary class group, $\epsilon_K>1$ generates the
units modulo signs, and $\chi_D$ is the primitive quadratic character.
For $\alpha\ne0$ put $t(\alpha)=\frac12\log|\alpha/\bar\alpha|$.
In particular $t(K^\times\cap\OO^\times)=R\Z$. Counting elements
with translates by all units typically gives the volume $V$.
Our aim is to retain both the finite index $h$ and the primitive
vertical period $R$ in the same set of small relations.

Let $\PP$ consist of the rational primes in $(Y,2Y]$ splitting in $K$.
Choose one prime $\pp_p$ over each $p\in\PP$, and put $n=|\PP|$.
For $v\in\Z^\PP$ use the fractional ideal
$\aaI(v)=\prod_{p\in\PP}\pp_p^{v_p}$. Define
\begin{equation}\label{paper-eq:lattice}
 \begin{split}
 L_D&=\{v\in\Z^\PP:\aaI(v)\text{ is principal}\},\\
 \LL_D&=\{(v,t(\alpha)):\aaI(v)=(\alpha)\}
                         \ \subset\ \Z^\PP\times\R .
 \end{split}
\end{equation}
The kernel of $\LL_D\to L_D$ is $\{0\}\times R\Z$.
For $v_p=0,1,-1$ with exactly $k$ nonzero entries, replace every
negative factor $\pp_p^{-1}$ by $\bar\pp_p$. This multiplies
$\aaI(v)$ by a positive rational number, preserving $t$.
Call the resulting integral ideal $I(v)$. Our rows are
\begin{equation}\label{paper-eq:rows}
 \WW_D=\{(v,t(\alpha)): |\supp v|=k,\ v_p\in\{0,\pm1\},\
                  I(v)=(\alpha),\ |t(\alpha)|<w\}.
\end{equation}
With $N=\prod_{v_p\ne0}p$, it suffices to consider the box
\begin{equation}\label{paper-eq:box}
 \alpha=(x+y\sqrt D)/2\in\OO,\qquad
 |x^2-Dy^2|=4N,\qquad
 \max(|\alpha|,|\bar\alpha|)<\ee^w\sqrt N .
\end{equation}
At a split prime exactly one of the two prime ideals divides
$(\alpha)$, specifying the sign. The numbers $x,y$ are integers,
also for even fundamental discriminants. The usual bound
$2\cosh R\ge\sqrt D$ follows by taking the difference of the
embeddings of the fundamental unit. Thus $2w<R$ for large $D$
when $w\le1$, and the real coordinate of a row is unique.
A row and its negative occur together.

\subsection{The main results}

Write $L=\log X$, $l=\log L$. Fix $B\ge0$, $0<\eps<1$ and
$0<\theta<1$. We take
\begin{equation}\label{paper-eq:parameters}
 Y=L^A,\qquad w=X^{-B},\qquad
 k=\text{an odd integer within }1\text{ of }
 \frac{1+2B+\eps/2}{A}\frac{L}{l}.
\end{equation}
Either choice in a tie works. All limiting assertions are as
$X\to\infty$. Unless specified otherwise the exceptional sets
are counted among $X<D\le 2X$ of odd class number. Constants
may depend on the fixed parameters.

\begin{thm}[Integral relations and length]\label{paper-thm:main}
For every sufficiently large fixed $A=A(B,\eps,\theta)$ the
following hold outside $O(X^\theta)$ exceptions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item We have $n\sim Y/(2\log Y)$, and the map
$v\mapsto[\aaI(v)]$ induces
\begin{equation}\label{paper-eq:index}
 \Z^\PP/\la\pr_1\WW_D\ra_{\Z}\ \simeq\ G,\qquad
 \la\WW_D\ra_{\Z}=\LL_D .
\end{equation}
All rows have squarefree norm product $N\le D^{1+2B+\eps}$.
\item There is $\gamma>0$ such that, for $(v,t)\in\LL_D$, every integer
$q$ satisfying
\begin{equation}\label{paper-eq:q}
 q\equiv\|v\|_1\pmod 2,\qquad
 q\ge\max\{2,3\|v\|_1,\, |t|/((1-X^{-\gamma})w)\}
\end{equation}
allows an expression of $(v,t)$ as a sum of $q$ rows.
The real coordinates of these rows can all be taken within
$X^{-\gamma}w/2$ of $t/q$.
\item Let $g_D$ be the least length of a sequence of rows, with
repetitions allowed, whose vectors sum to zero and whose real
coordinates are all strictly positive. Then
\begin{equation}\label{paper-eq:gir}
 R/w < g_D \le 2\left\lceil\frac{R}{2(1-X^{-\gamma})w}\right\rceil .
\end{equation}
The construction for the upper bound has total real coordinate
exactly $R$.
\end{enumerate}
Under \textup{(H-all)} below there are no exceptions and the parity
restriction on the ordinary class number can be dropped.
\end{thm}

In particular the gcd of the absolute values of the $n$-rowed
minors of the projected integer matrix is exactly $h$. Its real
rank alone is always $n$ in the theorem. The lattice with the real
coordinate has rank $n+1$ and covolume $hR$ in $\R^{n+1}$,
by lifting a basis of $L_D$ and adding $(0,R)$. In the case $B=0$
the leading exponent of the norm bound is best possible as
$\eps\downarrow0$. Indeed $\alpha$ in \eqref{paper-eq:box} cannot be
rational because $N>1$ is squarefree. Consequently
$\sqrt D\le|\alpha-\bar\alpha|\le 2\ee^w\sqrt N$.

\paragraph{The zero hypothesis (H-all).}
Every nontrivial zero of a unitary Hecke $L$-function over a
number field lies on the critical line. The only instances we
use have bounded degree, trivial finite conductor over the field
or are quadratic Dirichlet characters. The Hecke zeros theorem of
\cite{ATCII} asserts (H-all). We keep it as an explicit hypothesis and
give a separate proof of the assertion with exceptions. No result
of the arithmetic tensor curve series is required as an input
for that proof.

\subsection{Testing labels and comparing fields}

Fix once and for all a real, even, smooth function $W$ supported
on $[-1,1]$, positive on the interior, of integral one and with
nonnegative Fourier transform. One may convolve an even positive
bump on $(-1/2,1/2)$ with itself and normalize. Give rows the
probability proportional to $W(t/w)$, denoted by $\Pr_D$.
For a finite abelian group $F$ and $a\in F^\PP$ set
\[
 d_D(a)=\min_{\lambda\in\Hom(G,F)}\frac1n
             \#\{p\in\PP:a_p\ne\lambda([\pp_p])\},
 \qquad a(v)=\sum_p v_pa_p.
\]
The following assertion uses the same parameters and exceptional
set as Theorem~\ref{paper-thm:main} after a possible enlargement by
$O(X^\theta)$ fields.

\begin{thm}[Stability and concentration]\label{paper-thm:stab}
Uniformly over finite abelian groups $F$ and all labels,
\begin{equation}\label{paper-eq:hamming}
 \Pr_D(a(v)\ne0)\asymp\min(1,k d_D(a)).
\end{equation}
For every prime $\ell$, every $a\in\F_\ell^\PP$ and $d_D(a)>0$,
\begin{equation}\label{paper-eq:sharp}
 \Pr_D(a(v)=0)\le \frac1\ell+
                \frac{C}{\sqrt{k d_D(a)}}.
\end{equation}
The constant is independent of the prime, which may grow arbitrarily
with $X$. Both statements hold field by field under \textup{(H-all)}
as in Theorem~\ref{paper-thm:main}.
\end{thm}

To distinguish data fixed before the field is chosen, let
$b(p)\in F$ be given for \emph{every} prime in $(Y,2Y]$. Allow
signs $\sigma_p=\pm1$ chosen separately in every field, and put
$a_p=\sigma_pb(p)$ on $\PP$. Let $\Pr_D^0$ denote the law of
$k$ independent uniform choices from the $2n$ signed primes,
with replacement, with $v$ the sum of the signed coordinate vectors.
Thus no condition of principality or on the real coordinate is
imposed on $\Pr_D^0$.

\begin{thm}[Fixed labels across discriminants]\label{paper-thm:templates}
For each fixed choice of the group and the labels $b$, outside
$O(X^\theta)$ exceptional odd-class-number discriminants,
\begin{equation}\label{paper-eq:compare}
 \sup_{\sigma,\,z\in F}
 \left|\Pr_D(a(v)=z)-\Pr_D^0(a(v)=z)\right|\ll k^2/n .
\end{equation}
Both $F$ and $b$ may depend on $X$. The implicit constants are
uniform. The exceptional set can depend on $b$. The same conclusion
holds for a prescribed list of at most $X^u$ choices with at most
$O(X^{\theta+u})$ exceptions.
\end{thm}

For instance, take $F=\F_\ell$ and suppose that $b$ is nonzero
on at least a fixed fraction of $\PP$. For the fields in
Theorem~\ref{paper-thm:templates}, even the best choice of signs has
return probability at zero at most $1/\ell+O(k^{-1/2})$.
Section~\ref{paper-sec:gauss} explains why moving the supremum over
$b$ inside the field average is a substantive additional problem.

\subsection{Background and strategy}

The exact sequences relating ideals, units and the Arakelov class
group are classical, as is describing the class group by a lattice
of relations \cite{Sch,Rel}. Prime generation under a Riemann
hypothesis has a long history \cite{BD}. Our question concerns
\emph{which rows} generate that lattice. We require a single length,
distinct underlying primes in a dyadic interval and generators in
a small archimedean box, and also ask for the length needed to
recover a fundamental unit. The earlier manuscript \cite{Prev}
studies bounded products covering a class group, prime ideals in
logarithmic intervals and unit repetitions. Coverage in a finite
group need not imply integral generation of its lattice of relations.

We use three ideas suggested by the arithmetic tensor curve papers.
The phase of a prime retains a continuous coordinate
\cite[example on $\Q(\sqrt3)$]{ATCI}. The integral computation on
the trivial line at zero in \cite{ATCXV} retains a finite kernel of
order $p^{v_p(h)}$ even after the ratio of volume comparisons has
become a unit. Finally, the simultaneous column counts of
\cite{XVIB} use many prime factors to obtain fine resolution on
several id\`ele class groups. We adapt the last method to a
growing length at polylogarithmic primes. The proof below uses the
ordinary quotient at the real signs, a packing argument for half
of a product, and a path that traverses the auxiliary prime steps
in reverse order. The path supplies integral equalities without
division by a determinant. The proof of \eqref{paper-eq:hamming} instead
uses all characters of a finite target at once.

\section{The phase and a bound across fields}\label{paper-sec:input}

Let $J_K$ be the group of fractional ideals with the discrete
topology and put
\[
 C_D=(J_K\times\R)/\{((\alpha),-t(\alpha)):\alpha\in K^\times\}.
\]
Write its operation additively, $x(\aaI)$ for the image of
$(\aaI,0)$ and $\iota(s)$ for that of $(\OO,s)$. We have
\begin{equation}\label{paper-eq:phase}
 0\longrightarrow\R/R\Z\xrightarrow{\ \iota\ }C_D
       \longrightarrow G\longrightarrow0,\qquad
 x((\alpha))=\iota(t(\alpha)).
\end{equation}
In particular, $x(\bar\aaI)=-x(\aaI)$. We use Haar probability,
which on each circle is $ds/V$. Write $x_p=x(\pp_p)$.
Then \eqref{paper-eq:lattice} amounts to
$\sum_p v_p x_p=\iota(t)$.

For $\chi\in\widehat C_D$ define its frequency by
$\chi(\iota(s))=\exp(\ii\tau_\chi s)$. Every
$\tau\in(2\pi/R)\Z$ occurs with $h$ extensions. Indeed the
corresponding character of principal ideals extends to $J_K$
since the circle group is divisible, and the possible extensions
differ by characters of $G$. The values on ideals define an
unramified unitary Hecke character, with even real parameters
$\pm\tau_\chi/2$ up to sign convention. The only pure norm twist
in this family is the identity. In particular
\begin{equation}\label{paper-eq:number}
 \#\{\chi:|\tau_\chi|\le T\}\ll V(1+T),\qquad
 V\ll \sqrt X\log X.
\end{equation}
We use only $R\gg\log X$ and the elementary upper bound for
$L(1,\chi_D)$ here.

Use also each of the six intervals obtained by dividing $(Y,2Y]$
into six equal pieces. A pool is either the full set $\PP$ or
its restriction to one such interval. On any pool let $\mu$ be
the distribution of $x=\pm x_p$, with the prime and the two
signs chosen uniformly. Write $\widehat\mu(\chi)=\E\chi(x)$.
The coefficients are real. The same symbol will be used for a
measure in a pool when the pool is clear.

\subsection{An elementary form of a large sieve}

We supply the cross-field estimate with one character per
discriminant. The use of a positive kernel is related to
\cite{PT,Prev}. Removing the ramified primes in the kernel suffices
here. For a character of $C_D$ put
\[
 a_\chi(m)=\sum_{\N\aaI=m}\chi(x(\aaI)),\qquad
 a_\chi^*(m)=\1_{(m,D)=1}a_\chi(m).
\]
The sum is over integral ideals. Thus at an unramified split prime
$a_\chi^*(p)=2\Re\chi(x_p)$, and at an inert prime it is zero.

\begin{lem}\label{paper-lem:LS}
Take $M$ distinct discriminants in $(X,2X]$, with one character
$\chi$ per discriminant, satisfying $\chi^2\ne1$ and
$|\tau_\chi|\le T$, $T\ge1$. For $N\ge2$ and any $\eta>0$,
\begin{equation}\label{paper-eq:large}
 \sum_\chi\left|\sum_{m\le N}b_m a_\chi^*(m)\right|^2
 \ll_\eta (NXT)^\eta (N+MX^2T^2)\sum_{m\le N}|b_m|^2 .
\end{equation}
The analogous bound holds for one primitive quadratic Dirichlet
character $\chi_D$ per field.
\end{lem}
\begin{proof}
For a pair $\chi,\chi'$ of discriminants $D,D'$ set
\[
 C_{\chi,\chi'}(m)=
 \sum_{d^2r=m}\chi_D(d)\chi_{D'}(d)
                     a_\chi^*(r)\overline{a_{\chi'}^*(r)} .
\]
For each $m$ this is a sum of positive semidefinite rank-at-most-one
matrices, including the term $d=1$. Also
$C_{\chi,\chi}(m)\ll_\eta m^\eta$ by the divisor bound.

For $D\ne D'$ let $E=K_DK_{D'}$ and
$\Omega=(\chi\circ\N_{E/K_D})(\overline{\chi'}\circ\N_{E/K_{D'}})$
on ideals. Then
\begin{equation}\label{paper-eq:biq}
 \sum_{m\ge1} C_{\chi,\chi'}(m)m^{-s}
 = L_E^{(DD')}(s,\Omega),\qquad \Re s>1 ,
\end{equation}
where the superscript deletes Euler factors over $p\mid DD'$.
At those primes all the positive-degree coefficients vanish.
Elsewhere let $\alpha,\beta$ and $\alpha',\beta'$ be the two
local parameters, with pairwise products within each field
$\chi_D(p)$ and $\chi_{D'}(p)$. Geometric summation gives
\[
 \sum_{j\ge0}a_\chi(p^j)\overline{a_{\chi'}(p^j)}z^j
 =\frac{1-\chi_D(p)\chi_{D'}(p)z^2}
 {\prod_{\xi\in\{\alpha,\beta\},\,\xi'\in\{\alpha',\beta'\}}
       (1-\xi\overline{\xi'}z)} .
\]
The parameter lists include multiplicities. The numerator cancels
against the $d$-sum. If both primes split, the four factors are
exactly the four choices above $p$. If one is inert its parameters
are $1,-1$, yielding the factors of degree two. If both are
inert there are two primes of degree two, with character value
one at both. This proves \eqref{paper-eq:biq}.

The character $\Omega$ is unramified at finite places, with
archimedean parameters $(\pm\tau_\chi\pm\tau_{\chi'})/2$.
If a norm twist, all four parameters must be equal and hence zero.
For an ideal of $K_D$ extended to $E$ its norm back is the square
and its norm to $K_{D'}$ is extended from $\Q$. Thus triviality
would imply $\chi^2=1$. The complete $L$-function has no pole.
The products of integral bases span an order of discriminant
$D^2(D')^2$, whence $|\operatorname{disc} E|\ll X^4$.

Choose a smooth nonnegative majorant of $[1,2]$ supported in
$(1/2,3)$, and denote it by $U$. Mellin inversion and the Hecke
functional equation \cite{Tate,IK} give for $H\ge 1$ and
$D\ne D'$
\[
 \left|\sum_m C_{\chi,\chi'}(m) U(m/H)\right|
       \ll_\eta X^2T^2 (XT)^\eta .
\]
Indeed shift to $\Re s=-\eta'$ for sufficiently small $\eta'>0$.
There the dual series converges absolutely, the conductor factor
is $O(X^{2+4\eta'})$ and Stirling bounds the gamma ratio by
$O_{\eta'}((1+|\Im s|+T)^{2+4\eta'})$. The deleted Euler factors
cost at most $4^{O(\omega(DD'))}(DD')^{4\eta'}$,
where $\omega$ counts distinct prime divisors. The rapid decay
of $\widetilde U$ justifies the integral, using the standard
polynomial growth in vertical strips. For the Dirichlet version
use the rank-one kernels $\chi_D(m)\chi_{D'}(m)$ directly.
Their product character is nonprincipal off the diagonal, has
primitive conductor at most $DD'$ and has the same harmless
local deletions. The diagonal is bounded by $1$.

The dual quadratic form for $H\le m<2H$ is bounded by the form
with the smoothed kernels by positivity. The diagonal contributes
$\ll_\eta H^{1+\eta}\sum|v_\chi|^2$, the other terms at most
$\ll_\eta MX^2T^2(XT)^\eta\sum|v_\chi|^2$ by Cauchy--Schwarz.
Dyadic summation with a smaller $\eta$, and duality, prove
\eqref{paper-eq:large}.
\end{proof}

\begin{lem}[Amplification]\label{paper-lem:amplify}
Let $U_0=B+1$, $C_0=6+2B$, and take
\[
 b=\frac{A\theta}{32C_0}.
\]
For $A$ sufficiently large, for each prescribed sequence
$|u_p|\le1$ indexed by primes of a fixed interval
$J\subseteq(Y,2Y]$, at most $O(X^{\theta/2})$ discriminants
admit a character $\chi^2\ne1$, $|\tau_\chi|\le X^{U_0}$, with
\begin{equation}\label{paper-eq:largevalue}
 \left|\sum_{p\in J}u_p a_\chi^*(p)\right|
       > (Y/\log Y)L^{-b}.
\end{equation}
The same holds for $\chi_D(p)$ in place of $a_\chi^*(p)$.
\end{lem}

\begin{proof}
Suppose we can choose $M=\lfloor X^{\theta/2}\rfloor$
offending discriminants and one such character per discriminant.
Write $P=Y/\log Y$ and $j=\lfloor C_0 L/\log(2Y)\rfloor$.
For $z_p=u_p a_\chi^*(p)$ and $S=\sum z_p$, the sum over ordered
$j$-tuples of \emph{distinct} primes of the products $z_{p_1}
\cdots z_{p_j}$ is $(1+o(1))S^j$ on these discriminants.
For clarity, by the permutation form of Newton's identities,
the ratio to $S^j$ is the signed sum over permutations of
$\prod_{\mathcal C}(\sum_p z_p^{|\mathcal C|})/S^{|\mathcal C|}$
with one factor for each cycle. A cycle of length $r\ge2$ contributes
in absolute value at most $(C L^{2b}/P)^{r-1}$ since
$|z_p|\le2$ and $\#J\ll P$ when counting primes. There are at most
$j^{2d}$ permutations of cycle deficit $d$, by decomposition into
$d$ transpositions. Since $j^2 L^{2b}/P=o(1)$, all nonidentity
terms together are $o(1)$.

The distinct sum has the form in Lemma~\ref{paper-lem:LS} with
$N=(2Y)^j=X^{C_0+o(1)}$ and coefficient norm squared at most
$j!(C P)^j$, by multiplicativity on coprime arguments. The second
term in \eqref{paper-eq:large} is $o(N)$. Thus for each sufficiently
small fixed $\eta'>0$ we have
\[
 M\ll_{\eta'} X^{C_0+\eta'+o(1)} j!(C L^{2b}/P)^j
       \le X^{C_0(1+2b)/A+\eta'+o(1)} .
\]
Since $2b C_0/A=\theta/16$, this is a contradiction for large
fixed $A$ and small $\eta'$. The quadratic case is identical.
\end{proof}

Apply the lemma to the sequences $1$ in each interval. By the
prime number theorem, after the $O(\log X)$ possible ramified
primes are discarded, the number of split primes in each interval
is asymptotic to half its prime count. For odd $h$, every
$\chi\ne1$ satisfies $\chi^2\ne1$, since an order two character
must vanish on the connected circle in additive notation.
Therefore in all seven pools, outside one set of
$O(X^{\theta/2})$ fields,
\begin{equation}\label{paper-eq:bias}
 \sup_{\chi\ne1,\,|\tau_\chi|\le X^{B+1}}
                   |\widehat\mu(\chi)|\ll L^{-b}.
\end{equation}
We call these the good fields. This use of oddness is the only
one needed in the unconditional form of Theorems~\ref{paper-thm:main}
and \ref{paper-thm:stab}.

\subsection{A pointwise alternative under (H-all)}\label{paper-sec:grh}

Here are details for dyadic intervals under (H-all), also for the
fixed-degree fields used below. If the discriminant, finite
conductor norm and absolute archimedean parameters are at most a
fixed power of $X$ and the degree is bounded, a unitary character
$\xi$ trivial on the diagonal norm section satisfies
\begin{equation}\label{paper-eq:explicit}
 \sum_{\substack{N\mathfrak P\in J\\\deg\mathfrak P=1}}
       \xi(\mathfrak P)
 =\1_{\xi=1}\int_J\frac{du}{\log u}
      +O(\sqrt Y\log X\log(2Y)).
\end{equation}
Here the character is primitive, its ramified primes are omitted and
$J$ is any one of the fixed intervals. For the trivial character
one uses the Dedekind zeta function. To obtain this bound use the
classical explicit formula \cite{IK,Tate} with the following
smoothing. In the variable $u/Y$ round the two endpoints within
$\Delta=Y^{-1/2}$ and divide by $\log u$. The scaled Mellin
transform on $0\le\Re s\le1$ is bounded by
\[
 \frac{C_j}{\log Y}(1+|\Im s|)^{-1}(1+\Delta|\Im s|)^{-j},
\]
by integrating by parts using the $L^1$ bounds for the derivatives
of the cutoff. The zero count on a unit interval at height $t$
is $O(\log(X(2+|t|)))$, uniformly by the conductor and gamma
factors. Under (H-all) summing the transforms times $\sqrt Y$
gives \eqref{paper-eq:explicit}, with room to spare.
Equivalently shift the integral for the logarithmic derivative
to $\Re s=-1/4$, where the functional equation bounds it by
$O(\log(X(2+|\Im s|)))$ in the even unramified archimedean cases
used here. Trivial zeros on the imaginary axis and the new
integral are absorbed by the same bound. The endpoint errors
are $O(\sqrt Y+1)$ by counting integers, and the prime powers
and residue degrees above one cost $O(\sqrt Y\log(2Y))$.

For $K_D$, the degree-one primes away from ramification occur
in the two orientations over each split prime. The possible
ramification contributes $O(\log X)$. Thus \eqref{paper-eq:bias} and
the stated pool counts hold for every sufficiently large $D$
under (H-all), with any fixed $b<(A-2)/2$. This includes the $b$
of Lemma~\ref{paper-lem:amplify}.

\section{Resolving short arcs with half-products}\label{paper-sec:pack}

Let $v_0=1/2+B$, $m=(k-1)/2$ and
$T_*=X^{B+\delta}$, where $\delta>0$ will be small.
We need a bound for a sum of absolute moments, stronger than
bounding every coefficient by \eqref{paper-eq:bias} and then using
\eqref{paper-eq:number}. The gain comes from an archimedean packing
bound at small norm.

\begin{lem}[Packing]\label{paper-lem:packing}
Let $r=\lfloor v_0 L/\log(2Y)\rfloor$ and let $n_0$ denote the
number of primes in the pool. For $X$ sufficiently large,
\[
 \sum_{|\tau_\chi|\le T_*}|\widehat\mu(\chi)|^{2r}
       \ll V T_* (2r-1)!!\,(2n_0)^{-r}
       \le X^{\delta+v_0/A+o(1)}.
\]
\end{lem}
\begin{proof}
Record an ordered signed $r$-tuple by its net vector $v$.
Upon cancelling opposite occurrences of the same prime, the
remaining product is an integral ideal $I_v$ of norm at most
$H=(2Y)^r\le X^{v_0}$. Its phase is unchanged since rational
ideals have zero phase. It uses at most one orientation at each
prime, with arbitrary multiplicity.

Any interval of length $C/T_*$ in a single component contains
the phases of at most two different net vectors. Indeed, relative
to one reference ideal, write the others as its principal
multiples with $t$ chosen in that interval translated to the
reference point. Among three such ideals two multipliers have
the same sign of their field norm. For these two, $I_v\bar I_{v'}$
has a generator $\alpha$ of positive norm, with
$|t(\alpha)|\le C/T_*$. The generator is integral since the ideal
is integral. Consequently
\[
 |\alpha-\bar\alpha|\le 2H\sinh(C/T_*)=o(\sqrt D).
\]
A nonrational algebraic integer has embedding difference at least
$\sqrt D$. A rational generator forces the same signed exponent
at each prime, a contradiction. The factor two allows both signs
of the norm in the ordinary quotient.

For the Fourier bound periodize $W(T_*s/c)$ on the identity
component and extend by zero elsewhere, with a sufficiently small
fixed $c>0$. Its coefficients are nonnegative and at least
$c'/(V T_*)$ on the indicated frequencies. Integrate against the
difference of two independent $r$-fold sums. If $p_v$ is the
probability of a net vector, the packing bound and
$2p_vp_{v'}\le p_v^2+p_{v'}^2$ give an upper bound
$O(\sum_v p_v^2)$ for this integral. Equality of the two vectors
requires that the $2r$ signed letters, after reversing one sum,
pair into opposite letters. There are $(2r-1)!!$ possible
pairings and each costs $(2n_0)^{-r}$. This proves the first
bound. For the second,
$\log n_0=A l+o(l)$, $\log(2r)=l+o(l)$ and
$\log(VT_*)\le(v_0+\delta+o(1))L$.
\end{proof}

\begin{lem}[Moment margin]\label{paper-lem:margin}
For $A$ large enough there are $\delta,\kappa>0$ such that
uniformly in all seven pools of every good field,
\begin{equation}\label{paper-eq:moment}
 \sum_{\substack{\chi\ne1\\|\tau_\chi|\le T_*}}
       |\widehat\mu(\chi)|^{j}\ll X^{-2\delta}
 \quad\text{for every integer }j\ge (1-\kappa)k.
\end{equation}
\end{lem}
\begin{proof}
Choose $\kappa>0$ so small that
$(1-\kappa)(2v_0+\eps/2)>2v_0+\eps/4$.
Then $j-2r\ge(\eps/(4A)+o(1))L/l$ at the smallest such $j$.
Use Lemma~\ref{paper-lem:packing} for $2r$ factors and
\eqref{paper-eq:bias} for the remaining ones. The exponent of $X$
is at most
\[
 \delta+v_0/A-\frac{\eps\theta}{128C_0}+o(1).
\]
For instance take $0<\delta<\min(1/4,\eps\theta/(1024 C_0))$
and $A$ sufficiently large that $v_0/A<\delta$. Increasing $j$
can only decrease the sum.
\end{proof}

\subsection{Two consequences of the margin}

Choose $\gamma=\delta/4$ and put
\[
 \rho=wX^{-\gamma}/20 .
\]
If $F$ is a fixed smooth compactly supported function on $\R$,
let $F_u$ denote the periodization of $F(s/u)$ on the identity
circle and zero on the other components. With
$\widehat F(y)=\int_\R F(s)\exp(-\ii y s)\,ds$, the coefficient
at $\chi$ is $(u/V)\widehat F(u\tau_\chi)$. For $u=w$ or
$u=\rho$, \eqref{paper-eq:number} and rapid decay show that for
every fixed $J>0$,
\begin{equation}\label{paper-eq:tail}
 \sum_{|\tau_\chi|> T_*}|\widehat F(u\tau_\chi)|\ll_{F,J} X^{-J}.
\end{equation}
Indeed $uT_*\gg X^{\delta-\gamma}$, and one may sum on
dyadic intervals with an arbitrarily high fixed decay exponent.
Therefore for an independent sum $S_j$ of $j\ge(1-\kappa)k$
letters from one pool,
\begin{equation}\label{paper-eq:uniform}
 \frac{V}{u}\E F_u(S_j-z)=\widehat F(0)+O_F(X^{-2\delta})
                \quad(z\in C_D).
\end{equation}
In particular smooth counts with up to four fixed letters have
relative error $O(X^{-2\delta})$ for $F=W$. Conditional on a
return with this weight, repetitions of underlying primes cost
$O(k^2/n_0)$ by fixing two letters and applying a union bound.
For fixed distinct prescribed letters the same relative bound
holds, by fixing at most two more letters. These arguments apply
to the signed primes before the distinctness requirement.

Secondly, smooth $S_m$ by adding $\iota(s)$ with probability
density $\rho^{-1} W(s/\rho)\,ds$ and write $f_m$ for the resulting
density with respect to Haar probability. Plancherel gives
\[
 \|f_m-1\|_2^2=
 \sum_{\chi\ne1}|\widehat\mu(\chi)|^{2m}
                    |\widehat W(\rho\tau_\chi)|^2
            \ll X^{-2\delta},
\]
using $2m=k-1$. Discard tuples with a repeated prime. This
removes mass $O(k^2/n_0)$ from the smoothed probability. In
particular in each pool the set
\begin{equation}\label{paper-eq:goodset}
 H_{\rm pool}=\{z:z\text{ differs from a sum of }m\text{
 distinct-prime letters by }\iota(s),\ |s|<\rho\}
\end{equation}
has Haar probability $1-O(X^{-\delta}+k^2/n_0)=1-o(1)$.
This is a large-measure statement. It need not give a point of
the set at every specified position of one specified circle.

\section{An integral path with prescribed displacement}\label{paper-sec:path}

We first give the measure argument that allows us to use
\eqref{paper-eq:goodset} for a path of arbitrarily many steps.
Let $\nu$ be the distribution of a signed prime phase from the
sixth pool, smoothed by the same noise of size $\rho$.
On the mean-zero subspace of $L^2(C_D)$ convolution by $\nu$
has norm $o(1)$, by \eqref{paper-eq:bias} up to $T_*$ and the decay
of $\widehat W$ thereafter.

\begin{lem}\label{paper-lem:walk}
Let $E_0,\ldots,E_M$ be measurable sets of Haar probability at
least $9/10$ in a compact abelian group. If convolution with a
probability $\nu$ has norm at most $1/4$ on mean-zero functions,
there exists a path $z_0,\ldots,z_M$ with $z_i\in E_i$ and
successive increments drawn from any full-measure set for $\nu$.
This holds for every finite $M$.
\end{lem}
\begin{proof}
Starting with $E_M$, work backwards. If the set of possible next
points has measure $a\ge1/2$, the function giving the probability
of landing in it has mean $a$ and variance at most $a(1-a)/16$.
Thus the set where the probability is zero has measure at most
$1/16$. Intersect the set of positive probabilities with $E_i$.
The measure remains greater than $1/2$. This recursion leaves
a starting point, and at each step a suitable increment can be
chosen with the prescribed full-measure restriction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{paper-thm:main}]
The split prime classes generate $G$. Otherwise a nontrivial
character of the finite quotient would have frequency zero and
$\widehat\mu=1$, contradicting \eqref{paper-eq:bias}. The norm bound
follows from $(2Y)^k=X^{1+2B+\eps/2+o(1)}$.
We now prove \eqref{paper-eq:q}, which gives both integral equalities
in \eqref{paper-eq:index} by projection. Put $s=\|v\|_1$,
$M=(q-s)/2$ and $a=t/q$. Then $M\ge s$ and $M\ge1$.
Let $x(u)=\sum_p u_p x_p$ on integer vectors. Prepare $s$
signed coordinate vectors with sum $-v$, called prescribed steps.

\paragraph{The order of the steps.}
Travel along the indices $0,1,\ldots,M$ and then back to zero.
Before leaving each of $0,\ldots,s-1$ on the outward journey
insert one stationary step with the next prescribed vector.
This gives $q$ edges on a cycle, with the terminal vertex
identified with the initial one. Write $i_j$ for the index at
vertex $j$ ($0\le j\le q$), and $d_j$ for the sum of prescribed
vectors used strictly before the edge from $j$ to $j+1$.
Thus $d_0=0$ and $d_q=-v$. Index $i$ occurs at most three
times among vertices $0\le j<q$.

Assign each vertex a pool from the first five, requiring adjacent
vertices to have different pools. Also forbid at a vertex the
pools of prescribed primes on either incident edge. This is
possible by greedy coloring in any order, since there are at
most two forbidden pools and at most two colored neighbors.
This applies also to a cycle with two parallel edges.

\paragraph{Positions for the half-products.}
Use variables $z_0,\ldots,z_M\in C_D$. At vertex $j$ require
\[
 y_j=z_{i_j}+x(d_j)+\iota(ja)\in H_{\mathrm{pool}(j)} .
\]
One has $y_q=y_0$ by $x(v)=\iota(t)$. For each index $i$
these conditions on $z_i$ are an intersection of at most three
translates of sets in \eqref{paper-eq:goodset}, of measure $1-o(1)$
uniformly in $i,q,v,t$. Lemma~\ref{paper-lem:walk} chooses all the
$z_i$ with
\[
 z_{i+1}-z_i=x(c_i')+\iota(\xi_i'),\quad
 c_i'\text{ a signed letter in pool six},\quad |\xi_i'|<\rho .
\]
On forward edges use $(c_i',\xi_i')$, on the corresponding
backward edges use $(-c_i',-\xi_i')$, and on a stationary edge
use its prescribed vector and zero noise. Denote the resulting
pairs by $(c_j,\xi_j)$. Thus
\[
 y_{j+1}-y_j=x(c_j)+\iota(a+\xi_j),\qquad
 \sum_{j<q} c_j=-v,\qquad \sum_{j<q}\xi_j=0 .
\]

\paragraph{Exact addition.}
For each $j$ take a vector $u_j$ of $m$ signed letters on distinct
primes in the assigned pool with $x(u_j)=y_j+\iota(e_j)$,
$|e_j|<\rho$. Use $u_q=u_0$ and $e_q=e_0$. The edge gives the pair
\begin{equation}\label{paper-eq:edge}
 \big(u_{j+1}-u_j-c_j,\quad a+\xi_j+e_{j+1}-e_j\big).
\end{equation}
The three supports are pairwise disjoint by the coloring and
the sixth-pool rule. Hence the vector has exactly $2m+1=k$
entries in $\{\pm1\}$, all others zero. Its phase is the image
under $\iota$ of the displayed real number. That number differs
from $a$ by at most $3\rho<X^{-\gamma}w/2$ and lies strictly in
$(-w,w)$. The definition of $C_D$ now gives a generator with this
exact coordinate. Multiplying by the rational factors for the
negative entries gives a generator of $I(u_{j+1}-u_j-c_j)$.
Thus \eqref{paper-eq:edge} belongs to $\WW_D$. Summing gives $(v,t)$
as an equality in $\Z^\PP\times\R$.

A positive circuit has real sum in $R\Z_{>0}$, so its length
must exceed $R/w$. Apply the construction to $(0,R)$ with the
even $q$ on the right of \eqref{paper-eq:gir}. Since $R/w\to\infty$,
$a/w\to1$ and each coordinate in \eqref{paper-eq:edge} is positive.
This proves \eqref{paper-eq:gir}. The proof used only the pool counts,
\eqref{paper-eq:bias} and its consequences, which proves the pointwise
assertion under (H-all).
\end{proof}

\begin{cor}[A length determined by the signed rows]\label{paper-cor:only}
Let $r_D$ be the least number of projected rows with positive
real coordinate whose sum in $\Z^\PP$ is zero. No comparisons
of their real magnitudes are required. Then
\[
 r_D=g_D,\qquad
 0<\frac{w r_D}{V}-\frac1h
       \le \frac{X^{-\gamma}}{h(1-X^{-\gamma})}+\frac{2w}{V}.
\]
In particular, in the odd family $h=1$ if and only if $w r_D>V/2$
for all sufficiently large good fields.
\end{cor}
\begin{proof}
Positive rows are characterized by $|\alpha|>|\bar\alpha|$.
Since $0<t<w$ for each of them, a zero vector sum already
forces a positive unit period. Now use \eqref{paper-eq:gir} and
$V=hR$. If $h>1$ in this family then $h\ge3$.
\end{proof}

The conclusion concerns the length of an integral circuit.
A nonzero real dependence of the vectors with positive
coefficients gives no comparable lower bound on this length.

\section{Fourier analysis of one return}\label{paper-sec:stability}

Take the full pool. View a signed letter as $s=\pm e_p$, with
$e_p$ a coordinate vector, and write $x(s)=\pm x_p$.
A function $f$ of the letters has modulus one and satisfies
$f(-s)=\overline{f(s)}$. Set
\[
 A_\chi(f)=\E_s f(s)\overline{\chi(x(s))}\in[-1,1],\qquad
 F_f(v)=\prod_p f(e_p)^{v_p}.
\]
All norms of functions of the letters use the uniform probability.
For $|\tau_\chi|,|\tau_{\chi'}|\le X^{B+1}/2$ and $\chi\ne\chi'$,
\begin{equation}\label{paper-eq:separate}
 \|\chi(x(\cdot))-\chi'(x(\cdot))\|_2^2
    =2-2\widehat\mu(\chi\overline{\chi'})=2+o(1).
\end{equation}
We henceforth suppress $x(\cdot)$ in these norms.

\begin{lem}[Isolation of a frequency]\label{paper-lem:isolate}
There is a constant $c>0$ such that, with
$E_X=k^2/n+\ee^{-ck}+X^{-\delta}$,
\begin{equation}\label{paper-eq:one}
 \E_D F_f(v)
   = \sum_{\substack{|\tau_\chi|\le T_*\\|A_\chi(f)|>9/10}}
      \widehat W(w\tau_\chi) A_\chi(f)^k +O(E_X).
\end{equation}
The sum has at most one term in total, for large $X$.
We have $E_X\ll k^2/n=o(k^{-1/2})$ when $A$ is sufficiently large.
\end{lem}

\begin{proof}
For independent letters with replacement, Fourier inversion,
using the evenness of $W$, gives
\begin{equation}\label{paper-eq:twist}
 \frac Vw\,\E\left[W_w(S_j)\prod_{i=1}^j f(s_i)\right]
       =\sum_{\chi}\widehat W(w\tau_\chi) A_\chi(f)^j .
\end{equation}
Take an even $j$ in $[(1-\kappa)k,(1-\kappa/2)k]$.
Every term is nonnegative, while the absolute value of the left
side is at most $1+O(X^{-2\delta})$ by \eqref{paper-eq:uniform}. Thus
in \eqref{paper-eq:twist} with exponent $k$, all terms with
$|A_\chi(f)|\le9/10$ together cost $O((9/10)^{k-j})$.
The tail is bounded by \eqref{paper-eq:tail}. Two distinct large terms
would place $f$ within $\sqrt{1/5}$ of two signed characters.
Distinct signed characters in the cutoff have mutual distance
at least $\sqrt{2-o(1)}$ by \eqref{paper-eq:separate}, also for
opposite signs on the same character. This is impossible.

Divide by the unweighted return mass as evaluated in
\eqref{paper-eq:uniform}. Discarding tuples with repeated primes
changes the expectation of a function bounded by one by
$O(k^2/n)$. The remaining ordered tuples give each row the same
multiplicity $k!$ before weighting. This proves \eqref{paper-eq:one}.
\end{proof}

\begin{proof}[Proof of \eqref{paper-eq:hamming}]
Write $\Delta=\Pr_D(a(v)\ne0)$. For $\psi\in\widehat F$, use
$f_\psi(e_p)=\psi(a_p)$ and extend to signed letters. The
symmetry of the rows gives $\E_D F_{f_\psi}\ge1-2\Delta$.
Suppose first that $\Delta$ is at most a sufficiently small
absolute constant. Since $k$ is odd and $\widehat W\ge0$,
Lemma~\ref{paper-lem:isolate} gives a character $\chi_\psi$ of frequency
at most $T_*$ in absolute value with
\begin{equation}\label{paper-eq:close}
 \|f_\psi-\chi_\psi\|_2^2=2(1-A_{\chi_\psi}(f_\psi))
                       \ll (\Delta+E_X)/k .
\end{equation}
Indeed $A_{\chi_\psi}(f_\psi)^k\ge1-2\Delta-O(E_X)$, since
$\widehat W\le1$. The chosen characters must multiply exactly.
The triangle inequality places
$\chi_\psi\chi_{\psi'}$ within $o(1)$ of $\chi_{\psi\psi'}$,
and their frequencies permit the use of \eqref{paper-eq:separate}.
Consequently $\psi\mapsto\chi_\psi$ is a homomorphism. Its
frequency map is a homomorphism from a finite group into $\R$
and must be zero. Hence all the characters factor through $G$.
Finite duality gives $\lambda:G\to F$ with
$\chi_\psi(x_p)=\psi(\lambda([\pp_p]))$ for every $p,\psi$.
Averaging \eqref{paper-eq:close} over $\psi$ by orthogonality proves
$d=d_D(a)\ll(\Delta+E_X)/k$.

To remove the additive error, subtract a nearest exact labeling.
Let $Z$ count the number of erroneous letters in a row.
By the one- and two-position counts after \eqref{paper-eq:uniform},
\begin{equation}\label{paper-eq:hits}
 \E_D Z=(1+o(1))kd,\qquad
 \E_D Z(Z-1)\le(1+o(1))k^2d^2.
\end{equation}
These bounds are uniform down to a single incorrect letter.
Exactly one error forces failure and no error allows none, so
\[
 \E_D Z-\E_D Z(Z-1)\le\Delta\le \min(1,\E_D Z).
\]
For the small constant above, $kd$ is sufficiently small to
absorb the quadratic term. If $\Delta$ is larger, the lower
bound is automatic and the same upper bound always applies.
\end{proof}

\subsection{Uniformity over prime orders}

\begin{proof}[Proof of \eqref{paper-eq:sharp}]
Use $f_j(e_p)=\exp(2\pi\ii j a_p/\ell)$,
$j\in\F_\ell$. For $0<u\le1/10$ let
\[
 J_u=\{j:\text{some }|\tau_\chi|\le T_*
                          \text{ has } A_\chi(f_j)\ge1-u\}.
\]
This set contains zero. We claim, with $d=d_D(a)>0$, that
\begin{equation}\label{paper-eq:level}
 \frac{|J_u|-1}{\ell}\ll k^{-1/2}+\sqrt{u/d}.
\end{equation}
Let $r=(|J_u|-1)/\ell$. We may assume $r>k^{-1/2}$.
Cauchy--Davenport gives every element of $\F_\ell$ as a sum of
$h_0=\lceil(\ell-1)/(|J_u|-1)\rceil\le2/r$ members of $J_u$.
Use one representation for each element. Multiplication of the
associated characters gives a character $\chi_j$ of absolute
frequency at most $h_0T_*$ with
$\|f_j-\chi_j\|_2\le h_0\sqrt{2u}$.
If $h_0\sqrt{2u}\ge 1/4$, then $r\ll\sqrt{u}$ and the claim
follows. Otherwise the characters multiply exactly as above,
since $3h_0T_*<X^{B+1}/2$ for large $X$. Frequency zero and
orthogonality now give $d\le h_0^2 u$. This proves \eqref{paper-eq:level}.

In \eqref{paper-eq:one} the negative terms can be omitted for an upper
bound. For $j\ne0$ put $u_j=1-A_\chi(f_j)$ when there is a
positive term and $u_j=+\infty$ otherwise. This term is at most
$\exp(-ku_j)$. The trivial character of $\F_\ell$ contributes
$1/\ell$ to the zero probability. By orthogonality the excess
is bounded by
\[
 O(E_X)+\int_0^{1/10} k\ee^{-ku}\frac{|J_u|-1}{\ell}\,du
           +\ee^{-k/10}\ll (kd)^{-1/2}.
\]
This includes $\ell=2$ since we only used positive terms in
the odd moment.
\end{proof}

\begin{rem}[Scale of the error]\label{paper-rem:sharp}
For good fields the order $k^{-1/2}$ at fixed positive distance
cannot be improved uniformly for large primes. Take $\ell>\max(h,2k)$,
and give each prime independently label $0$ with probability $1/2$
and each of $1,-1$ with probability $1/4$. Each supported row
has independent symmetric summands under this random choice.
The probability of sum zero is $4^{-k}\binom{2k}{k}$ by the
generating function $(z^{-1}+2+z)^k/4^k$. The probability that
fewer than $n/3$ labels are nonzero is exponentially small in $n$.
Since $\Hom(G,\F_\ell)=0$, some deterministic labeling with
$d_D(a)\ge1/3$ has return probability at least
$(1-o(1))/\sqrt{\pi k}$.
\end{rem}

\section{How much can be removed?}\label{paper-sec:resilience}

For a subset $\mathcal A\subseteq\WW_D$, let $M_{\mathcal A}$
be its integral span in $\LL_D$. Write $e=(0,R)$ for the
primitive vertical vector. The following distinguishes generation
of the unit from generation in the other directions.

\begin{thm}[Vertical index]\label{paper-thm:vertical}
Suppose $D$ satisfies Theorems~\ref{paper-thm:main} and
\ref{paper-thm:stab} with the estimates above. Let
$d$ be the order, possibly infinite, of $e$ modulo
$M_{\mathcal A}$. Uniformly over all subsets of rows,
\begin{equation}\label{paper-eq:vertical}
 \Pr_D(\mathcal A)\le \frac1d+O(k^{-1/2}),\qquad 1/\infty=0 .
\end{equation}
For each fixed $d\ge2$ the main term is attained up to $o(1)$.
In particular any mass exceeding $1/2+C/\sqrt k$ generates
the primitive vertical vector, and some mass at least $1/2$
fails to do so. In contrast the least mass one can delete to
lose the full projected lattice $L_D$ is $(1+o(1))k/n$.
\end{thm}

\begin{proof}
If $d<\infty$, choose a finite character $\Psi$ of $\LL_D$
trivial on $M_{\mathcal A}$ and taking $e$ to
$\exp(2\pi\ii/d)$. Such a character is obtained by extending
from the cyclic subgroup in the finitely generated quotient
to $\Q/\Z$, which is divisible. For infinite order use any
positive integer $d$ as denominator in this construction and
at the end let it tend to infinity. On $\LL_D$ write
\[
 \Psi(v,t)=F_f(v)\exp(2\pi\ii t/(dR)).
\]
Indeed removing the real exponential makes the character trivial
on $e$, and the remaining character of $L_D$ extends to
$\Z^\PP$ by divisibility. Take a character $\xi$ of $C_D$ of
frequency $2\pi/R$. If $q_0$ is a multiple of the order of
$\Psi$ and of $d$, then $f^{q_0}\xi^{q_0/d}$ on the letters
is the restriction of a character of $G$ since it kills $L_D$.
Take $q=h q_0$. The functions
\[
       f_j=f^j\xi^{\lfloor j/d\rfloor}
\]
are periodic modulo $q$. With $r_j=\{j/d\}$ they satisfy
\begin{equation}\label{paper-eq:carry}
 f_j f_{j'}=f_{j+j'}\xi^{-\lfloor r_j+r_{j'}\rfloor},
 \qquad
 \Psi(v,t)^j=F_{f_j}(v)\exp(2\pi\ii r_j t/R).
\end{equation}
The last exponential differs from $1$ by $O(w/R)$ on all rows.

For $0<u\le1/10$ let $J$ consist of the $j\bmod q$ for which
$A_\chi(f_j)\ge1-u$ for some $|\tau_\chi|\le T_*$. Put
$a=|J|/q$ and let $H$ be the subgroup generated by $J$.
Every element of $H$ is a sum of at most $3/a$ signed elements
of $J$. Indeed on a shortest path using $J\cup(-J)$, translates
of $J$ from vertices three steps apart, taking every third
vertex, are disjoint. This bounds the diameter by
$3|H|/|J|$. The zero vertex belongs to $J$.

If $a>k^{-1/2}$ and $a>C_1\sqrt u$ with a sufficiently large
constant, multiplication along these paths and \eqref{paper-eq:carry}
give characters $\eta_j$, $j\in H$, with
\[
 \|f_j-\eta_j\|_2\le(3/a)\sqrt{2u}<1/4,\qquad
 |\tau_{\eta_j}|\le (3/a)(T_*+4\pi/R).
\]
For a negative summand invert the approximating character and
include the exact factor of $\xi$ from \eqref{paper-eq:carry}.
The last frequency bound accounts also for the carries in the sum.
By \eqref{paper-eq:separate}, the distance bound forces
$\eta_j\eta_{j'}=\eta_{j+j'}\xi^{-\lfloor r_j+r_{j'}\rfloor}$.
Hence $j\mapsto R\tau_{\eta_j}/(2\pi)+r_j$ is a homomorphism
from $H$ into $\R$. It is zero. Its first summand is integral,
so all $r_j$ on $H$ vanish. We conclude
\[
 a\le 1/d+k^{-1/2}+C_1\sqrt u .
\]
By orthogonality, the probability of $\Psi=1$ is the mean of
the expectations of $\Psi^j$ over $j\bmod q$. Use
\eqref{paper-eq:carry}, \eqref{paper-eq:one} and the same integral over
$u$ as in the proof of \eqref{paper-eq:sharp}. This gives
\eqref{paper-eq:vertical}, since $w/R\ll1/\log X$.

To see sharpness, $e$ is primitive in $\LL_D$ since the
projection has free image. Take any homomorphism
$\lambda:\LL_D\to\Z/d\Z$ sending $e$ to $1$.
Add to it $b\cdot v$ for uniform $b\in(\Z/d\Z)^n$.
Each row has a coefficient $\pm1$, so the mean mass of rows
killed is exactly $1/d$. Choose a kernel attaining at least
this mass and keep its rows. The order of $e$ modulo their
span is a multiple of $d$ or infinite, hence exactly $d$
for fixed $d$ and large $X$ by \eqref{paper-eq:vertical}.

For the projected lattice, removing all rows meeting one fixed
letter loses that direction and costs $(1+o(1))k/n$ by
\eqref{paper-eq:hits}. Conversely, if the remaining rows generate
a proper subgroup of $L_D$, take a nonzero finite character
of the quotient and extend it to $\Z^\PP$ with values in
a finite cyclic group. This is possible by extending into
$\Q/\Z$ and taking the finite image. Its labels have distance
at least $1/n$ from the exact labelings. If the deleted mass
is at most $2k/n$, \eqref{paper-eq:hamming} implies $k d_D(a)=o(1)$.
The probability of exactly one error in \eqref{paper-eq:hits} is then
at least $(1-o(1))k/n$ and all such rows must have been deleted.
\end{proof}

\section{The comparison for prescribed labels}\label{paper-sec:fixed}

\begin{proof}[Proof of Theorem~\ref{paper-thm:templates}]
Apply Lemma~\ref{paper-lem:amplify} to the real sequence
$u_p=\Re\psi(b(p))$, separately for each $\psi\in\widehat F$.
We discard the common exceptional set of the pool counts and
\eqref{paper-eq:bias}. For a fixed $\psi$ and every remaining
discriminant outside the additional $O(X^{\theta/2})$
exceptions for this sequence, no nontrivial $\chi$ in
\eqref{paper-eq:one} can occur, for \emph{any} choices of signs.
Indeed the real part of $f_\psi(e_p)=\psi(\sigma_p b(p))$ is
$u_p$, independently of $\sigma$. Put $c_p=\Re\chi(x_p)$.
As $\chi^2\ne1$, \eqref{paper-eq:bias} at twice the frequency gives
\[
 \frac1n\sum_{p\in\PP}c_p^2=\tfrac12+o(1).
\]
If $|A_\chi(f_\psi)|>9/10$ then for one sign $s\in\{\pm1\}$
we have $\frac1n\sum (u_p-sc_p)^2<1/5$.
By Cauchy--Schwarz,
\[
 \left|\frac1n\sum u_p c_p\right|
       \ge \tfrac12-\sqrt{1/10}-o(1),
\]
contradicting the bound of Lemma~\ref{paper-lem:amplify} since
$a_\chi^*(p)=2c_p$ on split primes and vanishes elsewhere.
Thus \eqref{paper-eq:one} gives
\[
 \E_D \psi(a(v))
    =\left(\frac1n\sum_{p\in\PP}u_p\right)^k+O(E_X)
    =\E_D^0\psi(a(v))+O(E_X).
\]
If the trivial frequency is omitted from \eqref{paper-eq:one} its
$k$-th power is absorbed in the exponential error, reducing $c$
there if necessary.

Average the indicator of the additional exceptions over
$\psi\in\widehat F$. Its sum over $D$ is $O(X^{\theta/2})$.
Outside $O(X^{3\theta/4})$ discriminants the exceptional fraction
is at most $X^{-\theta/4}$. On that fraction use the trivial
bound two. Fourier inversion on $F$ bounds every pointwise
difference by $O(E_X+X^{-\theta/4})=O(k^2/n)$.
Taking a union over the stated list proves the last assertion.
\end{proof}

For completeness, for $\F_\ell$ and $s$ the fraction of nonzero
labels in the pool, the independent probability at zero is
\[
 \frac1\ell\sum_{j\bmod\ell}
        \left(\frac1n\sum_p\cos(2\pi j b(p)/\ell)\right)^k
       \le\frac1\ell+O((ks)^{-1/2})\quad (s>0).
\]
Discard negative terms since $k$ is odd, use
$(1-x)^k\le\exp(-kx)$ on $[0,1]$ and Jensen's inequality on
the nonzero labels. For each one multiplication permutes
$\F_\ell$. The remaining estimate follows from
$1-\cos(2\pi y)\gg\dist(y,\Z)^2$ and an integral bound for
a Gaussian sum. This proves the consequence of
Theorem~\ref{paper-thm:templates} stated in the introduction.

\section{A family in which the exceptional set is fixed first}
\label{paper-sec:joint}

There is a stronger conclusion if the square classes in a family
are independent in $\Q^\times/\Q^{\times2}$. This includes all
prime discriminants in a dyadic interval. It also includes
$D=3p$ with $p>3$ prime, $p\equiv3\bmod4$. In the latter example
genus theory gives odd ordinary class number. The narrow group
has $2$-rank one, and its order is twice the ordinary order.
More explicitly the narrow kernel of order two is represented
by $(1+\sqrt D)$, whose generator has negative norm. The genus
character at $3$ is nontrivial on this ideal since its absolute
norm $D-1\equiv-1\bmod3$ is a nonsquare there. The class is therefore
outside the squares, which gives the assertion. For prime
discriminants the narrow $2$-rank is zero \cite{Cox}.

\begin{thm}[Joint prime phases]\label{paper-thm:joint}
Fix an integer $r\ge2$ and a family $\mathcal D$ of independent
positive fundamental discriminants in $(X,2X]$ of odd ordinary
class number. For sufficiently large $A$ one can delete
$O_{r,B,\theta}(X^\theta)$ fields \emph{once} so that the following
holds for every tuple of $s\le r$ distinct remaining fields.
In each of the seven intervals the proportion of rational primes
splitting in all $s$ fields is $2^{-s}+O(L^{-b_r})$ for some
$b_r=c_{r,B,\theta}A>0$. Choose uniformly one such prime and,
independently in each field, one of the two primes above it.
For every nonidentity character $\boldsymbol\chi$ of
$\prod_{i=1}^s C_{D_i}$ with
$\max_i|\tau_{\chi_i}|\le X^{B+1}$, its mean on this sample is
$O(L^{-b_r})$.

Under \textup{(H-all)} the conclusion holds without exceptions for
any distinct odd-class-number fields, with $2^{-s}$ replaced
by $1/[K_1\cdots K_s:\Q]$ and with any $b_r<(A-2)/2$.
\end{thm}

\begin{proof}
For a tuple put $E=K_1\cdots K_s$ and
$\Omega=\prod_i(\chi_i\circ\N_{E/K_i})$. The composition of
extension from $K_i$ to $E$ and norm to $K_j$, $i\ne j$, takes
each ideal to the extension of a rational ideal. This follows
by first taking the norm to $K_i K_j$ and using the two
quadratic conjugates there. The norm back to $K_i$ raises its
class to $[E:K_i]$. Hence a trivial $\Omega$ would force every
$\chi_i$ on ideals to have order a power of two. Its frequency
is then zero and oddness of $h_i$ forces triviality. A pure
norm twist is also excluded, since the characters are trivial
on the positive diagonal. The characters on ideals determine
the characters in \eqref{paper-eq:phase}: the values of $t(\alpha)$
for $\alpha\in K_i^\times$ are dense in $\R$ by weak approximation.

For independent square classes, every independent sign choice
above a completely split prime arises from one of the $2^s$
primes of $E$. Thus the sum of the values of the character
over these choices is the $p$-th ideal norm coefficient of
$L_E(s',\Omega)$. In this proof $s'$ denotes the complex
variable. We omit all rational primes ramifying in $E$.
Other unramified primes have no degree-one ideals. Complete
splitting itself is tested by expanding
$2^{-s}\prod_i(1+\chi_{D_i}(p))$.

Here are details of the uniformity over tuples. Among violating
tuples of any one fixed size, interval and test type take a
maximal collection with disjoint sets of fields. We show that
every such collection has size $O(X^{\theta/2})$. In the
splitting test select for each tuple a nonempty product of
quadratic characters with a large sum. These products are
nonprincipal and distinct on disjoint tuples by independence.
Their conductors are $O_r(X^r)$, and dropping ramified primes
costs $O_r(\log X)$ per sum. In the phase test choose one
offending character per tuple. For different members $E,E'$
of the collection the composita are linearly disjoint by the
same independence.

We record a coarse large sieve sufficient for both tests.
Write $a_i(n)$ for the ideal coefficients attached to the
chosen $\Omega_i$ with primes dividing $\operatorname{disc}E_i$
omitted, or for the Dirichlet coefficients in the splitting test.
There exists $C_r'=C_r'(B)$ such that
\begin{equation}\label{paper-eq:jointls}
 \sum_i\left|\sum_{n\le N} b_n a_i(n)\right|^2
 \ll_{\eta,r,B} N^\eta
       (N+M N^{1/2}X^{C_r'})\sum_{n\le N}|b_n|^2
\end{equation}
for $M$ members and each fixed small $\eta>0$.
For the phase test and distinct members the series of
$a_i(n)\overline{a_j(n)}$ equals
\[
 L_{E_i E_j}^{\rm omit}(s',
    (\Omega_i\circ\N_{E_i E_j/E_i})
      (\overline{\Omega_j}\circ\N_{E_i E_j/E_j}))\,H_{ij}(s'),
\]
where the primes ramifying in either field are omitted and
$H_{ij}$ is bounded uniformly on $\Re s'\ge1/2+\eta$.
Indeed the linear coefficients agree at unramified primes.
A prime splitting in both fields has independent choices
above it, and otherwise both linear coefficients vanish.
The ratio of the local factors is $1+O_{r,\eta}(p^{-2\Re s'})$
by the bounded degrees and unitary local parameters. At omitted
primes both series have local factor one. The product character
is nontrivial by the norm argument above applied to all the
distinct quadratic fields, with conjugation in the second group.
All degrees are bounded by $4^r$, discriminants are $X^{O_r(1)}$
by products of integral bases, and all real parameters are
$O_r(X^{B+1})$. The functional equation and convexity give a
bound $X^{C_r'}(2+|\Im s'|)^{C_r'}$ on $\Re s'=1/2+\eta$,
with the exponent independent of small $\eta$.
This also follows by interpolation between $-1$ and $2$ for
the completed-series comparison after applying the functional
equation on the left. The omitted Euler factors are bounded by
$X^{o(1)}$ there on the line of integration. On the diagonal the
coefficients have the fixed-degree divisor bound. The same proof
uses the product Dirichlet character for the splitting test.
Smoothing in dyadic intervals and duality as in
Lemma~\ref{paper-lem:LS} give \eqref{paper-eq:jointls}.

Take $M=\lfloor X^{\theta/2}\rfloor$ if possible, take
$C_2>2C_r'+4$, $b_r=A\theta/(32C_2)$, and use the argument
of Lemma~\ref{paper-lem:amplify} with $C_2$ in place of $C_0$.
The bounds $|a_i(p)|\le 2^r$ suffice, and constant multiples
in the lower threshold cost $X^{o(1)}$ after amplification.
This contradicts the chosen $M$. First delete the vertices
of maximal disjoint collections for the splitting test. The
remaining tuples have the asserted split counts, so a violating
normalized phase mean gives the required large unnormalized
sum. Delete the vertices for this second test as well.
Every violating tuple meets its maximal disjoint collection,
and there are only finitely many tests of size and interval.
This proves the unconditional assertion. The exponents may be
decreased to common values throughout.

Under (H-all) use \eqref{paper-eq:explicit} on $E$. Without independence
the prime choices from $E$ constitute one orbit of the subgroup
$\operatorname{Gal}(E/\Q)\subseteq\{\pm1\}^s$. The independent
sign choices are a union of its cosets. On each coset use the
same prime sum after inverting the corresponding $\chi_i$.
The nontriviality argument is unchanged. The trivial character
counts $[E:\Q]$ degree-one primes per completely split rational
prime. This proves the last assertion.
\end{proof}

\begin{cor}[Separation on the common primes]\label{paper-cor:onefield}
Delete the exceptions of Theorems~\ref{paper-thm:main},
\ref{paper-thm:stab} and \ref{paper-thm:joint} for $r=2$ once.
Let $D,D'$ be distinct remaining discriminants, and let
$\lambda:G_D\to\F_\ell$ and $\lambda':G_{D'}\to\F_\ell$
be nonzero homomorphisms. Among primes splitting in both fields
the proportion where
$\lambda([\pp_p])\ne\pm\lambda'([\pp'_p])$ is
\begin{equation}\label{paper-eq:distance}
             (1-1/\ell)^2+O(L^{-b_2}).
\end{equation}
Uniformly for every prime $\ell$, any assignment of labels
$b(p)\in\F_\ell$ on the rational primes in $(Y,2Y]$ and every
fixed $\sigma_0>0$, at most one remaining field has both
\begin{equation}\label{paper-eq:list}
 \frac{\#\{p\in\PP:b(p)\ne0\}}{n}\ge\sigma_0,\qquad
 \sup_{\sigma_p=\pm1}\Pr_D\left(\sum_p v_p\sigma_p b(p)=0\right)
       >\frac1\ell+\frac{C_{\sigma_0}}{\sqrt k}.
\end{equation}
The assignment may be selected after the exceptional fields
are removed. Under (H-all) the same holds for all distinct
odd-class-number fields.
\end{cor}

\begin{proof}
With independent orientations the probabilities of equality and
opposite equality of the two labels are each
$1/\ell+O(L^{-b_2})$ by the finite Fourier formula and
Theorem~\ref{paper-thm:joint}. Their intersection means both zero,
since $\ell$ is odd. Its probability is
$1/\ell^2+O(L^{-b_2})$ by the two-variable formula. The errors
do not grow with $\ell$, since the absolute coefficients in
each average sum to one. The union is independent of orientation.
This proves \eqref{paper-eq:distance}.

By \eqref{paper-eq:sharp}, taking $C_{\sigma_0}$ large enough, a field
in \eqref{paper-eq:list} agrees up to signs with a nonzero class
labeling except on fewer than $\min(\sigma_0,1/10)n$ primes.
For two such fields the common primes form $(1/2+o(1))$ of each
pool. The disagreement on the common primes is thus at most
$2/5+o(1)$, whereas \eqref{paper-eq:distance} gives at least
$4/9-o(1)$. If $\ell=2$ oddness already excludes the first
nonzero labeling.
\end{proof}

\subsection{Relations with a common rational norm}

The joint estimate gives one lattice realizing several groups.
A letter corresponds to one completely split prime with one
choice of prime in each of $s$ fields. Identify these choices
up to simultaneous reversal to obtain $2^{s-1}$ columns per
prime and fix one representative per column. Allow the negative
of each column. A word must use distinct underlying rational
primes. With $n'$ columns let $x:\Z^{n'}\to\prod_i C_{D_i}$
be their phase map and put
\[
 \LL_{\rm joint}=\{(v,\mathbf t):x(v)=
                     (\iota_i(t_i))_{i=1}^s\}.
\]
The rows are the words of one odd length $k'$ giving elements
of this lattice with $\|\mathbf t\|_\infty<w$. All $s$
generators have the same absolute norm.

\begin{cor}\label{paper-cor:jointlattice}
In Theorem~\ref{paper-thm:joint}, for fixed $s$, one can take
$k'\asymp L/l$ so that these rows generate $\LL_{\rm joint}$
integrally. Projection to the first coordinate has quotient
$\prod_i G_{D_i}$ in $\Z^{n'}$, and the vertical intersection
is $\prod_i R_{D_i}\Z$. The common norm is bounded by a
fixed power of $X$. Under \textup{(H-all)} one can take the bound
$X^{s(1+2B)+\eps}$, increasing $A$ if necessary.
\end{cor}
\begin{proof}
Use product Haar probability and product cutoffs in the $s$
coordinates. At frequencies of maximum norm at most
$X^{B+\delta}$ the number of characters is at most
$X^{s(v_0+\delta)+o(1)}$. By Theorem~\ref{paper-thm:joint} the sum
of nontrivial $(k'-1)$-st absolute powers is $O(X^{-2\delta})$
once $k'$ is a nearest odd integer to $c'L/l$ with
$c'b_r>s(v_0+\delta)+2\delta$. In the conditional case take
$c'=(s(1+2B)+\eps/2)/A$ and $b_r=(A-3)/2$,
choosing $\delta$ small and then $A$ large. The tails again
follow by smooth decay in each coordinate. The smoothed
half-product therefore has mean square distance $o(1)$ from
one. The discarded mass of repeated rational primes is
$O_s((k')^2\log Y/Y)=o(1)$, since each prime has the same
number of orientations. This proves the product version of
\eqref{paper-eq:goodset}. The sixth-pool smoothing has the same
mean-zero contraction.

For any $(v,\mathbf t)\in\LL_{\rm joint}$ choose $q$ in
\eqref{paper-eq:q} with $|t|$ replaced by $\|\mathbf t\|_\infty$.
Apply the path construction with vector drift $\mathbf t/q$
and noise in $(-\rho,\rho)^s$. The colors still refer to
intervals of rational primes. Hence the disjointness in
\eqref{paper-eq:edge} holds in every coordinate and every row has
one common squarefree norm. Finally the projection maps onto
the product of class groups since a nontrivial annihilator
would contradict Theorem~\ref{paper-thm:joint} at zero frequency.
The vertical assertion follows from the definition.
\end{proof}

\section{A single real test with no search over finite labels}
\label{paper-sec:real}

We give a second use of the same short rows. Its input consists
of one real frequency and a positive integral. In particular one
can sum the test over fields without first choosing a candidate
obstruction in each field. We also specify a finite sufficient
condition for its validity, to prevent an exceptional field
from giving a false positive.

\subsection{Checking the required moment at small height}

Let $\kappa,\delta$ be as in Lemma~\ref{paper-lem:margin}, with
$0<\delta<1/4$. Choose an even integer $j_0$ in
$[(1-\kappa)k,(1-\kappa/2)k]$. Choose $c_0>0$ such that
$\widehat W(y)\ge1/2$ on $|y|\le c_0$ and set
$u_0=c_0X^{-B-\delta/2}$. For this section only the full pool
is needed. Let
\[
 \widetilde V=\frac{\sqrt D}{2}\sum_{a\le X^{4+2B}}\frac{\chi_D(a)}a .
\]
Periodicity and partial summation give
$|\widetilde V-V|\ll X^{-5/2-2B}$.
Say that a field passes the preliminary test if
\begin{equation}\label{paper-eq:cert}
 \frac{Y}{4\log Y}\le n\le\frac{Y}{\log Y},\qquad
 \frac{\widetilde V}{u_0}\E W_{u_0}(S_{j_0})\le1+X^{-\delta}.
\end{equation}
Here the letters are independent with replacement.
For an integral product $I$ of the indicated oriented ideals,
$W_{u_0}(x(I))$ is the sum of $W(t(\alpha)/u_0)$ over
$I=(\alpha)$ modulo $\pm1$. At most one term is nonzero. This
sum can be formed using \eqref{paper-eq:box} at width $u_0$ and checking
the ideal, allowing repeated factors in this preliminary test.
Thus \eqref{paper-eq:cert} uses only finite data and the chosen smooth
weight. The weak inequality may be replaced by a strict
inequality, or the right side may be varied between
$1+X^{-\delta}/2$ and $1+2X^{-\delta}$.

All good fields pass by \eqref{paper-eq:uniform}, which applies also to
$u_0$ since $u_0 T_*\gg X^{\delta/2}$. Conversely, for any
passing field nonnegativity and Fourier inversion give
\begin{equation}\label{paper-eq:cert2}
 \sum_{\substack{\chi\ne1\\|\tau_\chi|\le X^{B+\delta/2}}}
           |\widehat\mu(\chi)|^{j_0}\ll X^{-\delta}.
\end{equation}
Indeed the trivial term is one after multiplication by $V/u_0$.
It follows that every individual nontrivial coefficient in this
range is $o(1)$, since $j_0=O(L/l)$. In the rest of this section
we may use \eqref{paper-eq:uniform} at $w$ for $j\ge j_0$ with
error $O(X^{-\delta})$, and Lemma~\ref{paper-lem:isolate} with
cutoff $X^{B+\delta/4}$. The proofs use \eqref{paper-eq:cert2},
rapid decay and \eqref{paper-eq:separate} in the smaller frequency
range. Thus the results hold even for any additional passing
fields, irrespective of the parity of $h$.

\subsection{A sharp gap for the real frequency}

Write $\mathbb T^n=(\R/2\pi\Z)^n$ with Haar probability $dz$.
For real $u$ put
\[
 \phi(z,u)=\E_D \cos(z\cdot v+u t),\qquad
 m_2=\int_\R x^2W(x)\,dx>0 .
\]
By symmetry this is the characteristic function of a row.
Its absolute maximum over $z$ is periodic in $u$ with period
$2\pi/R$. Indeed for the character $\xi$ of frequency $2\pi/R$
the vector $(\arg\xi(x_p))_p$ supplies the corresponding
translation. Also $\phi(z+\pi\mathbf1,u)=-\phi(z,u)$ because
$k$ is odd.

\begin{thm}[Real frequency profile]\label{paper-thm:real}
Uniformly for passing fields and real $u$,
\begin{equation}\label{paper-eq:real}
 1-\max_z|\phi(z,u)|
    =\left(\frac{m_2}{2}+o(1)\right)w^2
                \dist\big(u,(2\pi/R)\Z\big)^2 .
\end{equation}
At a zero of the right side the equality is exact.
In particular for every integer $a$ one can replace the
distance at $u=2\pi a/V$ by $(2\pi/V)\dist(a,h\Z)$.
\end{thm}

\begin{proof}
By periodicity take $|u|\le\pi/R$. For a signed letter $s$ let
$\beta(s)$ be a real lift of an angle, with $|\beta|\le\pi$
and $\beta(-s)=-\beta(s)$. At the endpoints use opposite
lifts on opposite letters. Write $H=\sum_{i=1}^k\beta(s_i)$,
$\sigma^2=\E_s\beta(s)^2$, $Z=t/w$, $b_0=k\sigma^2$.
Along any sequence with $b_0=o(1)$ and $\lambda=o(1)$,
\begin{align}
 \E_D(H+\lambda Z)^2
    &=b_0+m_2\lambda^2+o(b_0+\lambda^2),\label{paper-eq:quad}\\
 \E_D(H+\lambda Z)^4
    &\le \pi^2 b_0+o(b_0+\lambda^2).\label{paper-eq:four}
\end{align}
We include the relative error argument because the gap can be
much smaller than the error in the prime estimates.

For up to four fixed distinct prime positions, their marginal,
with an extra power $Z^a$, $0\le a\le4$, is the marginal under
uniform sampling without replacement times
\[
       \int_{\R} x^a W(x)\,dx+O(\epsilon_0),
 \qquad \epsilon_0=k^2/n+X^{-\delta}.
\]
Apply \eqref{paper-eq:uniform} with the fixed letters and test
$x^aW(x)$, using $W$ for the absolute cost of repeats and
fixing up to two further positions. This is an additive error
in the multiplier even when the integral vanishes.
Under the reference law, signs are independent and symmetric.
Thus $\E_D H^2=b_0+O(\epsilon_0 k^2\sigma^2)$ and
$|\E_D H Z|\ll\epsilon_0 k\sigma$.
The diagonal terms of the fourth moment of $H$ contribute at
most $(1+O(\epsilon_0))\pi^2 b_0$. The paired terms are
$O(b_0^2)$ since distinct positive factors can be majorized
by independent sampling up to a bounded density ratio.
All other terms cancel in the reference law. Their errors
are $O(\epsilon_0 k^4\sigma^2)$: for any two different
positions the average of the product of absolute angles is
at most $\sigma^2$ by Cauchy--Schwarz, and the other factors
are bounded by $\pi$. We have $k^3\epsilon_0=o(1)$ for the
chosen large $A$. This proves \eqref{paper-eq:quad} and the bound
$\E_D H^4\le\pi^2 b_0+o(b_0)$. The $L^4$ triangle inequality
and $|Z|\le1$ give \eqref{paper-eq:four}, since
$|\lambda|=o((b_0+\lambda^2)^{1/4})$.

At $z=0$ the loss $1-\phi(0,u)$ equals
$(m_2/2+o(1))u^2w^2$ by the marginal estimate and $uw=o(1)$.
Translate a maximizing $z$ by $\pi\mathbf1$ if necessary
so that $\phi(z,u)$ is positive. Then $\phi(z,0)=1-o(1)$.
Apply \eqref{paper-eq:one} to $f(e_p)=\exp(\ii z_p)$.
There is one character $\chi$ with
\[
 k\|f-\chi\|_2^2=o(1),\qquad w|\tau_\chi|=o(1).
\]
The second assertion follows because $\widehat W$ tends to zero
at infinity and has its unique maximum $1$ at zero. For $\beta$
take the angles of $f/\chi$. We have $b_0=o(1)$, since a principal
angle is bounded by $\pi/2$ times its chord length.
The phase on a row is $H+\lambda Z$ modulo $2\pi$ with
$\lambda=w(u+\tau_\chi)$. Using
$1-\cos y\ge y^2/2-y^4/24$ and \eqref{paper-eq:quad}--\eqref{paper-eq:four}
gives
\begin{equation}\label{paper-eq:loss}
 1-\phi(z,u)\ge
      (1/2-\pi^2/24+o(1))b_0+(m_2/2+o(1))\lambda^2.
\end{equation}
The first coefficient is positive and
$|u+\tau_\chi|\ge|u|$. This proves \eqref{paper-eq:real}. The
sequential argument proves uniformity since any violation of
a relative bound would supply a sequence of violations.
\end{proof}

\subsection{A nonnegative polynomial integral}

Let $T_j$ denote the Chebyshev polynomial
$T_j(\cos x)=\cos(jx)$. Put
\[
 \lambda=m_2(w/\widetilde V)^2,\qquad
 N_*=\left\lceil\frac{4(B+3)n\log X}{\sqrt\lambda}\right\rceil ,
 \qquad
 Q_*(x)=T_{N_*}\left(\frac{x}{1-2\lambda}\right)^2.
\]
Define the nonnegative statistic
\begin{equation}\label{paper-eq:cheb}
 \mathcal J_D=
    \int_{\mathbb T^n} Q_*\big(\phi(z,2\pi/\widetilde V)\big)\,dz
\end{equation}
on passing fields and set it to zero on other fields.
It is the constant coefficient in a finite Laurent polynomial.
All its variables are indexed by the small rational primes.
The degree of $Q_*$ is at most $X^{1/2+B+o(1)}$.

\begin{cor}[An amplified alternative]\label{paper-cor:amp}
For all sufficiently large $X$,
\begin{equation}\label{paper-eq:largegap}
  h>1\ \Longrightarrow\ \mathcal J_D\le1,\qquad
  h=1\text{ and \eqref{paper-eq:cert} holds}
          \ \Longrightarrow\ \mathcal J_D\ge X^{2n}.
\end{equation}
The first implication allows arbitrary positive fundamental
discriminants in the interval, including all exceptional fields.
For any polynomial $P$ of degree at most $R/w$,
$\int_{\mathbb T^n}P(\phi(z,u))\,dz$ is independent of $u$.
The first degree at which dependence is possible lies in
$(R/w,g_D]$ on the good fields.
\end{cor}
\begin{proof}
For $h\ge2$ the distance of $2\pi/V$ from $(2\pi/R)\Z$
equals $2\pi/V$, including at $h=2$. The error in
$\widetilde V/V$ is $o(1)$, hence by \eqref{paper-eq:real}
the absolute value of the argument of $Q_*$ on a passing field
is at most $1-2\lambda$ for large $X$, since $2\pi^2>2$.
The Chebyshev polynomial has absolute value at most one
after the rescaling in $Q_*$.

If $h=1$, use the translation in $z$ to replace $2\pi/\widetilde V$
by $2\pi/\widetilde V-2\pi/V$. The absolute contribution
of this last frequency on a row is $o(\sqrt\lambda)$.
On the cube $|z_p|\le \sqrt\lambda/(2k)$ the absolute phase
is at most $\sqrt\lambda$. Hence $\phi\ge1-\lambda/2$ and
$\phi/(1-2\lambda)\ge1+\lambda$. Since
$\operatorname{arcosh}(1+\lambda)\ge\sqrt\lambda$ for small
$\lambda>0$, the integral is at least
\[
 \frac14\left(\frac{\sqrt\lambda}{2\pi k}\right)^n
                     \exp(2N_*\sqrt\lambda).
\]
By $\widetilde V\ll\sqrt X\log X$ this exceeds $X^{2n}$.
For the degree bound use the same estimate and $n=L^{O(1)}$.

For the last assertion take $P(x)=x^j$ and expand the
characteristic function in exponentials. Only $j$-tuples of
rows with zero vector sum survive the integral. Their real
sum belongs to $R\Z$ and has absolute value strictly less than
$jw$ when $j>0$. If $jw\le R$, this forces zero. At
$j=g_D$ there is a positive circuit, contributing a nonconstant
Fourier coefficient of strictly positive weight. No other term
can cancel it since the coefficients are nonnegative.
\end{proof}

For example, let $\mathcal P_X$ be all prime discriminants
in $(X,2X]$. The one inequality
\begin{equation}\label{paper-eq:newtarget}
             \sum_{D\in\mathcal P_X}\mathcal J_D>|\mathcal P_X|
\end{equation}
on an unbounded sequence of blocks would prove infinitude.
The criterion has neither a search over finite target groups
nor an unbounded generator height in its rows. Its degree still
reaches the scale of the unknown unit period. The positivity
of the integrand does not itself give \eqref{paper-eq:newtarget}.

\subsection{The distribution of long sums}

We give a quantitative version for ordinary even moments. Here
the contribution from each separate period is visible. Use the
covariance matrix of the actual row $(v,Z)$, $Z=t/w$, and write
\[
 \Sigma=\begin{pmatrix}H&b\\ b^t&c\end{pmatrix},
 \qquad \sigma_*^2=c-b^tH^{-1}b,\qquad
 I_M(u)=\int_{\mathbb T^n}\phi(z,u)^{2M}\,dz .
\]
In particular $I_M(0)$ is the probability that $2M$ independent
rows have zero vector sum. We give an estimate in a range chosen
for simplicity.

\begin{thm}[Gaussian sum over the periods]\label{paper-thm:gaussian}
For passing fields, $H$ is positive definite,
$H=(k/n)(I_n+o_{\rm op}(1))$ and $\sigma_*^2=m_2+o(1)$.
Uniformly for integers $M\ge L^{100(A+B+2)}$ and $u\in\R$,
\begin{equation}\label{paper-eq:theta}
 \begin{aligned}
 \frac{(4\pi M)^{n/2}\sqrt{\det H}}{2h}\,I_M(u)
 &= (1+O(M^{-1/3}))\sum_{a\in\Z}
       \ee^{-M\sigma_*^2w^2(u-2\pi a/R)^2}\\
 &\quad+O\big(\exp(-M^{1/8})\big).
 \end{aligned}
\end{equation}
As a consequence, let $M$ be the nearest integer to
$10(V/w)^2\log X/(4\pi^2m_2)$. Then, uniformly on passing
fields in this range of $M$,
\begin{equation}\label{paper-eq:divisor}
 0\le\frac{I_M(2\pi j/V)}{I_M(0)}\le1,\qquad
 \frac{I_M(2\pi j/V)}{I_M(0)}
          =\1_{h\mid j}+O(X^{-8})\qquad (j\in\Z).
\end{equation}
The ratio is exactly one when $h\mid j$. The displayed choice
of $M$ is in range for large $X$ by the classical Siegel lower
bound for $L(1,\chi_D)$ \cite{IK}. Alternatively, increase $M$ to
the stated lower endpoint if necessary to avoid using this bound.
\end{thm}

\begin{proof}
The second moment argument for \eqref{paper-eq:quad}, by homogeneity,
shows that the covariance form is
\[
 (z,y)\Sigma(z,y)^t=(1+o(1))\big(k|z|_2^2/n+m_2y^2\big)
\]
uniformly on real vectors, where we use the signed lifts
$\beta(\pm e_p)=\pm z_p$ after rescaling. Minimizing over $z$
for fixed $y$ proves the claim on $\sigma_*^2$.

Reduce to $|u|\le\pi/R$. For every $\chi$ put
$z_\chi=(\arg\chi(x_p))_p$, $y_\chi=w(u+\tau_\chi)$.
Around $z_\chi$ and $z_\chi+\pi\mathbf1$ take the two regions
\[
              k|z'|_2^2/n+y_\chi^2\le M^{-4/5},
\]
where $z'$ is the lifted difference from the indicated center
in $[-\pi,\pi)^n$. The nonempty regions are disjoint by
\eqref{paper-eq:separate}, and lie in single charts, since
$\sqrt{n/k}\,M^{-2/5}=o(1)$ and their frequencies are
$O(1/w)$. Outside these regions
\begin{equation}\label{paper-eq:off}
 |\phi(z,u)|^{2M}\le \exp(-c_1 M^{1/5})
\end{equation}
for some $c_1>0$. Otherwise along a violating sequence the
absolute characteristic function tends to one. Change its sign
by translation if needed. The proof of Theorem~\ref{paper-thm:real}
from \eqref{paper-eq:one} to \eqref{paper-eq:loss} used only this convergence
in order to obtain a frequency with $b_0+\lambda^2=o(1)$.
Here $b_0=k|z'|_2^2/n$ and $\lambda=y_\chi$. Inequality
\eqref{paper-eq:loss} bounds the loss below by a positive constant
times $M^{-4/5}$ outside the regions. Choosing $c_1$ sufficiently
small gives \eqref{paper-eq:off}.

Inside either region the absolute phase after translation is
bounded by $\sqrt{k}|z'|_2+|y_\chi|\ll\sqrt n\,M^{-2/5}$
on every row. More precisely the cosine has argument
$z'\cdot v+y_\chi Z$ up to a constant multiple of $\pi$.
Taylor expansion of the cosine and then the logarithm gives
\[
 \phi(z,u)^{2M}=
 \exp\big(-M(z',y_\chi)\Sigma(z',y_\chi)^t\big)
 \big(1+O(n^2 M^{-3/5})\big).
\]
This error is $O(M^{-1/3})$. Integrating the Gaussian over
all $z'\in\R^n$ with measure $(2\pi)^{-n}dz'$ gives
\[
 (4\pi M)^{-n/2}(\det H)^{-1/2}
                  \exp(-M\sigma_*^2y_\chi^2).
\]
For clarity, the error from integrating outside a region, including
the case of an empty region, is bounded after removing the
Gaussian prefactor by
\[
 C^n\exp(-c_2 M^{1/5})\exp(-c_2 M y_\chi^2)
\]
by reserving half of the uniform lower bound for the quadratic
form. The sum over frequencies divided by $h$ costs
$O(1+R/(w\sqrt M))$ by summing a Gaussian on an arithmetic
progression. For \eqref{paper-eq:off} the normalizing factor costs at
most $\exp(O(n\log M))$. These costs are absorbed by the
exponential error in \eqref{paper-eq:theta}, since $\log(R/w)=O_B(L)$
and $M$ lies in the indicated range. There are $h$ characters
at every frequency and two signs per character, giving $2h$.

Finally, expansion before integration bounds $I_M(u)$ above
by $I_M(0)$ by the triangle inequality, and the even power
ensures nonnegativity. If $h\mid j$, translation in $z$ gives
exact equality. Otherwise every integer $j-ah$ is nonzero.
The Gaussian sum at $2\pi j/V$ is bounded by
$2\sum_{b\ge1}\exp(-9b^2\log X)$ for large $X$, whereas the
sum for zero is at least one. This proves \eqref{paper-eq:divisor}.
\end{proof}

Thus one common scalar test, for example $j=1$, eliminates
the need for a separate choice of a vector modulo each possible
prime divisor. In the proof, positivity concerns the integral
after the vector constraint has been imposed. It gives no
separate control of the number of fields having a large ratio.

\section{Exact small examples and two failures}\label{paper-sec:checks}

The finite check takes $w=\log 2$, $k=3$, and all
split primes in $(Y,2Y]$. These choices illustrate the definitions
only. None of these small inputs is claimed to satisfy the
asymptotic hypotheses. In particular the preliminary test
\eqref{paper-eq:cert} is not asserted for them.

For the positive orientation one may take $x,y>0$. Given
$N=p_1p_2p_3$, enumerate $4Dy^2\le25N$ and
$x^2=Dy^2\pm4N$. Retain the appropriate parity and
$4\min(x^2,Dy^2)<9N$. This last inequality expresses
$\sinh(t)<3/4$. A sign for each prime is read from
$x+y\sqrt D$ modulo that prime. Opposite rows can be omitted
from the integer span. The script compares the projected
index by Hermite and Smith normal forms and counts ordinary
classes independently by cycles of reduced quadratic irrationals.
The identity and the classes of the signed primes exhaust the
classes in each example.

\begin{center}
\begin{tabular}{rrrrrrr}
\toprule
$D$ & $Y$ & $n$ & positive rows & $h$ & index & $g_D$\\
\midrule
  17& 80& 9&227&1&1&4\\
  77&120& 9&206&1&1&4\\
 105& 80&11&101&2&2&8\\
 229&140&10& 91&3&3&6\\
 316&140&11& 59&3&3&10\\
 401&120& 9& 24&5&5&8\\
4229&100&12& 35&7&7&8\\
3137&120&13& 38&9&9&10\\
3137&140&16& 71&9&9&8\\
\bottomrule
\end{tabular}
\end{center}

For the circuit check every length must be even by parity.
Length two is impossible since $2w<R$ here, and
$2^q>\epsilon_K$ is necessary. Starting at this lower bound,
the program matches sums of $q/2$ positive rows with their
opposites, allowing repetitions. A negative result requires
a complete enumeration at that length. For each witness it
multiplies the corresponding generators in the quadratic ring
and divides by the positive rational factor contributed by the
paired primes, obtaining exactly $\epsilon_K$.

\paragraph{Counting individual periods.}
A second check uses equal weights on both orientations of all
rows. For $D=229$ and $Y=140$, among ordered tuples of four rows
there are $246570$ zero vector sums and every one has real sum
zero. At length six the number of zero vector sums is
$1044888860$, with $18242640$ at each of $+R$ and $-R$ and the
rest at zero. In this finite equal-weight analogue of
\eqref{paper-eq:divisor}, the ratio at $j=1$ is therefore
\[
 \frac{1008403580+2(18242640)\cos(2\pi/3)}{1044888860}
                 =\frac{49508047}{52244443}.
\]
For $D=401$ and $Y=120$ all $3518400$ zero vector sums at length
six have zero real sum. At length eight, $665280$ of the
$2070682320$ zero vector sums occur at each of $+R$ and $-R$.
These counts come from matching half sums in the quadratic
ring. They illustrate the onset of nonzero periods and the
distinction between that onset and suppression of the ratio
in the long-sum limit.

Two small examples show why it matters to justify the hypotheses.
For $D=733$ and $Y=100$, there are $61$ positive rows on ten
columns and the rank is only nine. For $D=568$ and $Y=80$
there are eight positive rows on six columns. They have full
rank and index $12$, while $h=3$. Thus even full rank and
surjectivity of the prime classes do not by themselves give
\eqref{paper-eq:index}. The finite check includes both of these cases.

\section{The remaining class-number problem}\label{paper-sec:gauss}

Here is a direct consequence involving only returns at the
heights of \eqref{paper-eq:box}. Restrict for example to prime
discriminants. Define $B_D$ by taking the maximum over primes
$3\le\ell\le X$ and $a\in\F_\ell^\PP$ supported on at least
$n/2$ coordinates of
\[
             \Pr_D(a(v)=0)-1/\ell .
\]
Set $B_D=0$ if no rows or labels exist. The statistic uses
neither $h$ nor $R$ in its definition. On the good fields,
\begin{equation}\label{paper-eq:gap}
 \begin{array}{ll}
 h=1 &\Longrightarrow B_D\le C/\sqrt k,\\[2pt]
 h>1 &\Longrightarrow B_D\ge2/3.
 \end{array}
\end{equation}
The first implication is \eqref{paper-eq:sharp}. In the second take
any prime divisor $\ell$ of $h$, necessarily at most $X$
for large $X$ by \eqref{paper-eq:number}. A nonzero homomorphism
$G\to\F_\ell$ gives a labeling nonzero at a proportion
$1-1/\ell+O(L^{-b})$ of primes by \eqref{paper-eq:bias} and
orthogonality. Its sum vanishes on every row.

For the prime discriminants in $(X,2X]$ a strict upper bound
below $2/3$ for the lower limit of the mean of $B_D$ would
therefore suffice for a positive proportion of class number
one along a subsequence. Corollary~\ref{paper-cor:onefield} gives
a uniform bound when the labels may be drawn from any
one list of $o(X/\log X)$ pairs $(\ell,b)$, with arbitrary
choices of signs. Indeed the list can account for at most its
own size in exceptional matches, in addition to the
$O(X^\theta)$ discarded fields. It does not bound the
unrestricted mean. Different fields could have different
nonzero homomorphisms giving mutually separated labels.

The single integral in \eqref{paper-eq:newtarget} avoids moving labels.
The numerator of \eqref{paper-eq:divisor} with $j=1$ also uses one
frequency across the entire family after scaling by $V$.
One would still need a lower bound across fields for one of
these two nonnegative statistics.

There is also a length formulation. Theorem~\ref{paper-thm:main}
builds small rows whose positive circuits have minimum length
$(1+o(1))R/w$. Proving that this length exceeds $V/(2w)$
for unboundedly many good prime discriminants would suffice.
The upper construction takes the period as a target. It gives
no lower bound of that size for the period across fields.
Neither the zero hypothesis nor the lattice identities prove
the required infinitude.

\clearpage
\parthead{II. Sampling short relations}
\part{Sampling short relations}\label{part-rand}
Having all the rows available and drawing a few of them are
different experiments. Here we impose principality and the real
window before sampling. The residual index measures the relations
that an independent sample misses.

\section{One extra relation}\label{rand-sec:intro}

Retain $K,G,h,R,V,t$, the split primes $\PP$ with $n=|\PP|$,
the choices $\pp_p$ and the lattices $L_D,\LL_D$ of
Section~\ref{paper-sec:intro}. We take $X<D\le2X$, $L=\log X$,
$l=\log L$, $B\ge0$, $0<\eps,\theta<1$ and $A$ sufficiently
large. Thus \eqref{paper-eq:parameters} gives $Y=L^A$, $w=X^{-B}$
and $k$ a nearest odd integer to $(1+2B+\eps/2)L/(A l)$.
We identify $\Z^\PP$ with $\Z^n$. The projected lattice has rank
$n$, the lifted one has rank $n+1$, and $e=(0,R)$ generates the
kernel of projection in \eqref{paper-eq:lattice}.

Take any fixed nonnegative function $W$ of bounded variation
on $\R$, vanishing outside $(-1,1)$ and of integral one.
In particular $W(x)=\tfrac12\1_{|x|<1}$ gives the uniform law.
A random row $(v,t)$ is drawn
from $\LL_D$ with weight $W(t/w)$ on
\begin{equation}\label{rand-eq:row}
 v\in\{0,\pm1\}^n,\qquad |\supp v|=k,\qquad |t|<w .
\end{equation}
Divide by the sum of the weights. Samples are independent,
with replacement between rows. There is at most one eligible
$t$ per $v$ since $R\gg\log D$. Replacing $\pp_p^{-1}$ by
$\bar\pp_p$ leaves the real coordinate unchanged. Hence a row
uses an integral generator $\alpha$ with
\[
 |\N\alpha|=\prod_{v_p\ne0}p\le(2Y)^k\le D^{1+2B+\eps},
 \qquad\max(|\alpha|,|\bar\alpha|)\le\e^w\sqrt{|\N\alpha|}.
\]
The constraints on a single row have strong arithmetic dependence.
Since reversing an entire row has no effect on the generated
subgroup, we independently randomize its sign in the proofs.
Thus we may and do take $W$ even, replacing it by
$(W(x)+W(-x))/2$. A uniform law on any fixed nonempty open
subinterval of $(-1,1)$ before symmetrization is allowed.

We use two lattices $\Lambda$, with the corresponding row $b$:
\[
 \begin{array}{c|c|c}
 \Lambda&d=\rk\Lambda& b\\\hline
 L_D&n&v\\
 \LL_D&n+1&(v,t)
 \end{array}
\]
For $u\ge1$ a fixed integer put
\[
 C_u(\Lambda)=\Lambda/\la b_1,\ldots,b_{d+u}\ra_\Z,\qquad
 c_u=\prod_{j=u+1}^\infty\zeta(j)^{-1}.
\]
Write $\mu_u(H)=c_u/(|H|^u|\Aut H|)$ for a finite abelian group
$H$, considered up to isomorphism. This is the Cohen--Lenstra
measure with parameter $u$ over all primes.

\begin{thm}[Within-field law]\label{rand-thm:main}
For $A$ sufficiently large in terms of $B,\eps,\theta$, outside
$O(X^\theta)$ discriminants of odd ordinary class number in
$(X,2X]$, the primes in $\PP$ generate $G$, we have
$n\sim Y/(2\log Y)$, and the law \eqref{rand-eq:row} is defined.
Uniformly for these fields the following assertions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item For either choice of $\Lambda$, $C_u(\Lambda)$ is finite
 with probability $1-o(1)$, and its law converges in total
 variation to $\mu_u$.
 \item For $\Lambda=\LL_D$, the joint law of $C_u$ and the image
 of $e$ converges to that of $H\sim\mu_u$ with a uniform element
 of $H$, up to isomorphism of the pair.
 \item The probabilities of generating the whole lattice and,
 respectively, of generating $e$ in the lifted case are
 \[
 c_u+o(1),\qquad \zeta(u+1)^{-1}+o(1).
 \]
\end{enumerate}
Under hypothesis \textup{(H)} below, the conclusions hold for
every sufficiently large fundamental discriminant, including
those of even class number.
\end{thm}

\begin{thm}[Unrestricted discriminants]\label{rand-thm:even}
Given any fixed $J>0$, for sufficiently large $A$ in terms of
$B,\eps,\theta,J$ the conclusions of Theorem~\ref{rand-thm:main}
hold unconditionally outside $O_J(X/(\log X)^J)$ positive
fundamental discriminants in $(X,2X]$, with no restriction on
class-number parity. The same applies to
Theorems~\ref{rand-thm:sub} and \ref{rand-thm:transform}.
\end{thm}

We first prove the version with a power bound for the exceptions
among fields of odd class number, and the conditional version.
Section~\ref{rand-sec:even} proves Theorem~\ref{rand-thm:even} by treating
genus characters separately. The errors as $X\to\infty$ can depend
on $W$ and the fixed parameters. Hypothesis (H) is the Riemann
hypothesis for unitary Hecke characters of real quadratic fields
unramified at finite places and even at infinity, and for the
quadratic Dirichlet characters. It is part of the assertion of
\cite{ATCII}. We use it only for the version without exceptions.

\begin{cor}[Class-number information]\label{rand-cor:class}
In the range of Theorem~\ref{rand-thm:main}, form the matrix of
$n+u$ projected rows and let $g$ be the gcd of its maximal
minors, zero when they all vanish. Then
\begin{align}
 \Pr(g=h)&=c_u+o(1), &
 \Pr(g=1)&=c_u\1_{h=1}+o(1).\label{rand-eq:class}
\end{align}
For the \emph{same} $n+1+u$ samples in the lifted problem,
the limiting probability that projection generates $L_D$ but
the rows fail to generate $e$ is $c_{u+1}-c_u$.
\end{cor}
\begin{proof}
Surjectivity onto $G$ identifies $\Z^n/L_D$ with $G$.
For full rank, $g=h\,|C_u(L_D)|$ by Smith normal form.
In the lifted problem generation after projection and generation
of $e$ together are equivalent to generation of the full lattice.
The two ranks differ by one.
\end{proof}

For $u=1$ the constants $c_1$ and $1/\zeta(2)$ are approximately
$0.43576$ and $0.60793$. In particular the extra row in the
title of this section means one more than the relevant rank.
The limiting probability of generation with exactly $d$ rows is
zero, as will also follow from the proof. A coarse upper bound for
the number of random rows required for generation would not give
these probabilities.

\paragraph{Interpretation for a family.}
On prime discriminants let $g=0$ if the row law is undefined.
The mean of $\Pr(g=1)$ over the prime discriminants in $(X,2X]$
equals $c_u$ times the proportion with $h=1$, up to $o(1)$.
Indeed prime discriminants here have odd class number by genus
theory and there are $\asymp X/\log X$ of them. This gives a
single statistic with no explicit class-number or unit-period
input to its sampling rule. A lower bound for this mean on
unboundedly many blocks remains open. The theorem does not give
the Cohen--Lenstra distribution of the class groups of the fields.

\paragraph{Comparison and proof.}
Theorem~\ref{rand-thm:sub} identifies the full sublattice law.
Theorem~\ref{rand-thm:transform} gives the resulting transform
of the ordinary class group and a bounded inverse, uniformly
even for growing class groups. The limiting quotient measures
go back to Cohen and Lenstra \cite{CL}.
For matrices of independent entries, Nguyen and Wood \cite{NW}
prove a global universality theorem including very sparse laws.
Here even without the archimedean constraint a single column of
the associated linear map is required to have fixed support size,
with no repetitions, and to give a principal ideal. The lifted
coordinate is determined by the other entries. We use no
universality theorem for independent entries.

Our starting point is the character group retaining the real phase
of a prime, as in \cite{ATCI}, together with the integral distinction
between the unit and the class-group directions emphasized in
\cite{ATCXV}. Theorems~\ref{paper-thm:main} and~\ref{paper-thm:stab}
give integral generation and stability for the entire set of
short rows. Section~\ref{rand-sec:input} adapts their analytic
input to independent sampling. An expansion over permutations gives
exponentially accurate Fourier estimates even after repetitions
have been excluded. A small initial sample then controls very
sparse angles by successive removal of coordinates. For primes
of polynomial size we count all remaining concentrated characters
by specifying a few of their powers. To pass to unrestricted primes
we repeatedly intersect a set of powers with translates of its
dilate. Separation of the Hecke characters makes the small angles
contract under this operation. This last step allows the use of
only one additional sample.

\section{The analytic input}\label{rand-sec:input}

Write $\EE(x)=\exp(2\pi\ii x)$, $\T=\R/\Z$,
$\wh W(a)=\int_\R W(x)\EE(-ax)\,dx$.
Write $C=C_D$ for the group in \eqref{paper-eq:phase}, with the
same maps $x,\iota$ and $x_p=x(\pp_p)$. We measure frequency
in cycles here and in Part~III. Thus
$\chi(\iota(t))=\EE(\tau_\chi t)$ and the angular frequency in
Part~I is $2\pi\tau_\chi$. Each $\tau\in R^{-1}\Z$ occurs
with $h$ extensions, with real Hecke parameters $\pm\pi\tau$.
By \eqref{paper-eq:number},
\begin{equation}\label{rand-eq:number}
     \#\{\chi:|\tau_\chi|\le T\}\ll V(1+T).
\end{equation}

A signed letter is $s=\pm e_p$ in the standard basis, chosen
uniformly among $2n$ possibilities, with $x(s)=\pm x_p$.
Let $\mu$ be the law of its phase,
$\wh\mu(\chi)=\E_s\chi(x(s))\in\R$.
We need the following form of Lemma~\ref{paper-lem:margin}.

\begin{prop}[Prime phases]\label{rand-prop:input}
In the field range of Theorem~\ref{rand-thm:main}, including its
conditional variant, we have $n\sim Y/(2\log Y)$ and, for
some fixed $\delta,\kappa,b>0$ with $\delta<1/4$,
\begin{align}
 \sup_{\chi\ne1,\ |\tau_\chi|\le X^{B+1}}
                 |\wh\mu(\chi)|&\ll L^{-b},\label{rand-eq:bias}\\
 \sum_{\chi\ne1,\ |\tau_\chi|\le T}
             |\wh\mu(\chi)|^{j_0}&\ll X^{-2\delta},\qquad
 T=X^{B+\delta},                                      \label{rand-eq:moment}
\end{align}
where $j_0$ is an even integer in
$[(1-\kappa)k,(1-\kappa/2)k]$ and
\begin{equation}\label{rand-eq:margin}
      j_0>(1+2B+\eps/4)L/(A l).
\end{equation}
In particular the classes of the $\pp_p$ generate $G$.
\end{prop}

\begin{proof}
Use the full pool of Part~I. In Lemma~\ref{paper-lem:amplify}
take the angular cutoff $2\pi X^{B+1}$. This fixed factor only
changes the constant in the second term of \eqref{paper-eq:large}
in Lemma~\ref{paper-lem:LS}, which is still $o(N)$ in the
amplification. With $C_0=6+2B$ and $b=A\theta/(32C_0)$, the
quadratic Dirichlet estimate gives the split count. For odd $h$
every nontrivial character has $\chi^2\ne1$, giving
\eqref{rand-eq:bias} outside $O(X^{\theta/2})$ exceptions.
Under (H), the proof of \eqref{paper-eq:explicit} in
Section~\ref{paper-sec:grh} uses only the zeros for the
characters being summed. Applied here, it gives error
$O(\sqrt Y\log X\log^2(2Y))$ and hence the count and the bias
bound for all fields. A proper subgroup of $G$ containing the
chosen classes would admit a nontrivial annihilator of frequency
zero, contradicting \eqref{rand-eq:bias}.

Use Lemma~\ref{paper-lem:packing} with cutoff $2\pi T$.
The factor $2\pi$ is absorbed into the constant in the packing
interval and the Fourier bound. For this proof and the smoothing
below let $\rho$ be the convolution square of an even nonnegative
smooth density supported on $[-1/2,1/2]$ and positive in its
interior. It can serve as the bump in that lemma, since
$\wh\rho\ge0$. Choose $\kappa>0$ small enough that
$(1-\kappa)(1+2B+\eps/2)>1+2B+\eps/4$. For large $k$ the
specified interval contains an even $j_0$ and
\eqref{rand-eq:margin} holds. The calculation in
Lemma~\ref{paper-lem:margin} now gives \eqref{rand-eq:moment},
since the exponent there is unchanged by a constant factor in
the cutoff. Packing itself uses no parity condition.
\end{proof}

Henceforth we work deterministically in a field satisfying
Proposition~\ref{rand-prop:input}. Randomness refers only to the
choice of rows. We may assume $A>20$. In particular
\begin{equation}\label{rand-eq:sizes}
 n=k^{A+o(1)},\quad L=k^{1+o(1)},\quad
 \log(V(1+T))=O_B(L).
\end{equation}
For distinct characters in the frequency range
$|\tau|\le X^{B+1}/2$ the functions $(\chi(x_p))_p$ have
normalized squared distance $2+o(1)$ by \eqref{rand-eq:bias}.
The same is true after changing the sign of one function.
Opposite signs on the same function have distance two.

\section{Fourier estimates for distinct primes}\label{rand-sec:fourier}

Write $Z=t/w$ for a row. Give the positive letters complex
values $f_p$ of modulus one and the negative letters their
conjugates. Write $F_f(v)=\prod f_p^{v_p}$,
\[
  A_\chi(f)=\frac1n\sum_{p\in\PP}\Re(f_p\overline{\chi(x_p)}),
 \qquad
  \|f-g\|_2^2=\frac1n\sum_p|f_p-g_p|^2.
\]
We identify $\chi$ with its function on the positive letters in
these expressions. For $|a|\le1/R$ consider the expectation for
one row
\[
             \Phi(f,a)=\E F_f(v)\EE(at).
\]

\begin{lem}[Exponential precision]\label{rand-lem:isolate}
There is at most one $\chi$ with $|\tau_\chi|\le T$ and
$|A_\chi(f)|>9/10$. If it exists,
\begin{equation}\label{rand-eq:iso}
 \Phi(f,a)=\wh W\big(w(a+\tau_\chi)\big) A_\chi(f)^k
                  (1+O(k^2/n))+O(\e^{-c k})
\end{equation}
for some fixed $c>0$. The multiplicative factor is real and
positive. If there is no such character, only the last error
remains. In particular set $\zeta_0=k^{-1/4}$. Unless there is a
character in this range with $|A_\chi(f)|>1-\zeta_0/4$ we have
\begin{equation}\label{rand-eq:positive}
                      |\Phi(f,a)|\le \exp(-c' k^{3/4}).
\end{equation}
No hypothesis on the sign of $\wh W$ is needed.
\end{lem}

\begin{proof}
Put $\lambda=\exp(-k)=X^{-o(1)}$,
$\rho_\lambda(x)=\lambda^{-1}\rho(x/\lambda)$ with $\rho$
as in the packing argument, and $W_\lambda=W*\rho_\lambda$.
For a sum of at least $j_0$ independent letters, translated by
any fixed element of $C$, the expected value of the periodized
$\rho_{2\lambda}(t/w)$ on the identity circle, extended by
zero elsewhere, is
\[
                   (w/V)(1+O(X^{-2\delta})).
\]
Indeed the zero character gives $w/V$, \eqref{rand-eq:moment} bounds
the other terms up to $T$, and rapid decay beyond $T$ gives
an arbitrarily large power saving since $\lambda wT\ge X^{\delta/2}$.
Translations contribute only phases. As $\rho$ is positive
on $[-1/2,1/2]$, every interval of length $2\lambda$ in
$t/w$ on the identity circle has mass $O(\lambda w/V)$.
The pointwise difference $|W(x)-W_\lambda(x)|$ is bounded by
the variation of $W$ on $[x-\lambda,x+\lambda]$. Partition
its support into intervals of length $\lambda$ and use the
interval mass bound, summing variations over the enlarged
intervals with bounded overlap. Thus the cost of smoothing in
the expectation is $O_W(\lambda w/V)$, even after inserting
any complex factor bounded by one. This proof covers arbitrary
values at jumps consistent with the bounded variation assumption.

For $k$ independent letters, insert the indicator of distinct
underlying primes and the periodization on the identity circle of
$W_\lambda(t/w)\EE(at)$, extended by zero to the other components.
Divide by $w/V$. Fourier expansion gives
\begin{equation}\label{rand-eq:twisted}
  \sum_{\chi}\wh W_\lambda(w(a+\tau_\chi)) D_k(\chi,f),\qquad
 D_k(\chi,f)=\E\1_{\rm distinct}
                  \prod_{i=1}^k f(s_i)\overline{\chi(x(s_i))}.
\end{equation}
Use the conjugate characters as expansion functions. We have
$|\wh W_\lambda(x)|\le\wh\rho(\lambda x)$, since $\|W\|_1=1$.
The sum outside $|\tau_\chi|\le T$ is $O_J(X^{-J})$ for each
$J$ by \eqref{rand-eq:number} and the same rapid decay.
The desired expectation is the ratio with the expression for
$f=1,a=0$, with $O(\lambda)$ additive errors in both numerator
and denominator, since each vector has $k!$ orderings.

We first allow repetitions at exponent $j_0$. By nonnegativity,
\begin{equation}\label{rand-eq:even}
 \sum_{|\tau_\chi|\le T}
   \wh\rho(\lambda w(a+\tau_\chi))|A_\chi(f)|^{j_0}
                          \le 1+O(X^{-2\delta}).
\end{equation}
Indeed the full sum equals the version with $\rho_\lambda$
in place of $W_\lambda$ without the distinctness indicator,
since $j_0$ is even. Bound its physical side by taking absolute
values, so $f=1,a=0$, and use \eqref{rand-eq:moment} and rapid decay.
Also $\sum_\chi\wh\rho(\lambda w(a+\tau_\chi))\ll V/(\lambda w)$
by \eqref{rand-eq:number} and rapid decay.

For clarity put $z_p=\Re(f_p\overline{\chi(x_p)})$ and
$A_\chi=A_\chi(f)$. The exact formula for distinct primes is
\[
 D_k(\chi,f)=
 \sum_{\pi\in S_k}\operatorname{sgn}(\pi)n^{-k}
            \prod_{\mathcal C\ {\rm cycle\ of}\ \pi}
                          \sum_p z_p^{|\mathcal C|}.
\]
This follows by expanding and summing over the permutations
preserving each prime tuple. Averaging signs first produces
$z_p$ in every position. The terms with cycle deficit $d$
are bounded together in absolute value by
\[
       (k^2/n)^d |A_\chi|^{(k-2d)_+},
\]
since there are at least $k-2d$ singletons.
When $|A_\chi|>9/10$ this gives
$D_k=A_\chi^k(1+O(k^2/n))$, with a real relative error.
Two such terms in the cutoff would put $f$ within distance
$\sqrt{1/5}$ of two distinct signed characters, excluded by
separation.

On $|A_\chi|\le9/10$, for $d\le(k-j_0)/4$, sum using
\eqref{rand-eq:even} and retain a factor $(9/10)^{(k-j_0)/2}$.
For larger $d$, interpolation between \eqref{rand-eq:even} and
the total Fourier weight bounds the cost at deficit $d$ by
\[
 \ll (k^2/n)^d
      \max(1,(C V/(\lambda w))^{2d/j_0}).
\]
By \eqref{rand-eq:margin}, the logarithm of the base
$(k^2/n)(C V/(\lambda w))^{2/j_0}$ is at most
\[
 \left(2-A+\frac{A(1+2B)}{1+2B+\eps/4}+o(1)\right)l .
\]
For large $A$ this is less than $-l$. Thus the total in the
second range is $O(\e^{-ck})$ as well.
For $f=1,a=0$ the only large term is the identity, giving a
denominator $1+O(k^2/n)$. Finally
$\|\wh W_\lambda-\wh W\|_\infty\le\|W_\lambda-W\|_1\ll_W\lambda$
by bounded variation. This proves \eqref{rand-eq:iso}. The last
claim follows since $|\wh W|\le1$.
\end{proof}

\begin{lem}[Two positions]\label{rand-lem:positions}
Write $H(v)=\supp v$. Uniformly in different primes $p,q$,
\[
 \Pr(p\in H(v))=(1+o(1))k/n,\qquad
 \Pr(p,q\in H(v))=(1+o(1))k(k-1)/(n(n-1)).
\]
\end{lem}
\begin{proof}
For tuples with replacement, after fixing up to four positions
and their signed letters, the remaining sum with the weight
$W$ on the identity circle has expectation
$(w/V)(1+O(\exp(-c k)))$ by \eqref{rand-eq:moment} and the same
smoothing and tail bounds. The prescribed letters contribute a translation of
the circle test on $C$ and hence factors of modulus one.
Conditional on any zero, one or two prescribed positions with
distinct underlying primes, repetitions cost $O(k^2/n)$ of the
weighted mass by a union bound using at most two further fixed
positions. Now sum over positions and signs.
\end{proof}

\subsection{How to represent a character of a relation lattice}

If $\Psi$ is a character on $\Lambda$, write
\begin{equation}\label{rand-eq:rep}
             \Psi(b)=F_f(v)\EE(at),\qquad 0\le a<1/R.
\end{equation}
For projection take $a=0$. For the lift choose $a$ by
$\Psi(e)=\EE(aR)$, remove this factor and extend from $L_D$
to $\Z^n$ by divisibility of the circle. Two representations
differ on the letter coordinates by a character of $G$ for the
same $a$. More generally if $F_f(v)\EE(at)$ is identically one
on the lifted lattice with arbitrary real $a$, then $aR\in\Z$
and $f$ is the restriction of a character of $C$ of frequency
$-a$. Indeed choose one such extension and divide by it.
The resulting labels kill $L_D$ and factor through $G$.

Fix a character $\xi$ of $C$ of frequency $1/R$. If $\Psi$ has
finite order $m$ then
\begin{equation}\label{rand-eq:mroots}
 a=\frac{a_0}{mR},\quad 0\le a_0<m,\quad a_0\in\Z,\qquad
 f^m\xi^{a_0}=\lambda,\quad\lambda\in\wh G .
\end{equation}
For $j\bmod m$ take its representative $0\le j<m$ and use
\begin{equation}\label{rand-eq:power}
 f_j=f^j\xi^{\lfloor j a_0/m\rfloor},\qquad
 a_j=\{j a_0/m\}/R .
\end{equation}
Then $F_{f_j}(v)\EE(a_jt)=\Psi(b)^j$.
The quotient $f_j f_{j'}/f_{j+j'}$ is a character of $C$ of
frequency $-(a_j+a_{j'}-a_{j+j'})$. Indices on this quotient
are read modulo $m$. This observation permits changing
representatives even when $m$ is arbitrarily large.

\section{A uniform consequence of the first rows}\label{rand-sec:seed}

Set
\[
  m_0=\lfloor n k^{-1/40}\rfloor,\qquad
  s_0=\lfloor n k^{-1/20}\rfloor,\qquad
  P_0=\lceil 5A+30\rceil .
\]
For a real angle $z$ write $\|z\|_{\T}=\dist(z,\Z)$.
In this section all angle representatives belong to $[-1/2,1/2)$.

\begin{lem}[Sparse angles]\label{rand-lem:seed}
With probability $1-o(1)$ the first $m_0$ rows satisfy the
following simultaneous statement. Let $z\in\T^n$, $y\in\R$
and $\sigma\in\{1,-1\}$ satisfy
\begin{equation}\label{rand-eq:sparse}
 \#\{p:\|z_p\|_{\T}>k^{-P_0}\}\le s_0,\quad
 |y|\le k^{-P_0},\qquad \EE(z\cdot v_i+y Z_i)=\sigma
                   \quad (1\le i\le m_0).
\end{equation}
Then $\sigma=1$ and $\max_p\|z_p\|_{\T}\le1/(10k)$.
If $y=0$ and $z$ is supported on at most $s_0$ positions,
then $z=0$.
\end{lem}

\begin{proof}
We establish three events concerning the initial rows.

\emph{Small sets.}
Choose a sufficiently small constant $\eta_0>0$.
For $1\le s=|S|\le\eta_0 n/k$ and $U\subseteq S$ of size $u$,
Lemma~\ref{rand-lem:positions} gives
\begin{equation}\label{rand-eq:single}
 \Pr\big(H(v)\cap S=\{p\}\text{ for some }p\in U\big)
                       \ge k u/(2n)
\end{equation}
by subtracting all other hits for each $p$.
The probability of avoiding $S$ is at least $1-2\eta_0$.
Consequently, simultaneously for every such $S$, some initial
row avoids $S$, and fewer than $s/\sqrt k$ of its vertices
are never the only hit on $S$. Indeed failure of the latter
bound would give a set $U$ of size $\lceil s/\sqrt k\rceil$ with
no singleton hit. Its probability for fixed $S,U$ is at most
$\exp(-c k^{39/40}u)$, and there are at most $(2n)^s$ choices.
Sum over $s$, using $k^{19/40}\gg\log^2 n$ for large $X$.
For the avoidance claim the failure probability per set is
at most $(2\eta_0)^{m_0}$ and there are $\exp(o(m_0))$ sets.

\emph{Larger sparse sets.}
There is a constant $c_0>0$ such that for every angle vector
$x$ with support of size at most $s_0$ and
\[
        n^{-1}\sum_p|\EE(x_p)-1|^2\ge c_0/k
\]
the absolute empirical mean
$|m_0^{-1}\sum_{i\le m_0}\EE(x\cdot v_i)|$ is bounded away
from one. Here $c_0$ can be any fixed positive constant, with a
gap depending on it. Indeed $f_p=\EE(x_p)$ has
$\|f-1\|_2^2\le4s_0/n=o(1)$, so only the identity can be the
large term in \eqref{rand-eq:iso}. Its $k$th power is at most
$(1-c_0/(2k))^k$. For the uniform assertion use a grid of mesh
at most $k^{-3}$ on each support. There are at most
$\exp(O(s_0\log(nk)))=\exp(o(m_0))$ choices. Rounding changes
each test by $O(k^{-2})$ because $v_i$ has $k$ nonzero entries,
and changes the displayed squared norm by $O(k^{-3})$.
Apply the bounded independent variables inequality of Hoeffding
\cite{Hoe} to real and imaginary parts on the grid with threshold
$c_0/(2k)$ for the squared norm and a sufficiently small fixed
tolerance for the empirical mean. A union bound proves the event.

\emph{Reduction to small sets.}
Suppose \eqref{rand-eq:sparse} holds. Write $J$ for those positions
exceeding the given cutoff and $z_J$ for restriction by zero.
If at least $\eta_0 n/k$ angles have size greater than
$k^{-P_0+3}$, then for some integer $1\le j\le k^{P_0-2}$
\[
       n^{-1}\sum_p|\EE(j(z_J)_p)-1|^2\ge\eta_0/(2k).
\]
Indeed average over $j$, using the geometric sum on each
indicated position, where the mean of $\EE(jz_p)$ is $O(1/k)$.
The empirical mean at $jz_J$ is within $O(1/k)$ of $\sigma^j$
by \eqref{rand-eq:sparse}. This contradicts the preceding event with
$c_0=\eta_0/2$. Thus $S_0=\{p:\|z_p\|_\T>k^{-P_0+3}\}$ is small.
A row avoiding $S_0$ forces $\sigma=1$.

For $a\ge0$ put $t_a=(2k)^a k^{-P_0+3}$ and
$S_a=\{p:\|z_p\|_\T>t_a\}$. A position occurring alone on
$S_a$ has $\|z_p\|_\T\le k t_a+k^{-P_0}\le t_{a+1}$.
Thus $|S_{a+1}|\le |S_a|/\sqrt k$. After $\lceil 3A+4\rceil$
iterations the set is empty by \eqref{rand-eq:sizes}, while the last
$t_a$ is less than $1/(10k)$. This also covers the case of an
empty starting set.

Finally if $z$ is exactly supported on at most $s_0$ positions
and $y=0$, a nonzero such vector trivial on the initial rows
could be multiplied by an integer to have an angle of size at
least $1/4$. Applying the first assertion to this multiple gives
a contradiction.
\end{proof}

Denote the event of Lemma~\ref{rand-lem:seed} by $\mathcal E$.
This event concerns the lifted rows and implies the projected
version by taking $y=0$.

\begin{lem}[Small orders]\label{rand-lem:small}
On $\mathcal E$, for any nontrivial character $\Psi$ of either
lattice of order $m\le k^{1/64}$ trivial on the first $m_0$
rows, we have
\begin{equation}\label{rand-eq:small}
           |\E_b\Psi(b)|\le\exp(-c k^{3/4})
\end{equation}
for a fresh row $b$.
\end{lem}
\begin{proof}
If a character with $|\tau_\chi|\le T$ has
$|A_\chi(f)|>1-\zeta_0$, then
$\|f-\sigma\chi\|_2\le\sqrt{2\zeta_0}$ for one sign $\sigma$.
By \eqref{rand-eq:mroots}, $\lambda$ lies within
$m\sqrt{2\zeta_0}=o(1)$ of $\sigma^m\chi^m\xi^{a_0}$.
Separation implies equality of the characters and $\sigma^m=1$.
The frequency gives $mR\tau_\chi+a_0=0$, so $a_0=0$ and
$\tau_\chi=0$. Each $f_p/(\sigma\chi(x_p))$ is an $m$th root
of unity, and the number different from one is
$O(m^2\zeta_0 n)<s_0$. The corresponding angle vector gives
constant $\sigma$ on the first rows because $k$ is odd.
Lemma~\ref{rand-lem:seed} gives $\sigma=1$ and zero angles.
Then $\Psi$ is trivial on $\Lambda$, a contradiction. Apply
Lemma~\ref{rand-lem:isolate}.
\end{proof}

\section{Local laws and rank}\label{rand-sec:local}

\begin{lem}[First part of the matrix]\label{rand-lem:early}
For each fixed prime or a single varying prime $\ell$ the
first $m_0$ projected rows in $\F_\ell^n$ are independent with
probability $1-o(1)$, with error uniform in $\ell$.
Consequently the first $m_0$ rows in $\Lambda/\ell\Lambda$
are independent, also together with $e$ in the lifted case,
with at least the same probability.
\end{lem}
\begin{proof}
Expose the rows one at a time through $m_0$. For any previous
span in $\F_\ell^n$, let $U$ be its annihilator of dimension at
least $3n/4$. The probability of landing in the span is the
average of $\Phi(f,0)$ for $f_p=\EE(r_p/\ell)$, $r$ uniform
on $U$. At least $3n/4$ coordinates of $r$ are independent and
uniform, by choosing pivot coordinates. For each fixed signed
character, the mean squared distance to it on each of these
coordinates is two. Hoeffding's inequality bounds the probability
of total normalized squared distance below $1/5$ by $\exp(-c n)$.
There are $\exp(O_B(L))$ possible signed characters in the
cutoff. By \eqref{rand-eq:iso}, the probability of landing in the span
is $O(\exp(-c'k))$ after adjustment of the constant. Sum over
the first $m_0$ exposures. For the consequence use the natural
projection to $\F_\ell^n$ and primitivity of $e$, since the
quotient by $e$ is free.
\end{proof}

\begin{prop}[Reduction to a Haar matrix]\label{rand-prop:local}
Let $M$ be a fixed positive integer. With $r=\lceil(\log n)^2\rceil$
and $u\ge0$ fixed, the law of the quotient of $\Lambda$ by
$M\Lambda$ and the $d+u$ rows is within $o(1)$ in total variation
of the cokernel of $r+u$ independent uniform vectors in
$(\Z/M)^r$. In the lifted case the image of $e$ can be included,
using the first basis vector as the mark in the model.
Furthermore, for any prime $\ell\le k^{1/64}$ and fixed $u\ge0$,
\begin{equation}\label{rand-eq:smalltail}
 \Pr\big(\mathcal E,\ \rk_\ell(b_1,\ldots,b_{d+u})<d\big)
 \le \frac{1}{(\ell-1)\ell^u}+O\big(\exp(-c'' k^{3/4})+
                                      n\exp(-c'' k)\big),
\end{equation}
where rank is taken in $\Lambda/\ell\Lambda$.
\end{prop}

\begin{proof}
For \eqref{rand-eq:smalltail} expose $m_0$ rows, assuming $\mathcal E$
and full initial rank. By Lemma~\ref{rand-lem:small} and orthogonality,
each nonzero functional vanishing on them vanishes on a fresh
row with probability at most $\ell^{-1}+\exp(-c k^{3/4})$.
There are $(\ell^{d-m_0}-1)/(\ell-1)$ lines of such functionals.
Use independence for the next $d+u-m_0$ rows and take a union
bound. The relative error in the power is at most
$O(n\ell\exp(-c k^{3/4}))$. The initial rank error in
Lemma~\ref{rand-lem:early} gives the second exponential error displayed.

For fixed $M$ expose instead $d-r$ rows. For each $\ell\mid M$
their rank is $d-r$ with probability $1-o(1)$, and in the lifted
case they remain independent together with the mark. Indeed the
first $m_0$ rows have this property for the finitely many primes
simultaneously. Afterward the chance of hitting any current span
of codimension $s$, possibly including the mark, is at most
$\ell^{-s}+\exp(-c k^{3/4})$ by \eqref{rand-eq:small} and Fourier
inversion. Summing through $d-r$ costs $O_M(2^{-r})+o(1)$.
These statements include $\mathcal E$ at a loss $o(1)$.

Conditional on such a prefix, the quotient modulo $M$ by its
span is free of rank $r$ over $\Z/M$, with the mark extendible
to a basis in the lifted case. This follows by extending the
independent vectors to bases modulo each prime, lifting the
remaining basis vectors modulo the prime powers, and using
the Chinese remainder theorem. By \eqref{rand-eq:small} every
nontrivial Fourier coefficient of a fresh row there is at most
$\exp(-c k^{3/4})$ in absolute value. The total variation error
for the remaining $r+u$ samples is at most
$(r+u)M^r\exp(-c k^{3/4})=o(1)$. This proves the assertion.
\end{proof}

\begin{cor}[Rational rank]\label{rand-cor:rank}
For either lattice the first $d$ rows have full rational rank
with probability $1-o(1)$.
\end{cor}
\begin{proof}
Take a prime tending to infinity below $k^{1/64}$ in
\eqref{rand-eq:smalltail}, with $u=0$. Independence modulo this prime
implies independence over $\Q$ in any integral basis.
\end{proof}

\section{Counting powers up to an exponential prime cutoff}\label{rand-sec:moderate}

Let $\ell$ be prime, and let $\Psi$ be a nontrivial character
of order $\ell$ on $\Lambda$. For the representatives of
\eqref{rand-eq:power} put
\[
 S=S(\Psi)=
 \{j\in\F_\ell:\max_{|\tau_\chi|\le 3T}A_\chi(f_j)>1-\zeta_0\},
 \quad \alpha=|S|/\ell,\quad p(\Psi)=\Pr_b(\Psi(b)=1).
\]
Use one fixed extension $f$ for each $\Psi$. We have $0\in S$,
and for every odd prime,
\begin{equation}\label{rand-eq:upper}
       p(\Psi)\le\alpha+\exp(-c k^{3/4})
\end{equation}
by orthogonality, \eqref{rand-eq:positive} and doubling the power.
Indeed, an index $i$ whose Fourier coefficient has absolute
value above the exponential error gives a character $\chi$ in
the cutoff $T$ with $|A_\chi(f_i)|>1-\zeta_0/4$. Thus $f_i$
is within distance $\sqrt{\zeta_0/2}$ of $\pm\chi$.
Writing $g_{ii}=f_i^2/f_{2i}$, the labels $f_{2i}$ are within
distance $\sqrt{2\zeta_0}$ (strictly) of the character
$\chi^2/g_{ii}$ by \eqref{rand-eq:power}. Its frequency has absolute
value at most $2T+2/R\le3T$. Hence $2i\in S$, and doubling is
injective. This step allows a sharp cutoff in the row law.

\begin{lem}[Large sets of powers]\label{rand-lem:dense}
On $\mathcal E$, every nontrivial $\Psi$ as above killing the
initial $m_0$ rows, with $\ell>k^{1/64}$, satisfies
$\alpha\le 4k^{-1/64}$.
\end{lem}
\begin{proof}
If $\alpha>4k^{-1/64}$ then $|S|>4$ and the
Cauchy--Davenport inequality \cite{CD} gives every $j$ as a sum of at most
$h_0=\lceil(\ell-1)/(|S|-1)\rceil\le 3/\alpha$ elements of $S$.
Choose one such representation per $j$. Multiply the approximating
characters and remove the character factors coming from
\eqref{rand-eq:power}. This gives a character $\eta_j$ of $C$ with
\[
 \|f_j-\eta_j\|_2\le h_0\sqrt{2\zeta_0}=o(1),\qquad
 |\tau_{\eta_j}|\le h_0(3T+2/R).
\]
Writing $g_{ij}=f_i f_j/f_{i+j}$, separation now gives
$\eta_i\eta_j=g_{ij}\eta_{i+j}$ exactly. Indeed both sides
are characters within the separation range and their distance
is $o(1)$. The frequency relation shows that
$j\mapsto \tau_{\eta_j}+a_j$ is a homomorphism into $\R$.
It is zero. As $0\le a_j<1/R$, both summands vanish.

The functions $f_j/\eta_j$ now multiply exactly in $j$.
At each prime they give a character of $\F_\ell$.
Averaging $\|f_j-\eta_j\|_2^2$ over $j$ shows that the number
of nontrivial such characters is $O(n h_0^2\zeta_0)<s_0$ by
orthogonality. Since the $\eta_j$ have frequency zero, their
values on a relation multiply to one. The sparse angle vector
for $f_1/\eta_1$ is therefore trivial on the first rows.
Lemma~\ref{rand-lem:seed} makes the vector zero, contradicting
nontriviality of $\Psi$.
\end{proof}

\begin{lem}[Counting concentrated characters]\label{rand-lem:encoding}
Fix any first $m_0$ rows satisfying $\mathcal E$. Uniformly for
$k^{1/64}<\ell\le\exp(L^2)$ and $2\le s\le\ell$, the number
of characters of order $\ell$ of either lattice trivial on
these rows with $|S|=s$ is at most
\begin{equation}\label{rand-eq:encoding}
       \exp(o(n))\left(1+C\, k^{-1/16}\ell/s\right)^n .
\end{equation}
Here $C$ is absolute and the $o(n)$ is uniform in the prefix.
\end{lem}
\begin{proof}
Set $\rho=k^{-1/16}$ and $h_1=\lceil k^3\rceil$.
For each $j\in S$ fix a witnessing character $\chi_j$.
There is a list $j_1,\ldots,j_{h_1}$ in $S$ with repetitions,
such that for every $d\in\F_\ell$,
\begin{equation}\label{rand-eq:downsample}
 \left|\frac1{h_1}\sum_i|\EE(j_i d/\ell)-1|^2
      -\frac1s\sum_{j\in S}|\EE(j d/\ell)-1|^2\right|
              \le\rho^2 .
\end{equation}
Indeed sample uniformly with replacement and apply Hoeffding's
inequality and a union bound. The failure probability is at most
$2\ell\exp(-c h_1\rho^4)=o(1)$ since $L^2=k^{2+o(1)}$.

Specify $a_0,\lambda$ in \eqref{rand-eq:mroots} with $m=\ell$,
then this list and the corresponding $\chi_{j_i}$. The number
of specifications is at most
$\ell h(\ell\,O(V(1+T)))^{h_1}=\exp(o(n))$
by \eqref{rand-eq:sizes}. Given this information there are $\ell$
choices at each position for $f_p$ before using the list.
All but at most $2\zeta_0 n/\rho^2$ positions must satisfy
\[
    \frac1{h_1}\sum_i
      |(f_{j_i})_p-\chi_{j_i}(x_p)|^2\le\rho^2 .
\]
Specifying the set of exceptional positions costs $\exp(o(n))$.
Once all other labels and $a_0$ are known, there is at most one
choice on this set. Indeed the ratio of two choices gives a
character supported on at most $2\zeta_0 n/\rho^2\le s_0$
coordinates with $y=0$ killing the first $m_0$ rows.
Lemma~\ref{rand-lem:seed} makes the ratio one. This is why the count
is taken after a short initial sample. The powers in the display
are determined by $f_p$ and $a_0$ through \eqref{rand-eq:power}.

At any other position compare to one admissible choice if there
is one. The ratio to this choice has the form $\EE(d/\ell)$.
By the triangle inequality and \eqref{rand-eq:downsample}, all
possible differences belong to
\[
 \mathcal B=\left\{d:\left(\frac1s\sum_{j\in S}
             |\EE(j d/\ell)-1|^2\right)^{1/2}\le\sqrt5\,\rho\right\}.
\]
For $r_0=\lfloor1/(20\rho)\rfloor$ the left norm is at most
$\sqrt5/20$ on $r_0\mathcal B$, by subadditivity. There the
Fourier transform of uniform probability on $S$ has real part
at least $1-5/800$. Parseval therefore gives
$|r_0\mathcal B|\le(1-5/800)^{-2}\ell/s<\ell$, since $s\ge2$.
Cauchy--Davenport gives
$r_0(|\mathcal B|-1)+1\le |r_0\mathcal B|$.
Thus each such coordinate has at most $1+C\rho\ell/s$ choices.
A representation determines $\Psi$, so this proves the bound
even if several specifications are possible.
\end{proof}

\begin{prop}[Moderate primes]\label{rand-prop:moderate}
Fix $P>1$ and $u\ge1$. With probability $1-o(1)$ there is
no nontrivial character of prime order
$k^{1/64}<\ell\le \exp(L^2)$ with $p(\Psi)>k^{-P}$ killing
all $d+u$ rows.
\end{prop}
\begin{proof}
We may discard failure of $\mathcal E$ once.
By \eqref{rand-eq:upper}, the concentration requirement gives
$\alpha>k^{-P}/2$. If $|S|=1$, then $\ell\le 2k^P$.
Use \eqref{rand-eq:upper} on all the rows, retaining for the union
bound one functional on each line with this property. The sum
of the resulting bounds is at most
\[
 \sum_{k^{1/64}<\ell\le 2k^P}
      \frac{\ell^d-1}{\ell-1}
          (\ell^{-1}+\exp(-c k^{3/4}))^{d+u}=o(1).
\]
Indeed $d$ and $\ell$ are polynomial in $k$ and the final sum
is majorized by a constant times the tail of
$\sum_{\ell}\ell^{-1-u}$.

For $s\ge2$ we need only consider $s/\ell\le4k^{-1/64}$ by
Lemma~\ref{rand-lem:dense}. Condition on the first $m_0$ rows
satisfying $\mathcal E$ and use Lemma~\ref{rand-lem:encoding}.
For fixed $\ell,s$ the probability of any such character
killing all remaining rows is at most
\[
 \exp(o(n))(1+C k^{-1/16}/\alpha)^n
                (\alpha+\exp(-c k^{3/4}))^{d+u-m_0}
 \le \exp(o(n))(4k^{-1/64}+C k^{-1/16})^n .
\]
Here $\alpha>k^{-P}/2$ and $m_0\log k=o(n)$, so the loss of
the first $m_0$ samples in the exponent costs only $\exp(o(n))$.
There are at most $\exp(2L^2)=\exp(o(n))$ pairs $\ell,s$.
This proves the claim.
\end{proof}

\section{All larger primes}\label{rand-sec:large}

For larger primes we cannot afford to sample the list of
Lemma~\ref{rand-lem:encoding} or sum over the possible orders.
We use the archimedean frequency as an additional coordinate.

\begin{lem}[Contraction of angles]\label{rand-lem:contract}
Fix $P>0$. On $\mathcal E$, if the first $d$ rows have full
rational rank, the following holds for all sufficiently large $X$.
For every prime $\ell>\exp(L^2)$ and every nontrivial character
$\Psi$ of order $\ell$ killing these rows,
\[
                         p(\Psi)\le k^{-P}.
\]
\end{lem}
\begin{proof}
Suppose $p(\Psi)>k^{-P}$. By orthogonality at least
$\ell k^{-P}/2$ indices $i\bmod\ell$ have
$\E_b\Psi(b)^i>k^{-P}/2$. These expectations are real by
symmetry. For the character $\chi$ of \eqref{rand-eq:iso} at such
an index we have $|w(a_i+\tau_\chi)|\ll_W k^P$, since
$|\wh W(x)|\ll_W(1+|x|)^{-1}$ by bounded variation.
Let $J_0$ consist of the indices $j=2i$ obtained this way.
As in \eqref{rand-eq:upper}, with $\chi_j=\chi^2/g_{ii}$,
\[
 A_{\chi_j}(f_j)>1-\zeta_0,\qquad
 |w(a_j+\tau_{\chi_j})|=2|w(a_i+\tau_\chi)|\le k^{P+1} .
\]
Here we used the exact frequency of $g_{ii}$ from
\eqref{rand-eq:power}.

Use angles $z_j\in[-1/2,1/2)^n$ and numbers $y_j\in\R$ defined by
\[
 \EE(z_{j,p})=(f_j)_p/\chi_j(x_p),\qquad
 y_j=w(a_j+\tau_{\chi_j}).
\]
Thus $\EE(z_j\cdot v+y_j Z)=\Psi(b)^j$ on $\Lambda$,
where $Z=t/w$, and for projection we read this as an identity
on $\LL_D$ after pullback. Each $j$ has at most $O(n k^{-1/8})$
coordinates at which $|z_{j,p}|>k^{-1/16}$, by the bound on
$A_{\chi_j}$. Put $r=\lfloor k^{1/32}\rfloor$.

\paragraph{Exact relations among the approximations.}
Whenever $j,j',i,i'\in J_0$ satisfy $r(j-j')=i-i'$ modulo
$\ell$, we have
\begin{equation}\label{rand-eq:contract}
 \begin{aligned}
       r(z_j-z_{j'})&=z_i-z_{i'}\pmod{\Z^n},\\
       r(y_j-y_{j'})&=y_i-y_{i'}.
 \end{aligned}
\end{equation}
Indeed, the difference between the two sides gives the trivial
character on the entire lifted lattice, by the formula for
$\Psi(b)^j$. Hence the resulting vector of phases is the
restriction of a character of $C$ whose frequency is minus
the real discrepancy divided by $w$, by the observation after
\eqref{rand-eq:rep}. Its absolute frequency is at most
$2(r+1)k^{P+1}/w<X^{B+1}/2$. Outside $O(n k^{-1/8})$ coordinates,
the discrepancy of the angles as real numbers is
$O(r k^{-1/16})=o(1)$. The character is consequently at
distance $o(1)$ from the identity on the letters.
By \eqref{rand-eq:bias} it must be the identity. This proves both
relations, including equality in the real coordinate.

\paragraph{Successively smaller differences.}
For a subset $J_a\subseteq J_0$ there is a translate $c+J_a$
containing at least $|J_a|^2/\ell$ members of $rJ_a$, where here
$rJ_a$ denotes the dilation $\{rj:j\in J_a\}$.
This follows by averaging over $c$ and using $\ell>r$.
Take $J_{a+1}$ to be the preimage of this intersection in $J_a$.
Then
\[
           |J_a|/\ell\ge(k^{-P}/2)^{2^a}.
\]
For any pair $j,j'\in J_a$ we claim
\begin{equation}\label{rand-eq:shrink}
 |y_j-y_{j'}|\le 2k^{P+1}r^{-a},\qquad
 |z_{j,p}-z_{j',p}|\le 2 k^{-1/16} r^{-a}
 \quad\text{outside }O((a+1)n k^{-1/8})\text{ positions}.
\end{equation}

The bounds hold at $a=0$. For $j,j'\in J_{a+1}$ use
$i=rj-c$, $i'=rj'-c$ in $J_a$ in \eqref{rand-eq:contract}.
At a position good for the pair $i,i'$ by induction and with both
$|z_{j,p}|,|z_{j',p}|\le k^{-1/16}$, the two sides of the
congruence have absolute value less than $1/2$. Thus division by
$r$ is valid in the real representatives. Each step discards
at most $O(n k^{-1/8})$ further positions. This proves
\eqref{rand-eq:shrink}.

Choose a fixed integer $a\ge40(P_0+P+3)$. Then
$|J_a|\ge\ell k^{-(P+1)2^a}>\exp(L^2/2)$ for large $X$.
For projection, $a_j=0$, so $y_j$ is a multiple of $w/R$
in $[-k^{P+1},k^{P+1}]$. There are at most
$1+2k^{P+1}R/w=\exp(O_B(L))$
such values. In this case select two distinct indices of $J_a$
with exactly the same $y_j$. In the lifted case choose any
two distinct indices of $J_a$.
Take their difference in \eqref{rand-eq:shrink}, reducing angles
to principal representatives.
It satisfies \eqref{rand-eq:sparse} with $\sigma=1$, since the
exceptional positions number at most $s_0$ and $\Psi$ kills
the first $d$ rows. By Lemma~\ref{rand-lem:seed} the resulting
$(z,y)$ has $\|z\|_\infty\le1/(10k)$ and $|y|\le k^{-P_0}$.
Thus $z\cdot v_i+y Z_i$ is an integer of absolute value less
than $1/2$ for $1\le i\le d$. It vanishes as a real number.
For the lifted lattice full rational rank in a lattice basis
implies full real rank in $\R^{n+1}$, so $z=0,y=0$.
For projection $y=0$ by the choice of the pair, so full rational
rank of the projected matrix forces $z=0$ as well.
Then $\Psi^{j-j'}$ is the identity on the entire lattice,
impossible since $\ell$ is prime and $j\ne j'$.
\end{proof}

\begin{prop}[Global tail]\label{rand-prop:global}
Let $u\ge1$ be fixed. Uniformly for the fields in question,
\[
 \limsup_{X\to\infty}\ \sup_D\
 \Pr\left(\rk_\ell(b_1,\ldots,b_{d+u})<d
                  \text{ for some prime }\ell>P_1\right)
       \le\sum_{\ell>P_1}\frac{1}{(\ell-1)\ell^u},
\]
where the sum is over primes and the supremum refers only to
the fields satisfying the common estimates of
Proposition~\ref{rand-prop:input}.
\end{prop}
\begin{proof}
For primes through $k^{1/64}$ this follows by summing
\eqref{rand-eq:smalltail}, discarding $\mathcal E^c$ once.
Set $P=3A+10$. For the remaining primes
Proposition~\ref{rand-prop:moderate} and Lemma~\ref{rand-lem:contract}
dispose of all characters with $p(\Psi)>k^{-P}$ up to probability
$o(1)$, by Corollary~\ref{rand-cor:rank}.

For the remaining case we use one deletion that preserves
both ranks. Suppose the whole matrix has rational rank $d$
and is deficient modulo $\ell$, with a character of concentration
at most $k^{-P}$ in its annihilator. Since $u\ge1$ there is a
nonzero integral relation among the $d+u$ rows. Divide the
coefficients by their gcd. At least one coefficient is nonzero
modulo $\ell$. Deleting the corresponding row leaves both the
rational span and the span modulo $\ell$ unchanged.

Take a union over the $d+u$ possible deletions. For a fixed
deletion first expose all the \emph{other} rows. If their rational
rank is full, select $d$ rationally independent ones. Their index
$I$ in $\Lambda$ satisfies $1\le I\le(k+1)^{d/2}$ by Hadamard's
inequality, since the row lengths are at most $\sqrt{k+1}$ and
the covolumes are $h$ and $V$ respectively. For the lift the
covolume follows by lifting a basis of $L_D$ and adjoining $e$.
Both covolumes are at least one for large $X$. Only
$O(d\log k)$ primes divide $I$. These include every prime of
deficient rank for the exposed rows.

For each such prime choose one character of order $\ell$
annihilating the exposed rows with $p(\Psi)\le k^{-P}$ if it
exists. The deleted row must belong to their span modulo $\ell$
for this deletion to witness the event. Thus it must be killed
by the chosen character, regardless of the dimension of the
annihilator. Its conditional probability of doing so is at most
$k^{-P}$. No condition on the deleted row was imposed before
this bound. The total is
$O((d+u)d\log k\, k^{-P})=o(1)$. This proves the assertion.
\end{proof}

\section{The integral distribution and the primitive unit}\label{rand-sec:law}

We give the passage from fixed moduli to a probability measure
on finite abelian groups. This also identifies the law of the
distinguished unit. For a prime $\ell$ let $\Z_\ell$ denote
the ring of $\ell$-adic integers.

\begin{lem}[The model at one prime]\label{rand-lem:haar}
For a random $r$ by $r+u$ matrix over $\Z_\ell$ with independent
Haar entries, $u\ge0$, the probability of cokernel $H$ for a
fixed finite abelian $\ell$-group is
\begin{equation}\label{rand-eq:haar}
 \frac{1}{|H|^u|\Aut H|}
 \prod_{j=u+1}^{u+r}(1-\ell^{-j})
 \prod_{j=r-d_\ell(H)+1}^{r}(1-\ell^{-j}),
 \qquad d_\ell(H)=\dim_{\F_\ell}(H/\ell H),
\end{equation}
when $r\ge d_\ell(H)$, and zero otherwise.
Conditional on the isomorphism type $H$, the image of the
first basis vector, up to automorphisms of $H$, has distance
$O(\ell^{-r})$ in total variation from a uniform element of $H$.
\end{lem}
\begin{proof}
The number of open submodules of $\Z_\ell^r$ with quotient
isomorphic to $H$ equals the number of surjections to $H$
divided by $|\Aut H|$. The number of surjections is $|H|^r$
times the last product, by reduction modulo $\ell$.
For any such submodule the chance that all $r+u$ columns
land in it is $|H|^{-(r+u)}$. Conditional on this, they are
independent Haar vectors in a free module of rank $r$.
They generate it exactly when they span modulo $\ell$, giving
the first product. The reduction assertions follow from
Nakayama's lemma or elementary row operations.

The law is invariant under $\operatorname{GL}_r(\Z_\ell)$ acting
on the target. We can replace the mark by an independent
uniform primitive vector. Such a vector is Haar conditioned
to avoid $\ell\Z_\ell^r$, a conditioning that costs $\ell^{-r}$
in total variation. The image of the unconditioned Haar vector
is uniform in the finite quotient.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rand-thm:main}]
The prime counts and generation assertion are in
Proposition~\ref{rand-prop:input}. The normalization in
Lemma~\ref{rand-lem:isolate} proves the law is defined, and
Corollary~\ref{rand-cor:rank} gives finiteness with probability
$1-o(1)$.

For any fixed finite set of primes use Proposition~\ref{rand-prop:local}
with $M$ the product of fixed powers of those primes. The model
factors into independent reductions of the Haar matrices above.
For a fixed local target $H$ use an exponent $a$ such that
$\ell^{a-1}H=0$. Reduction modulo $\ell^a$ detects the exact
local type $H$ by the structure theorem for finitely generated
abelian groups, including the absence of a free factor. It also
retains the mark. Thus the probabilities for specified local groups
and marks tend to the products of the limits in Lemma~\ref{rand-lem:haar}.

Here is a direct tightness check. The expected number of
surjections from a Haar cokernel to $\Z/\ell^a$ is at most
$\ell^{-au}$, by counting maps on $\Z_\ell^r$ and then testing
the columns. A group of exponent at least $\ell^a$ in its
$\ell$-primary part admits at least $\varphi(\ell^a)$ such maps.
Likewise the expected number of surjections to $\F_\ell$ is at
most $\ell^{-u}$, and rank at least $b$ gives at least
$\ell^b-1$ of them. These bounds concern fixed finite reductions,
so the corresponding upper probabilities transfer with an
$o(1)$ error to our model. They show tightness at each fixed prime.
Consequently the local limits sum to one. With
$c_{u,\ell}=\prod_{j=u+1}^\infty(1-\ell^{-j})$ the local probabilities
of nontrivial groups sum over primes to at most
$\sum_\ell 1/((\ell-1)\ell^u)<\infty$ for $u\ge1$.

Proposition~\ref{rand-prop:global} allows the prime cutoff to tend
to infinity. More explicitly, given any tolerance first omit
large primes at a cost less than the tolerance for both laws,
then bound the ranks and exponents at the remaining primes
by the preceding tightness check. On the resulting finite set
pointwise convergence is convergence in total variation.
The limiting group is the direct sum of the local groups,
with independent uniform marks, hence with a uniform global mark.
Since automorphisms factor over primes and
$\prod_\ell c_{u,\ell}=c_u$, the global mass function is
exactly $\mu_u$.

The event of full integral generation has limiting probability
$\mu_u(0)=c_u$. For the marked event the probability tends to
\[
      \sum_H\frac{\mu_u(H)}{|H|}
         =\frac{c_u}{c_{u+1}}=\zeta(u+1)^{-1}.
\]
This proves all the assertions.
\end{proof}

\begin{cor}[The rank threshold]\label{rand-cor:rankthreshold}
For exactly $d$ rows the probability of generating $\Lambda$
tends to zero. For $d+u(X)$ rows with any $u(X)\to\infty$ it
tends to one.
\end{cor}
\begin{proof}
For $u=0$ use Proposition~\ref{rand-prop:local} for any finite set
of primes. The upper limit of the probability of generation is
at most the product of $1-1/\ell$ over those primes, which
can be arbitrarily small. The second statement follows from
monotonicity and $c_u\to1$.
\end{proof}

\begin{cor}[A single surplus row and projected minors]\label{rand-cor:gcd}
With $n+1$ projected rows, for each fixed positive integer $m$
we have
\[
 \Pr(g=m h)=c_1\sum_{|H|=m}\frac1{m|\Aut H|}+o(1).
\]
Given $n+1+u$ lifted rows with $u\ge1$, let $j$ be the least
positive integer with $j e$ in their integral span, when it
exists. The pair $(g/h,j)$ converges in law to
$(|H|/\ord_H(x),\ord_H(x))$ for $H\sim\mu_u$, $x$ uniform
conditional on $H$. Here $g$ uses the projections of these same
$n+1+u$ rows and $\ord_H(0)=1$.
\end{cor}
\begin{proof}
Use the Smith formula in Corollary~\ref{rand-cor:class} and project
the lifted quotient by the subgroup generated by its mark.
The event that either index is infinite has probability $o(1)$.
\end{proof}

\section{The full sublattice law}\label{rand-sec:latticelaw}

One can retain the actual location of the generated sublattice.
For a rank $d$ lattice $\Lambda$ consider the probability measure
on its finite-index sublattices
\begin{equation}\label{rand-eq:zeta}
  \nu_{\Lambda,u}(S)
  =c_{d,u}[\Lambda:S]^{-d-u},\qquad
  c_{d,u}=\prod_{j=u+1}^{u+d}\zeta(j)^{-1}.
\end{equation}
Indeed, summing by triangular Hermite bases with diagonal
$a_1,\ldots,a_d>0$, the number of choices for the other
entries is $\prod_i a_i^{d-i}$ in the upper triangular column
convention. The normalizing sum factors accordingly.

\begin{thm}[Individual sublattices]\label{rand-thm:sub}
Under the hypotheses of Theorem~\ref{rand-thm:main}, for either
lattice and $u\ge1$ fixed, the law of
$S=\la b_1,\ldots,b_{d+u}\ra_\Z$ is at distance $o(1)$ in
total variation from $\nu_{\Lambda,u}$. Here the state space
includes all subgroups of $\Lambda$, and \eqref{rand-eq:zeta} assigns
mass zero to those of smaller rank.
\end{thm}

The statement concerns a growing state space. For example,
there are $2^d-1$ different index-two sublattices. Convergence
of the abstract quotient law leaves open how its mass is
distributed among them.

\begin{proof}
Fix a finite abelian group $H$ and a finite set of primes $F$.
Let $\mathcal E_F$ be $\mathcal E$ together with independence
of the first $m_0$ rows in $\Lambda/\ell\Lambda$ for $\ell\in F$.
It has probability $1-o(1)$ by Lemma~\ref{rand-lem:early}.
For any specific $S_0$ with $\Lambda/S_0\simeq H$, we claim
\begin{equation}\label{rand-eq:localupper}
 \Pr(S=S_0,\ \mathcal E_F)\le
 |H|^{-d-u}\left(\prod_{\ell\in F}c_{u,\ell}+o(1)\right)
\end{equation}
uniformly in $S_0$. The claim is immediate when no prefix in
$\mathcal E_F$ lies in $S_0$. Otherwise every nontrivial
character of $\Lambda/S_0$ satisfies \eqref{rand-eq:small} by using
one such prefix. Thus the unconditional single-row probability
of lying in $S_0$ is
$|H|^{-1}(1+O_H(\exp(-c k^{3/4})))$. The probability that
all the rows lie there is $|H|^{-d-u}(1+o(1))$.

Condition on all rows lying there, and expose a prefix of
length $m_0$ satisfying $\mathcal E_F$. The prefix is independent
modulo $\ell$ in $S_0$ for every $\ell\in F$, by the map to
$\Lambda/\ell\Lambda$. Every nontrivial character of $S_0$ of
order dividing $M=\prod_{\ell\in F}\ell$ that kills the prefix
has conditional mean $O_H(\exp(-c k^{3/4}))$ in absolute value on
a fresh row. In fact extend it to $\Lambda$. Each extension
has order dividing $M\exp(H)$, where $\exp(H)$ is the exponent
of $H$. The extensions are all nontrivial, kill the prefix
and have bounded order. Apply \eqref{rand-eq:small} to all of them,
average to insert the indicator of $S_0$, and divide by the
single-row probability above.

The remaining rows are independent with this conditional
single-row law. Consequently the argument of
Proposition~\ref{rand-prop:local}, starting just after the prefix
and using $S_0$ in place of $\Lambda$, applies uniformly to them.
It gives probability $\prod_{\ell\in F}c_{u,\ell}+o(1)$ of
generating modulo $M S_0$. This necessary condition for
$S=S_0$ proves \eqref{rand-eq:localupper}. Conditioning on the
prefix has imposed no constraint on the future beyond membership
in $S_0$.

There are $\#\operatorname{Sur}(\Lambda,H)/|\Aut H|$
such $S_0$, where $\operatorname{Sur}$ denotes surjective
homomorphisms. This number is at most $|H|^d/|\Aut H|$ and
is asymptotic to it, since $d$ independent uniform elements of
a fixed finite group generate it with probability tending to one.
Subtract \eqref{rand-eq:zeta} from the probabilities in
\eqref{rand-eq:localupper} and sum positive parts over this type.
The upper limit, including the error $\Pr(\mathcal E_F^c)$
once, is at most
\[
       \frac{\prod_{\ell\in F}c_{u,\ell}-c_u}{|H|^u|\Aut H|}.
\]
Let $F$ exhaust the primes. This proves vanishing positive excess
on every fixed finite list of types. Theorem~\ref{rand-thm:main}
gives tightness of the sampled types, which controls the remaining
positive excess. This is total variation convergence.
\end{proof}

\begin{cor}[Independence of the missed period]\label{rand-cor:period}
For $n+1+u$ lifted samples let $S'$ be their projected span,
and use $j$ as in Corollary~\ref{rand-cor:gcd}. Up to $o(1)$ in
total variation,
\begin{equation}\label{rand-eq:period}
  (S',j)\ \sim\ \nu_{L_D,u+1}\otimes
  \left(\frac{a^{-1-u}}{\zeta(1+u)}\right)_{a\ge1}.
\end{equation}
In particular the missed multiple of the fundamental unit
is asymptotically independent of the \emph{entire} projected
sublattice, including its position in $\Z^n$.
\end{cor}
\begin{proof}
Split $\LL_D$ as $L_D\oplus\Z e$. For fixed projected sublattice
$S'$ of finite index and $S\cap\Z e=\Z a e$, a lift $S$ is
specified by a homomorphism $S'\to\Z/a$. There are $a^n$
choices, each of index $a[L_D:S']$ in $\LL_D$.
Substitute into \eqref{rand-eq:zeta} with $d=n+1$ and use
$c_{n+1,u}=c_{n,u+1}/\zeta(u+1)$. Apply
Theorem~\ref{rand-thm:sub}.
\end{proof}

\section{Recovering the law of ordinary class groups}\label{rand-sec:inverse}

The distinction between a subgroup and its abstract quotient
allows us to work entirely in the observable group
\[
                     A_D=\Z^n/\la v_1,\ldots,v_{n+u}\ra_\Z .
\]
In this section even the target class group $G$ may grow with
$D$. Use a separate cemetery value on rank failure. Denote
the set of isomorphism classes of finite abelian groups by
$\mathfrak G$, and the point mass at $G$ by $\delta_G$.
We take the $\ell^1$ norm on signed measures on $\mathfrak G$.
Write $\operatorname{Sur}(A,G)$ for the set of epimorphisms.

\begin{thm}[A uniform class-group transform]\label{rand-thm:transform}
For the fields in Theorem~\ref{rand-thm:main} or \ref{rand-thm:even},
the law of $A_D$ is within $o(1)$
in total variation of $T_u\delta_G$, where the probability kernel
$T_u$ is
\begin{equation}\label{rand-eq:Tu}
       T_u(A,G)=c_u
       \left(\frac{|G|}{|A|}\right)^u
          \frac{\#\operatorname{Sur}(A,G)}{|\Aut A|}.
\end{equation}
There is no bound on the number or size of the invariant factors
of $G$ in the error term. The operator $T_u$ is invertible on
$\ell^1(\mathfrak G)$, with
\begin{align}
 T_u^{-1}(A,G)
 &=\frac1{c_u}\left(\frac{|G|}{|A|}\right)^u
  \frac1{|\Aut A|}
     \sum_{f\in\operatorname{Sur}(A,G)}
                         \mu_{\rm sub}(\ker f),\label{rand-eq:inv}\\
 \|T_u^{-1}\|_{1\to1}
 &=\prod_{j=u+1}^\infty\frac{\zeta(j)^2}{\zeta(2j)}<\infty .
                                                    \label{rand-eq:norm}
\end{align}
Here $\mu_{\rm sub}(H)$ is the M\"obius function of the interval
$[0,H]$ in the subgroup lattice.
\end{thm}

\begin{proof}
First fix $H\in\mathfrak G$. For the model
$\nu_{L_D,u}$ conditional on $L_D/S\simeq H$, choose a uniform
surjection $F:L_D\to H$ and take its kernel. It is uniform on
sublattices of this type. Replacing it by a uniform homomorphism
costs $o_H(1)$ in total variation, independently of $G$.
In a Smith basis $q_i$ of $\Z^n$ with $L_D$ generated by $a_iq_i$,
use the presentation with a copy of $H$, generators $q_i$ and
relations
\[
                         a_i q_i=F(a_i q_i).
\]
This is an abelian extension of $G$ by $H$, since the indicated
relations impose no further relations on $H$. For surjective
$F$ the middle group is exactly $\Z^n/\ker F$.
Changing the lifts $q_i$ changes the right sides by elements
of $a_i H$. The equivalence classes of extensions with fixed
endpoints are thus parameterized by $\prod_i H/a_i H$, and a
uniform homomorphism gives a uniform class. Their number is
$\prod_i |H[a_i]|=|\Hom(G,H)|$.

For a possible middle group $A$, set
\[
          N_{A,G}(H)=
            \#\{f\in\operatorname{Sur}(A,G):\ker f\simeq H\}.
\]
The number of short exact sequences with these three specified
groups is $N_{A,G}(H)|\Aut H|$. The stabilizer of a sequence
under $\Aut A$ consists of the maps $1+i\varphi f$ with
$\varphi:G\to H$ and $i:H\to A$ the injection. Indeed an
automorphism acting trivially on both endpoints differs from
the identity by such a map, and $(i\varphi f)^2=0$.
Taking orbits and dividing by the number of extension classes
gives the probability of middle type $A$:
\begin{equation}\label{rand-eq:middle}
              E_H(A,G)=\frac{N_{A,G}(H)|\Aut H|}{|\Aut A|}.
\end{equation}
In particular each $E_H$ is a probability kernel, for every $G$.

By Theorems~\ref{rand-thm:main} and \ref{rand-thm:sub}, the model types
converge in total variation to $\mu_u$. Restrict to a finite
list of $H$ of arbitrarily high mass and use the preceding
uniform replacement on that list. Mixing \eqref{rand-eq:middle}
with $\mu_u$ gives precisely \eqref{rand-eq:Tu} since $|H||G|=|A|$.
This proves the approximation including its uniformity.

For inversion put
$\mu_{\rm sub}(0)=1$ and
$\sum_{J\le H}\mu_{\rm sub}(J)=0$ for $H\ne0$.
This function is multiplicative over primary components.
At a prime $\ell$ it vanishes off elementary abelian groups
and equals $(-1)^r\ell^{r(r-1)/2}$ on $\F_\ell^r$.
Indeed for an elementary abelian group use the expansion
\[
 \prod_{i=0}^{r-1}(1-\ell^i x)
  =\sum_{b=0}^r(-1)^b\ell^{b(b-1)/2}
                      \genfrac{[}{]}{0pt}{}{r}{b}_{\ell} x^b ,
\]
where $\genfrac{[}{]}{0pt}{}{r}{b}_{\ell}$ counts $b$-subspaces. This identity
follows by induction using the subspace recursion. Set $x=1$.
For a non-elementary $\ell$-group use induction and the fact
that all elementary subgroups lie in $H[\ell]$. Duality also
gives $\sum_{J\le H}\mu_{\rm sub}(H/J)=\1_{H=0}$.

Multiply \eqref{rand-eq:Tu} and \eqref{rand-eq:inv} in either order.
For fixed endpoints, summing over intermediate types $B$ counts
factorizations $A\twoheadrightarrow B\twoheadrightarrow G$
with weight $1/|\Aut B|$. For a fixed composite $f$ these
are in bijection, after this division, with subgroups
$J\le\ker f$. The inner sum is
$\sum_J\mu_{\rm sub}(J)$ or $\sum_J\mu_{\rm sub}(\ker f/J)$.
Only isomorphisms survive, with the required diagonal weight one.

It remains to prove the norm assertion so this formal calculation
applies on all of $\ell^1$. By \eqref{rand-eq:middle}, every column
of the absolute inverse has sum
\[
   \frac1{c_u}\sum_H\frac{|\mu_{\rm sub}(H)|}{|H|^u|\Aut H|}.
\]
Indeed the nonzero M\"obius values for fixed $|H|$ all have
the same sign. At one prime the factor in the sum is
\[
 \sum_{r\ge0}\frac{\ell^{-ur-r(r+1)/2}}
                    {\prod_{i=1}^r(1-\ell^{-i})}
               =\prod_{j>u}(1+\ell^{-j}).
\]
For the equality expand the product and sum over $r$ increasing
indices using their successive gaps. Multiplying the absolutely
convergent products proves \eqref{rand-eq:norm} and completes the proof.
\end{proof}

\begin{cor}[Transfer in families]\label{rand-cor:transfer}
Let $\pi_X$ be any probability distribution on discriminants in
the block with $o(1)$ mass outside the good fields. Let
$\gamma_X$ be the law of $G$ and $\beta_X$ the law of $A_D$
after sampling $D\sim\pi_X$ and the $n+u$ rows. Discard mass on
rank failure or undefined sampling. Then
\[
 \|\beta_X-T_u\gamma_X\|_1=o(1),\qquad
 \|\gamma_X-T_u^{-1}\beta_X\|_1=o(1).
\]
Consequently for any proposed probability law $\gamma$, even
one varying with $X$, total variation approximation of $\gamma_X$
by $\gamma$ is equivalent to approximation of $\beta_X$ by
$T_u\gamma$. The statements hold for uniform prime discriminants
in the block without a zero hypothesis.
\end{cor}
\begin{proof}
Average Theorem~\ref{rand-thm:transform} and apply the bounded
inverse. The forward operator has norm one. Use genus theory
and the prime number theorem in progressions in the last case.
\end{proof}

At the trivial group the inverse is particularly simple:
$\gamma_X(0)=\beta_X(0)/c_u+o(1)$. Thus bounded inversion does
not supply missing lower bounds. It permits transferring any
such estimate from the observable presentation, with no
requirement to first control large primary parts of $G$.

\paragraph{An odd-order refinement.}
On the unconditional odd-class-number family one can use a
larger success event than $A_D=0$. For example
\begin{equation}\label{rand-eq:two}
 \Pr(A_D\text{ is a finite }2\text{-group})
   =\frac{c_u}{c_{u,2}}\,\1_{h=1}+o(1).
\end{equation}
The group always surjects onto $G$. When $G=0$ this is the
mass of $2$-groups in $\mu_u$. Equivalently one retains every
nonzero power of two as a possible gcd of the projected
maximal minors, including $1$. For fixed odd $G$, or varying
odd $G$, the odd part of $A_D$ alone obeys
\eqref{rand-eq:Tu} over odd groups with constant $c_u/c_{u,2}$.
This follows by summing out the $2$-primary component.

For $u=1$ the constant in \eqref{rand-eq:two} is approximately
$0.75446$, and the operator norm in \eqref{rand-eq:norm} is
approximately $4.75714$. The zero false-positive statement
in \eqref{rand-eq:two} for odd $h>1$ requires that the prime classes
generate $G$. This is part of the field hypotheses.

\section{Genus characters and unrestricted discriminants}\label{rand-sec:even}

We prove Theorem~\ref{rand-thm:even}. Two modifications to the
estimates suffice. For all but $O_J(XL^{-J})$ fundamental
discriminants, one may replace \eqref{rand-eq:bias} and
\eqref{rand-eq:moment} by
\begin{align}
 \sup_{\chi\ne1,\ |\tau_\chi|\le X^{B+1}}|\wh\mu(\chi)|
        &\le 1-k^{-1/200},\label{rand-eq:weakgap}\\
 \sum_{\chi\ne1,\ |\tau_\chi|\le T}|\wh\mu(\chi)|^{j_0}
        &\ll\exp(-k^{19/20}).\label{rand-eq:weakmoment}
\end{align}
The strong estimates already proved for nonquadratic characters
hold in this larger family as well. In particular the packing
bound uses no parity condition and the off-diagonal argument
for \eqref{paper-eq:large} only needs $\chi^2\ne1$ for the selected
characters. The prime count follows from the same estimate
for $\chi_D$.

\paragraph{Quadratic discriminant factors.}
Write $P_Y$ for the exact number of primes in $(Y,2Y]$.
A nontrivial quadratic character of $C$ has frequency zero
and is an ordinary genus character. It gives
$D=d_1 d_2$ with $d_1,d_2>1$ positive fundamental
discriminants and induced character $\chi_{d_1}\oplus\chi_{d_2}$.
To see this, its unramified quadratic extension of $K$ is
totally real and Galois over $\Q$ since conjugation inverts
ideal classes. A ramified finite prime has inertia of order
two mapping onto $\operatorname{Gal}(K/\Q)$, so the quartic
extension is biquadratic. Compare its discriminant $D^2$
with the product $Dd_1d_2$ of its quadratic discriminants.
The induced character is the sum of the two characters
restricting nontrivially over $K$. This is the ordinary
genus-theory description. For such $\chi$,
\begin{equation}\label{rand-eq:genusp}
 2n\wh\mu(\chi)=
     \sum_{Y<p\le2Y}\big(\chi_{d_1}(p)+\chi_{d_2}(p)\big)+O(L),
 \qquad 2n=P_Y+O(P_Y/L).
\end{equation}
For the second estimate take $A$ large enough in the proof
of Proposition~\ref{rand-prop:input}. Using the exact prime count
here avoids any loss in the gap from an approximation to $P_Y$.

Fix $C_1=40(J+1)$ and $Q=L^{C_1}$. Except on a set of
discriminants of the required size, every positive fundamental
factor $d>Q$ of $D$ satisfies
\begin{equation}\label{rand-eq:largefactor}
                  \left|\sum_{Y<p\le2Y}\chi_d(p)\right|
                           \le P_Y/L .
\end{equation}
In fact on $M<d\le2M$, $Q\le M\le2X$, take
$j=\lceil 2\log(2M)/\log(2Y)\rceil$.
Use the classical multiplicative large sieve for primitive
Dirichlet characters \cite{IK} on the $j$th power of the
prime sum, of length $(2Y)^j\ge(2M)^2$ and squared coefficient
norm at most $j!P_Y^j$. The number of violations in this
interval is
\[
       \ll (2Y)^j j!(L^2/P_Y)^j
       \le (C_A l L^3)^j\ll M^{1/2}.
\]
Indeed $j\le1+2\log(2M)/(A l)$, $\log M\ge C_1 l$ and $A$
can be large. Summing the bound for the number of multiples
of these exceptions costs $O(X Q^{-1/2})$.

For $1<d\le Q$, each of the signs $\chi_d(p)=\pm1$ occurs
at least $P_Y L^{-1/500}$ times for large $X$, if $A$ is
sufficiently large in terms of $C_1$. We give the details
because a possible exceptional real zero cannot be discarded
on the basis of the preceding large sieve. Use the relative
error theorem of Thorner and Zaman \cite[Theorem 1.1]{TZ} for
$\Q(\sqrt d)/\Q$ at $x=Y,2Y$. With $A/C_1$ large it gives
each count up to $x$ as
\[
 \tfrac12\big(\operatorname{Li}(x)-
       \vartheta\operatorname{Li}(x^\beta)\big)(1+O(\eta)),
\]
where the relative error can be made smaller than any chosen
small absolute constant $\eta>0$, uniformly in $d$. Here
$\vartheta=0$ without an exceptional zero and
$\vartheta=\pm1$ with such a zero $\beta$. The derivative of
the parenthesis is $(1-\vartheta x^{\beta-1})/\log x$.
Consequently its increment over $(Y,2Y]$ is
$\gg P_Y m$, while both endpoint values are $O(P_Y m)$, for
$m=1$ if $\vartheta\ne1$ and
$m=\min(1,(1-\beta)\log Y)$ if $\vartheta=1$.
The endpoint estimate in the latter case follows also by
integrating $1/\log t$ from $x^\beta$ to $x$, with
$\beta\ge1/2$. We can therefore subtract the two counts.
Siegel's bound $1-\beta\gg_\eta d^{-\eta}$ for any fixed
$\eta>0$ gives the claim, by taking $\eta<1/(1000 C_1)$.
The threshold is ineffective.

At most one of $d_1,d_2$ is at most $Q$. The other one satisfies
\eqref{rand-eq:largefactor}. Hence \eqref{rand-eq:genusp} gives
\eqref{rand-eq:weakgap} since $k=L^{1+o(1)}$. Discard also the
$D$ with $\omega(D)>\sqrt L$, numbering
$O(X L\,2^{-\sqrt L})$ by $\sum_{m\le 2X}2^{\omega(m)}
\le\sum_{m\le2X}\tau(m)\ll X L$. There are at most
$2^{\omega(D)}$ genus characters by genus theory. Their total
nontrivial contribution to the moment is
$\le 2^{\sqrt L}\exp(-j_0 k^{-1/200})\ll\exp(-k^{19/20})$.
Combining with the nonquadratic estimate proves
\eqref{rand-eq:weakmoment}. The gap also proves generation of $G$.

\paragraph{Changes to the Fourier and probability arguments.}
Distinct signed characters in the separation range now have
distance at least $\sqrt2 k^{-1/400}$. Replace the threshold
$9/10$ throughout Lemma~\ref{rand-lem:isolate} and its proof by
$1-k^{-1/40}$. The corresponding neighborhoods of signed
characters of radius $\sqrt2 k^{-1/80}$ are disjoint.
The right side of \eqref{rand-eq:even} is now
$1+O(\exp(-k^{19/20}))$. For small cycle deficit the factor
$(1-k^{-1/40})^{(k-j_0)/2}$ is $O(\exp(-c k^{39/40}))$.
For large deficit the interpolation bound is unchanged.
Thus one may use $O(\exp(-c k^{9/10}))$ for the additive
error in \eqref{rand-eq:iso}. In particular \eqref{rand-eq:positive}
holds as stated.
The proof of Lemma~\ref{rand-lem:positions} uses
\eqref{rand-eq:weakmoment} in place of \eqref{rand-eq:moment}, which
still gives an $o(1)$ relative error.

In the sparse-angle argument $\|f-1\|_2\le2\sqrt{s_0/n}
=O(k^{-1/40})$, so only the identity is relevant. In
Lemma~\ref{rand-lem:small} and Lemma~\ref{rand-lem:dense} the errors
compared with separation are $O(k^{1/64-1/8})$. In
\eqref{rand-eq:contract} the distance of the discrepancy character
from the identity is $O(k^{-1/32}+k^{-1/16})$ by summing
squares over good and exceptional positions separately.
All are $o(k^{-1/400})$, so the exact conclusions persist.
In Lemma~\ref{rand-lem:early} the Hoeffding bound at squared
distance $1/5$ still applies to the smaller neighborhoods.
The resulting error $O(n\exp(-c k^{9/10}))$ in the early
rank bound and in \eqref{rand-eq:smalltail} is summable over the
same small-prime range. All other estimates use the unchanged
$k^{3/4}$ exponential bound or the sizes \eqref{rand-eq:sizes}.
This proves Theorem~\ref{rand-thm:even}, including the assertions
about the lattice law and the inverse transform.

\section{Congruences on the unit and a sharp norm exponent}
\label{rand-sec:covers}

The integral result is stable under a family of simultaneous
restrictions on the allowed lifts. The number of possible
restrictions can be much larger than the number of fields.

\begin{thm}[Prescribing lifts]\label{rand-thm:covers}
In either Theorem~\ref{rand-thm:main} or Theorem~\ref{rand-thm:even} fix
any integer $1\le m\le k^{1/1000}$ and any homomorphism
\[
  F:\LL_D\longrightarrow\Z/m,\qquad F(e)=1.
\]
Retain only rows satisfying $F(b)=0$ and renormalize. Uniformly
over all these choices, the retained mass under the original
row law is
\[
                    m^{-1}(1+O(\exp(-c k^{9/10}))).
\]
The conclusions on random sublattices, quotient groups,
unit multiples, and the class-group transform hold for the
restricted law with lifted lattice $\ker F$, primitive mark $me$
and the same projected lattice $L_D$. This requires no additional
exceptional fields.
\end{thm}

\begin{proof}
Put $\LL'=\ker F$. Its projection is all of $L_D$ since one
can change $F$ by any residue on adding multiples of $e$.
Its vertical subgroup is $\Z me$. Replace $C$ by
\[
             C'=(\Z^n\times\R)/
                 \{(v,-t):(v,t)\in\LL'\},
\]
using the coordinate vectors as the new letters. Mapping
$(v,s)$ to $\sum_p v_p x_p+\iota(s)$ induces a surjection
$C'\to C$ with kernel of order $m$ generated by the image of
$(0,R)$. Thus the period and volume are $mR,mV$, the component
group is still $G$, and the old characters are exactly those
trivial on this kernel. In particular $\wh C'$ has $m$ cosets
of $\wh C$. We show that the weakened estimates used in
Section~\ref{rand-sec:even} persist.

Use $T'=X^{B+\delta/2}$ in place of $T$. For a new character
$\psi$ of frequency $\tau$ with $|\tau|\le X^{B+1/2}$, the
$m$th power is old of nonzero frequency $m\tau$. If the
absolute signed-letter mean of $\psi$ is $1-\gamma$, its
positive-letter values have distance $\sqrt{2\gamma}$ to a
constant sign. Taking the $m$th power increases the distance by
at most $m$. By \eqref{rand-eq:weakgap}, or the stronger
\eqref{rand-eq:bias}, we have $m^2\gamma\ge k^{-1/200}$. Thus all
nontrivial characters of $C'$ in this range have absolute
mean at most $1-k^{-1/100}$.

For the moment, choose a representative $\psi$ of each coset
with frequency in $[0,1/R)$ and denote its positive-letter
values by $g_p$. For the old characters,
\[
     \sum_{|\tau_\chi|\le 2T'}|A_\chi(g)|^{j_0}\ll 1 .
\]
Indeed insert the Fourier majorant
$\wh\rho(c_0\tau_\chi/T')$ with a sufficiently small fixed
$c_0>0$, which is at least $1/2$ in this range. The argument of
\eqref{rand-eq:even} with width $c_0/T'$ bounds the majorized sum
using the old moment at $T$ and $T/T'=X^{\delta/2}$ for the tail.
Every signed-letter mean in this coset up to $T'$ is of the
form $A_\chi(g)$ with $|\tau_\chi|\le2T'$. Increase the even
exponent $j_0$ by a nearest even integer to $\kappa k/4$.
The gap just proved bounds the new nontrivial moment up to
$T'$ by $O(m\exp(-c k^{99/100}))$, sufficient for
\eqref{rand-eq:weakmoment}. The new exponent still leaves a fixed
positive proportion of the $k$ positions free, and
\eqref{rand-eq:margin} holds.

The proofs from Section~\ref{rand-sec:fourier} onwards now apply
with these substitutions. For precision, separation is at
least $\sqrt2 k^{-1/200}$, still larger than all errors listed
in Section~\ref{rand-sec:even}. Every frequency used for separation
is at most $X^{B+1/2}/2$ since it is bounded by a fixed power of
$k$ times $T'+1$. The factors $m$ in the period and volume
preserve \eqref{rand-eq:sizes} and the bound for the number of
possible real coordinates in Lemma~\ref{rand-lem:contract}. The
proofs use only the component sequence, letter evaluations and
these estimates, so no extension to characters of the full
ideal group is needed.

Finally, in the normalizing sum in \eqref{rand-eq:twisted} with
$f=1,a=0$, after division by the respective $w/V$ or $w/(mV)$
the identity term is the same falling factorial
$n(n-1)\cdots(n-k+1)/n^k$ in the two cases. Its error from
smoothing is $O(\exp(-k))$, and all other terms together are
$O(\exp(-c k^{9/10}))$ by the proof of Lemma~\ref{rand-lem:isolate}.
Taking the ratio proves the retained mass assertion.
\end{proof}

\begin{cor}[Norm signs and optimality]\label{rand-cor:sign}
Suppose $K$ has a unit of negative norm. This includes every
prime discriminant. In the preceding field ranges, either norm
sign alone gives the same projected sublattice law and the same
class-group transform as unrestricted rows. Each sign has mass
$1/2+O(\exp(-c k^{9/10}))$. The lifted statement for a single
sign uses an index-two sublattice with primitive mark $2e$.

For any such field, regardless of the analytic estimates, every
set of rows of odd support size as in \eqref{rand-eq:row} generating
the full lifted lattice must contain an integral generator with
\begin{equation}\label{rand-eq:optimal}
                 |\N\alpha|>\frac{D}{4\sinh^2 w}.
\end{equation}
Consequently the norm exponent $1+2B$ for full generation as
$\eps\downarrow0$ is sharp even for deterministic choices
of rows in this model.
\end{cor}
\begin{proof}
The sign of $\N\alpha$ is a well-defined character on $\LL_D$,
since the ideal and exact real coordinate specify $\alpha$
up to sign. Its value at $e$ is $-1$. For positive norm apply
Theorem~\ref{rand-thm:covers} to this character, identifying $\{\pm1\}$
with $\Z/2$. For negative norm multiply the character by
$(-1)^{\sum_p v_p}$. It still takes $-1$ on $e$ and, since
$k$ is odd, its kernel among eligible rows selects negative norm.
For prime discriminants genus theory gives odd narrow class
number, so the narrow-to-ordinary kernel is trivial and there
is a unit of negative norm.

If all generators had negative norm then every row would lie
in the second proper kernel. Some generator must therefore
have positive norm. After replacing inverse prime ideals by
conjugates, this generator is integral of squarefree norm $>1$,
so it cannot be rational. Its embeddings have the same sign
and their difference satisfies
\[
   \sqrt D\le|\alpha-\bar\alpha|
      =2\sqrt{|\N\alpha|}\sinh|t(\alpha)|
      <2\sqrt{|\N\alpha|}\sinh w .
\]
This proves \eqref{rand-eq:optimal}. For $w=X^{-B}$ the right side of
\eqref{rand-eq:optimal} is $\asymp_B D^{1+2B}$ on the dyadic block.
The upper result gives generation with positive probability
with norms at most $D^{1+2B+\eps}$.
\end{proof}

\section{Common norms in a growing family of fields}\label{rand-sec:joint}

We now require the \emph{same} set of rational primes in every
field in a tuple. A single integer matrix will present all their
class groups. There is extra dependence in the matrix since
many columns correspond to the same rational prime and can
never occur together in a row.

Let $K_i$, $1\le i\le s$, be distinct real quadratic fields of
odd ordinary class number with $X<D_i\le2X$. Attach the
subscript $i$ to the notation for one field and put
\[
 E=K_1\cdots K_s,\quad g_E=[E:\Q],\qquad
 C_\Pi=\prod_i C_i,\quad G_\Pi=\prod_i G_i,\quad V_\Pi=\prod_i V_i .
\]
For each rational prime $p\in(Y,2Y]$ splitting in all the
fields fix a prime $\pp_{p,i}$ above it in each $K_i$.
Use one column for every
$\boldsymbol\sigma\in\{\pm1\}^s$ up to simultaneous reversal.
Choose a representative of each pair. Its image under the
phase map $x:\Z^n\to C_\Pi$ is
$(\sigma_i x_i(\pp_{p,i}))_i$. Both signs of each column
are allowed as letters. Write $N$ for the number of such primes,
so $n=2^{s-1}N$. Define
\[
 \LL_\Pi=\{(v,\mathbf t):x(v)=(\iota_i(t_i))_i\},
 \quad L_\Pi=\pr_{\Z^n}\LL_\Pi,\qquad
 U=\ker(\LL_\Pi\to L_\Pi)=\bigoplus_i\Z e_i ,
\]
where $e_i$ is $R_i$ in real coordinate $i$, zero elsewhere.
Sample uniformly from the elements of $\LL_\Pi$ given by $k$
signed columns from \emph{distinct rational primes}, with
$\|\mathbf t\|_\infty<w$. Thus a row gives $s$ integral principal
ideals with the same squarefree absolute norm. Continue to use
independent draws with replacement between rows.

Let (H$^*$) denote the Riemann hypothesis for unitary Hecke
characters unramified at finite places and even at infinity on
all totally real multiquadratic fields, including their Dedekind
zeta functions. This is a larger part of the assertion in
\cite{ATCII} than (H).

\begin{thm}[Simultaneous presentations]\label{rand-thm:joint}
Assume \textup{(H$^*$)}. Uniformly for $1\le s\le l=\log\log X$,
with $A$ sufficiently large in terms of $B,\eps$, take $k$ a
nearest odd integer to
\[
             \frac{s(1+2B+\eps/2)}{A}\frac{L}{l}.
\]
Then $N\sim Y/(g_E\log Y)$, the sampling law is defined, the
common norm is at most $X^{s(1+2B+\eps)}$, and
$\Z^n/L_\Pi=G_\Pi$ via the column classes. For either
$(\Lambda,d)=(L_\Pi,n)$ or $(\LL_\Pi,n+s)$ the sublattice
generated by $d+u$ samples has law
$\nu_{\Lambda,u}+o_{\rm TV}(1)$, for each fixed integer $u\ge1$.

Unconditionally fix $r\ge1$ and start with any family of such
fields whose discriminants have independent square classes.
For $A$ sufficiently large in terms of $r,B,\eps,\theta$ we
can delete $O_{r,B,\theta}(X^\theta)$ fields once and obtain the
same conclusions for \emph{every} tuple of $s\le r$ remaining
fields, with $k$ a nearest odd integer to $c_s L/l$ for a
sufficiently large constant $c_s$ and common norm at most
$X^{C_s}$ for some fixed $C_s$. In particular the initial
family may consist of all prime discriminants in the block.
\end{thm}

\begin{proof}
We detail the estimates depending on the number of fields.
A uniform signed column chooses the underlying prime uniformly
and the signs independently across fields. Write $\mu_\Pi$
for its phase law and use the maximum norm on frequency vectors.

\paragraph{The degree in the prime estimate.}
Under (H$^*$), $g_E\le 2^s\le L^{\log 2}$.
Products of integral bases of an independent subfamily give
an order of discriminant at most $(2X)^{sg_E/2}$.
For $\boldsymbol\chi=(\chi_i)_i\ne1$ consider the characters
\[
      \Omega=\prod_i(\chi_i^{\epsilon_i}\circ\N_{E/K_i}),
                    \qquad \epsilon_i\in\{\pm1\}.
\]
None is a pure norm twist. They are trivial on positive rational
principal ideals, so such a twist would be trivial. On extending
a $K_i$-ideal to $E$ and taking its norm to $K_j$ for $j\ne i$
one obtains a rational ideal extended to $K_j$, by first passing
through $K_iK_j$. The norm back to $K_i$ gives the $(g_E/2)$th
power. Thus triviality would force $\chi_i^{g_E/2}=1$ on ideals
and hence on $C_i$ by density. Every frequency would be zero
and oddness of all $h_i$ then gives a contradiction.

Over an unramified completely split prime the degree-one ideals
of $E$ correspond to an orbit of $\operatorname{Gal}(E/\Q)$ on
the sign choices. All other sign choices are accounted for
by averaging over coset representatives, using the corresponding
$\epsilon_i$ above. No other unramified primes contribute
degree-one ideals. For $\|\boldsymbol\tau\|_\infty\le X^{B+1}$
the real parameters have absolute value $O(sX^{B+1})$.
The explicit formula as in Proposition~\ref{rand-prop:input} gives,
for each sign choice, an error at most
\[
     O_B\big(\sqrt Y\,g_E s L\log^2(2Y)\big)
\]
in the sum over degree-one prime ideals, with main term
$\int_Y^{2Y}dt/\log t$ only for the trivial character.
For clarity, the unit-interval zero count at height $t$ is
$O_B(g_E(sL+\log(2+|t|)))$, by the real part of the completed
logarithmic derivative at $2+\ii t$ and the gamma factors.
The Euler series there costs $O(g_E)$ by comparison with
$-\zeta'/\zeta(2)$. Equivalently one can use the explicit
formula with the two zero sums for the character and its dual.
Summing against the Mellin bound in Proposition~\ref{rand-prop:input}
gives the displayed error. The endpoint intervals of length
$O(\sqrt Y)$, prime powers and higher degrees cost
$O(g_E\sqrt Y\log^2(2Y))$, and deletions at ramified primes
cost $O(g_E sL)$. These bounds use no constants exponential
in the degree.

Counting with the trivial character gives the stated estimate
for $N$. Dividing the averaged nontrivial estimates by $g_E N$
gives, for large $X$,
\begin{equation}\label{rand-eq:jointbias}
 \max_{\substack{\boldsymbol\chi\ne1\\
      \|\boldsymbol\tau\|_\infty\le X^{B+1}}}
       |\wh\mu_\Pi(\boldsymbol\chi)|\ll_B L^{-(A-7)/2}.
\end{equation}
In the unconditional version use Theorem~\ref{paper-thm:joint}
with the given fixed $r$ and its parameter $B$ increased by one
to absorb the angular factor $2\pi$ (or
Proposition~\ref{rand-prop:input} for $r=1$). This gives the count
and \eqref{rand-eq:jointbias} with some exponent $b_r>0$ in place
of $(A-7)/2$, after the single deletion. In both cases the
frequency-zero estimate proves surjectivity onto $G_\Pi$.

\paragraph{Moment and sizes.}
With $T=X^{B+\delta}$ the number of characters in the box is
at most $X^{s(1/2+B+\delta)+o(s)}$ by \eqref{rand-eq:number}.
Under (H$^*$) take $j_0$ a nearest even integer to
$s(1+2B+\eps/3)L/(A l)$. Choosing $\delta>0$ small and then
$A$ large gives
\begin{equation}\label{rand-eq:jointmoment}
 \sum_{\substack{\boldsymbol\chi\ne1\\
                 \|\boldsymbol\tau\|_\infty\le T}}
 |\wh\mu_\Pi(\boldsymbol\chi)|^{j_0}\ll X^{-2s\delta},
 \qquad j_0>\frac{s(1+2B+\eps/4)L}{A l}.
\end{equation}
For fixed $r$ unconditionally choose $j_0$ a nearest even integer
to $c_s L/(2l)$ and take $c_s$ large enough for both bounds.
In either version $k-j_0\gg k$, $s=O(\log k)$, $k=O(L)$,
$L=k^{1+o(1)}$, and
\[
       L^{A-1-o(1)}\le N\le n\le k^{A'},\qquad A'=A+2.
\]
The norm bound follows from $(2Y)^k$.

\paragraph{Fourier truncation in the product.}
Use $W_0(t)=\tfrac12\1_{|t|<1}$ in each coordinate. Take
$\lambda=\exp(-k^{9/10})$, so $\lambda wT\ge X^{\delta/2}$.
To give a uniform tail bound, start with the density $\rho$ of
Lemma~\ref{rand-lem:isolate} scaled to support $[-3/4,3/4]$.
Convolve it with $2m$ uniform probability densities on
$[-1/(16m),1/(16m)]$, with $m=\lceil C_{B,\delta}s\rceil$.
The result $\rho_*$ is supported in $[-1,1]$, is bounded below
by a fixed positive constant on $[-1/2,1/2]$, and satisfies
\[
       0\le\wh\rho_*(x)\le\min(1,Cm/|x|)^{2m}.
\]
For $0\le a_i<1/R_i$, the sum of
$\prod_i\wh\rho_*(\lambda w(a_i+\tau_i))$ over the complement
of the frequency box is
\[
 \ll s(Cm)^{O(s)}\frac{V_\Pi}{(\lambda w)^s}
           \left(\frac{Cm}{\lambda wT}\right)^{2m-1}
 \ll X^{-10s}
\]
for a sufficiently large $C_{B,\delta}$. Indeed sum on each
mesh $R_i^{-1}\Z$ with multiplicity $h_i$, using the power
bound in at least one coordinate. The unrestricted sum is
at most $(Cm)^{O(s)}V_\Pi/(\lambda w)^s$. The same estimates
apply for widths in $[\lambda w,4w]$.

To compare sharp and smoothed boxes in physical space, bound
the boundary layer in each coordinate by two translated boxes
of half-width $2\lambda$ in that coordinate and $2$ in the
others in the variables $t_i/w$. Majorize each box using the
product of translates and dilates of $\rho_*$, with dilation
$4\lambda$ in that coordinate and $4$ elsewhere, at cost
$C^s$. For at least $j_0$ independent letters, even after
translation, \eqref{rand-eq:jointmoment} and the tail bound give
total boundary cost $O(s C^s\lambda w^s/V_\Pi)$. This also
bounds the cost with the distinctness condition or with any
extra twist of modulus one. The transform of the product
weight changes by $O(s\lambda)$ in supremum norm. Nonnegativity
gives \eqref{rand-eq:even} with the product majorant and error
$O(X^{-2s\delta})$ as before.

\paragraph{Excluding repeated rational primes.}
In the permutation formula of Lemma~\ref{rand-lem:isolate} use $N$
in place of $n$ and for $z_p$ the average of the real parts
over the $2^{s-1}$ columns at $p$. Conditional on the underlying
primes these choices and signs are independent. Their mean
over $p$ is the original correlation $A_{\boldsymbol\chi}$
averaged over all $n$ columns. Interpolation at large cycle
deficit now has base
\[
 \frac{k^2}{N}
 \left((Cm)^{O(s)}\frac{V_\Pi}{(\lambda w)^s}\right)^{2/j_0}.
\]
Its logarithm is at most
$(3-A+A(1+2B)/(1+2B+\eps/4)+o(1))l<-l$
for large $A$. Thus \eqref{rand-eq:iso} holds with the product of
the $s$ transforms, relative error $O(k^2/N)$ and additive
error $O(\exp(-c k^{9/10}))$. It proves positive mass, and
\eqref{rand-eq:positive} holds unchanged. Fixing up to four positions
as in Lemma~\ref{rand-lem:positions} gives inclusion probability
$(1+o(1))k/n$ for every column. For two columns over different
primes it gives $(1+o(1))k(k-1)/n^2$, since $N\to\infty$.
Over the same prime the probability is zero. Only the upper
bound for pairs is used in \eqref{rand-eq:single}.

\paragraph{Uniformity in the integral argument.}
We give the remaining changes, to specify the role of the
extra coordinates. Use $A'$ in place of $A$ in $P_0$, the
number of iterations of Lemma~\ref{rand-lem:seed} and the choice of
$P$ in Proposition~\ref{rand-prop:global}. In \eqref{rand-eq:sparse}
take $y\in\R^s$ with $\|y\|_\infty\le k^{-P_0}$ and replace
$y Z_i$ by a scalar product. The error $s k^{-P_0}$ in peeling
is absorbed by $k t_a$, and under multiplication by at most
$k^{P_0-2}$ this error is $O(s/k^2)=o(1/k)$. The support and
grid estimates are unchanged.

In \eqref{rand-eq:rep}--\eqref{rand-eq:power} use one $\xi_i$ and one
$a_{0,i}$ per real coordinate, multiplying the factors for the
different coordinates. Lemma~\ref{rand-lem:small} forces
$m R_i\tau_i+a_{0,i}=0$ for each $i$. The homomorphism into
$\R$ in Lemma~\ref{rand-lem:dense} now takes values in $\R^s$ and
still vanishes. The early rank proof has $\exp(O_B(sL))$
signed characters and error $O(n\exp(-c k^{9/10}))$ after
the union over rows. The unmarked version of
Proposition~\ref{rand-prop:local} follows, with this change in the
second error of \eqref{rand-eq:smalltail}. No marked local limit
of growing dimension is required.

Replace the intermediate cutoff $\exp(L^2)$ by
$\exp((sL)^2)$. The sampling estimate \eqref{rand-eq:downsample}
still holds since $(sL)^2=k^{2+o(1)}$. The number of
specifications in Lemma~\ref{rand-lem:encoding} is bounded by
\[
       \ell^s |G_\Pi|\,(\ell\exp(O_B(sL)))^{\lceil k^3\rceil}
                            =\exp(o(n)).
\]
The coordinate counts and the use of $d+u-m_0\ge n+u-m_0$
are unchanged. For the larger primes, the product transform
bound forces $|w(a_i+\tau_i)|\ll k^P$ in every coordinate of
a large Fourier coefficient, since each factor is bounded by
one and $|\wh W_0(x)|\ll(1+|x|)^{-1}$. Consequently one uses
$\|y_j\|_\infty\le k^{P+1}$ after doubling.
The equalities \eqref{rand-eq:contract} and bounds \eqref{rand-eq:shrink}
hold coordinatewise for these vectors, with simultaneous
exactness from separation on $C_\Pi$. For projection the number
of possible $y_j$ is at most
$\prod_i(1+2k^{P+1}R_i/w)=\exp(O_B(sL))$,
smaller than $\exp((sL)^2/2)$, so equality of two such vectors
is available. For the lift full rank now forces all $n+s$
coordinates to vanish. This proves the contraction assertion.

Finally the two covolumes are $|G_\Pi|$ and $V_\Pi$.
Hadamard's bound becomes $(k+s)^{d/2}$, still giving
$O(d\log k)$ possible prime divisors in the deletion argument.
This proves the global tail bound. The unmarked proof of
Theorem~\ref{rand-thm:main} gives the quotient law and tightness.
The proof of Theorem~\ref{rand-thm:sub} then applies verbatim, since
it uses just the estimates for bounded orders, the early ranks,
and tightness. All errors above are uniform in the indicated
tuples.
\end{proof}

\begin{cor}[Separating the units and the class groups]\label{rand-cor:units}
Under Theorem~\ref{rand-thm:joint}, use $n+s+u$ lifted rows and
denote their span by $S$. Then
\begin{equation}\label{rand-eq:jointind}
 (\pr_{\Z^n}S,S\cap U)\ \sim\
      \nu_{L_\Pi,u+s}\otimes\nu_{U,u}+o_{\rm TV}(1).
\end{equation}
For any specified $t$ of the $s$ fundamental units the
probability that all $t$ are generated is
$\prod_{j=u+1}^{u+t}\zeta(j)^{-1}+o(1)$. The probability that
the projection presents $G_\Pi$ exactly is $c_{u+s}+o(1)$.

If $s\to\infty$, with probability $1-o(1)$ the projected
presentation recovers \emph{each labeled group} $G_i$. The
fraction of fundamental units in $S$ converges in law to
$1/|H|$ for $H\sim\mu_u$.
\end{cor}
\begin{proof}
Split $\LL_\Pi$ as $L_\Pi\oplus U$. With given projection
$A$ and intersection $B_0\le U$ of finite index, the lifts are
parametrized by $\Hom(A,U/B_0)$. They have multiplicity
$[U:B_0]^n$ and index $[L_\Pi:A][U:B_0]$. Substitution into
\eqref{rand-eq:zeta} proves \eqref{rand-eq:jointind} since
$c_{n+s,u}=c_{n,u+s}c_{s,u}$. The same calculation splitting
off $t$ coordinates of $U$ gives the probability $c_{t,u}$
of including those coordinates. Projection is exact with
probability $c_{n,u+s}+o(1)=c_{u+s}+o(1)$ uniformly in $s$.

When the projection is exact, use the signed columns for two
orientations over the same $p$ differing only at coordinate
$i$. Their difference has zero image outside that coordinate
and image $2[\pp_{p,i}]$ there for an appropriate order.
These differences as $p$ varies generate the $i$th factor:
the indicated primes generate by surjectivity and doubling
is invertible on an odd group. This identifies each factor
from the marked columns. The exactness probability tends to
one when $s\to\infty$.

Under $\nu_{U,u}$ the quotient types tend to $\mu_u$ as
$s\to\infty$, by the surjection count in the proof of
Theorem~\ref{rand-thm:sub} and the fact that $\mu_u$ has mass one.
Given a fixed type $H$, the images of the ordered basis are
uniform among generating $s$-tuples up to automorphisms.
The conditioning on generation costs $o_H(1)$. For independent
uniform elements of $H$ the fraction that are zero tends in
probability to $1/|H|$. Truncating to finitely many types and
using \eqref{rand-eq:jointind} proves the distributional assertion.
\end{proof}

For $u=1$ and $s\to\infty$ an individual unit is captured
with probability tending to $0.60793\ldots$ and all of them
together with probability tending to $0.43576\ldots$.
For the shorter sample of $n+1$ projected rows alone,
\eqref{rand-eq:two} gives the simultaneous class-number test
\[
 \Pr\big(\text{gcd of maximal minors is a positive power of
 $2$ or $1$}\big)
   =\left(\frac{c_1}{c_{1,2}}+o(1)\right)
              \prod_{i=1}^s\1_{h_i=1}.
\]
Indeed a nontrivial odd factor forces failure exactly for
these tuples, and otherwise the sampled quotient has the
within-lattice law. This formula leaves open how often the
product of indicators is one.

\section{Finite checks and limitations}\label{rand-sec:checks}

\paragraph{Exact lifts.}
The finite checks take $k=3$, $w=\log 2$ and use
\emph{uniform} weights on the eligible signed rows in twelve
small examples. These choices illustrate the lattice operations.
The dimensions and prime ranges are far from the asymptotic
regime of the theorems.
For $N$ the product of the three primes write a generator as
$(x+y\sqrt D)/2$. Up to sign and conjugation the conditions are
$x,y>0$, $x\equiv Dy\bmod2$,
$x^2-Dy^2=\pm4N$ and $4\min(x^2,Dy^2)<9N$.
In particular $4Dy^2\le25N$. The last strict inequality before
the bound on $y$ expresses $\sinh t<3/4$ for this orientation.
Reduction cycles give $h$ and $\epsilon_K$ independently. The
classes of the signed primes together with the identity exhaust
the ordinary classes in each test.

Choose $n$ projected rows forming a matrix $B$ with
$|\det B|=h$, which is possible in the examples. In the basis
of their lifts and $e$, the coordinates of any lifted row are
$(vB^{-1},j)$, where
\[
     \alpha\prod_i\alpha_i^{-(vB^{-1})_i}
              \in \Q^\times\epsilon_K^j.
\]
Here $\alpha_i$ are the chosen integral generators for the
basis rows. The test uses exact multiplication up to rational
scaling, and $|j|\le 1+\sum_i|(vB^{-1})_i|$ follows from the
height restriction and $R>\log 2$ in the examples.

\paragraph{Counting draws.}
Reversing a row leaves its generated group unchanged.
With $t_0$ pairs of opposite rows, a support of $r$ distinct
pairs contributes $\sum_{i=0}^r(-1)^{r-i}\binom ri i^m$
ordered draws to a denominator $t_0^m$.
For each support Hermite forms give the projected and lifted
indices, checked by gcds of minors. Adjoining the last basis
vector tests membership of $e$ even in deficient rank.
The table gives counts for $m=n+2$. The three right columns
count generation of $L_D$ by projection, generation of $\LL_D$,
and containment of $e$, respectively.

\begin{center}\small
\begin{tabular}{rrrrrrrrr}
\toprule
$D$ & $Y$ & $h$ & $n$ & $t_0$ & $t_0^{n+2}$ &
 $L_D$ & $\LL_D$ & $e$\\
\midrule
17 &30&1&4&10&1000000&299640&234720&405720\\
145&37&4&5&7&823543&297360&0&0\\
229&49&3&5&10&10000000&4453680&2081520&2723280\\
257&70&3&6&9&43046721&9787680&1935360&2318400\\
316&51&3&6&8&16777216&3185280&0&0\\
401&76&5&7&13&10604499373&1550344320&658990080&2220913800\\
401&87&5&7&9&387420489&56216160&6168960&8497440\\
\bottomrule
\end{tabular}
\end{center}
For example, at $D=316$ all eight pairs together generate the
projected lattice but their lifts have rank only six instead
of seven. The two intervals at $D=401$ give different rates.

\paragraph{Finite-group checks.}
Another script enumerates the $37$ abelian group types of
order at most $24$ and counts epimorphisms by generator images.
It checks that the columns of \eqref{rand-eq:middle} sum to one
whenever $|G||H|\le24$. For example an extension of
$\Z/3$ by $\Z/3$ has middle group $\Z/9$ with probability
$2/3$ and $(\Z/3)^2$ with probability $1/3$.
After removing the scalar factors $c_u$ and $1/c_u$, both
matrix products of \eqref{rand-eq:Tu} and \eqref{rand-eq:inv} are checked
over the rationals for $u=1,2,4$. Every intermediate type has
order dividing that of the output, so these checks have no
truncation error.

\paragraph{Scope.}
Although each sampled relation has small norm, generating
independent samples with the prescribed conditional distribution
can be expensive. No polynomial-time sampling assertion is made.
The limiting distributions do not average over discriminants
until Corollary~\ref{rand-cor:transfer}. Even there the class-group
law is an unknown input. In particular this work does not prove
that there are infinitely many real quadratic fields of class
number one.

\addtocontents{toc}{\protect\newpage}

\clearpage
\parthead{III. Representations at a common norm}
\part{Representations at a common norm}\label{part-pois}
We now choose the rational primes first. The first problem is
to count the successful choices of prime ideals above them.
We then ask which lattice these choices generate. The transition
from a squarefree norm in Section~\ref{pois-sec:onelattice} to a
square in Section~\ref{pois-sec:common} permits a common sample
across discriminants.

\section{Selecting the norm before its representations}\label{pois-sec:intro}

Let $D>1$ be a positive fundamental discriminant, $K=\Q(\sqrt D)$,
$G=\Cl(K)$ the ordinary class group, $h=|G|$ and $R$ the ordinary
regulator. Put
\[
    V=hR=\tfrac12\sqrt D\,L(1,\chi_D),\qquad
    t(\alpha)=\tfrac12\log|\alpha/\bar\alpha|,\qquad
    \chi_D=(D/\cdot).
\]
We use $X<D\le2X$, $L=\log X$ and $Y=L^A$.
Choose $k$ distinct rational primes uniformly without replacement
from the split primes in $(Y,2Y]$, and form their product $M$.
All $2^k$ integral ideals of norm $M$ are obtained by orienting
the chosen primes, that is, choosing one prime ideal above each.
They occur in $2^{k-1}$ conjugate pairs for $k\ge1$.

Let $Z_{\rm pr}(M)$ count the principal pairs. For $0<w<R/2$
let $Z_w(M)$ count the pairs having a generator with $|t|<w$.
Equivalently $Z_w$ counts the solutions
\begin{equation}\label{pois-eq:Pell}
 x^2-Dy^2=\pm4M,\qquad x\equiv Dy\bmod 2,\qquad
          |t((x+y\sqrt D)/2)|<w
\end{equation}
up to overall sign and conjugation. The two signs of the norm
are both included. Indeed $|t|<w$ selects at most one generator
of an ideal up to sign, and squarefree $M>1$ is not the norm
of a rational integer. The test amounts to requiring both
embeddings of a generator to have absolute value below
$\exp(w)\sqrt M$.
Write
\begin{equation}\label{pois-eq:means}
 \lambda_{\rm pr}=\frac{2^{k-1}}h,\qquad
 \lambda_w=\frac{2^k w}{V}.
\end{equation}

\paragraph{Field ranges.}
Fix $C>0$, $0<\theta<1$ and $J>0$ throughout.
The parameter $A$ is a sufficiently large constant in terms
of these parameters. Our basic range consists of all fields
of odd ordinary class number in the block, with at most
$O(X^\theta)$ exceptions. It includes all but this many
prime discriminants, by genus theory. One common exceptional
set works for all $k,w$ below and for all fixed moment orders.
In the conditional range we assume (H), the Riemann hypothesis
for unitary Hecke characters of real quadratic fields unramified
at the finite places and even at infinity, including the Dedekind
zeta functions, and for quadratic Dirichlet characters.
Then there are no exceptions for large $X$. This is a
special case of the assertion of \cite{ATCII}, used here as
a hypothesis.

\begin{thm}[A single norm]\label{pois-thm:single}
In the basic range, or for all fields of odd class number in the
conditional range, take $k\to\infty$, $k\le C L$.
Use $(Z,\lambda)=(Z_{\rm pr},\lambda_{\rm pr})$
or $(Z_w,\lambda_w)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\lambda$ stays bounded then
\[
           d_{\tv}\big(\mathop{\rm Law}(Z),\Poi(\lambda)\big)=o(1).
\]
All fixed factorial moments differ from the corresponding
Poisson moments by $o(1)$.
\item If $\lambda\to\infty$, then $Z/\lambda\to1$ in mean square.
In particular, uniformly through the transition,
\[
                         \Pr(Z>0)=1-\e^{-\lambda}+o(1).
\]
\end{enumerate}
\end{thm}

For example, if $2^{k-1}/h\to\infty$, put one point at
\begin{equation}\label{pois-eq:process}
        \frac{2^k}{V}\dist(t(\alpha),R\Z)
\end{equation}
for each principal conjugate pair, choosing a generator of
either ideal. These points tend to the Poisson process of
intensity one on $\R_{\ge0}$, in the sense of joint counts
on any finite collection of disjoint bounded intervals.
In particular the least point, taken as $+\infty$ for an
empty set, converges in law to an exponential random variable
of mean one. The assertion about the whole process follows
from Theorem~\ref{pois-thm:targets} below. At a prescribed small
width $w=X^{-B}$ the transition is at
$k=\log(V/w)/\log 2+O(1)$. Its location uses just the
class number formula, with no separation of $h$ from $R$.

\begin{thm}[Coverage by one integer]\label{pois-thm:cover}
Use the same field ranges. For either target in the following
table suppose $Q\to\infty$, $Q\le X^C$.
\[
 \begin{array}{lc}
   \text{target for the ideals of norm }M & Q\\
   \hline
   \text{every ordinary ideal class} & h\\
   \text{every open arc of length }a\text{ in every class},
                           \quad 0<a\le R & V/a
 \end{array}
\]
In the second line an ideal in the class of $\aaa$ represented
by $(\alpha)\aaa$ has coordinate $t(\alpha)\bmod R$.
The covering condition is independent of the reference ideals.
For some constant $C_1$ the target is attained with probability
$1-o(1)$ at
\begin{equation}\label{pois-eq:coverage}
       k=\left\lceil \frac{\log Q}{\log 2}
                 +C_1\frac{\log Q}{\log\log Q}\right\rceil .
\end{equation}
The conclusion persists at all larger sample sizes up to
the number of split primes available. For $2^k<Q$ coverage
is impossible.
\end{thm}

Thus for $h\to\infty$ the leading constant in the number of
prime factors needed to represent all classes is sharp. For
example one can use a single squarefree $M$ with
$\log M=O((\log h)\log\log X)$, every prime factor in the
same short interval. Under (H) these statements hold for
every sequence of odd class number in the indicated range.
The conclusion does not give a near-optimal bound for the
\emph{size} of an arbitrary representing integer.

\paragraph{Related questions.}
The random partitioning literature studies the spacings of
signed sums of independent real weights \cite{BCMN}.
Here the weights are prime ideals in a fixed field, the ambient
group has a finite part of unbounded exponent and rank, and
we do not average over the field to form the probability law.
The prime phases keep the real motion of the arithmetic tensor
curve \cite{ATCI}. The prime estimates come from
Sections~\ref{paper-sec:input}, \ref{paper-sec:joint},
\ref{rand-sec:input} and~\ref{rand-sec:even}. Part~II samples \emph{after} imposing the principal and real
conditions. Here the product of primes is sampled first and
we count all successful choices above it. The presence of a
Poisson law in this problem is unrelated to a Poisson assumption
about the prime ideals themselves.

\section{Targets, genera and common norms}\label{pois-sec:targets}

We write $\mathcal C=C_D$ for \eqref{paper-eq:phase}, with
$x(\aaa),\iota(v)$ as before. The frequency convention is
that of Section~\ref{rand-sec:input}. Haar probability $\mu$ is $dt/V$ on each component. The
conjugate ideal gives the opposite point since positive
rational principal ideals map to zero. The ordinary genus
quotient used here is
\[
       \Gg=G/2G=\mathcal C/2\mathcal C,\qquad g=|\Gg|.
\]
All orientations of the same $M$ have the same image
$\gamma(M)$ in $\Gg$. Write $\mathcal C_\gamma$ for the
preimage of a genus and $\mu_\gamma=g\mu|_{\mathcal C_\gamma}$.

A target $B$ is invariant under negation and is a union of a
bounded number of arcs in individual components, allowing a
whole component and either convention at endpoints. For
$B\subset\mathcal C_\gamma$ put
\[
    Z_B=\#\{\text{conjugate pairs above }M
                               \text{ whose points lie in }B\},
       \qquad \lambda_B=2^{k-1}\mu_\gamma(B).
\]
For example, when $G$ has odd order a nonzero class and its
negative together give a target of mass $2/h$. For the identity
class alone the mass is $1/h$.

\subsection{A class group presentation with all norms equal}

Fix a prime above each of the $k$ prime factors of $M$.
Let $x:\Z^k\to\mathcal C$ send the coordinate vectors to their
phases. Introduce
\begin{align}
 P_k&=\{v\in\Z^k:v_i\equiv v_j\bmod 2\ \text{for all }i,j\},
                       \label{pois-eq:parity}\\
 \mathcal L(M)&=\{(v,t)\in P_k\times\R:x(v)=\iota(t)\},
            \quad L(M)=\pr_{\Z^k}\mathcal L(M).\label{pois-eq:lattice}
\end{align}
A short row is the sign vector $v\in\{\pm1\}^k$ of a principal
orientation with generator having $|t|<w$, augmented by its exact
coordinate $t$. Negative exponents in a fractional ideal can
be replaced by conjugate primes, since the rational factors
do not affect the phase. Thus these rows are precisely the
solutions of \eqref{pois-eq:Pell} up to sign of the generator, with
both conjugate orientations allowed. Let $m(M,w)$ be the
gcd of the absolute values of the $k$-rowed minors of the
matrix of their sign vectors, and use zero for deficient rank.

\begin{thm}[One-norm presentation at the counting threshold]
\label{pois-thm:presentation}
In the odd-class-number ranges of Theorem~\ref{pois-thm:single}
take either of the following cases, with $Q\to\infty$ and
$Q\le X^C$:
\[
 \begin{array}{lll}
 \text{lifted}& Q=V/w,\quad 0<w<R/2&\text{use the short rows},\\
 \text{finite}& Q=h&\text{use all principal sign vectors}.
 \end{array}
\]
For a sufficiently large absolute constant $C_2$ take
\begin{equation}\label{pois-eq:sharpk}
  k=\left\lceil\frac{\log Q}{\log 2}
       \left(1+C_2\frac{\log\log\log Q}{\log\log Q}\right)
          \right\rceil .
\end{equation}
With probability $1-o(1)$ all the following statements hold:
\begin{enumerate}[label=\textup{(\roman*)}]
\item In the lifted case the short rows of this \emph{one}
squarefree norm generate $\mathcal L(M)$ integrally.
In particular they generate the fundamental period $(0,R)$.
\item In both cases the projected rows generate $L(M)$, and
$P_k/L(M)\simeq G$. In the ambient coordinates, with $m$ the
gcd of the maximal minors for the indicated rows,
\[
     \Z^k/L(M)\simeq G\oplus(\Z/2)^{k-1},\qquad m=2^{k-1}h .
\]
\item The same sample works simultaneously for all target
classes, and in the lifted case for all centers on all their
circles. More precisely, for any $z\in\mathcal C$ the set
\[
    \mathcal B_z=\{(v,t):v\in\{\pm1\}^k,\ |t|<w,\
                                  x(v)=z+\iota(t)\}
\]
is nonempty and its pairwise differences generate
\[
    \mathcal L_0=\{(v,t)\in\mathcal L(M):v\in2\Z^k\}.
\]
In the finite case use $z\in G$, omit the real coordinate
and take the projection of $\mathcal L_0$.
\end{enumerate}

For arbitrary class numbers use the fields of
Theorem~\ref{pois-thm:targets}(ii) below and require $k\ge c_0 L$
for a fixed $c_0>0$. Part (iii) holds simultaneously for all
$z$ of genus $\gamma(M)$ with probability $1-o(1)$, also
conditional on any specified value of $\gamma(M)$.
If $\gamma(M)=0$, parts (i) and (ii) hold with conditional
probability $1-o(1)$ upon replacing the quotient assertions by
\[
             P_k/L(M)\simeq 2G,\qquad m=2^{k-1}h/g .
\]
If $\gamma(M)\ne0$ there is no principal row.
\end{thm}

For $g=1$, on the event that the chosen prime classes generate
$G$, the equality $m=2^{k-1}$ implies $h=1$ even without full
generation by the rows. The probability of that class generation
event is $1-o(1)$ in the theorem. Conversely when $h=1$ the
equality holds with probability $1-o(1)$.
At $w=X^{-B}$ for fixed $B\ge0$, the class number formula and
Siegel's bound \cite{Dav} give $\log Q=(1/2+B+o(1))L$.
Thus the theorem uses
$k=(1/2+B+o(1))L/\log 2$ primes. One may increase the upper
parameter $C$ to cover this choice.

The leading constant in \eqref{pois-eq:sharpk} is sharp.
For example to generate $\mathcal L(M)$ one needs at least
$k+1$ conjugate pairs. For odd $h$ and $k\to\infty$ with
$2^k/Q=o(k)$, Theorem~\ref{pois-thm:single} and Markov's inequality
give success probability $o(1)$ in either case, using $k$ pairs
in the finite case. Even the requirement that every target in
(iii) admit $k+1$ rows costs $2^k\ge(k+1)Q/(2g)$ in the
lifted case by integration over $z$. There remains a gap in
the secondary term. The integer $M$ can be much larger than
the norms in Section~\ref{rand-sec:intro}, where the rows may have different
supports.

\subsection{Several targets or fields}
\begin{thm}[Joint counts]\label{pois-thm:targets}
The following versions use $k\to\infty$, $k\le C L$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Use a single odd-class-number field in either range of
Theorem~\ref{pois-thm:single}.
\item For a single field of arbitrary class number suppose
$k\ge c_0 L$ with $c_0>0$ fixed. The assertion holds outside
$O_J(X/L^J)$ fundamental discriminants, or in the conditional
range for every field. In this version, uniformly for every
$\gamma\in\Gg$, we have
\begin{equation}\label{pois-eq:gen}
           \Pr(\gamma(M)=\gamma)=(1+o(1))/g .
\end{equation}
Condition on this event and take all targets in
$\mathcal C_\gamma$.
\item Fix $s\ge2$ and use $s$ distinct fields of odd class
number, choosing the same $k$ primes uniformly from those
splitting in every field. Start with a family in the block
of independent square classes. One can delete $O(X^\theta)$
fields once so the assertion holds for every $s$-tuple of
remaining fields, with $A$ also sufficiently large in terms
of $s$. Under \textup{(H$^*$)} of Section~\ref{pois-sec:input}
the conclusion holds for every $s$-tuple of distinct fields
of odd class number in the block, without independence.
\end{enumerate}
Take any fixed number of targets, disjoint within each field.
If their parameters $\lambda_B$ are bounded, their counts
have joint law within $o(1)$ in total variation of independent
Poisson variables with means $\lambda_B$, also with all fixed
mixed factorial moments correct to $o(1)$. If a parameter
tends to infinity its count divided by that parameter tends
to one in mean square. Errors are uniform for a bounded
number of arcs and bounded parameters in the Poisson assertion.
\end{thm}

The even case has a necessary restriction. The class of each
prime can change only by twice a class upon reorientation.
For example, in case (ii) the probability of a solution
of \eqref{pois-eq:Pell} is
\begin{equation}\label{pois-eq:evenPell}
             \frac{1-\exp(-g\lambda_w)+o(1)}{g}.
\end{equation}
For an odd-class-number tuple in case (iii) the probability
of a solution in \emph{every} field, with separate widths
$0<w_i<R_i/2$, is
\[
         \prod_{i=1}^s\left(1-\exp(-2^kw_i/V_i)\right)+o(1).
\]
The product is over fields, although all prime factors of the
common norm have been selected just once. Both formulas follow
by taking subsequences of the parameters converging in the
extended half-line and using the theorem.

\section{Prime input and a comparison on arcs}\label{pois-sec:input}

A character $\chi$ of $\mathcal C$ has frequency
$\tau\in R^{-1}\Z$ if $\chi(\iota(t))=\exp(2\pi\ii\tau t)$.
There are $h$ characters of each frequency. Indeed a character
of the circle extends to the group, and the choices differ
by a character of $G$. The restrictions to ideals are the
unitary, finitely unramified, even Hecke characters with
real parameters $\pm\pi\tau$ in this normalization.
For several fields use one such coordinate per field.
Write $\mathcal C_\Pi=\prod_i\mathcal C_i$ and
$\Gamma_\Pi=\prod_i\Gg_i$, with the single-field notation
when $s=1$. The symbol $\nu$ denotes the law of a uniformly
chosen split prime from the required pool, independently
oriented in every field, mapped to $\mathcal C_\Pi$.
In a product, all norms of frequency vectors are maximum norms.

\begin{prop}[Prime estimates used below]\label{pois-prop:input}
Fix $F_0>1$. In the three ranges of
Theorem~\ref{pois-thm:targets}, for $A$ sufficiently large, the
pool size $n$ satisfies $n\asymp_s Y/\log Y$ and
\begin{equation}\label{pois-eq:prime}
    |\wh\nu(\chi)|\le L^{-4}
       \qquad(\chi^2\ne1,\quad \|\tau_\chi\|_\infty\le X^{F_0}).
\end{equation}
For case (ii) the following also hold:
\begin{equation}\label{pois-eq:genprime}
 \begin{split}
   \max_{\chi^2=1,\ \chi\ne1}|\wh\nu(\chi)|&\le 1-L^{-1/100},\\
                  \log g&\ll\sqrt L
                  \quad\text{unconditionally on the good set}.
 \end{split}
\end{equation}
In the conditional version of case (ii) one has
$\log g=O(L/\log L)$ and the stronger bound $L^{-4}$ in the
first line. In cases (i) and (iii) there are no nontrivial
quadratic characters.
\end{prop}
\begin{proof}
For one field these are the prime character estimate and its
genus refinement in Proposition~\ref{rand-prop:input} and Section~\ref{rand-sec:even}.
More precisely, in the large sieve argument of the prime
phase proposition there, put $B+1\ge F_0$. For
$\chi^2\ne1$ the exponent in the bias bound is at least
$A\theta/(32(6+2B))$ before absorbing constants. The proof
for such characters does not require $h$ odd. The prime count
comes from the corresponding quadratic Dirichlet estimate.
In the unrestricted case the proof in the section on genus
characters gives the gap $k_*^{-1/200}$ with
$k_*\asymp L/\log L$ for quadratic characters, and explicitly
discards fields with more than $\sqrt L$ prime factors.
We use $g\le2^{\omega(D)}$ by genus theory. Under (H) use
the explicit formula there, with prime sum error
$O_{F_0}(\sqrt Y L\log^2(2Y))$, and the elementary bound
$\omega(D)\ll L/\log L$.

For the unconditional assertion in case (iii) use
Theorem~\ref{paper-thm:joint} with $B+1>F_0$ to allow for $2\pi$.
There the exponent is $c_{s,F_0,\theta} A$ with a fixed
positive coefficient. Here (H$^*$) means the same Hecke
zero hypothesis on all totally real multiquadratic fields,
including the trivial characters. For clarity, on
$E=K_1\cdots K_s$ one sums the prime ideal characters
$\prod_i (\chi_i^{\pm1}\circ\N_{E/K_i})$ over degree-one
ideals. Independent orientations are accounted for by
averaging the cosets of $\Gal(E/\Q)$ in the sign cube.
A pole would force each $\chi_i^{[E:K_i]}$ trivial by extending
ideals from $K_i$, since the cross norms are rational ideals.
Oddness of the class numbers excludes this unless all characters
are trivial. This is the multiquadratic input from the Hecke
statement in \cite{ATCII}. We take $A$ large enough throughout
to absorb constants into \eqref{pois-eq:prime} and to have $A>10$.
\end{proof}

In what follows take $F_0=20(C+2)$, increasing it by a fixed
amount if needed. This choice does not depend on any specified
moment order. For a sample of \emph{independent} primes with
replacement the genus of the sum of $b$ oriented letters has
relative error at most
\[
           (g-1)\max_{\chi^2=1,\ \chi\ne1}|\wh\nu(\chi)|^b
\]
from uniformity at each genus. This is $o(1)$ in case (ii)
for $b\ge c L/\sqrt{\log L}$, for every fixed $c>0$, by
\eqref{pois-eq:genprime} and its conditional variant.

\paragraph{Arc approximations.}
In each field for a target of parameter $\lambda_B$ put
\[
                 \delta_B=2^{1-k}\max(1,\lambda_B).
\]
Its full Haar mass is at most $\delta_B/g$.
Below $0<\eta<1/10$ is fixed. Such a target has nonnegative
smooth majorants and minorants taking values in $[0,1]$ with
integral error $O(\eta\delta_B/g)$ and Fourier $\ell^1$ norm
$O_\eta(1)$. These approximations are supported on the same
components as the target or a subset of them. To see this,
first enlarge or erode the target by
$2v$ in the circle direction, where
$v=\eta\min(R,V\delta_B/g)$. Then convolve in that direction
with a nonnegative smooth probability density supported on
$[-v,v]$, scaled from a fixed one. This brackets any given
endpoint values of the indicator. Arc lengths in the
enlargement are $O(\min(R,V\delta_B/g))$ with constants
depending on the fixed number of arcs. The Fourier coefficients
are bounded for any fixed $a>1$ by
\begin{equation}\label{pois-eq:coeff}
      O_a\big(\min(1/h,\delta_B/g)(1+v|\tau|)^{-a}\big).
\end{equation}
Summing the $h$ choices on each frequency mesh proves the
$\ell^1$ bound. Moreover the tail above $X^{F_0/2}$ is
$O_{\eta,H}(X^{-H})$ for every fixed $H$, since
$v\gg_\eta R2^{-k}$ and $R\gg L$. Finite sums and differences
of a bounded number of arcs of comparable lengths satisfy the
same majorant statement with adjusted constants.

\begin{lem}[Replacing frequently used columns]\label{pois-lem:bulk}
Fix nonnegative integers $r_i$ and put $r=\sum_i r_i>0$.
Let $\sigma=(\sigma_i)_i$ belong to
$\prod_i\{\pm1\}^{r_i}$. Its column map sends
$(x_i)_i\in\mathcal C_\Pi$ to
$(\sigma_{i,j} x_i)_{i,j}$. Given a nonempty set $T$ of
such columns, each repeated at least
\[
                  b_0=3+\lceil k/\sqrt{\log L}\rceil
\]
times, add their images of independent letters of law $\nu$.
Let $\mathcal H_T$ be the closed sum of the column images
of $\mathcal C_\Pi$. For a product of the smooth nonnegative
arc tests above, uniformly after any translation, the expectation
is the integral against Haar probability on $\mathcal H_T$
times $1+o(1)$, with an additional error $o_{\eta,H}(2^{-Hk})$
for every fixed $H$. The result holds if up to two prescribed
letters have been removed.
\end{lem}
\begin{proof}
First replace each sum of letters with a given column by an
independent point with the same genus distribution, uniform
within each genus. On characters pulled back by that column
which have square one this leaves the coefficient unchanged.
On any other character of frequency at most $X^{F_0}$ in each
field the error is at most $L^{-4(b_0-2)}$ by
\eqref{pois-eq:prime}. Products of the arc tests have bounded
Fourier $\ell^1$ norm for fixed $\eta,r$. Frequencies in the
individual cutoff pull back to frequencies at most
$rX^{F_0/2}\le X^{F_0}$, and outside it we use the tail of
\eqref{pois-eq:coeff}. Summing proves the stated additive error,
since $(b_0-2)\log L/k\to\infty$. In case (ii) the genus
probabilities for each of these at most $2^r$ independent
points differ from uniform by a relative $o(1)$.
Thus their joint law has density $1+o(1)$ relative to the full
product Haar measure. In the other two cases this is exact.
Use nonnegativity and push forward under the sum of the column
maps, which sends product Haar probability to Haar probability
on its image.
\end{proof}

\section{The geometry of a sign matrix}\label{pois-sec:signs}

For each field take $r_i$ rows of signs on the $k$ positions.
The columns of the combined matrix belong to $\{\pm1\}^r$.
Let $T$ be the set of patterns used at least $b_0$ times.
It is nonempty for all sufficiently large $X$, since $r$ is
fixed and $b_0=o(k)$. Put $T_i=\pr_i T$, viewing its elements
as columns. Define
\[
      d_i=\min_{\ell\text{ odd prime}}\rk_{\F_\ell} T_i,\quad
       d=\sum_i d_i,\qquad d_i=0\ \text{if }r_i=0 .
\]
We will use equal targets in the moment for one count, or
several disjoint targets of bounded parameters. Write
$\delta_i=2^{1-k}$ in the latter case, allowing a fixed
constant factor in arc estimates. For the moments of a single
count of unbounded parameter use $\delta_i=\delta_B$. Thus
in any one field all tests use a common upper scale.

\begin{lem}[Counting patterns and controlling the Haar image]\label{pois-lem:rank}
We have $|T|\le2^d$. If equality holds then in each field
$d_i$ of its rows can be chosen as free rows, the other rows
being copies or negatives of free rows on $T$. All choices of
the $d$ free signs occur on $T$.

For any translate of $\mathcal H_T$ the integral of the product
of the majorants in Lemma~\ref{pois-lem:bulk} is at most
\begin{equation}\label{pois-eq:massrank}
             \exp(o(k))\prod_i\delta_i^{d_i}.
\end{equation}
If $|T|=2^d$, the bound can be taken as
$O(\prod_i\delta_i^{d_i})$ in the odd case, and
$O(\delta_1^{d_1}/g)$ in case (ii).
\end{lem}
\begin{proof}
In each $T_i$ reduce modulo a prime attaining the minimum.
The signs stay distinct and projection onto $d_i$ pivot rows is
injective on $T_i$. Hence $|T|\le\prod_i |T_i|\le 2^d$.
Equality forces every pivot pattern, jointly across the fields.
Every remaining row in one field is a linear form in the pivot
signs over this odd prime field. If one coefficient is nonzero,
changing that sign alone changes the output, so the two outputs
must be opposite. Their sum forces the form on the other
coordinates to vanish throughout the sign cube and thus
identically. The one nonzero coefficient is $1$ or $-1$.
Lifting these equalities of signs is exact.

The image splits into the product of the images for the separate
fields, because each input coordinate on a column is independent
of the others. Fix one field and omit the subscripts. The
component projection of its image has size at least
$|G_{\rm odd}|^d$, using here the local $d=d_i$. Indeed at
each odd prime take a minor of size $d$ with determinant a unit
there. The corresponding rows are surjective on the primary
part by the adjugate formula. These rows need not agree across
primes. Haar measure assigns at most
$O(|G_{\rm odd}|^{-d})$ mass to the bounded number of
component tuples supporting the tests. Within each component
tuple one can translate by the circle image of the columns.
The rational rank is at least $d$, so some $d$ circle coordinates
are jointly uniform upon this averaging, since a nonsingular
integer matrix is surjective on a torus. The arc fractions
there are $O(\min(1,\delta h/g))$. This proves the result
for odd $h$.

For even $h$ use the following refinement on the $2$-part.
A nonzero minor of size $d$ in the fixed sign matrix has
determinant of absolute value at most $d!$. The image on the
chosen $d$ coordinates contains $2^a G_2^d$ for
$a\le \log(d!)/\log 2$ by the adjugate formula, where $G_2$
is the primary part. Its index is at most $g^{ad}$ by the
structure theorem. Thus the component size is at least
$h^d/g^{O_r(1)}$, which with the arc fractions gives
\eqref{pois-eq:massrank}, since $\log g=o(k)$.

In the equality case use just the free rows. Their full sign
cube has image precisely the tuples with a common genus in
that field. Indeed the all-positive column gives the diagonal
and subtracting two columns differing at just one row supplies
$2\mathcal C$ there. Conditional on the common genus, the
free rows are independent uniform points in its preimage.
For a translated test one of the $g$ genera is required by
the first row, and the conditional masses are $O(\delta)$.
This proves the last bounds.
\end{proof}

We next use the fact that different solutions in a factorial
moment must be different even modulo simultaneous reversal of
all signs in a row.

\begin{lem}[Exceptional positions]\label{pois-lem:near}
Suppose $|T|=2^d$ and $d<r$. Let $m$ be the number of columns
outside $T$ and suppose that no two rows of a single field
agree up to sign on all $k$ positions. Then $1\le m=o(k)$.
For independent primes with replacement the probability of
meeting all the required targets is at most
\begin{equation}\label{pois-eq:near}
    O\left(\prod_i\delta_i^{d_i}\right)
    \left(O\left(\sum_{i:\,d_i<r_i}\delta_i\right)+L^{-4m}\right)
                         +o_H(2^{-Hk})
\end{equation}
in the odd case. In case (ii) the main bound can be divided
by $g$, with $\delta_1$ inside the parentheses replaced by
$g^{O_r(1)}\delta_1$.
\end{lem}
\begin{proof}
By definition $m\le 2^r b_0=o(k)$. For each dependent row
subtract its corresponding signed free row, using the fixed
choices on $T$. The differences vanish on the frequent columns.
Every other column gives at least one nonzero difference,
necessarily $\pm2$, since the set $T$ includes every assignment
consistent with the copying rules. Thus $m=0$ is impossible.

For the original tests to succeed each difference must lie
in the difference of the corresponding signed targets.
In each field this is a bounded union of arcs of length
$O(\min(R_i,\delta_i V_i/g_i))$. Use smooth majorants as in
\eqref{pois-eq:coeff}, with a fixed small smoothing constant.
In Fourier expansion on the $r-d$ difference coordinates,
each of the $m$ independent exceptional positions contributes
the coefficient of $\nu$ on a character with components
\[
          \prod_a \chi_{i,a}^{c_{i,a}},\qquad
          c_{i,a}\in\{0,2,-2\}.
\]
The vector of integers here is specified by the column, and
is nonzero. Inside the individual cutoff, if none of the
pulled-back characters has square one, the product is at most
$L^{-4m}$ in absolute value. The Fourier $\ell^1$ bounds
control the sum with this restriction.

Otherwise choose a column \emph{pattern} where that square is
one, with at most $2^r$ choices. Fix all characters except one
whose exponent is $2$ or $-2$ in this pattern, in field $i$.
Its fourth power is prescribed. The possible characters form
at most a coset of the fourth torsion of the dual of
$\mathcal C_i$, hence have cardinality at most $g_i^2$.
Indeed torsion has frequency zero and
$|\wh G_i[4]|\le|\wh G_i[2]|^2$. At each such choice
\eqref{pois-eq:coeff} costs $O(\delta_i/g_i)$, while the other
factors have bounded Fourier $\ell^1$ norm. Outside the cutoff
we have an arbitrarily small exponential error.
This bounds the probability for the differences by the
parenthesized factor, with a fixed multiplicative constant.

Finally fix all exceptional letters. Apply Lemma~\ref{pois-lem:bulk}
to majorants for the full set of targets after translation, and
use the equality case of Lemma~\ref{pois-lem:rank}. Multiplication
gives \eqref{pois-eq:near} and the stated variant. In particular,
the exponent $4m$ involves \emph{all} exceptional positions,
with no loss depending on the number of pairs of rows.
\end{proof}

\section{Factorial moments}\label{pois-sec:proof}

\begin{proof}[Proof of Theorems~\ref{pois-thm:single}
and~\ref{pois-thm:targets}]
We first use independent primes with replacement. Randomize the
base orientation of every prime independently in every field.
This merely permutes the sign choices on each fixed list.
With repetitions we temporarily count sign choices by positions.
The mixed factorial moment of the counts is a sum over the
$r$ ordered rows, divided by $2^r$, since each pair has two
representatives. Within each field use only rows distinct up to
sign. For disjoint targets two equal or opposite rows cannot
meet both. The other exclusions are exactly those in the
falling factorials. Fields with no requested rows can be
ignored in the sign matrix while retaining the prime pool.

For the bounded-parameter assertion the scale of the result
is one. To also handle a single large parameter, throughout
the proof divide the moment by
\[
                     \prod_i (2^{k-1}\delta_i)^{r_i}.
\]
In case (ii) multiply as well by $g$ to account for conditioning
on the prescribed genus. Before conditioning this event is
forced by any successful row. We justify its probability below.
Take $H$ in the exponential errors larger than $3r+10$.
These errors remain negligible after summing over $2^{rk}$
sign matrices and including $g=\exp(o(k))$.

\paragraph{The full cube.}
All but $o(2^{rk})$ matrices have every pattern frequent.
Indeed a fixed pattern in a uniform sign matrix occurs with
binomial parameters $k,2^{-r}$ and $b_0=o(k)$.
For these matrices the image in Lemma~\ref{pois-lem:bulk} has
independent uniform coordinates within the common genus in
each field, by Lemma~\ref{pois-lem:rank}. Apply the comparison to
majorants and minorants. For targets $B_{i,a}$ the probability
for a given such matrix is
\[
 \frac{1}{\prod_i g_i}
 \left(\prod_{i,a}\mu_{\gamma_i}(B_{i,a})
          +O_r(\eta+o(1))\prod_i\delta_i^{r_i}\right)
        +o_{\eta,H}(2^{-Hk}).
\]
This uses the conditional mass error $O(\eta\delta_i)$ in
each coordinate. The main probability is the same for every
full-cube matrix.

\paragraph{All other patterns.}
There are finitely many possible $T$ for fixed $r$. For fixed
$T$ and $m\le2^r b_0$ the number of sign matrices is at most
\[
                \binom{k}{m} 2^{rm}|T|^{k-m}.
\]
The total is at most $|T|^k\exp(o(k))$, since $m=o(k)$.
If $|T|<2^d$, Lemmas~\ref{pois-lem:bulk} and \ref{pois-lem:rank},
conditioning first on all exceptional positions, bound the
normalized contribution by
\[
  \exp(o(k))\left(\frac{|T|}{2^d}\right)^k
                       \prod_i(2^{k-1}\delta_i)^{d_i-r_i}=o(1).
\]
In the remaining case $|T|=2^d$ and $d<r$. By
Lemma~\ref{pois-lem:near}, the part from the $\delta_i$ terms tends
to zero: at least one factor $(2^{k-1}\delta_i)^{-1}$
is available in the normalization for each index in that sum,
so its cost is at most $2^{1-k}\exp(o(k))$.
The rest is bounded by a constant times
\[
             \sum_{m\ge1}\binom{k}{m}(2^r L^{-4})^m=o(1).
\]
The genus multiplier $g$ has been cancelled by the factor $1/g$
in Lemma~\ref{pois-lem:near}. Its extra fixed powers occur only in
the exponentially small part.

\paragraph{Removing repeated primes.}
All counts of events are nonnegative. The probability of
distinctness is $1-O(k^2/n)=1-o(1)$. Thus all the upper
estimates for non-full patterns persist. For the full cube
use a union bound over pairs of positions required to have
the same underlying prime, an event of probability $1/n$.
Fix these two oriented letters. Each pattern in the original
cube has lost at most two positions. Lemma~\ref{pois-lem:bulk}
and the full-cube bound of Lemma~\ref{pois-lem:rank} still apply,
with a translation. The loss after normalization is
$O_r(k^2/n)+o(1)$. The same reasoning on the genus quotient
alone, using the prime estimate after fixing two letters,
gives \eqref{pois-eq:gen} for distinct primes. Thus multiplication
by $g$ above implements conditioning up to a relative $o(1)$.

Let $X\to\infty$ and then $\eta\downarrow0$. Restoring the
normalization gives the claimed mixed factorial moments for
bounded parameters. Passing to subsequences where the means
converge proves convergence to independent Poisson variables:
the moment generating function of the limiting law is finite
in a neighborhood of zero, and higher moments give uniform
integrability of each lower one. On a countable state space
tightness and point mass convergence give total variation
convergence. This subsequence argument also covers varying
bounded means. For one diverging parameter the first two
normalized factorial moments tend to one, proving mean square
convergence. Theorem~\ref{pois-thm:single} is the indicated special
case, with the probability assertion following by subsequences.
\end{proof}

\section{Covering a continuum by one norm}\label{pois-sec:cover}

\begin{proof}[Proof of Theorem~\ref{pois-thm:cover}]
Write $P=G$ for the class problem and $P=\mathcal C$ for
the arc problem, with Haar probability $m_P$. Let $x$ denote
one oriented prime phase projected to $P$. We use independent
sampling with replacement until the last step. Because $h$ is
odd, a nontrivial character of $P$ has nontrivial square.
The estimate \eqref{pois-eq:prime} applies to that square in the
range $|\tau|\le T=X^{F_0/2}$. All the estimates below use
$k\le 2(C+1)L$, as follows from \eqref{pois-eq:coverage} for
large $Q$.

For a list of $j$ phases put
\[
    \mathcal S_j=\{\pm x_1\pm\cdots\pm x_j\},\qquad
    \sigma_j=2^{-j}\sum_{\boldsymbol\epsilon}
                   \delta_{\sum_{i\le j}\epsilon_i x_i}.
\]
Here $\delta_z$ denotes a point mass. In the finite case use
$B=\{0\}$ and in the circle case use a closed arc
$B=\iota([-a/4,a/4])$. Covering $P$ by $\mathcal S_j+B$
suffices in both cases. Put
\[
             U_j=P\setminus(\mathcal S_j+B),\qquad
             \Delta_j=m_P(U_j).
\]
For a nontrivial character in the cutoff, independence gives
\begin{equation}\label{pois-eq:parseval}
   \E|\wh\sigma_j(\chi)|^2
       =\left(\frac{1+\Re\wh\nu(\chi^2)}2\right)^j
       \le 2^{-j}(1+L^{-4})^j .
\end{equation}

\paragraph{First cover almost all the mass.}
Take a nonnegative smooth density $f$ of integral one supported
on $B$, by scaling a fixed smooth bump, or $f=h\1_{\{0\}}$
in the finite case. Then $\|f\|_2^2\ll Q$.
In the circle case its squared Fourier tail above $T$ is
$\ll_H X^{-H}$ for each fixed $H$. Indeed
$|\wh f(\chi)|\ll_b(1+a|\tau|)^{-b}$ for all fixed $b>1$,
and $a=V/Q\gg X^{-C}$. From \eqref{pois-eq:parseval} it follows
that
\[
     \E\Delta_j\le \E\|\sigma_j*f-1\|_2^2
                   \ll Q 2^{-j}+X^{-10(C+2)} .
\]
At $j_0=\lceil (\log Q+6\log\log Q)/\log 2\rceil$, with
probability $1-o(1)$ we have $\Delta_{j_0}\le(\log Q)^{-3}$.

\paragraph{Eliminating the remaining gaps.}
After a new prime the uncovered set is the intersection of
$U_j+x$ and $U_j-x$. The missing mass never increases.
Fourier inversion of the autocorrelation of $\1_{U_j}$ gives
\begin{equation}\label{pois-eq:shrink}
 \E(\Delta_{j+1}\mid x_1,\ldots,x_j)
     \le \Delta_j^2+L^{-4}\Delta_j+O(X^{-5(C+2)}).
\end{equation}
In fact the sum over nonzero modes is bounded above by the
sum of $|\wh{\1_{U_j}}(\chi)|^2|\wh\nu(\chi^2)|$.
For the high frequencies in the circle case, translate by
$\iota(t)$ and average the squared $L^2$ difference of
indicators for $0<t<1/T$. Each frequency with $|\tau|>T$
contributes at least its squared coefficient, since the
average of $|1-\exp(2\pi\ii\tau t)|^2$ there is greater than
one. There are at most $2^j$ translated arcs in the covered
set, so the average squared difference is $O(2^j/(VT))$.
This is within the stated error. The finite case has no tail.

On the successful event at $j_0$, iterate \eqref{pois-eq:shrink}
with multiplier at most $2(\log Q)^{-3}$ for large $Q$.
After $\lceil 3\log Q/\log\log Q\rceil$ further steps the
conditional expected missing mass is $o(1/Q)$.
Missing a class costs at least $1/Q$ in the finite case.
If an open arc of length $a$ contains no point of
$\mathcal S_j$, its middle open subarc of length $a/2$ lies in
$U_j$, costing at least $1/(2Q)$. Markov's inequality now
proves coverage with probability tending to one, for a suitable
$C_1$. The probability of any repeated prime in these steps is
$O(k^2/n)=o(1)$, so conditioning on distinctness preserves
the result. If more primes are requested, the enlarged set of
signed sums contains a translate of the earlier set. This
proves the upper assertion. Finally fewer than $h$ points
cannot cover $G$, and fewer than $V/a$ arcs of length $a$
cannot cover $\mathcal C$ by Haar measure.
\end{proof}

\begin{cor}[The number of classes reached]\label{pois-cor:occupied}
In the odd case let $h\to\infty$ and $2^k/h$ stay bounded.
The fraction of all ideal classes represented by integral
ideals of norm $M$ differs from $1-\exp(-2^k/h)$ by $o(1)$
in mean square. For each fixed $j\ge0$ the fraction represented
by exactly $j$ ideals differs in mean square by $o(1)$ from
the mass of $j$ under $\Poi(2^k/h)$.
\end{cor}
\begin{proof}
For $c\ne0$ use as target the components of $c$ and $-c$.
Each successful pair gives exactly one ideal in $c$.
The means and joint laws for two different unordered pairs
are uniform by Theorem~\ref{pois-thm:targets}. Average the first
and second moments of the indicated fractions. The identity
class and the pairs of classes equal up to sign have negligible
weight. If $k$ stays bounded, the assertions instead follow
from the deterministic bound of $2^k$ represented classes.
\end{proof}

\section{A uniform Fourier estimate for the chosen primes}
\label{pois-sec:generate}

To prove Theorem~\ref{pois-thm:presentation} it is important to
retain cancellation \emph{between} Fourier terms. Absolute
values term by term would lose part of the range. We use a
high moment restricted to characters having no relation with
coefficients $0,\pm1$. For the other terms the same relations
can be imposed by integration on the phase group. This allows
an estimate in terms of the unknown supremum itself.

\subsection{Notation and statement}

Use $P=\mathcal C$ in the lifted case and $P=G$ in the finite
case. Regard $x_1,\ldots,x_k$ initially as independent oriented
prime phases of law $\nu$ projected to $P$. The prescription of
$k$ ensures $k\le 2(C+1)L$ for large $X$ and
\begin{equation}\label{pois-eq:marginK}
        k\log 2-\log Q\ \ge\ C_4\,k\log\log k/\log k ,
\end{equation}
where $C_4$ can be any fixed large absolute constant by the
choice of $C_2$. Only these two inequalities, $k\to\infty$,
and the stated lower bound in the even case will be used in
the proof.

Write $\mathcal D=\wh{2P}$. Choose once and for all an
extension $\tilde\chi\in\wh P$ of each $\chi\in\mathcal D$,
extending the identity by the identity. There are $g$ choices,
all with the same frequency $\tau_\chi$ when $P=\mathcal C$.
The surjection $P\to 2P$ by doubling gives an injection
$\chi\mapsto\tilde\chi^2$ on the dual. Use the cutoff
\[
  T_*=\exp(k^{17/20}),\qquad
  \mathcal D_*=\{\chi\in\mathcal D: |w\tau_\chi|\le T_*\},
       \qquad |\mathcal D_*|\ll T_* Q
\]
and in the finite case use the entire dual, with frequencies
zero. All characters on $P$ involved in the prime estimates
below have frequency at most $X^{F_0}$, since
$1/w=Q/V\ll X^C$, $T_*=X^{o(1)}$ and the number of
factors is polynomial in $k$. For $\psi\in\wh P$ the letter mean is real, by symmetry.

Choose a nonnegative even smooth probability density $W$
supported in $(-1,1)$ with
$|\wh W(u)|\ll\exp(-c\sqrt{|u|})$ and
$\wh W(u)=\int W(v)\exp(-2\pi\ii uv)\,dv$.
For example convolve the uniform probability measures on
$[-1/(4j^2),1/(4j^2)]$ for $j\ge1$. Their random series
converges absolutely in this interval sum, and at least
$c\sqrt{|u|}$ sinc factors have absolute value below $1/2$
for large $|u|$. Fourier inversion gives the smooth density.
In addition to $W$ we allow either density
\[
  W_\pm=\frac{\1_{[-1\mp\delta_*,\,1\pm\delta_*]}}
                    {2(1\pm\delta_*)}*
          \left(\delta_*^{-1}W(\cdot/\delta_*)\right),
             \qquad \delta_*=\exp(-k^{5/6}).
\]
Their transforms are bounded by one, have uniformly bounded
derivatives, and decay as $O(\exp(-c\sqrt{\delta_*|u|}))$.
The estimates in the proposition hold for all three weights.
Write $\EE(t)=\exp(2\pi\ii t)$. Given $f=(f_j)$ of modulus one,
$z\in P$ and $|b|\le1$, put
\begin{align}
 D_\chi(f)&=\prod_{j=1}^k\Re(f_j\overline{\tilde\chi(x_j)}),
                    \label{pois-eq:Dchi}\\
 U_\chi(f,b,z)&=\tilde\chi(z)\wh W(b+w\tau_\chi)\,D_\chi(f).
                    \label{pois-eq:Uchi}
\end{align}
In the finite case omit the transform and use $b=0$.

\begin{prop}[At most one significant term]\label{pois-prop:sharp}
With probability $1-o(1/g)$ in the independent model, the
following holds simultaneously for every $f,b,z$ above.
For $\chi_*$ maximizing $|D_\chi(f)|$ on $\mathcal D_*$,
\begin{equation}\label{pois-eq:sharp}
       \left|\sum_{\chi\in\mathcal D_* \setminus\{\chi_*\}}
                        U_\chi(f,b,z)\right|
                    \le \exp(-k^{4/5}).
\end{equation}
Every individual term other than the chosen one satisfies
$|D_\chi(f)|\le\exp(-k^{9/10})$. With the same probability
the $2x_j$ project onto a generating set of $2G$.
\end{prop}

\subsection{Separation and dissociated tuples}

Let $\beta=L^{-1/100}$ when using the weak genus estimate
in the unconditional unrestricted range. In all other cases
take $\beta=1/2$. Thus $k\beta\gg k^{99/100}$ and
$\log g=o(k\beta)$. With probability $1-o(1/g)$,
\begin{equation}\label{pois-eq:sep2}
      \sum_{j=1}^k(1-\Re\tilde\chi^2(x_j))\ge c k\beta/(\log k)^2
\end{equation}
for every nonidentity $\chi$ in the doubled frequency box
$|w\tau_\chi|\le T_*^2$, or on the whole finite dual.
Indeed put $X_j=(1-\Re\tilde\chi^2(x_j))/2\in[0,1]$.
When $\tilde\chi^2$ is not quadratic,
$\E X_j\ge(1-L^{-4})/2$. By convexity
$\E\exp(-a X_j)\le1-(1-\exp(-a))\E X_j$.
Take $a=2\log k$ in Markov's inequality. The probability that
$\sum X_j\le k/(\log k)^2$ is at most
$2^{-k}\exp(O(k/\log k))$.
This suffices to sum over the $O(T_*^2 Q)$ choices by
\eqref{pois-eq:marginK}, since in the conditional unrestricted
range $\log g=O_{c_0}(k/\log k)$. For the at most $g$
choices with $\tilde\chi^2$ nontrivial quadratic, use $a=1$ and
$\E X_j\ge\beta/2$ for failure probability $\exp(-c k\beta)$
at threshold $c' k\beta$. In fact for \emph{all} nonidentity
$\chi$ restricting trivially to $4P$ we have this stronger
separation. The assertion about generation in
Proposition~\ref{pois-prop:sharp} follows by considering the
frequency-zero characters of $2P$.

The quantity $|D_\chi(f)|$ is bounded by
\[
          \exp\left(-\tfrac18\sum_j
                      |f_j^2-\tilde\chi^2(x_j)|^2\right)
\]
by $\log(1-t)\le-t$. Two distinct characters differ by a
nonidentity character in the doubled box, and squaring their
chosen extensions removes any ambiguity. The triangle
inequality and \eqref{pois-eq:sep2} therefore give the following
simultaneous facts. Write
\[
        a_k=k\beta/(\log k)^3,\qquad
        b_k=k\beta\sqrt{\log\log k}/\log k .
\]
For each $f$, at most one term has $|D_\chi|>\exp(-a_k)$,
and in each coset of the kernel of restriction to $4P$ at most
one has $|D_\chi|>\exp(-b_k)$. Here
$\log g=o(b_k)$ and $a_k\gg k^{19/20}$ for large $k$.

Call a tuple of members of $\mathcal D_*$ dissociated if
their restrictions to $4P$ have no nontrivial relation with
coefficients $0,1,-1$. Choose
\[
                      m=\lfloor(\log k)/100\rfloor .
\]
For any tuple of length $q\le 2m$ with a maximal dissociated
subtuple of size $r$, each remaining restriction is a signed
sum, allowing zeros, of the chosen restrictions. Hence the
number of tuples of length $q$ of this rank (taking the
largest possible $r$) is at most
\begin{equation}\label{pois-eq:dcount}
             2^q|\mathcal D_*|^r(3^r g)^{q-r}.
\end{equation}
Indeed the kernel of restriction is the dual of $2P/4P$,
of size at most $g$.

For one independent oriented prime $x$ and any $|f|=1$,
expansion into signs gives
\begin{equation}\label{pois-eq:dterm}
   \left|\E_x\prod_{i=1}^q
          \Re(f\overline{\tilde\chi_i(x)})\right|
                       \le 2^{-r}+L^{-4}.
\end{equation}
Fix the signs outside the chosen subtuple. At most one choice
of the remaining $r$ signs can produce a character of square
one. Two such choices would imply a relation with coefficients
$0,\pm1$ on $4P$ by taking their difference and squaring.
All other terms have mean at most $L^{-4}$ in absolute value
by \eqref{pois-eq:prime}. This proves the inequality.

\subsection{Two uniform moment bounds}

Define the nonnegative sum
\[
     D^{(m)}(f)=\sum_{\mathbf\chi\text{ dissociated}}
                              \prod_{i=1}^m |D_{\chi_i}(f)|^2 ,
\]
and for each possible omission $\chi_0\in\mathcal D_*$
the signed sum
\[
     U^{(m)}_{\chi_0}(f,b,z)=
             \sum_{\substack{\mathbf\chi\text{ dissociated}\\
                            \chi_i\ne\chi_0\ \forall i}}
                            \prod_{i=1}^m U_{\chi_i}(f,b,z).
\]
Both sums use ordered $m$-tuples. With probability $1-o(1/g)$,
uniformly in all the arguments,
\begin{equation}\label{pois-eq:high}
      D^{(m)}(f)+\max_{\chi_0}|U^{(m)}_{\chi_0}(f,b,z)|^2
                           \le \exp(-4m b_k).
\end{equation}

We give the proof, including the cost of taking the supremum.
For $D^{(m)}$ use \eqref{pois-eq:dterm} on the $2m$-tuple in
which each entry occurs twice, of rank $m$. For the second
moment of $U^{(m)}_{\chi_0}$ group the concatenated tuples by
their rank $m\le r\le2m$. Complex conjugation leaves $D_\chi$
unchanged. The other factors have absolute value at most one.
For fixed arguments the sum of the two expectations is bounded by
\begin{equation}\label{pois-eq:secondhigh}
  2\sum_{r=m}^{2m} 2^{2m}|\mathcal D_*|^r
                (3^r g)^{2m-r}(2^{-r}+L^{-4})^k .
\end{equation}
With the derivative of $U^{(m)}_{\chi_0}$ in $b$ the same
bound holds times $O(m^2)$, by boundedness of $\wh W'$.
Here we have used independence over the $k$ positions.
The logarithm of \eqref{pois-eq:secondhigh} is at most
\[
  -m(k\log 2-\log Q)
     +O\big(m^2+m\log(T_* g)+k2^{2m}L^{-4}\big) .
\]
In both field ranges the error is $o(k\log\log k)$.

For a nonnegative trigonometric polynomial on a compact
abelian group the supremum is at most the number of its
Fourier modes times its mean: each coefficient is bounded by
the mean. For either squared sum or $D^{(m)}$ there are
at most $(4m+1)^k$ modes in $f$. In $z$ the number is at most
$O(m T_* Q)$, by adding the frequencies and counting extensions
to $P$ (in the finite case use $h$). For the remaining
supremum in $b$ use
\[
    \sup_{[-1,1]}|F|^2\ll
            \int_{-1}^1(|F|^2+|F'|^2)\,db ,
\]
by the fundamental theorem of calculus and Cauchy--Schwarz.
One can apply the nonnegative polynomial bound after this
integration. Finally sum over at most $O(T_* Q)$ omissions.
These operations cost $\exp(k\log\log k+O(k))$ in total.
By \eqref{pois-eq:marginK}, choosing $C_4$ sufficiently large,
the expectation of the supremum in \eqref{pois-eq:high} is at most
$\exp(-3k\log\log k)$. Since $m b_k=o(k\log\log k)$,
Markov's inequality proves \eqref{pois-eq:high} with the stated
probability.

\subsection{Putting back the other tuples}

Work on the simultaneous separation and moment events.
A useful consequence of the positive moment is that for
any subset of the cutoff on which $|D_\chi|\le\exp(-u)$,
with $u=b_k$, one has
\begin{equation}\label{pois-eq:positive2}
                \sum_{\text{subset}} |D_\chi|^2\le\exp(-u).
\end{equation}
For $u=a_k$ we prove the same bound after taking
at most one representative per coset of the kernel of restriction
to $4P$. Indeed, when selecting a dissociated tuple successively,
at most $3^m g$ choices are forbidden at each step, reduced to
$3^m$ in the representative case. Their squared mass is at most
$3^m g\exp(-2b_k)$ or $3^m\exp(-2a_k)$, respectively.
If the asserted bound failed, the positive moment would be
at least $(\exp(-u)/2)^m$ by successive summation, contrary
to \eqref{pois-eq:high}.

For fixed $f,b$ remove a maximizing $\chi_*$ and write
$F(z)=\sum_{\chi\ne\chi_*}U_\chi(f,b,z)$ over the cutoff and
$H_*=\sup_{z\in P}|F(z)|$. On every translate of $4P$,
\begin{equation}\label{pois-eq:subL2}
   \int_{4P}|F(z+y)|^2\,dy\le
          2\exp(-a_k)+2g\exp(-b_k)\le 3\exp(-a_k),
\end{equation}
using Haar probability. In fact keep first the terms
$|D_\chi|>\exp(-b_k)$. They have distinct restrictions and
all are at most $\exp(-a_k)$ after the omission. Use
orthogonality and \eqref{pois-eq:positive2}. On the remaining
terms use Cauchy--Schwarz in each coset of size at most $g$
and the other bound in \eqref{pois-eq:positive2}. This proves
\eqref{pois-eq:subL2}, including arbitrary phases from $z$.

Expand $F(z)^m$. Its dissociated part is
$U^{(m)}_{\chi_*}(f,b,z)$. The complementary condition is the
union of the relations
$\prod_i\tilde\chi_i^{c_i}|_{4P}=1$ for at most $3^m$ nonzero
vectors $c\in\{0,\pm1\}^m$. Use inclusion-exclusion. For each
nonempty list of imposed relations insert the corresponding
character integrals over independent variables $y_c\in4P$.
The sum factors into an integral of
\[
                      \prod_{i=1}^m F\left(z+\sum_c c_i y_c\right).
\]
For one relation and one of its nonzero coefficients, integrate
the corresponding factor in absolute value over that variable
using \eqref{pois-eq:subL2}. Bound every other factor by $H_*$.
It follows that
\[
  H_*^m\le\exp(-2m b_k)+
       2^{3^m}\sqrt3\exp(-a_k/2)\,H_*^{m-1}.
\]
Since $3^m=o(a_k)$ this gives $H_*\le\exp(-k^{4/5})$ for
large $k$. This completes the proof of
Proposition~\ref{pois-prop:sharp}.

\section{One-norm presentations}\label{pois-sec:onelattice}

\begin{proof}[Proof of Theorem~\ref{pois-thm:presentation}]
Take a sample satisfying Proposition~\ref{pois-prop:sharp} and
its separation estimate \eqref{pois-eq:sep2}. Let $z\in P$ be of
the same genus as the sign vectors. Thus $x(v)-z\in2P$
for every sign vector $v$. In the lifted case use the
nonnegative weights $W(t/w)$ on $\mathcal B_z$, in the finite
case the constant weight one on the vectors of target $z$.
For $F_f(v)=\prod_j f_j^{v_j}$ the normalized Fourier sum
before dividing by the mass in the lifted case is
\begin{equation}\label{pois-eq:eval}
  \frac{V}{g w}\,2^{-k}
       \sum_{(v,t)\in\mathcal B_z}
            W(t/w) F_f(v)\EE(bt/w)
               =\sum_{\chi\in\mathcal D} U_\chi(f,b,z).
\end{equation}
Indeed expand the periodized test $W(t/w)\EE(bt/w)$ on the
identity circle of $2P$ and zero elsewhere in the conjugate
characters. Its coefficient is $(gw/V)\wh W(b+w\tau_\chi)$.
Evaluating at $x(v)-z$ is independent of the chosen extension,
and averaging over the $k$ signs gives \eqref{pois-eq:Dchi}.
In the finite case replace $V/(gw)$ by $h/g$ and omit $W$
and the real phases. The omitted tail of \eqref{pois-eq:eval} in
the lifted case is $O(Q\exp(-c k^2))$ uniformly, by the
decay of $\wh W$ and the mesh count. The same tail bound
applies to $W_\pm$ since $\sqrt{\delta_*T_*}\gg k^3$.
For these two tests always sum over all real lifts in their
support, including any just beyond the original window.

For $f=1,b=0$ the identity has $D_1=1$, so the normalized
mass is $1+O(\exp(-k^{4/5}))$. In particular all targets have
rows. For general $f,b$, writing $\E_z$ for expectation with
the indicated weights, we have
\begin{equation}\label{pois-eq:eval2}
         \E_z F_f(v)\EE(bt/w)=U_{\chi_*}(f,b,z)
                                      +O(\exp(-k^{4/5})).
\end{equation}
All estimates are simultaneous. They give, in particular,
uniform relative precision for smooth counts in an arbitrary
class and window of the given size.

We record the corresponding \emph{uniform} row estimate. With
$W_0=\tfrac12\1_{(-1,1)}$ one has
$(1-\delta_*)W_-\le W_0\le(1+\delta_*)W_+$.
The two normalized masses, including these scalar factors, differ
by $O(\exp(-k^{4/5}))$ by \eqref{pois-eq:eval} with $f=1,b=0$.
Thus switching to $W_0$ in \eqref{pois-eq:eval2} has this same
cost, even with the twist, since the transform changes by at
most $O(\delta_*)$. In particular
\begin{equation}\label{pois-eq:sharpcount}
           |\mathcal B_z|=(1+O(\exp(-k^{4/5})))\,2^{k+1}g w/V
\end{equation}
in the lifted case and the corresponding count in the finite
case is $(1+O(\exp(-k^{4/5})))\,2^k g/h$.
The formula for $W_0$ is used again in Section~\ref{pois-sec:draws}.

Suppose a character of $\mathcal L_0$ kills all differences
of the indicated rows. Its values on $\mathcal L_0$ can be
written as
\[
                      F_f(v)\EE(bt/w),\qquad |b|\le 1
\]
in the lifted case. Choose $b/w$ first in $[0,1/R)$ using its
value at $(0,R)$, divide out the real character, and extend
the resulting character from the projected lattice to $\Z^k$
by divisibility of the circle. In the finite case only this
last step is needed. The extension has constant value on
the rows themselves, since they differ by elements of
$\mathcal L_0$. Therefore the absolute value of the left
side of \eqref{pois-eq:eval2} is one.

There is a maximizing character $\chi_*$ in \eqref{pois-eq:eval2}
such that the following bounds hold, with $\sigma_j\in\{\pm1\}$
and $r_j\in[-1/2,1/2)$:
\begin{equation}\label{pois-eq:smallphase}
  f_j=\sigma_j\tilde\chi_*(x_j)\EE(r_j),\qquad
  \max_j|r_j|+|b+w\tau_{\chi_*}|
                 \ll\exp(-k^{4/5}/2).
\end{equation}
Indeed all factors have modulus at most one, and
$1-|\wh W(x)|\gg\min(1,x^2)$ by the positive second moment,
strict inequality off zero and decay. The cosine factors give
the corresponding quadratic bounds modulo a sign. On
$\mathcal L_0$ the signs disappear because the vectors are even,
and the character of $P$ can be removed exactly using
$x(v)=\iota(t)$. Our original character thus has the new
representation with labels $\EE(r_j)$ and real parameter
$b'=b+w\tau_{\chi_*}$, both small as in \eqref{pois-eq:smallphase}.
In the finite case omit $b'$.

Square this representation. The identity is the unique peak for
these new labels, because
$\prod_j\cos(4\pi r_j)=1-o(1)$ and the separation estimate
excludes a second such peak. The real parameter $2b'$ is
still within the allowed range. Since the squared character
still kills all row differences, the same estimate forces
$2r_j,2b'$ to satisfy the original small bounds with the same
constant. There is no reduction modulo signs for these small
angles. Repeating indefinitely gives $r_j=b'=0$ for all $j$.
Thus the annihilator on the lattice is trivial. A proper
subgroup of a finitely generated free abelian group has a
nontrivial circle character killing it, by the structure
theorem. This proves (iii).

For genus zero, $z=0$, adjoining one of the rows to the
differences generates the whole lattice in \eqref{pois-eq:lattice}:
subtract it from any element with all coordinates odd, and the
remainder has even coordinates. This includes the primitive unit
direction in the lift. By \eqref{pois-eq:sep2} the even vectors map
onto $2G$, and the odd vectors of $P_k$ also map into $2G$ in
this case. Thus $P_k/L(M)\simeq2G$, and Smith normal form gives
\[
                 m=[\Z^k:P_k][P_k:L(M)]=2^{k-1}h/g.
\]
For odd $h$ the map to $G\oplus(\Z^k/P_k)$ is surjective since
$P_k$ maps onto $G$, and the kernel equals $L(M)$, proving (ii).

The estimates hold before conditioning with failure probability
$o(1/g)$. A given genus has probability $(1+o(1))/g$ in the
independent model, so conditioning preserves probability
$1-o(1)$ of success. Repeated primes have conditional probability
$O(k^2/n)$ as in Section~\ref{pois-sec:proof}. The conclusion after
conditioning on distinctness does not depend on the preliminary
orientations: reversing any of them changes the sign of the
corresponding lattice coordinate. This proves all the claims.
\end{proof}

Even in the unrestricted case the statement in (iii) recovers
$2G$ for \emph{any} genus of the sampled integer. The quotient
of $2\Z^k$ by the projected differences is $2G$. Together with
$g$ this determines the abstract group $G$. Multiplication
by two is invertible on the odd part. For the $2$-part, increase
the exponent of each nontrivial cyclic factor of $2G$ by one in
its prime-power notation, and adjoin factors of order two to reach
$\log g/\log 2$ cyclic factors.

\section{How many representations must be kept?}
\label{pois-sec:draws}

Theorem~\ref{pois-thm:presentation} uses the set of all
representations at the chosen norm. At the same number of prime
factors, we can determine the distribution after retaining only
slightly more representations than the rank.

Fix a target $z$ as in part (iii) and \emph{any} anchor
$(v_*,t_*)\in\mathcal B_z$. Take independent uniform draws
$(v,t)$ from $\mathcal B_z$ with replacement, and form rows
\[
           r=(v-v_*)/2,\qquad t'=t-t_* .
\]
Thus $r$ has entries in $\{0,\pm1\}$ with the possible
nonzero sign at each position fixed by the anchor. Use the
following lattices and their corresponding rows:
\begin{align*}
    \Lambda_0&=\{r\in\Z^k:2x(r)\text{ has trivial class}\},
                         &d&=k,       &b_r&=r,\\
    \Lambda_1&=\{(r,t'):2x(r)=\iota(t')\},
                         &d&=k+1,     &b_r&=(r,t').
\end{align*}
In the finite case use only $\Lambda_0$ and omit the real
coordinates. In the lifted case either lattice can be used.
The kernel of projection is generated by $e=(0,R)$.

\begin{thm}[Sampling at one norm]\label{pois-thm:draws}
With probability $1-o(1)$ in the choice of primes in
Theorem~\ref{pois-thm:presentation}, simultaneously for every
allowed target and anchor and each of the indicated lattices
$\Lambda$, the following holds. For fixed $u\ge1$ take $d+u$
independent draws in addition to the anchor. Conditional on
the chosen primes, the law of their integral span $S$ in
$\Lambda$ is at distance $o(1)$ in total variation from
\begin{equation}\label{pois-eq:zeta}
    \Pr_{\rm model}(S=S_0)
       =\left(\prod_{j=u+1}^{d+u}\zeta(j)^{-1}\right)
                          [\Lambda:S_0]^{-d-u}
\end{equation}
on finite-index sublattices $S_0$. In particular the quotient
law tends to
\[
              \Pr(H)=\frac{c_u}{|H|^u|\Aut H|},\qquad
                    c_u=\prod_{j=u+1}^{\infty}\zeta(j)^{-1}
\]
on isomorphism types of finite abelian groups. Full generation
has probability $c_u+o(1)$, and in $\Lambda_1$ the probability
of containing $e$ is $1/\zeta(u+1)+o(1)$. Conditional on any
specified genus for $M$ the same conclusions hold.
\end{thm}

Hence $k+2$ representations, including the anchor, suffice
to obtain the exact projected presentation with limiting
probability $c_1=0.43575\ldots$. This is a statement about
differences from an anchor. The projected presentation uses
$\Z^k$ and the rows $r$, with no parity factor. In particular
the observable quotient surjects onto $2G$, which equals $G$
when $h$ is odd. For any number of surplus rows tending to
infinity the probability of generation tends to one by
monotonicity. We give the proof since the number of positions
is much smaller here than in the random model of Section~\ref{rand-sec:intro}.
In particular one cannot afford to specify a long list of
Hecke characters one by one in an exceptional-set argument.

\subsection{A fixed sample and small characters}

Work on the probability $1-o(1)$ event of the proof of
Theorem~\ref{pois-thm:presentation}, including \eqref{pois-eq:sep2},
\eqref{pois-eq:eval2} for $W_0$ and surjectivity of the component
map to $2G$. Put
\[
        P'=2P,\quad y_j=2x_j\in P',\qquad
        Z=t'/w,\qquad |Z|\le 2
\]
in the lifted case. In the finite case all expressions involving
the real coordinate are simply omitted, with frequency zero.
Every character $\Psi$ of the row lattice has a representation
\begin{equation}\label{pois-eq:rep}
          \Psi(b_r)=\prod_{j=1}^k f_j^{r_j}\EE(a t'),
             \qquad 0\le a<1/R ,
\end{equation}
with $|f_j|=1$. In projection $a=0$. Extend after choosing
the value on $e$ as in the proof of \eqref{pois-eq:smallphase}.
For any real $a$ the expression is trivial on the lifted
lattice if and only if $f_j=\chi(y_j)$ for a character of $P'$
of frequency $-a$. In fact $aR$ must be integral. Choose
a character with this frequency and divide out its labels.
The remaining labels kill $\Lambda_0$ and hence factor through
$2G$. The corresponding assertion in the finite case uses
just the same factorization.

Write $\|f-g\|_2^2=k^{-1}\sum_j|f_j-g_j|^2$ and identify a
character of $P'$ with its labels $\chi(y_j)$. Distinct
characters with $|w\tau|\le T_*^2/2$ are separated by at
least $k^{-1/80}$ in this norm for large $k$ by
\eqref{pois-eq:sep2}. For a projected or lifted test, take square
roots of its labels in \eqref{pois-eq:eval2}, putting $b=wa$.
The fixed anchor contributes a phase of modulus one.
By \eqref{pois-eq:Dchi} and the bound just after \eqref{pois-eq:sep2},
\begin{equation}\label{pois-eq:labelgap}
 \big|\E\Psi(b_r)\big|\le\exp(-c k^{3/4})
 \quad\text{unless some $\chi\in\mathcal D_*$ satisfies }
          \|f-\chi\|_2<k^{-1/8}.
\end{equation}
If the expectation has modulus above $k^{-P_1}$ for fixed
$P_1>0$, this $\chi$ also has $|w(a+\tau_\chi)|\le k^{P_1+1}$,
by the decay $|\wh W_0(u)|\ll(1+|u|)^{-1}$.
For labels $f_j=\EE(z_j)$ supported off the identity on
$o(k)$ positions with $\|f-1\|_2=o(k^{-1/80})$, the expectation
with $a=0$ has modulus at most
\begin{equation}\label{pois-eq:sparsecos}
          \prod_j|\cos(\pi z_j)|+O(\exp(-k^{4/5})).
\end{equation}
Indeed the identity term gives the displayed product, and
if the maximizing character is different its distance from
the labels is at least $k^{-1/80}/2$, giving an even smaller
bound for that term.

Set $m_0=\lfloor k^{39/40}\rfloor$, $s_0=\lfloor k^{19/20}\rfloor$.
With probability $1-o(1)$ the first $m_0$ rows have the
following property, denoted by $\mathcal E$. For
$z'\in(\R/\Z)^k$ use representatives in $[-1/2,1/2)$.
If at most $s_0$ entries exceed $k^{-12}$ in absolute value,
$|y|\le k^{-12}$ and
\begin{equation}\label{pois-eq:seed}
              \EE(z'\cdot r_i+y Z_i)=1\quad(1\le i\le m_0),
\end{equation}
then $\|z'\|_\infty\le 1/(10k)$. If the support has size at
most $s_0$ and $y=0$, then $z'=0$.

Indeed for all angles supported on at most $s_0$ positions
with some entry of absolute value at least $1/5$, the absolute
empirical mean of $\EE(z'\cdot r_i)$ is bounded away from one.
For a fixed angle this follows from \eqref{pois-eq:sparsecos}, since
$2\sqrt{s_0/k}=o(k^{-1/80})$, and Hoeffding's inequality
\cite{Hoe}. For uniformity take a grid of mesh at most $k^{-3}$
on each support, relaxing $1/5$ to $1/6$. It has
$\exp(O(s_0\log k))=\exp(o(m_0))$ points in total and rounds
each test with error $O(k^{-2})$. If any entry of a vector
in \eqref{pois-eq:seed} exceeded $1/(10k)$ in absolute value,
some multiple by an integer at most $4k$ would put that
entry in absolute value at least $1/4$ modulo one.
Omitting $y$ and the original entries below the cutoff in
this multiple costs only $O(k^{-10})$. This contradicts the
uniform empirical bound. For exact support and $y=0$ one
can use any integer multiple in \eqref{pois-eq:seed}, proving the
last assertion.

For precision we record the power representatives used below.
Fix $\xi$ of frequency $1/R$ on $P'$ in the lifted case.
If $\Psi$ has order $m$, then
\[
 a=a_0/(m R),\quad 0\le a_0<m,\quad
      f^m\xi^{a_0}=\lambda,\qquad\lambda\in\wh{2G}.
\]
This follows from the triviality criterion after
\eqref{pois-eq:rep}. For $0\le j<m$ use
\[
         f_j=f^j\xi^{\lfloor ja_0/m\rfloor},\qquad
         a_j=\{j a_0/m\}/R
\]
as labels and real parameter for $\Psi^j$. In this notation
$f_j$ is a vector. The ratio $f_i f_j/f_{i+j}$ is a character
of $P'$ of frequency $-(a_i+a_j-a_{i+j})$, with indices
read modulo $m$. For projection take $a_0=0$ throughout.

On $\mathcal E$, every nontrivial character of order
$m\le k^{1/64}$ killing the prefix satisfies the small bound
in \eqref{pois-eq:labelgap}. Otherwise $\lambda$ is within
$m k^{-1/8}=o(k^{-1/80})$ of $\chi^m\xi^{a_0}$. Separation
forces equality, since the frequencies used are in the larger
box. Thus $mR\tau_\chi+a_0=0$, so $a_0=0$ and $\tau_\chi=0$.
The vector $f/\chi$ consists of $m$th roots of unity and all
but $O(k^{3/4}m^2)<s_0$ equal one. It kills the prefix and
must be trivial by $\mathcal E$, which is a contradiction.

\subsection{Initial ranks and fixed moduli}

For any one prime $\ell$, uniformly in $\ell$, the first $m_0$
projected rows are linearly independent in $\F_\ell^k$
except with probability $O(\exp(-c k^{3/4}))$.
To see this, expose a row after any span of at most $m_0$
earlier rows. In its annihilator in the ambient space take
a uniform linear functional. At least $k-m_0$ pivot entries
are independent uniform residues. For their labels
$\EE(j/\ell)$ the mean real part after any phase rotation is
zero. The convexity calculation proving \eqref{pois-eq:sep2},
with $a=2\log k$, shows that the probability of squared
distance $< k^{-1/4}$ to a specified character is at most
\[
             2^{-(k-m_0)}\exp(O(k^{3/4}\log k)).
\]
There are at most $O(Q T_*)$ possible characters. By the
margin \eqref{pois-eq:marginK} the union still costs
$O(\exp(-2k^{9/10}))$. In Fourier inversion for the probability
of landing in the span use \eqref{pois-eq:eval2} and the product
bound on the other functionals, giving error
$O(\exp(-c k^{3/4}))$ per exposure. Sum over the prefix, decreasing $c$.
Independence in ambient coordinates implies independence in
$\Lambda/\ell\Lambda$ and in the lift also independence
together with the primitive mark $e$.

We spell out the local conclusions. For fixed $u\ge0$ and prime
$\ell\le k^{1/64}$,
\begin{equation}\label{pois-eq:smalltail}
 \Pr(\mathcal E,\ \rk_\ell(b_1,\ldots,b_{d+u})<d)
          \le ((\ell-1)\ell^u)^{-1}+O(\exp(-c k^{3/4})).
\end{equation}
Indeed after a good independent prefix take a union over the
$(\ell^{d-m_0}-1)/(\ell-1)$ lines in its annihilator.
Each functional there vanishes on a fresh row with probability
at most $\ell^{-1}+\exp(-c k^{3/4})$ by orthogonality.
Use the remaining $d+u-m_0$ independent draws and the initial
rank estimate. In particular for $u=0$ and a prime tending to
infinity in this range the rational rank is full with probability
$1-o(1)$.

For a fixed modulus $M_0$ expose $d-r_0$ rows with
$r_0=\lceil(\log k)^2\rceil$. At each prime dividing $M_0$
they are independent with probability $1-o(1)$. In fact after
the prefix the probability to hit a span of codimension $a$
is at most $\ell^{-a}+\exp(-c k^{3/4})$ by the small character
bound. Sum over the exposures, also including $e$ in the span
for a marked assertion. The remaining free module modulo
$M_0$ has rank $r_0$ by extending bases modulo the individual
primes and lifting by the Chinese remainder theorem.
The $r_0+u$ new rows can be replaced there by independent
uniform vectors with total variation error at most
$(r_0+u)M_0^{r_0}\exp(-c k^{3/4})=o(1)$ by Fourier inversion.
This is the fixed-modulus assertion of Section~\ref{rand-sec:local} for our
lattices.

\subsection{A bounded number of powers suffices}

For $\ell>k^{1/64}$ prime, a character $\Psi$ of order $\ell$
and its power representatives as above, set
\[
    T(\Psi)=\{j\in\F_\ell:\exists\chi_j\in\mathcal D_*,
                  \ \|f_j-\chi_j\|_2<k^{-1/8}\},\quad
      s=|T(\Psi)|,\quad \alpha=s/\ell.
\]
Use one fixed representation per character. Then $0\in T(\Psi)$
and
\[
          p(\Psi):=\Pr(\Psi(b_r)=1)
                            \le\alpha+\exp(-c k^{3/4})
\]
by \eqref{pois-eq:labelgap} on each power.
If $\Psi$ kills a prefix satisfying $\mathcal E$, then
$\alpha\le4k^{-1/64}$. Indeed otherwise Cauchy--Davenport
\cite{CD} expresses every residue as a sum of at most
$3/\alpha$ members of $T(\Psi)$. Multiply the approximating
characters and divide by the carry factors
$f_i f_j/f_{i+j}$ to obtain characters $\eta_j$ within
$3k^{-1/8}/\alpha$ of $f_j$, at frequencies at most
$(3/\alpha)(T_*/w+2/R)$ in absolute value. By separation
$\eta_i\eta_j=(f_i f_j/f_{i+j})\eta_{i+j}$ exactly.
The map $j\mapsto\tau_{\eta_j}+a_j$ is a homomorphism to
$\R$, hence zero, forcing both summands zero. The vectors
$f_j/\eta_j$ multiply exactly in $j$. Averaging their squared
distances to one shows that all but
$O(k^{3/4}/\alpha^2)<s_0$ coordinates are identically one.
Their angles kill the prefix, so $\mathcal E$ proves the
character trivial, a contradiction. In the finite case the
same proof has no frequency or carry terms.

\begin{lem}[Selection of powers]\label{pois-lem:select}
Fix $D_0>1$. Suppose $2\le s=|T|\le\ell\le k^{D_0}$,
$\ell$ prime and $T\subset\F_\ell$. There is a list
$j_1,\ldots,j_h$ from $T$ of length $O_{D_0}(1)$ with
\[
  \#\{d\in\F_\ell:\|j_i d/\ell\|_{\R/\Z}\le k^{-1/16}
                      \text{ for every }i\}
          \le 1+C k^{-1/64}\ell/s .
\]
\end{lem}
\begin{proof}
Put $\rho=k^{-1/32}$. When $s\le k^{1/32}$ take just one
nonzero $j\in T$, giving at most $1+2k^{-1/16}\ell$ choices.
Otherwise start with $B=\F_\ell$ and successively intersect
with $\{d:\|j d/\ell\|_{\R/\Z}\le\rho\}$.
If $|B|> k^{1/64}\ell/s$ then some choice $j\in T$ retains
at most $O(k^{-1/128})|B|$ elements. To see this, majorize
the interval by twice the periodic tent function of height one
and half-width $2\rho$. Its Fourier coefficients are
nonnegative of sum two and its mean is $4\rho$.
The sum of coefficients at nonzero multiples of $\ell$ is
$O(1/(\rho\ell^2))$, since the coefficients at nonzero $a$
are $O(1/(\rho a^2))$. For every other Fourier mode the
average of $\EE(ajd/\ell)$ over $T\times B$ is at most
$\sqrt{\ell/(s|B|)}$ in modulus by Cauchy--Schwarz and
orthogonality. This proves the retention bound by averaging.
After $O_{D_0}(1)$ steps $|B|\le k^{1/64}\ell/s<\ell$.
For the final narrower set $B'$ in the statement,
the $\lfloor k^{1/32}\rfloor$-fold sumset lies in $B$ by
the triangle inequality. Cauchy--Davenport proves the lemma.
\end{proof}

Now fix $P_1=12$ and a constant $D_0$ to be chosen below.
For $k^{1/64}<\ell\le k^{D_0}$ discard the event of a bad
prefix once. For characters with $s\ge2$ killing a good
prefix, specify $a_0,\lambda$, the list supplied by
Lemma~\ref{pois-lem:select} for $T(\Psi)$, and the corresponding
$\chi_{j_i}$. There are $\exp(O_{D_0}(k))$ possible
specifications, since $|2G|\le Q$ in both cases and
$|\mathcal D_*|\ll T_*Q$. Pin down the set of coordinates
where at least one approximation has absolute error greater
than $k^{-1/16}$. It has size $O_{D_0}(k^{7/8})<s_0$
by summing squares, and specifying it costs $\exp(o(k))$.

At any other coordinate two possible choices for its label
have ratio an $\ell$th root $\EE(d/\ell)$ by the specified
$\ell$th power. Their powers in the list have ratio
$\EE(j_i d/\ell)$ within $2k^{-1/16}$ of one, since all
carry terms agree. Thus the distance of $j_i d/\ell$ to
$\Z$ is at most $k^{-1/16}$. Compare with one admissible
choice and apply the selection lemma. The exceptional labels
are unique given the others, since the quotient of any two
choices kills the prefix and is supported on at most $s_0$
positions with zero real parameter. We obtain the count
\[
        \exp(O_{D_0}(k))(1+C k^{-1/64}/\alpha)^k .
\]
Restrict to $p(\Psi)>k^{-P_1}$, so $\alpha\ge k^{-P_1}/2$.
Multiply by $(\alpha+\exp(-c k^{3/4}))^{d+u-m_0}$ for the
remaining rows. Using $m_0\log k=o(k)$, the resulting
probability for each $\ell,s$ is at most
$\exp(O_{D_0}(k))(C' k^{-1/64})^k$. This sums to $o(1)$.

For $s=1$ the order must satisfy $\ell\le2k^{P_1}$ at
the same concentration threshold. Use the unconditional union
bound over the $(\ell^d-1)/(\ell-1)$ lines of functionals,
choosing one representative with $s=1$ when available.
The sum of
\[
     \frac{\ell^d-1}{\ell-1}
          (\ell^{-1}+\exp(-c k^{3/4}))^{d+u}
\]
over these primes is $o(1)$ for $u\ge1$ since the lower
endpoint $k^{1/64}$ tends to infinity.

\subsection{The larger primes and completion of the proof}

For the lifted sampling law, even when studying projection,
require full rational rank of the first $k+1$ lifted rows.
In the finite case require full rank of the first $k$ rows.
By \eqref{pois-eq:smalltail} this costs $o(1)$ and the rows exist
because $u\ge1$. We show that for all $\ell>k^{D_0}$ on this
event and $\mathcal E$, every nontrivial order-$\ell$
character killing these rows has $p(\Psi)\le k^{-P_1}$.
This is why the preceding selection lemma only needs an
arbitrarily large fixed polynomial cutoff.

Indeed, if $p(\Psi)>k^{-P_1}$ then at least
$\ell k^{-P_1}/2$ powers have mean of modulus exceeding
$k^{-P_1}/2$. Denote their indices by $J_0$.
For each, write $f_j/\chi_j=\EE(z_j)$ with principal angle
representatives and put $y_j=w(a_j+\tau_{\chi_j})$.
By \eqref{pois-eq:labelgap} and its proof, $|y_j|\le k^{P_1+2}$
and all but $O(k^{7/8})$ entries of $z_j$ have absolute
value at most $k^{-1/16}$. The power on all rows of the
lifted lattice is
\[
                       \Psi^j=\EE(z_j\cdot r+y_j Z),
\]
pulling the character back if necessary. In the finite case
omit $y_j$ and use the projected lattice throughout.

Put $q=\lfloor k^{1/32}\rfloor$. For $j,j',i,i'\in J_0$
with $q(j-j')=i-i'\bmod\ell$ we have
\begin{equation}\label{pois-eq:contract}
     q(z_j-z_{j'})=z_i-z_{i'}\pmod{\Z^k},\qquad
     q(y_j-y_{j'})=y_i-y_{i'} .
\end{equation}
Indeed the discrepancy gives a trivial character, so its
labels are the restriction of a character of $P'$ of frequency
bounded by $2(q+1)k^{P_1+2}/w$ in the lifted case. The label
distance to one is $O(k^{-1/32}+k^{-1/16})$ by the separate
bounds at the good and bad positions. Separation forces the
identity, proving \eqref{pois-eq:contract}.

Given $J_a$, choose a translate $c+J_a$ meeting the dilation
$qJ_a$ in at least $|J_a|^2/\ell$ elements by averaging over
$c$. Take $J_{a+1}$ to be their preimages in $J_a$.
For each pair in $J_a$, induction using \eqref{pois-eq:contract}
gives
\[
 \begin{split}
 |y_j-y_{j'}|&\le 2k^{P_1+2}q^{-a},\\
 |z_{j,b}-z_{j',b}|&\le 2k^{-1/16}q^{-a}
             \quad\text{off } O((a+1)k^{7/8})\text{ positions }b .
 \end{split}
\]
At each step use $i=qj-c,i'=qj'-c$ from the previous set.
Outside the two new exceptional sets both sides of the angle
congruence have absolute value below $1/2$, allowing real
division by $q$. Take $a=1200$ and
$D_0=2+(P_1+1)2^a$. Then
$|J_a|\ge\ell(k^{-P_1}/2)^{2^a}>1$, and for any distinct
pair in this set the differences meet the hypotheses of
\eqref{pois-eq:seed}. Thus the resulting angles are at most
$1/(10k)$ in absolute value and the real parameter is at
most $k^{-12}$. Their linear expression is integral on the
first full-rank sample and has absolute value below $1/2$,
so it is zero there over $\R$. Full rank then makes every
coefficient zero. This is impossible for a nonzero power of
a character of prime order.

\begin{proof}[Proof of Theorem~\ref{pois-thm:draws}]
By the preceding estimates, above $k^{1/64}$ only characters
with concentration at most $k^{-P_1}$ remain to be handled,
outside probability $o(1)$. On full rank, if a prime of
deficiency has such a character in the annihilator, delete a
row preserving both rational and modular spans. This is possible
by taking any nonzero integer dependency among the $d+u$ rows,
dividing by its content, and choosing a coefficient nonzero
modulo the prime. For each possible deletion expose the other
rows first. The index of any $d$ independent among them in
$\Lambda$ is at most $(k+4w^2)^{d/2}$ when $w\le1$ by
Hadamard and the covolumes $h/g$ and $V/g$. For arbitrary
$w$ scale the real coordinate by $1/(2w)$. The covolume of
the scaled lift is $(h/g)R/(2w)\ge1$, so the bound
$(k+1)^{d/2}$ suffices in every case. Thus there are
$O(k\log k)$ possible deficient primes for the exposed rows.
For each choose one low-concentration character killing these
rows if available. The deleted row must also be killed since
its deletion preserves the modular span. The total probability
is $O(k^2\log k\,k^{-P_1})=o(1)$. Together with
\eqref{pois-eq:smalltail} this gives the global tail
\[
  \limsup \Pr(\text{deficiency at some prime }\ell>M_1)
                    \le\sum_{\ell>M_1}((\ell-1)\ell^u)^{-1}.
\]

For completeness we specify how the passage to the sublattice
law in Sections~\ref{rand-sec:law} and~\ref{rand-sec:latticelaw} applies.
The fixed-modulus comparison above, for products of fixed prime
powers, and the global tail give tight quotient types with
the stated mass $c_u/(|H|^u|\Aut H|)$. Locally, an $r_0$ by
$r_0+u$ Haar matrix over $\Z_\ell$ has probability
\[
 \frac{\prod_{j=u+1}^{u+r_0}(1-\ell^{-j})
        \prod_{j=r_0-b+1}^{r_0}(1-\ell^{-j})}
           {|H|^u|\Aut H|}
\]
of quotient $H$ of $\ell$-rank $b\le r_0$, by choosing
a surjection onto $H$ up to automorphisms and then generating
its kernel modulo $\ell$. The expected numbers of surjections
onto $\Z/\ell^a$ and $\F_\ell$ are at most $\ell^{-au}$ and
$\ell^{-u}$, respectively. Divide by $\varphi(\ell^a)$
or $\ell^b-1$ to bound the corresponding exponent or rank
tails, using fixed finite reductions. This proves the local
tightness needed when taking limits.

To keep track of the actual sublattice, fix $H$, a finite set
$F$ of primes and a sublattice $S_0$ of type $\Lambda/S_0\simeq H$.
Impose $\mathcal E$ and prefix independence for $\ell\in F$.
If no such prefix lies in $S_0$ the probability of interest
is zero. Otherwise the characters of $\Lambda/S_0$ satisfy
the prefix bound, so a fresh row belongs to $S_0$ with
probability $|H|^{-1}(1+O_H(\exp(-c k^{3/4})))$.
Condition all rows to lie there. Characters of $S_0$ of
order dividing $\prod_{\ell\in F}\ell$ killing the prefix
extend to characters of $\Lambda$ of bounded order, dividing
$|H|\prod_{\ell\in F}\ell$. For a nontrivial character
each extension is nontrivial and kills the prefix. Averaging
the extended tests and dividing by the membership probability
gives the same exponential bound with adjusted constant.
The prefix remains independent in $S_0/\ell S_0$ by its
image in $\Lambda/\ell\Lambda$. The fixed-modulus argument
after this prefix therefore bounds the probability of
$S=S_0$ together with the prefix conditions by
\[
   |H|^{-d-u}\left(\prod_{\ell\in F}\prod_{j>u}
                                     (1-\ell^{-j})+o(1)\right)
\]
uniformly. There are at most $|H|^d/|\Aut H|$ such sublattices.
Sum positive excess over \eqref{pois-eq:zeta} for a fixed finite
list of types, charging the bad prefix only once. Let $F$
exhaust the primes and use tightness for the remaining types.
This proves total variation convergence. The normalization
in \eqref{pois-eq:zeta} follows by counting Hermite bases.
Splitting off $\Z e$ and counting lifts of a fixed projection
with intersection $\Z n e$ gives $n^{d-1}$ choices, so the
model probability of $e\in S$ is $1/\zeta(u+1)$. All estimates
after fixing the primes are uniform in the target and anchor.
\end{proof}

\section{A common square norm across discriminants}\label{pois-sec:common}

There is a way to use just one integer for a whole block of
fields. The integer must now accommodate inert primes. We square
the product and use only positive norms. This gives three choices
at each split prime. Put
\[
 w=X^{-B},\qquad B\ge0\text{ fixed},\qquad
 a=\tfrac12+B,\qquad \kappa=a/\log 3 .
\]
For $0<t<1$ set $I(t)=t\log(2t)+(1-t)\log(2(1-t))$.
Let $c_B$ be the unique solution
\begin{equation}\label{pois-eq:cstar}
      c_B I(\kappa/c_B)=1,\qquad c_B>2\kappa .
\end{equation}
Indeed the left side starts at zero, tends to infinity and has
positive derivative $\log(2(1-\kappa/c_B))$ on this interval.
For instance $c_0=3.36670\ldots$ here.

Take $m=\lceil cL\rceil$ distinct primes uniformly from \emph{all}
primes in $(Y,2Y]$ and write $P$ for their product. In each field
let $J_D$ be the split primes in $P$, $k=|J_D|$. Fix a prime
$\pp_j$ over each $j\in J_D$. For each positive integer $u$ with
\begin{equation}\label{pois-eq:commonpell}
     0<u<2P(\cosh w-1),\qquad u(4P+u)=D y^2,\quad y\in\Z ,
\end{equation}
use both signs of $y$ and set
\[
   \alpha=(2P+u+y\sqrt D)/2,\qquad
   v_j=\ord_{\pp_j}(\alpha)-1,\qquad t=\log(\alpha/P).
\]
These are totally positive integers $\alpha$ of norm $P^2$ with
$|t|<w$, excluding $P$ itself. Indeed the parity follows modulo
four, and the trace is $2P\cosh t$. Each $v_j$ is in $\{0,1,-1\}$.
At a nonsplit prime dividing $P$ the local ideal of $\alpha$ is
the local ideal of $P$. At a split prime the exponent at the other
prime is $1-v_j$. Thus these rows can also be read off by reduction
modulo $j$, using the root of $D$ corresponding to $\pp_j$ when
$j\nmid u$, and $v_j=0$ when $j\mid u$.

\begin{thm}[One integer for a block]\label{pois-thm:block}
Fix $0<\theta<1$ and $c>c_B$. For sufficiently large fixed $A$,
outside one deterministic set of $O(X^\theta)$ discriminants,
with probability $1-o(1)$ the following hold \emph{simultaneously}
for every field of odd ordinary class number in the block.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The projected rows of \eqref{pois-eq:commonpell} satisfy
\[
      \Z^{J_D}/\langle v\rangle\simeq G_D .
\]
In particular the gcd of their maximal minors is exactly $h_D$.
\item The lifted rows $(v,t)$ generate a lattice whose intersection
with the real axis is $\{0\}\times R_D^+\Z$, with $R_D^+$ the
logarithm of the least totally positive unit greater than one.
\item Ideals of norm $P^2$ cover every open arc of length $2w$
in every narrow class belonging to twice the narrow class group,
with coordinates taken modulo $R_D^+$.
\end{enumerate}
Under \textup{(H)} the exceptional set is empty for large $X$.
The constant in \eqref{pois-eq:cstar} is sharp for simultaneous
coverage in this random model. For $0<c<c_B$, with probability
$1-o(1)$ part (iii) fails for at least one prime discriminant
even after any predetermined deletion of $O(X^\theta)$ fields.
\end{thm}

\begin{proof}
Write $\mathcal C^+$ for the version of $\mathcal C$ using
only totally positive generators in the quotient, and $G^+$
for the narrow group. Put $H=2\mathcal C^+$. Its circle has
period $R_D^+\in\{R_D,2R_D\}$ and its component group is
$2G^+\simeq G_D$. Indeed the kernel of $G^+\to G_D$ has order
one or two, and $h_D$ is odd. Set $V'=h_DR_D^+$,
$Q'=V'/w=X^{a+o(1)}$ by the class number formula and Siegel's
bound. Write $y_j=2x^+(\pp_j)$, where $x^+$ takes the ideal
phase in $\mathcal C^+$. The ideal $(\alpha/P)$ of a row has
phase $\sum v_j y_j$. Conversely every ternary vector gives an
integral ideal of norm $P^2$ after multiplication by $(P)$.
A point of this form on the identity circle of $H$ in $(-w,w)$
gives precisely a row, including $(0,0)$ for the discarded
rational solution. Thus the lattice we want to generate is
\[
 \Lambda=\{(v,t)\in\Z^{J_D}\times\R:
                     \textstyle\sum v_j y_j=\iota(t)\}.
\]

First sample independently with replacement. Until we condition
on distinctness, $J_D$ indexes split positions with multiplicity
and all estimates concern the resulting list of phases. The
ideal interpretation of the rows is used on the event of
distinctness. For a split prime with a random
orientation the distribution $\nu'$ of $y_j$ has
$|\wh{\nu'}(\chi)|\le L^{-4}$ for every nontrivial character of
$H$ in the polynomial frequency range used below. In fact
doubling factors through $\mathcal C$ since the kernel of
$\mathcal C^+\to\mathcal C$ has exponent at most two. Its map
from $\mathcal C$ onto $H$ gives a nontrivial pullback with
twice the frequency. Apply Proposition~\ref{pois-prop:input} with
$F_0$ large enough in terms of $B,c$. We also use the split
probability $1/2+O(L^{-4})$ from the same quadratic character
estimate, increasing $A$ if needed. Ramified primes contribute
$O(L\log Y/Y)$. Conditional on $k$ the split letters are
independent with law $\nu'$.

\paragraph{Uniformity in the field.}
Take $\delta>0$ so small that
$cI((\kappa+\delta)/c)>1$ and $(\kappa+\delta)/c<1/2$.
The binomial large deviation bound and a union bound show
$k\ge(\kappa+\delta)L$ simultaneously with probability $1-o(1)$.
In this range $k\log3-\log Q'\gg L$. We detail the changes to
Sections~\ref{pois-sec:generate} and~\ref{pois-sec:onelattice}, since here
the failure probabilities must be summable over the fields.

Use the dual of $H$, the same cutoff $T_*$, and the factors
\[
  D_\chi(f)=\prod_{j\in J_D} \psi(f_j\overline{\chi(y_j)}),
   \qquad \psi(z)=(1+z+\bar z)/3\quad (|z|=1).
\]
For separation require $\sum_j|1-\chi(y_j)|^2\ge k/(\log k)^2$
for every nonidentity character in the doubled box of
\eqref{pois-eq:sep2}. For one such character of order three the
conditional failure probability is at most $3^{-k}\exp(o(L))$.
For all other nonidentity characters the bound is
$5^{-k}\exp(o(L))$. Indeed use respectively $r=3,5$ and the
test $|1+z+\cdots+z^{r-1}|^2/r^2$ of mean $1/r+O(L^{-4})$
under the prime law, since all the indicated positive powers
below $r$ are nontrivial. There is no even torsion in the dual.
Outside $o(k)$ positions a failing sample has
$|1-z|\le1/\sqrt{\log k}$. The test there is $1-o(1)$.
Independence and a union over these exceptional positions give
the bounds.

By the real quadratic case of Davenport--Heilbronn
\cite{DH}, the number of order-three characters over the whole
block is $O(X)$, since torsion has frequency zero. For all
other characters there are $X^{1+a+o(1)}$ or fewer choices.
On $k\ge\kappa L$ use $5^{-k}\le3^{-k}(3/5)^{\kappa L}$.
Averaging $3^{-k}$ over the binomial distribution gives
$(2/3)^m\exp(o(L))$. Thus the total failure probability is at most
\[
 X^{1-c\log(3/2)+o(1)}
      +X^{1+\kappa\log(9/5)-c\log(3/2)+o(1)}=o(1).
\]
To check the strict inequality at $c_B$, put $r=\kappa/c_B$.
Then $1/8<r<1/2$ since $r/I(r)$ is increasing there and
$(1/8)/I(1/8)<1/(2\log3)$. The convex function
$I(r)+r\log(9/5)$ is below $\log(3/2)$ at both endpoints.

\paragraph{The ternary moment.}
Call a tuple dissociated if no nonzero relation holds with
coefficients in $\{0,\pm1,\pm2\}$. At rank $r$ each further
character has at most $2\cdot5^r$ choices, since squaring is
injective on the dual. In \eqref{pois-eq:dterm} the new bound is
$3^{-r}+L^{-4}$, by expanding into ternary digits. For fixed
digits off the independent subtuple, at most one choice on it
can give the identity. Use moment order
$l=\lfloor(\log k)/100\rfloor$. The logarithm of the analogue
of \eqref{pois-eq:secondhigh} is at most
\[
 -l(k\log3-\log Q')+
 O(l^2+l\log T_*+k3^{2l}L^{-4}).
\]
The supremum costs $\exp(O(k\log\log k))$ as before.
This proves \eqref{pois-eq:high} with $m$ there replaced by $l$,
$\beta=1/2$, and failure probability $\exp(-\Omega(k\log k))$.
Consequently these estimates too hold simultaneously across
all the fields.

For $|z|=1$ one has $|\psi(z)|\le\exp(-c'|1-z|^2)$ for an
absolute $c'>0$. Separation leaves at most one term larger
than $\exp(-a_k)$, with $a_k$ as in Section~\ref{pois-sec:generate}
and $\beta=1/2$. The proof of \eqref{pois-eq:positive2} applies to
all remaining terms with $5^l$ forbidden choices. In
\eqref{pois-eq:subL2} integrate on $H$ itself. Inclusion-exclusion
now costs at most $2^{5^l}$ and integration in a coefficient
$\pm2$ still gives Haar probability, since doubling is onto
$H$. Thus \eqref{pois-eq:sharp} follows with the same error.

Use the original bump $W$ in \eqref{pois-eq:eval}, replacing
$2^{-k}$ by $3^{-k}$ and $V/g$ by $V'$. The transform formula
follows by averaging over the ternary vector. At $f=1,b=0$
it gives a positive mass at every center, proving (iii).
At the identity center the mass includes the zero vector.
A character on $\Lambda$ killing the rows also kills this
vector. Repeat \eqref{pois-eq:smallphase} using the bound on $\psi$,
now with \emph{no} ambiguity of signs. Removal of the character
of $H$ and repeated squaring force all the errors to vanish
as before. This proves integral generation. The frequency-zero
part of separation gives generation of $2G^+$ by the projected
$y_j$, so projection and intersection give (i) and (ii).
The probability of any repeated underlying prime is $O(m^2\log
Y/Y)=o(1)$ for the common sample. Conditioning on distinctness
proves the assertions for $P$.

\paragraph{Lower bound for simultaneous coverage.}
Use only prime discriminants $D\equiv1\bmod4$ in the block.
After a further deletion of $O(X^\theta)$ such primes we may
assume, for every distinct pair $D,D'$, that the four patterns
of splitting have probabilities $1/4+O(L^{-4})$ at a random
prime in the pool. Indeed the extra character is the primitive
quadratic character of conductor $DD'$. The quadratic large
estimate of Lemma~\ref{paper-lem:amplify} applies at scale $X^2$
with exception exponent smaller than $\theta/2$, increasing $A$
if needed. Split the conductor range into two dyadic blocks.
In each, $Y$ differs from the corresponding power of the
logarithm by a bounded factor depending only on $A$, which
leaves the exponents in the amplification unchanged. Each
product determines its pair, so discarding both endpoints of
every exceptional pair costs $O(X^\theta)$ fields. This deletion
is permitted also when proving the lower bound under (H).

For $c<c_B$ choose $0<t<1/2$ with $ct<\kappa$ and $cI(t)<1$,
by continuity. The event $k=\lfloor tm\rfloor$ has probability
$(1+o(1))2^{-m}\binom m{\lfloor tm\rfloor}=X^{-cI(t)+o(1)}$.
For two retained primes the joint probability is $1+o(1)$
times the product, uniformly, since the relative errors per
position are $O(L^{-4})$. There remain $\gg X/L$ fields by
the prime number theorem in progressions. The second moment
therefore gives at least one such field with probability
$1-o(1)$. In it $3^k<V'/(2w)$, making (iii) impossible by
volume. Conditioning on distinct primes again costs $o(1)$.
\end{proof}

In particular the integers $u(4P+u)$ in one fixed interval
give a simultaneous test. Group the entries by the fundamental
discriminant of their square class, retaining the integral
condition in \eqref{pois-eq:commonpell}. For prime discriminants
the fraction with gcd one differs from the class-number-one
fraction by $O(X^{\theta-1}\log X)$ with probability $1-o(1)$.
The estimate is for a single common choice of $P$. It gives
no lower bound on that fraction. The threshold above concerns
coverage, not a lower bound on the number of primes needed by
every possible test of class number one.

\section{The unit period and the class-number question}\label{pois-sec:period}

There is a useful formulation in which the test does not
begin by reducing generators modulo an unknown unit.
Take any sequence of good fields of odd class number and
$k\to\infty$ with $k\le C L$. Put
\[
             a_D=\frac{2^{k-1}}{h}.
\]
On the whole real line mark the points
\[
      \frac{2^k}{V}\,t(\alpha),\qquad
      \alpha\in\OO_K/\{\pm1\},\qquad |\N\alpha|=M .
\]
All generators are counted, including unit multiples.
The process is invariant under reflection and has period
$2a_D$. Its behavior on a bounded interval changes with $h$.

\begin{thm}[Three limits]\label{pois-thm:period}
In the sense of joint counts on fixed bounded intervals with
boundary of zero limiting intensity, the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $a_D\to\infty$, the process is asymptotically a
unit-rate Poisson process on the positive line together with
its reflection.
\item If $a_D\to a\in(0,\infty)$, the limit is a unit-rate
Poisson process on $(0,a)$, reflected about zero and then
repeated with period $2a$.
\item If $a_D\to0$, with probability $1-o(1)$ the entire
process is empty.
\end{enumerate}
\end{thm}
\begin{proof}
There are no points at the endpoints of a half-period.
Indeed $t=0$ would give $\alpha=\pm\bar\alpha$, hence
$(\alpha)=\overline{(\alpha)}$, impossible for squarefree
$M>1$ supported on split primes. Also $2t=0\bmod R$ would
make $\alpha/\bar\alpha$ equal up to sign to a unit. This
follows by comparing their absolute values in the chosen real
embedding. It gives the same contradiction. Thus each pair
contributes exactly one point in $(0,a_D)$, with its other
points obtained by reflection and translation. A subinterval
of length $b$ there has symmetric target of mass $2^{1-k}b$.
Theorem~\ref{pois-thm:targets} gives (i) and the Poisson law on a
half-period for (ii). For (ii) one can first rescale the
half-period to $(0,a)$, take the joint law on the finite
partition cut out by the desired intervals after folding, and
then undo this rescaling. Any endpoints moved by $o(1)$ have
expected intervening count $o(1)$ by the first moment.
Part (iii) follows from Theorem~\ref{pois-thm:single} with
$\lambda_{\rm pr}=a_D$.
\end{proof}

For example, for fixed $x>0$ the probability that
\eqref{pois-eq:Pell} without any restriction on fundamental
representatives has a solution with $|t|<xV/2^k$ equals
\begin{equation}\label{pois-eq:minlaw}
             1-\exp\big(-\min(x,a_D)\big)+o(1).
\end{equation}
It is the same for all class numbers as long as $a_D\ge x$,
up to the error. Near the origin the balanced count therefore
has a genuine limitation as a class-number test.

\section{Finite checks}\label{pois-sec:checks}

For the example on page~\pageref{guide-example}, \texttt{check\_common\_square\_norm.py}
finds the same $60$ pairs in $91$ fields by varying $u$ in
\eqref{pois-eq:commonpell} and by testing $4P^2+Dy^2<(5P/2)^2$
for squareness with $y>0$.

The script \texttt{check\_poisson\_split\_norms.py} enumerates
the conjugate pairs over $18$ sample norms using the first $k$
split primes in $(Y,2Y]$. We use $w=\log 2$ and strict inequalities.
These are fixed small samples, with no assumption that a limiting
probability should already be accurate.

For a chosen orientation take $b$ by the Chinese remainder
theorem, with $b^2\equiv D\bmod 4M$, representing
$(M,(b+\sqrt D)/2)$. Assign the ordinary class by the reduction
cycle. At a step from $(a,b)$ write
\[
    q=\left\lfloor\frac{b+\sqrt D}{2a}\right\rfloor,\qquad
    b'=2aq-b,\qquad a'=(D-(b')^2)/(4a).
\]
Multiplying the new ideal by $(b'-\sqrt D)/(2a')$ gives the
old one, as can be checked on the two basis elements. For a
principal ideal continue until $|a|=1$, retaining these multipliers
up to nonzero rational factors. Normalize to get
$(x+y\sqrt D)/2$ and check both $|x^2-Dy^2|=4M$ and
$x\equiv by\bmod 2M$. The unit from the principal cycle gives
the representative with $|t|<R/2$ by comparing the larger
squared absolute embedding with $M\exp R$. Now $|t|<\log 2$
is equivalent to $4\min(x^2,Dy^2)<9M$. All comparisons are
integral. On $138$ smaller norms a separate direct enumeration
in $x,y$ agrees in all $106$ short conjugate pairs, including
the orientations.

For each projected difference lattice of full rank use a column
Hermite basis $H$ and find generators for the corresponding
ideals of signed exponents twice those columns, with negative
exponents replaced by conjugates up to rational scaling.
Dividing each ratio of a generator to the anchor generator
by the prescribed product of these basis lifts gives a unit
up to a rational factor. Its exponent gives the last integral
coordinate. Reversing all signs of the anchor supplies the
additional row needed when retaining just one orientation per
pair. Hermite indices are cross-checked by Smith factors.
The table gives the number $Z_w$ of short pairs, the index
$I$ for the projected differences $(v-v_*)/2$ in $\Z^k$
and the least $j>0$ with $(0,jR)$ in the lifted difference
span. Zero indicates deficient rank, and a dash indicates
that no lift check was made.
\begin{center}\small
\begin{tabular}{rrrrrrrrr}
\toprule
$D$&$Y$&$k$&$h$&$g$&$Z_{\rm pr}$&$Z_w$&$I$&$j$\\\midrule
17&125&6&1&1&32&22&1&1\\
85&125&8&2&2&128&80&1&1\\
85&125&9&2&2&0&0&0&--\\
145&125&8&4&2&64&28&2&1\\
229&125&8&3&1&40&20&3&0\\
229&155&9&3&1&88&43&3&1\\
316&125&8&3&1&40&12&6&0\\
316&135&9&3&1&80&22&3&1\\
401&125&8&5&1&25&9&0&--\\
401&125&9&5&1&52&21&5&1\\
4229&180&9&7&1&37&16&7&1\\
3137&135&11&9&1&119&37&9&1\\
\bottomrule
\end{tabular}
\end{center}
For example at $D=316$ the first displayed norm misses an
index two even after removing the forced parity index.
At $D=229$ the first norm gives the correct projected group
but the lifted difference span has no nonzero vertical element.
These examples distinguish the two assertions.

For $D=60029,120413$ the same script also uses \emph{every}
$k$-subset of pools of twelve split primes for $k=4,5,6$,
giving $4422$ products across the two fields. At $D=60029$,
$h=13$, $Y=155$, $k=6$ the counts of norms with respectively
$0,1,2,3,4$ short pairs are $480,341,83,18,2$. The small pools
give visibly different frequencies for unrestricted principal
pairs. The finite calculations also give their joint histograms.

\paragraph{What remains to be counted.}
For odd $h$, Theorem~\ref{pois-thm:presentation} uses $O_B(\log X)$
columns. Replacing $V$ by $\sqrt X\log^2 X$ when choosing $k$
preserves \eqref{pois-eq:marginK} and $k=O_B(\log X)$.
For a uniform prime discriminant in the block, followed by the
draw for $M$, the probability of $m(M,w)=2^{k-1}$ therefore
equals the class-number-one proportion up to $o(1)$. The prime
number theorem in progressions makes exceptions, including
undersized pools, negligible. A positive lower bound remains
open. Enumeration can cost exponentially many tests in $k$.

\clearpage
\parthead{IV. Regulators in a two-prime family}
\part{Regulators in a two-prime family}\label{part-reg}
We turn to the size of the period. The relation lattice of
Part~I has a vertical direction even if very few primes are
used. Two prescribed principal primes allow a determinant
argument at the two finite places. The results of this part
are independent of the sampling estimates in Parts~II and~III.

\section{The result and its scope}\label{reg-sec:main}

For a real quadratic order $\mathcal A$ let $R(\mathcal A)$ denote
the logarithm of its generator greater than one for the units
modulo signs. For a positive fundamental discriminant $D$ write
$R_D$ for the regulator of the maximal order and $h_D$ for the
ordinary class number. In this normalization
\begin{equation}\label{reg-eq:formula}
  2 h_D R_D=\sqrt D\, L(1,\chi_D),\qquad \chi_D=(D/\cdot).
\end{equation}
Logarithms are natural, with $\log_j$ denoting $j$ iterations
when $j\ge2$. Implied constants can depend on $p,q$ and on $\eta$.

\begin{thm}[Two principal primes and small class numbers]\label{reg-thm:translated}
There is a fixed prime $p\ne5$ such that for every $0<\alpha<1$
and arbitrarily large $Z$, at least $(\log Z)^\alpha$ distinct
positive fundamental discriminants $D\le Z$ satisfy all of the
following conditions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Both $p$ and $5$ split into principal prime ideals.
Every other prime up to $c_\alpha\log_2 Z$ is inert.
\item We have $R_D\gg(\log D)^3$ and
\begin{equation}\label{reg-eq:translatedbound}
  h_D\ll_\alpha
   \frac{\sqrt D}{(\log D)^2\log_2 D\,\log_3 D}.
\end{equation}
\end{enumerate}
Here $c_\alpha>0$. Under the Riemann hypothesis for primitive
quadratic Dirichlet $L$-functions, the same selection satisfies
\begin{equation}\label{reg-eq:translatedH}
  h_D\ll_\alpha\frac{\sqrt D}{(\log D)^3\log_3 D}.
\end{equation}
\end{thm}

All ideals of norm at most $c_\alpha\log_2 Z$ in these fields are
principal. This follows by prime ideal factorization, since a
prime ideal over an inert prime is generated by that rational prime.
The range is far below the Minkowski bound.
The small-prime construction refines \cite{Two}. Its new analytic
ingredient is an average over the translation and the exponent,
carried out after the local conditions have been imposed.
Bernardini \cite[Theorem 1]{Ber} gets the right-hand side of
\eqref{reg-eq:translatedbound} without the factor $\log_3 D$ in the
denominator for at least $Z^{1/2-\eps}$ fields up to $Z$.
Our count is much sparser. We prove Theorem~\ref{reg-thm:translated}
in Section~\ref{reg-sec:translations}.

\subsection{Regulators beyond the cubic logarithm}

Fix distinct primes $p,q$ and $m\in\{1,2\}$. For $n\ge1$ put
\begin{equation}\label{reg-eq:family}
 b=pq,\qquad a=b^m,\qquad T_n=a+1+q b^n,\qquad
 \Delta_n=T_n^2-4a,\qquad \theta_n=\frac{T_n+\sqrt{\Delta_n}}{2}.
\end{equation}
We suppress finitely many small indices throughout. Then $\Delta_n$
lies strictly between $(T_n-1)^2$ and $T_n^2$. Write $K_n=\Q(\theta_n)$,
let $D_n$ be its fundamental discriminant and set
\[
 \mathcal A_n=\Z[\theta_n],\qquad
 f_n=[\OO_{K_n}:\mathcal A_n],\qquad
 \Delta_n=f_n^2 D_n .
\]
An overorder $\mathcal B$ means
$\mathcal A_n\subseteq\mathcal B\subseteq\OO_{K_n}$, with either
equality allowed. The index $r=[\mathcal B:\mathcal A_n]$ divides $f_n$.

\begin{thm}[Simultaneous estimate for overorders]\label{reg-thm:reg}
Fix $0<\eta<1/2$. For every sufficiently large integer $N$ and every
real $1\le K\le N^{1/5}$, the number of $n\in[N,2N)$ for which
\begin{equation}\label{reg-eq:bad}
 \text{some overorder }\mathcal B\text{ has }\quad
 [\mathcal B:\mathcal A_n]\le T_n^{1/2-\eta},
 \qquad R(\mathcal B)\le K N^3
\end{equation}
is
\[
 \ll_{p,q,\eta} K^5.
\]
In particular the single exceptional set works for all the indicated
indices of overorders.
\end{thm}

\begin{cor}[Logarithmic exponent]\label{reg-cor:field}
Fix $0<\eps<1/5$. For all except $O_\eps(N^{1-5\eps})$
indices in $[N,2N)$,
\[
 R(\mathcal B)\gg_{p,q,\eta,\eps}
 (\log\operatorname{disc}\mathcal B)^{16/5-\eps}
\]
for all overorders of the specified index. This applies
unconditionally to $\mathcal A_n$ and, on the same good indices,
to the field $K_n$ if $f_n\le T_n^{1/2-\eta}$.
\end{cor}
\begin{proof}
Take $K=N^{1/5-\eps}$. For these orders
$\operatorname{disc}\mathcal B=\Delta_n/r^2$ and its logarithm
is comparable to $N$.
\end{proof}

For at least a fixed positive fraction of the indices one can also
take $K=cN^{1/5}$ with a sufficiently small constant
$c>0$. These are estimates in the index $n$. They give no density
among all discriminants. The field hypothesis is substantive.
The regulator of a suborder can exceed the regulator of the field by
the index of the unit groups. We do not bound this index by a constant.

For the field itself Theorem~\ref{reg-thm:weak} below proves
\[
 \#\{N\le n<2N:\log D_n\ge N/U_0,\ R_{D_n}\le K N^3\}
 \ll U_0^{20}K^{11/2}\sqrt N\,(\log(2N))^2
\]
for $U_0,K\ge1$ and $U_0^{40}K^{11}\le N$. Thus the field
regulator exceeds $N^{61/20}$ apart from $O(N^{39/40}\log^2(2N))$
indices and those with $\log D_n<N^{99/100}$. No lower bound on
the proportion avoiding this latter alternative is assumed in
Theorem~\ref{reg-thm:translated}. Theorem~\ref{reg-thm:field} and
Corollary~\ref{reg-cor:weaker} describe the additional benefits of
a lower bound on $\log D_n$.

\paragraph{The conductor under a fixed-field hypothesis.}
For $m=1$ take $F=\Q(\sqrt{pq})$, and for $m=2$ take $F=\Q$.
In Section~\ref{reg-sec:field} we factor $\Delta_n$ over this
fixed field. A three-point $abc$ inequality with exponent $5/4$
over $F$ gives $f_n\ll T_n^{2/5}$. By
Corollary~\ref{reg-cor:abcfields}, for each fixed $0<\rho<1$
and all large $Z$, at least $(1-\rho)\log Z/(2\log b)$ distinct
fields in the family have $D\le Z$ and
\[
 R_D\gg_\rho(\log D)^{16/5},\qquad
 h_D\ll_\rho\frac{\sqrt D}{(\log D)^{11/5}\log_2 D}.
\]
For $m=1$ the primes over $p$ and $q$ are principal.
For $m=2$ we assert principality of their squares.
The bound on $h_D$ here uses no zero hypothesis.

\paragraph{Comparison.}
Yamamoto \cite[Theorems 3.1 and 3.2]{Yam} constructed real quadratic
fields with principal primes over two fixed primes and obtained a
cubic logarithm. Reiter \cite{Reiter} gave effective criteria.
Bernardini \cite{Ber} discusses the obstruction to a fourth power
and bounds class numbers in a much denser family. Diao \cite{Diao}
treats almost all radicands by a determinant with two layers of
Taylor coefficients. The related preprint \cite{Fixed}
uses finite places in fixed-norm families with the trace varying
over an interval. Its exceptional set could contain our entire
sequence. We use an exponential trace for which the large parameter
is small at \emph{both} places carrying the independent principal
ideals. Our main counting step on a rational curve has no restriction
on the heights of the coefficients of that curve.

\paragraph{The two parts of the argument.}
The two known elements first reduce a putative short unit to an
element with primitive ideal supported over $p,q$, and real coordinate
of size $O(N)$. Over a short interval of exponents the two finite
Taylor estimates force an extra polynomial relation. It remains to
bound the number of indices on each such relation. On the rational
curve parametrized by $Z=\theta_n$, zeros of a norm-one function
must be disjoint from their images under $Z\mapsto a/Z$.
Lemma~\ref{reg-lem:orbit} shows that every nonboundary orbit of
zeros projects to a polynomial of logarithmic Mahler measure
at least a constant times $N$. Otherwise simultaneous expansion
at the two finite places forces the orbit to be invariant under
the involution. A second moment over both roots and indices in
Lemma~\ref{reg-lem:overlap} controls repeated large valuations.
These two estimates give a count linear in the degree, independent
of the heights of the auxiliary coefficients.

\section{Reduction by two principal ideals}\label{reg-sec:reduction}

Write $\theta=\theta_n$ and $\beta=\theta-1$; conjugation is denoted
by a bar. We have
\begin{equation}\label{reg-eq:norms}
 \N\theta=a,\qquad \N\beta=-q b^n,\qquad
 (\theta-1)(\theta-a)=q b^n\theta.
\end{equation}
At either prime $\ell=p,q$, the roots of
$Z^2-T_n Z+a$ modulo $\ell$ are $0,1$. In particular
$(b,\Delta_n)=1$ and both primes split. Denote by $\mathfrak l$
the prime above $\ell$ at which $\theta$ vanishes. The valuations
of $(\theta)$ at $\mathfrak p,\mathfrak q$ are $(m,m)$, with zero
valuations at their conjugates. The valuations of $(\beta)$ at the
conjugates are $(n,n+1)$, with zero valuations at the first two.
Consequently
\begin{equation}\label{reg-eq:rho}
 \rho=\bar\beta^{\,m}/\theta^n,\qquad
 (\rho)=\mathfrak q^m .
\end{equation}
These ideal statements are in the maximal order. The element $\rho$
also belongs to $\mathcal A_n$. Indeed it belongs to
$\mathcal A_n[1/b]$ by conjugating $\theta$, and
$\OO_{K_n}\cap\mathcal A_n[1/b]=\mathcal A_n$ since $b$ is
prime to $f_n$. In particular for $m=1$ both $\mathfrak p$ and
$\mathfrak q$ are principal. For $m=2$ their squares are principal.

Put $u(x)=\tfrac12\log|x/\bar x|$ in the embedding with $\theta>1$.
We have
\begin{equation}\label{reg-eq:angles}
 \lambda=u(\theta)=n\log b+O(1),\quad
 u(\beta)=\tfrac12 n\log b+O(1),\quad
 u(\rho)=-n\lambda-mu(\beta).
\end{equation}
For an element supported on the primes above $p,q$, write the two
differences of valuations, first prime minus conjugate, as a vector.
Multiplication by a rational number leaves it unchanged.

\begin{lem}[Reduced element]\label{reg-lem:red}
Suppose \eqref{reg-eq:bad} holds. There is an algebraic integer
$\delta$ in $\mathcal B$ with primitive ideal supported above $p,q$.
Here primitive means that no rational prime divides the element
in $\OO_{K_n}$. For integers $i,j$ we have
\begin{equation}\label{reg-eq:reduce}
 \delta\in\Q^\times \epsilon_{\mathcal B}\theta^i\rho^j,\qquad
 |i|\ll N,\qquad |j|\ll KN,\qquad 0\le u(\delta)<\lambda ,
\end{equation}
where $\epsilon_{\mathcal B}>1$ generates the units modulo signs.
Write
\[
 C=|\N\delta|=p^{e_p}q^{e_q},\qquad r\delta=A+B\theta,\quad A,B\in\Z .
\]
Then
\begin{gather}
 e_p=m|i|\ll N,\qquad e_q=m|i+j|\ll KN,\qquad AB\ne0,
 \label{reg-eq:exp}\\
 |A|\ll r\sqrt C\exp(-u(\delta)),\qquad
 |B|\ll r\sqrt C\exp(u(\delta))/T_n
 \label{reg-eq:ab}
\end{gather}
\end{lem}
\begin{proof}
First choose $j$ so that $|R(\mathcal B)+j u(\rho)|\le|u(\rho)|/2$,
then choose $i$ so that the remaining coordinate lies in
$[0,\lambda)$. Equation \eqref{reg-eq:angles} gives both asserted bounds.
Clear negative powers with rational powers of $p,q$ and divide out
the rational content. All denominators and all content are supported
at $p,q$. The resulting integral element lies in $\mathcal B$ by
the same intersection argument as for $\rho$. Its valuation
differences are $(mi,m(i+j))$. Primitivity gives \eqref{reg-eq:exp}
for the exponents. Since $r\mathcal B\subseteq\mathcal A_n$, the
coordinates are integral.

No nontrivial unit can be in $\Q^\times\theta^\Z\rho^\Z$.
The two valuation differences would force both exponents to vanish,
and a rational unit is a sign. This rules out $A=0$ and $B=0$.
Put $v=u(\delta)\ge0$. Subtraction
of the two embeddings gives
\[
 B=\frac{r(\delta-\bar\delta)}{\theta-\bar\theta},\qquad
 A=\frac{r(\theta\bar\delta-\bar\theta\delta)}{\theta-\bar\theta}.
\]
Now $|\delta|=\sqrt C\exp(v)$, $|\bar\delta|=\sqrt C\exp(-v)$,
$\theta\asymp T_n$, $\bar\theta=a/\theta$ and
$\exp(2v)\le\exp(2\lambda)\ll T_n^2$. This proves \eqref{reg-eq:ab}.
\end{proof}

\section{The two finite places}\label{reg-sec:det}

Let $n_0$ be an integer in $[N,2N)$, and suppose
$n_0\le n\le n_0+H$ within this block. Write $X_n=b^n$ and
$Y_n=b^{n-n_0}$. We work first with the rows
\begin{equation}\label{reg-eq:row}
  (A,A X_n,\ldots,A X_n^d,\ B,B X_n,\ldots,B X_n^d).
\end{equation}

\begin{lem}[Local volume]\label{reg-lem:local}
At each $\ell=p,q$ suppose $e_\ell\ge E_\ell\ge0$ for all the rows,
and that when $E_\ell>0$ the reduction of $A/B$ modulo $\ell$
is fixed. If the determinant $M$ of $2(d+1)$ such rows is nonzero,
then
\begin{equation}\label{reg-eq:local}
 \log|M|\ge d(d+1)n_0\log b
 +(d+1)\sum_{\ell=p,q} E_\ell\log\ell
 -\sum_{\ell=p,q}\frac{E_\ell^2\log\ell}{4n_0}.
\end{equation}
\end{lem}
\begin{proof}
Use the valuation $v_\ell(\ell)=1$. For $E_\ell>0$,
$A^2+T_n AB+a B^2=\pm r^2 C$ is zero modulo $\ell^{E_\ell}$.
If $B$ were zero modulo $\ell$, so would be $A$, contradicting
primitivity since $\ell\nmid r$. The polynomial
\[
 Z^2+(a+1+qX)Z+a
\]
has two simple roots $0,-1$ modulo $(\ell,X)$. The prescribed
one lifts to $F_\ell(X)\in\Z_\ell[[X]]$ by solving recursively
with unit derivative. Its value at $b^n$ converges. The other
factor at $A/B$ is a unit, whence
\[
 A/B=F_\ell(X_n)+\ell^{E_\ell}u_n,\qquad u_n\in\Z_\ell .
\]
Divide each row by its $\ell$-adic unit $B$. Its columns are
convergent $\Z_\ell$-linear combinations of evaluation columns
$X_n^i,\ell^{E_\ell}u_n X_n^i$ for $i\ge0$. In a nonzero term
of the multilinear expansion there are no repeated columns.
With $s$ columns of the second kind and $h=2(d+1)$, the valuation
is at least
\begin{align*}
 &\frac{n_0}{2}\big((h-s)(h-s-1)+s(s-1)\big)+s E_\ell\\
 &\qquad=d(d+1)n_0+(d+1)E_\ell-\frac{E_\ell^2}{4n_0}
       +n_0\left(d+1-s-\frac{E_\ell}{2n_0}\right)^2 .
\end{align*}
One can first truncate all the series and then take the limit.
If $E_\ell=0$, just factor $b^{in_0}$ out of the two columns of
degree $i$. Sum the two bounds with weights $\log\ell$ and use
integrality at the other primes. This is the two-layer minimization
of \cite[\S4.3]{Diao}, here with separate errors at two places.
\end{proof}

\begin{prop}[Auxiliary equations]\label{reg-prop:aux}
Choose one witness for each bad $n$ in \eqref{reg-eq:bad}. All the
chosen indices can be partitioned into $O(K^3)$ sets, each in
an interval $[n_0,n_0+H]$ with $H\ll N/d$, where
$d=\lceil C_0 K^2\rceil$ and $C_0$ is a fixed sufficiently large
constant. On each set, outside at most $d$ indices, there are
fixed coprime polynomials $P,Q\in\Q[Y]$, of degrees at most $d$,
such that
\begin{equation}\label{reg-eq:curve}
     (A:B)=(P(Y_n):Q(Y_n)).
\end{equation}
An empty set of remaining indices is allowed.
\end{prop}
\begin{proof}
Divide $[N,2N)$ into intervals of length at most
$\tau N/d$ with integer left endpoint $n_0$. Here $\tau>0$
will be small and fixed. The number of intervals is $O(d)$ as
$d\ll N^{2/5}$. Within each interval partition the three numbers
\[
 e_p\log p,\quad e_q\log q,\quad u(\delta)
\]
in bins of width $\tau N$. By Lemma~\ref{reg-lem:red} the numbers of
bins are respectively $O(1),O(K),O(1)$. Take $E_\ell$ to be the
least exponent attained in each nonempty set and, when positive,
separate the two possible reductions at $\ell$. This costs at most
four extra sets. The previous minima are still lower bounds.

Write $\Lambda=\sum E_\ell\log\ell$. Let $A_*,B_*$ be the maxima
of the respective absolute coordinates on one set. By
\eqref{reg-eq:bad} and \eqref{reg-eq:ab}, with an implied constant
independent of $C_0,\tau$,
\[
 \log(A_*B_*)\le \Lambda-2\eta n_0\log b+
                      O(\tau N+1).
\]
Indeed the two real coordinates differ by at most $\tau N$,
$\log C\in[\Lambda,\Lambda+2\tau N]$, and
$\log r\le(1/2-\eta)((n_0+H)\log b+O(1))$.
The determinant expansion gives
\[
 \log |M|\le d(d+1)(n_0+H)\log b+
     (d+1)\log(A_*B_*)+O(d\log(2d))
\]
if $M\ne0$. In \eqref{reg-eq:local} the last sum is $O(K^2 N)$
by \eqref{reg-eq:exp}. Subtracting the upper bound from the lower
one gives at least
\[
 (d+1)\{2\eta N\log b-O(\tau N)-O(\log(2d))\}-O(K^2N).
\]
Choose $\tau$ small in terms of $p,q,\eta$, then $C_0$ sufficiently
large. This expression is positive for all large $N$. Thus all
maximal determinants vanish.

The matrix has a nonzero rational column relation, also if there
are fewer than $2(d+1)$ rows. Replacing $X_n$ by $b^{n_0}Y_n$
gives $A Q_1(Y_n)-B P_1(Y_n)=0$. Removing a common polynomial
factor loses at most $d$ indices because the $Y_n$ are distinct.
This proves the assertion, including the case of a zero block
polynomial by $AB\ne0$.
\end{proof}

\section{Counting on the auxiliary curves}\label{reg-sec:curves}

This section uses only the rational parameter $Z$ and its
involution $Z\mapsto a/Z$. Set
\[
 c=q b^{n_0},\quad
 \pi(Z)=\frac{(Z-1)(Z-a)}{cZ},\qquad
 T(Y)=a+1+cY,\qquad \Delta(Y)=T(Y)^2-4a .
\]
Thus $\pi(\theta_n)=Y_n$, and the two points above $Y$ satisfy
$Z^2-T(Y) Z+a=0$. An $S$-unit has zero valuation away from primes
above $S=\{p,q\}$.

\begin{prop}[Count independent of the coefficients]\label{reg-prop:count}
Let $1\le d\ll N^{2/5}$, $H\ll N/d$, $n_0+H<2N$.
For any rational function
$U(Z)=P(\pi(Z))+ZQ(\pi(Z))\ne0$ with $\deg P,\deg Q\le d$,
write $V(Z)=U(Z)/U(a/Z)$. Assume $V$ has a zero or pole
outside $0,\infty,1,a$. Then
\begin{equation}\label{reg-eq:count}
 \#\{0\le j\le H:V(\theta_{n_0+j})\text{ is defined and is an }
                    S\text{-unit}\}\ll d.
\end{equation}
Here $N\le n_0<2N$, $j$ is integral and the constant is independent
of all the coefficients of $P,Q$.
\end{prop}

\subsection{The roots that remain after cancellation}

Let $z_1,\ldots,z_s$ be the distinct zeros of $V$ outside the
four excluded points, of multiplicities $m_i>0$. The identity
$V(Z)V(a/Z)=1$ pairs them with the poles $a/z_i$ and excludes
zeros at the two fixed points. Set
\[
 \lambda_i=\pi(z_i),\qquad e=\sum_i m_i,\qquad
 F(Y)=L\prod_i(Y-\lambda_i)^{m_i}\in\Z[Y]
\]
with $L>0$ and $F$ primitive. The $\lambda_i$ are nonzero and
pairwise distinct since each nonbranch fiber is one inverse pair.
Galois invariance gives the rational polynomial up to scaling.
Moreover $\Delta(\lambda_i)\ne0$. Multiplying $U$ by $Z^d$
makes a polynomial of degree at most $2d+1$. The poles of $U$
lie at zero and infinity, so $1\le e\le 2d+1$.

For an algebraic number $\xi$ let $h(\xi)$ denote the absolute
logarithmic Weil height. Put
\[
 h_F=\log L+\sum_i m_i\log\max(1,|\lambda_i|)
      =\sum_i m_i h(\lambda_i).
\]
Use any one complex realization of the roots in the first sum.
The identity is the Mahler measure formula, obtained by factoring
the primitive polynomial into primitive irreducibles and using
the product formula. All roots have positive multiplicities, even
when some occur repeatedly.

\begin{lem}[Largest valuations]\label{reg-lem:max}
Let $\mathcal J$ be any subset of the indices in \eqref{reg-eq:count}
with $F(b^j)\ne0$. For each $\ell\notin S$ fix an embedding
of a splitting field into $\overline{\Q}_\ell$ and use
$v_\ell(\ell)=1$. Write $v^+=\max(0,v)$. Then
\begin{equation}\label{reg-eq:max}
 \sum_{\ell\notin S}\log\ell
 \sum_i m_i\max_{j\in\mathcal J}v_\ell^+(b^j-\lambda_i)
 \ll e(N+h_F).
\end{equation}
The maximum over an empty set is zero.
\end{lem}
\begin{proof}
Fix such a prime and index $j$ and suppress the subscript $\ell$.
Write $z=\theta_{n_0+j}$ and $z'=a/z$. Both are units. For an
integral $\lambda_i$ both points above it are units too, and
\[
 v(b^j-\lambda_i)=v(z-z_i)+v(z'-z_i)
\]
by evaluating the monic quadratic with roots $z,z'$ at $z_i$.
The number $cz_i$ is a unit here. A nonintegral $\lambda_i$ has
one point of positive valuation and one of negative valuation.
In that case $v(z-z_i)=v(z'-z_i)$ and $v^+(b^j-\lambda_i)=0$.

Write $x_i=v(z-z_i)$, $y_i=v(z'-z_i)$ for integral $\lambda_i$.
The condition that $V(z)$ be a unit implies
\begin{equation}\label{reg-eq:balance}
 \sum_{\lambda_i\ {\rm integral}}m_i(x_i-y_i)=0.
\end{equation}
Indeed the divisor of $V$ is a sum of inverse pairs. The factor
$(Z-z_i)/(Z-a/z_i)$ has valuation $x_i-y_i$ at $z$ for integral
$\lambda_i$. For a nonintegral $\lambda_i$ use the normalized
factor $(Z-z_i)/(a/Z-z_i)$, of valuation zero. The latter
normalization works for all $i$, contributes only a further zero
or pole at $0,\infty$, and has product one with its inverse
translate. The part at $1,a$ is a power of $(Z-1)/(a/Z-1)$,
also a unit at $z$ by \eqref{reg-eq:norms}. The remaining factor is
$C_0 Z^k$ with $C_0^2 a^k=1$ and so has valuation zero. This
proves \eqref{reg-eq:balance}.

Put $w_i=v^+(b^j-\lambda_i)$. For each integral $\lambda_i$,
\begin{equation}\label{reg-eq:pointwise}
 m_i w_i\le
 m_i v^+(\Delta(\lambda_i))+
    \sum_{k\ne i}m_i m_k v^+(\lambda_i-\lambda_k).
\end{equation}
It suffices to prove this when $w_i>0$. If $w_k\ge w_i$ for
some $k\ne i$, the corresponding difference already has valuation
at least $w_i$. Otherwise each $w_k$ for $k\ne i$ is at most
$v^+(\lambda_i-\lambda_k)$. If $w_i\le v(\Delta(\lambda_i))$
there is nothing to prove. If $w_i>v(\Delta(\lambda_i))$, the
integrality of the coefficients of $\Delta(Y)$ at this place gives
\[
  2v(z-z')=v(\Delta(b^j))=v(\Delta(\lambda_i)).
\]
Since $\min(x_i,y_i)\le v(z-z')$, use
$w_i=2\min(x_i,y_i)+|x_i-y_i|$ and
$m_i|x_i-y_i|\le\sum_{k\ne i}m_k w_k$ by \eqref{reg-eq:balance}.
This proves \eqref{reg-eq:pointwise}, which also holds trivially for
nonintegral $\lambda_i$.

The right side is independent of $j$. After summing over $i$
it is invariant under the permutations of roots induced by Galois.
We can therefore average it over all embeddings above each $\ell$.
For any nonzero algebraic number the sum of these averaged positive
valuations times $\log\ell$ is bounded by its height, by the product
formula applied to its inverse. Finally
\[
 h(\Delta(\lambda_i))\le 2h(\lambda_i)+O(N),\qquad
 h(\lambda_i-\lambda_k)\le h(\lambda_i)+h(\lambda_k)+\log 2.
\]
After weighting, the two sums are $O(eN+h_F)$ and
$O(eh_F+e^2)$ respectively. This proves \eqref{reg-eq:max}.
\end{proof}

\subsection{All valuations and the archimedean lower bound}

For $F(b^j)\ne0$ put
\[
 W(j)=\log|F(b^j)|-\sum_{\ell=p,q}v_\ell(F(b^j))\log\ell .
\]
This is the logarithm of its part away from $S$.

\begin{lem}[Local sum over the exponents]\label{reg-lem:sum}
For $\mathcal J$ as in Lemma~\ref{reg-lem:max} and any real interval
$I$ of length $M\ge1$ we have
\begin{equation}\label{reg-eq:sum}
 \sum_{j\in\mathcal J\cap I}W(j)\ll e(N+h_F+M^2).
\end{equation}
\end{lem}
\begin{proof}
By the $\ell$-adic Gauss norm identity for the primitive polynomial,
\[
 v_\ell(L)+\sum_i m_i\min(0,v_\ell(\lambda_i))=0 .
\]
Thus $v_\ell(F(b^j))=\sum_i m_i v_\ell^+(b^j-\lambda_i)$ at
$\ell\notin S$. For each such $\ell$ and each root choose a maximizing
index $j_*$ within $\mathcal J\cap I$ if that set is nonempty.
For every other index, its positive valuation is at most
$v_\ell(b^{|j-j_*|}-1)$ by subtraction and the fact that $b$
is a unit. Each difference occurs at most twice. Summing over
the primes for this bound costs at most
\[
 2\sum_{1\le t\le M}\log(b^t-1)\ll M^2
\]
per root with multiplicity. The maximizing terms are bounded by
Lemma~\ref{reg-lem:max}. The choice of $j_*$ is allowed to vary with
both the prime and the root.
\end{proof}

\begin{lem}[Lower bounds]\label{reg-lem:lower}
Outside $O(e)$ indices among $0\le j\le H$, there is a single
real $u$ independent of $j$ such that
\begin{align}
 W(j)&\ge h_F-eH\log b-O(e),\label{reg-eq:heightlower}\\
 W(j)&\ge \tfrac12 e\log b\,|j-u|-O(e).\label{reg-eq:distlower}
\end{align}
\end{lem}
\begin{proof}
Discard all integers $j$ for which $b^j$ is within a factor two
of some $|\lambda_i|$, and all $j$ equal to $v_\ell(\lambda_i)$
for one of $\ell=p,q$ under fixed local embeddings. This loses
$O(e)$ indices and removes all zero values. At infinity, writing
$t=j\log b$ and $c_i=\log|\lambda_i|$, we obtain
\[
 \log |F(b^j)|\ge\log L+\sum_i m_i\max(t,c_i)-e\log 2 .
\]
At $\ell=p,q$ the valuation is exactly
$v_\ell(L)+\sum_i m_i\min(j,v_\ell(\lambda_i))$. This is at
most $ej$ by the Gauss norm identity, and also at most either
$v_\ell(L)+ej$ or $v_\ell(F(0))$. Using the first estimate gives
\eqref{reg-eq:heightlower}. The latter two, summed over the two primes,
give respectively
\[
 W(j)\ge\sum_i m_i(c_i-t)_+-e\log 2,\qquad
 W(j)\ge\sum_i m_i(t-c_i)_+-e\log 2,
\]
using $\log|F(0)|=\log L+\sum_i m_i c_i$ in the second.
Average them and take $u=\sum_i m_i c_i/(e\log b)$.
\end{proof}

\subsection{A height obstruction to choosing just one sheet}

The following observation strengthens the count on the rational
curve. A Galois-stable choice of points, with at most one point
over each base value, cannot have base polynomial of small height.
Large coefficients of the trace at the real place and its
divisibility at the two finite places are both important.

\begin{lem}[Height of a projected orbit]\label{reg-lem:orbit}
Let $r_1,r_2$ be nonzero integers of absolute value at most
$N^{C_*}$, with $|r_1|\ne |r_2|$. Suppose that at both $p,q$
one has $v_\ell(r_1)=0$ and $1\le v_\ell(r_2)\le C_*$.
Here $C_*$ is fixed. Put $a_*=r_1r_2$, $c=q b^{n_0}$,
$N\le n_0\le 2N$, and
\[
    B_*(Z)=(Z-r_1)(Z-r_2),\qquad
    \lambda(z)=B_*(z)/(cz).
\]
Let $\mathcal Z$ be a nonempty Galois orbit of nonzero algebraic
numbers, with $e_0=|\mathcal Z|\le N^{9/20}$,
containing no $r_1,r_2$ and no pair $z,a_*/z$,
including a fixed point of this involution. Then
\[
                     h_0:=\sum_{z\in\mathcal Z}h(\lambda(z))\gg N
\]
with constants depending at most on $p,q,C_*$.
\end{lem}
\begin{proof}
It suffices to rule out a sequence with $h_0=o(N)$. In this
proof all bounds denoted by $o(N)$ are uniform in the indices
of products or coefficients. In particular
$e_0^2\log(2N)=o(N)$. Put
\[
     P(Z)=\prod_{z\in\mathcal Z}(Z-z),\qquad
     L_0\prod_{z\in\mathcal Z}(Y-\lambda(z))\in\Z[Y]
\]
with the latter polynomial primitive and $L_0>0$.
The base values are distinct, and the sums of either the
positive or the negative parts of their complex logarithmic
absolute values are at most $h_0$. Also $\log L_0\le h_0$.
At a finite prime $\ell$ fix an embedding into
$\overline{\Q}_\ell$. The Gauss norm identity gives
$\sum_z v_\ell^-(\lambda(z))=v_\ell(L_0)$, where
$v^-(x)=\max(0,-v(x))$. Similarly the sum of the positive
valuations, weighted by $\log\ell$ and summed over all primes,
is at most $h_0$ by the constant coefficient.
The equation
\[
       z+a_*/z=r_1+r_2+c\lambda(z)
\]
shows $v_\ell(z),v_\ell(a_*/z)\ge-v_\ell^-(\lambda(z))$.
Consequently $L_0P$ has integral coefficients and
$|\log|\prod z||\le h_0+e_0\log|a_*|=o(N)$.

At infinity one root over each base value has size comparable
to $c|\lambda(z)|$ and the other to $|a_*|/(c|\lambda(z)|)$,
since every $c|\lambda(z)|\ge c\exp(-h_0)$.
If $k_0$ of the chosen roots are large, the logarithm of the
absolute product is $(2k_0-e_0)\log c+o(N)$. It follows that
$e_0=2k_0$. The elementary symmetric functions, using the bounds
on the products of the base values and their reciprocals, satisfy
\begin{equation}\label{reg-eq:smallends}
       |[Z^i]P|\le \exp(o(N))\,c^{\min(i,e_0-i)}
                      \qquad(0\le i\le e_0).
\end{equation}

At $\ell=p,q$ every $z$ lies close to exactly one $r_j$, since
$c\lambda(z)$ has valuation at least $v_\ell(c)-v_\ell(L_0)$,
and $r_1-r_2$ is a unit. More precisely the valuation of
$z-r_j$ at the nearer root is
$v_\ell(c)+v_\ell(\lambda(z))+v_\ell(z)$ by the equation.
If $u_\ell$ roots are near $r_1$ then
\[
 v_\ell\left(\prod z-r_1^{u_\ell}r_2^{e_0-u_\ell}\right)
                      \ge v_\ell(c)-v_\ell(L_0).
\]
Multiplication by $L_0$ gives an integer of absolute value
$\exp(o(N))$ or smaller. Hence it vanishes. The two counts
$u_p,u_q$ agree, say with value $u_0$, by $|r_1|\ne|r_2|$.

To see $u_0=k_0$, consider $\prod_z(z-r_1)$. Its logarithmic
absolute value is $k_0\log c+o(N)$ at infinity. At $p,q$ the
two sums of valuations times $\log\ell$ total
$u_0\log c+o(N)$ by the preceding local formula. Away from
$p,q$ the absolute contribution is $O(h_0+e_0\log|a_*|)$.
Indeed negative valuations of either $z-r_j$ are bounded by
$v_\ell^-(\lambda(z))$, and the product of the two differences
is $c z\lambda(z)$. The product formula gives the assertion.

We prove by induction that there are rational numbers $d_j$ with
\begin{equation}\label{reg-eq:recpoly}
                 P(Z)=\sum_{j=0}^{k_0}d_j(cZ)^j B_*(Z)^{k_0-j}.
\end{equation}
Here is a denominator check for this step. Having removed the terms
with $j<h$, divide the remainder by $(cZ)^h$, calling the result
$P_h$. Start with $P_0=P$. Inductively $P_h$ is a polynomial
of degree at most $2g$, $g=k_0-h$, with denominator dividing
$L_0 b^{hE_0}$, where $E_0=\lceil 3(C_*+1)e_0\rceil$.
Set $d_h=[Z^{2g}]P_h$. Both $d_h$ and the constant term of $P_h$
are bounded in absolute value by $\exp(o(N))$. Indeed they come
from the coefficients of degrees $e_0-h,h$ of $P$ divided by
$c^h$, as in \eqref{reg-eq:smallends}, and from terms with $j<h$,
each costing at most $|d_j|c^{j-h}\exp(O_{C_*}(e_0\log(2N)))$.
The sum of these latter multipliers of $\max_{j<h}|d_j|$ is
$o(1)$ uniformly, giving the bound by induction.

For $g>0$ and $\ell=p,q$ all Taylor coefficients of $P$ at
$r_1$ or $r_2$ in degrees $i<k_0$ have valuation at least
$(k_0-i)v_\ell(c)-v_\ell(L_0)$. This follows by expanding the
product using the $k_0$ roots near that center, since the
negative valuations of all the base values cost at most
$v_\ell(L_0)$ in total. The terms already removed from $P$
have Taylor coefficients in degree $i$ of valuation at least
$(k_0-i)v_\ell(c)-v_\ell(L_0)-hE_0$, since a term with $j<k_0-i$
vanishes to higher order. After division by $(cZ)^h$ all the
Taylor coefficients of $P_h$ of degrees below $g$ at both
centers have valuation at least
\[
                    v_\ell(c)-v_\ell(L_0)-(h+1)E_0 .
\]
Indeed expanding $Z^{-h}$ at $r_j$ through degree $g-1$
loses at most $(h+g)C_*$ in valuation there.

The same lower bound thus holds for all coefficients of
$P_h-d_h B_*^g$. The polynomial has degree below $2g$ and
vanishes to order $g$ at both centers modulo the indicated
prime power. The two monic powers of the linear factors are
comaximal there. This proves the coefficient bound by division
by their monic product. In particular, the constant coefficient
is zero over $\Q$: it has size $\exp(o(N))$ and denominator
dividing $L_0 b^{hE_0}=\exp(o(N))$, whereas already its
$p$-adic valuation is $\gg N$ if it is nonzero.
Dividing this difference by $cZ$ gives the asserted degree
and denominator for $P_{h+1}$. At other primes $c$ is a unit.
The final constant $P_{k_0}$ completes \eqref{reg-eq:recpoly}.

Now $P(Z)/Z^{k_0}$ is a polynomial in $B_*(Z)/Z$, which is
invariant under $Z\mapsto a_*/Z$. Thus every root of $P$
occurs with its inverse partner, a contradiction.
\end{proof}

\subsection{Overlaps of the local conditions}

In the situation of Proposition~\ref{reg-prop:count}, apply
Lemma~\ref{reg-lem:orbit} to each orbit of the zeros $z_i$ with
$r_1=1$, $r_2=a$. Multiplicities are constant on each orbit.
Since $e\le 2d+1\ll N^{2/5}$ we obtain
\begin{equation}\label{reg-eq:hlarge}
             h_F\gg N\max_i m_i .
\end{equation}

\begin{lem}[Overlaps]\label{reg-lem:overlap}
Suppose the admissible indices form a subset $\mathcal J$
of $[0,H]$ with $F(b^j)\ne0$. Put $t=|\mathcal J|$. Then
\begin{equation}\label{reg-eq:overlap}
             \sum_{j\in\mathcal J}W(j)
                    \ll e h_F+t\sqrt{e h_F H}.
\end{equation}
\end{lem}
\begin{proof}
Fix $\ell\notin S$ and write $v=v_\ell$. At one index $j$ set
$w_i=v^+(b^j-\lambda_i)$ and put
\[
       A_i=v^+(\Delta(\lambda_i))
          +\sum_{k\ne i}\frac{m_k}{m_i}
                                 v^+(\lambda_i-\lambda_k).
\]
The $A_i$ are independent of the index. The useful truncation is
\begin{equation}\label{reg-eq:truncmass}
       \sum_i m_i w_i\le4\sum_i m_i\min(w_i,2A_i).
\end{equation}
Indeed, if there is any $i$ with $w_i>2A_i$, take such an
$i$ with the largest $w_i$. The total weight $m_k w_k$ of
the other roots with $w_k\le w_i$ is at most $m_i A_i$ by the
ultrametric inequality. As $w_i>v^+(\Delta(\lambda_i))$,
the calculation with the two sheets in \eqref{reg-eq:balance} gives
\[
  m_i w_i\le m_i v^+(\Delta(\lambda_i))+\sum_{k\ne i}m_k w_k
       \le m_i A_i+\sum_{k:\ w_k>w_i}m_k w_k .
\]
Thus the weight of $i$ is at most twice the weight strictly
above it, which is retained in full by the choice of $i$.
The other roots at or below it cost at most half its weight.
This proves \eqref{reg-eq:truncmass}, including in the presence
of unequal multiplicities.

For $x>0$ let $d_x$ be the order of $b$ modulo
$\ell^{\lceil x\rceil}$. For a root with $2A_i\ge x$ the set of
$j\in\mathcal J$ with $w_i\ge x$ is empty or the intersection
of $\mathcal J$ with a residue class modulo $d_x$. Indeed two
powers of $b$ are within this valuation distance exactly when
their exponents agree modulo $d_x$. For each class $a_0$ let
$M_{a_0}(x)$ be the sum of the $m_i$ assigned to this nonempty
class, and let $t_{a_0}(x)$ count its indices in $\mathcal J$.
The truncated sum over $j$ equals the integral of
$\sum_{a_0}M_{a_0}(x)t_{a_0}(x)$ with respect to $dx$.
We use the combined measure $\sum_{\ell\notin S}(\log\ell)\,dx$,
also summing over residue classes. Write $\int$ for this
combined integral in the next two formulas.

The diagonal and off-diagonal terms give
\begin{equation}\label{reg-eq:rootsecond}
 \begin{aligned}
 \int M_{a_0}^2
 &\le\sum_{\ell\notin S}\log\ell
     \left(2\sum_i m_i^2 A_i+
        \sum_{i\ne k}m_i m_k v_\ell^+(\lambda_i-\lambda_k)\right)
 \ll e h_F .
 \end{aligned}
\end{equation}
For two different roots assigned to the same nonempty class
the difference has valuation at least $x$. For the final bound
average over embeddings as in Lemma~\ref{reg-lem:max}. The terms
from branch values cost
$O(N\sum_i m_i^2+\sum_i m_i^2 h(\lambda_i))=O(e h_F)$
by \eqref{reg-eq:hlarge}, and the other terms cost
$O(e h_F+e^2)$. On the index side we have
\[
       \int (t_{a_0}-1)_+^2\le
       \int t_{a_0}(t_{a_0}-1)
       \le\sum_{j\ne j'\in\mathcal J}
                 \log(b^{|j-j'|}-1)\ll H t^2 .
\]
Each ordered pair contributes at most the positive valuations
of its difference of powers outside $S$, with the powers of
$b$ removed. Now $\int M_{a_0}\le\int M_{a_0}^2$ by
integrality. Use Cauchy--Schwarz on
$M_{a_0}(t_{a_0}-1)_+$, then \eqref{reg-eq:truncmass}
and the Gauss norm formula in Lemma~\ref{reg-lem:sum}.
This gives \eqref{reg-eq:overlap}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{reg-prop:count}]
First restrict to intervals of length at most $\tau N/d$
for a sufficiently small fixed $\tau>0$. This costs only a
bounded number of pieces when $H\ll N/d$. At a new integral
left endpoint replace $n_0$ by that endpoint in the original
$n$ coordinate and rescale $Y$ accordingly. This preserves
the degrees and the nonboundary roots in the $Z$ coordinate.
We consider indices in $[N,2N)$ throughout.
In each piece \eqref{reg-eq:hlarge} and \eqref{reg-eq:heightlower}
give $W(j)\ge h_F/2$ after removing $O(e)$ indices, since
$e\le 2d+1$. By Lemma~\ref{reg-lem:overlap}, the count $t$ of all
remaining admissible indices satisfies
\[
            t h_F/2\ll e h_F+t\sqrt{\tau N h_F}.
\]
The second term is absorbed by taking $\tau$ small enough,
again by \eqref{reg-eq:hlarge}. Hence $t\ll e\ll d$.
\end{proof}

\section{The four excluded points and the regulator}\label{reg-sec:finish}

\begin{proof}[Proof of Theorem~\ref{reg-thm:reg}]
On each nonempty set of Proposition~\ref{reg-prop:aux} after removal
of its exceptional indices use the displayed $U$ of
Proposition~\ref{reg-prop:count}. It is not identically zero,
since $Z$ is quadratic over $\Q(\pi(Z))$ and $P,Q$ are not both
zero. By \eqref{reg-eq:curve},
\[
 V(\theta_n)=\frac{A+B\theta_n}{A+B\bar\theta_n}
             =\delta/\bar\delta .
\]
In particular it is an $S$-unit. It remains to exclude the possibility
that $V$ has divisor supported on $0,\infty,1,a$.

For such a divisor the identity $V(Z)V(a/Z)=1$ implies
\[
 V(Z)=C_0 Z^k\left(\frac{Z-1}{a/Z-1}\right)^l,\qquad
 k,l\in\Z,\qquad C_0^2a^k=1.
\]
Indeed the displayed factors account first for the multiplicities
at $1,a$ and then for those at $0,\infty$. Squaring and evaluating
gives
\[
 (\delta/\bar\delta)^2
   =(\theta_n/\bar\theta_n)^k(\beta/\bar\beta)^{2l}.
\]
By \eqref{reg-eq:rho}, $\rho/\bar\rho$ belongs to the group generated
by $\theta_n/\bar\theta_n$ and $\beta/\bar\beta$. Insert
\eqref{reg-eq:reduce}. It follows that
$(\epsilon_{\mathcal B}/\bar\epsilon_{\mathcal B})^2$ belongs to
the same group. A unit in this group must be the identity because
the valuations of its two generators at $\mathfrak p,\mathfrak q$
form the two independent columns $(m,m)$ and $(-n,-n-1)$.
But the indicated square has absolute value $\epsilon_{\mathcal B}^4>1$.
The four-point case is therefore impossible.

By Proposition~\ref{reg-prop:count} each set has
$O(d)$ remaining indices. The further $O(d)$ removed
ones per set fit in the same bound. There are $O(K^3)$ sets and
$d\ll K^2$, which proves Theorem~\ref{reg-thm:reg}.
\end{proof}

\section{An estimate allowing much larger conductors}\label{reg-sec:large}

We give a second argument that uses the ramified primes of the
field directly. We use $S$ for the set $\{p,q\}$ as before, and
use $U_0$ for a real size parameter.

\begin{thm}[A discriminant cutoff]\label{reg-thm:weak}
For $U_0,K\ge1$ with $U_0^{40}K^{11}\le N$, the number of
$N\le n<2N$ with
\begin{equation}\label{reg-eq:weak}
          \log D_n\ge N/U_0,\qquad R_{D_n}\le K N^3
\end{equation}
is
\[
       \ll_{p,q} U_0^{20}K^{11/2}\sqrt N\,(\log(2N))^2 .
\]
No hypothesis on the zeros of $L$-functions or on radicals is used.
\end{thm}

For instance with $U_0=N^{1/100}$ and $K=N^{1/20}$, outside
$O(N^{39/40}(\log(2N))^2)$ indices the following alternative holds:
\[
 \log D_n<N^{99/100}\qquad\text{or}\qquad R_{D_n}>N^{61/20}.
\]
In this statement the first alternative cannot currently be discarded.
For any fixed $c>0$ and $\log D_n\ge cN$, the conclusion for almost
all indices becomes $R_{D_n}\gg(\log D_n)^{3+1/11-\eps}$.
The exponent in Corollary~\ref{reg-cor:field} is stronger when its
conductor restriction holds.

\subsection{An auxiliary polynomial vanishing at the branch points}

Apply the reduction of Lemma~\ref{reg-lem:red} with $r=f_n$,
$\mathcal B=\OO_{K_n}$. Its construction and bounds for $i,j$ use
only the bound on the regulator. We do not use the former restriction
on $r$. Write $Z=\theta_n$ and $W=\delta/\bar\delta$. At infinity
take the embedding used for $u$, and at $p,q$ take the place where
$Z$ vanishes. Then
\[
 |\log|W||\ll N,\qquad
 |v_p(W)|\ll N,\qquad |v_q(W)|\ll KN.
\]
The conjugate places have the opposite signs. Both $Z,W$ are
$S$-units. If $\ell\notin S$, every extension of the valuation
satisfies
\begin{equation}\label{reg-eq:contact}
  v_\ell(Z^2-a)\ge\tfrac12 v_\ell(D_n),\qquad
  v_\ell(W-1)\ge\tfrac12 v_\ell(D_n).
\end{equation}
In fact $Z^2-a=Z(Z-\bar Z)$,
$W-1=(\delta-\bar\delta)/\bar\delta$, and the difference between
an algebraic integer and its conjugate belongs to $\sqrt{D_n}\Z$.

\begin{lem}[Polynomial in two coordinates]\label{reg-lem:bigdet}
There are integers $J\asymp U_0^2$, $I\asymp J^2 K^2$, with
$I\ge J$, such that the indices in \eqref{reg-eq:weak} can be
partitioned into $O(I J^3 K)$ sets. Each set lies in a real
interval of length $O(N/I)$ and admits a nonzero polynomial
$G\in\Q[Z,W]$ of degrees less than $I,J$, respectively, satisfying
$G(\theta_n,\delta/\bar\delta)=0$ throughout the set.
\end{lem}

\begin{proof}
Let $r_0=\lceil C_1 U_0\rceil$, $J=\lceil C_2 r_0^2\rceil$ and
$I=\lceil C_3 J^2K^2\rceil$ with large fixed constants to be
chosen. Partition the exponent $n$ in intervals of length $N/I$.
Within each such interval partition $\log|W|,v_p(W),v_q(W)$ for
the three chosen places in bins of width $N/J$. The numbers of bins
are $O(J),O(J),O(JK)$, respectively. Any choice between the two
embeddings at infinity can be replaced by the specified one before
forming the bins.

Use the following linearly independent integral polynomials, with
distinct leading monomials $Z^{2h+u}W^l$:
\begin{equation}\label{reg-eq:basis}
 Z^u(Z^2-a)^h(W-1)^l,\qquad
 u=0,1,\quad 0\le 2h+u<I,\quad 0\le l<J,\quad h+l\ge r_0 .
\end{equation}
Take $I\ge 2r_0$ and $J\ge r_0$. Exactly $R_0=r_0(r_0+1)$
columns of the full triangular basis are omitted. Write
$M=I J-R_0\ge I J/2$. Form the evaluation matrix on the chosen
set, including both conjugate rows for every index. Suppose that
some $M$ rows give a nonzero determinant. Work in a
compositum of the quadratic fields, with the normalized product
formula. At places away from $S$ and infinity, \eqref{reg-eq:contact}
bounds the sum of the logarithms of the absolute values with local
weights by
\begin{equation}\label{reg-eq:gain}
                  -M r_0 N/(2U_0).
\end{equation}
Repeated indices here cause no problem. Every entry in the row
has the indicated divisibility.

For the three remaining places it is convenient to center the
exponents. Subtract from the local logarithm of the determinant
the sum over its rows of
\[
       i_* \log|Z|_v+l_*\log|W|_v,\qquad
       i_*=(I-1)/2,\qquad l_*=(J-1)/2 .
\]
The total subtracted over the places is zero. Half-integral
exponents are used only in real logarithms. By multilinearity we
need only bound minors for $M$ distinct monomials chosen from
$Z^iW^l$, $0\le i<I$, $0\le l<J$. At the finite places the
coefficients are integral. At infinity the sum of the absolute
coefficients for any column is at most $\exp(O(I+J))$ by
\eqref{reg-eq:basis}. Thus passing to monomials costs $O(M(I+J))$
in the logarithm there.

Let $n_*$ be the least index of the set and put $t=n_*\log b$.
At infinity $\log |Z|$ at the large root is $t+O(1+N/I)$,
at its conjugate $-t+O(1+N/I)$. The corresponding values of
$\log|W|$ are $\pm w+O(N/J)$ for a fixed $|w|\ll N$, with
the same choice of signs. The determinant expansion, allowing
either sign independently in each row, gives the following
upper bound for the centered archimedean logarithm:
\[
 \sum_{l=0}^{J-1}\sum_{i=0}^{I-1}
       |(i-i_*)t+(l-l_*)w|+O(MN).
\]
Here we restored missing summands, all nonnegative. The errors
include $\log(M!)$ and the coefficient cost, as $I+J\ll N$.
For any $x\in\R$,
\[
 \sum_{i=0}^{I-1}|(i-i_*)t+x|\le I^2t/4+O(t+x^2/t).
\]
Indeed the sum at $x=0$ is at most $I^2t/4$, and pairing opposite
indices leaves an increase of at most
$2|x|(1+|x|/t)$. Thus the total archimedean bound is
\begin{equation}\label{reg-eq:infbig}
                 JI^2 t/4+O(MN+J^3 N).
\end{equation}

At $\ell\in S$ use valuations in the normalization $v_\ell(\ell)=1$.
Group the selected columns by $l$. In the Laplace expansion for
these groups let $h_l\le I$ rows be assigned to the $l$th group,
of which $k_l$ are in the branch $Z\equiv0\bmod\ell$ and the others
in the branch $Z\equiv1\bmod\ell$. These are the two roots of
$Z^2-(a+1+q b^n)Z+a$ modulo $\ell$.
Within either branch any two values of $Z$ agree modulo
$\ell^{n_*}$ by simple root lifting, including at $\ell=2$ if
applicable. A determinant of distinct nonnegative powers of $Z$
contains the Vandermonde product as an integral polynomial factor.
Consequently the $Z$-part of this group contributes valuation at least
\[
 n_*\left\{\binom{k_l}{2}+\binom{h_l-k_l}{2}\right\}
    =n_*\left\{h_l^2/4-h_l/2+(k_l-h_l/2)^2\right\}.
\]
This bound holds also for a vanishing term. The centering in $Z$
costs $O(MI)$ in total since $0\le v_\ell(Z)\le m$.
For the $W$-part the centered valuation in this group equals
\[
  2(k_l-h_l/2)(l-l_*)w_\ell+O(h_l N),
  \qquad |w_\ell|\ll KN ,
\]
because the two signs correspond precisely to the two branches.
Completing the square in $k_l-h_l/2$ costs $O(J^2K^2 N)$ per
group. Also $\sum_l h_l^2\ge J I^2-2 I R_0$.
It follows that the sum of the two centered finite logarithms
is at most
\begin{equation}\label{reg-eq:finbig}
     -JI^2 t/4+O(MN+I R_0 N+J^3 K^2N).
\end{equation}
All estimates are uniform in the embedding of the compositum.

Combining \eqref{reg-eq:gain}, \eqref{reg-eq:infbig} and \eqref{reg-eq:finbig},
the product formula would give
\[
 0\le MN\left\{-\frac{r_0}{2U_0}
   +O_{p,q}\left(1+\frac{R_0}{J}+\frac{J^2 K^2}{I}\right)\right\}.
\]
The implied constant here is independent of the three large
constants in the definitions, for sufficiently large $N$.
Choose $C_2,C_3$ large enough that the two ratios are at most one,
then $C_1$ sufficiently large. This is impossible. All full minors
therefore vanish. The full row span is stable under Galois by
the inclusion of both conjugates, and hence has a rational
annihilator. Equivalently, take the unique reduced row-echelon
matrix of this row space and use its Galois invariance. Applying
the annihilator to \eqref{reg-eq:basis} gives the claimed nonzero
polynomial.
\end{proof}

\subsection{A version of the curve count after a power substitution}

We will need the count of Section~\ref{reg-sec:curves} when the base
variable is replaced by a power. The covering curve may then have
positive genus.

\begin{lem}[Power substitution]\label{reg-lem:pull}
Let $s_0\ge1$ be integral, $c=q b^{n_0}$ with $N\le n_0<2N$,
and
\[
  T(Y)=a+1+cY^{s_0},\qquad \Delta(Y)=T(Y)^2-4a,\qquad
  Z^2-T(Y)Z+a=0,\qquad Z'=a/Z .
\]
Suppose $P,Q\in\Q[Y]$ are coprime, of degrees at most $d_1$,
and put $V=(P+Z Q)/(P+Z' Q)$. Let $d_2=d_1+s_0+1\ll\sqrt N$.
For $0\le j\le H\ll N/d_2$ take
$Y=b^j$, $n=n_0+s_0 j$, $Z=\theta_n$.
There are $O(\sqrt N\log(2N))$ such indices where
\begin{equation}\label{reg-eq:pullreturn}
 V=\delta/\bar\delta
\end{equation}
for a reduced element of \eqref{reg-eq:reduce} arising from a
nontrivial unit. The constants do not depend on the polynomial
coefficients.
\end{lem}
\begin{proof}
Multiply the pair by a common rational scalar to give integral
coefficients with joint content one. Put
\[
 H_1=P^2+TPQ+aQ^2.
\]
The polynomial $\Delta$ has simple nonzero roots in characteristic
zero, so it is not a square and $H_1\ne0$. Every branch root
of $H_1$ (a root shared with $\Delta$) has multiplicity one.
Indeed $4H_1=(2P+TQ)^2-\Delta Q^2$, and $Q$ cannot vanish
there. Let $F$ be the primitive, positive-leading-coefficient
polynomial retaining all nonzero nonbranch roots of $H_1$ with
their multiplicities.

If $F$ is constant, the divisor of $V$ on the smooth projective
model of the quadratic function field lies entirely over zero
and infinity. There is no contribution at branch points because
the divisor is anti-invariant and the points there are fixed.
Each of the two boundary fibers consists of an inverse pair.
The anti-invariant divisors supported there have rank two, and
\[
                  Z/Z',\qquad (Z-1)/(Z'-1)
\]
have independent divisors supported there. Indeed $Z/Z'$ has
nontrivial order at infinity and order zero over zero, while
$(Z-1)(Z'-1)=-cY^{s_0}$ and $a\ne1$ give nontrivial order
for the other ratio over zero. A positive power of $V$ is
therefore a product of powers of these functions up to a constant,
necessarily a sign by inversion. The contradiction at the end of
Section~\ref{reg-sec:finish}, after raising to a further power if
necessary, excludes \eqref{reg-eq:pullreturn}.

Suppose $F$ is nonconstant and retain the notation $\lambda_i,m_i,e,h_F$
of Section~\ref{reg-sec:curves} for its roots, multiplicities, degree
and logarithmic Mahler measure. Then $1\le e\ll d_2$. We prove
the replacement for \eqref{reg-eq:max}
\begin{equation}\label{reg-eq:maxpull}
 \sum_{\ell\notin S}\log\ell\sum_i m_i
       \max_{j\in\mathcal J}v_\ell^+(b^j-\lambda_i)
    \ll eN+(e+s_0)h_F,
\end{equation}
where $\mathcal J$ is the set of admissible indices after omitting
zeros of $F(b^j)$. Such a zero would make $H_1(b^j)=0$ in any
case. The two factors in $H_1(b^j)$ have equal valuations by
\eqref{reg-eq:pullreturn}.

Fix $\ell\notin S$. The Gauss norm of $H_1$ here is one.
Indeed if its reduction vanished identically with $Q$ nonzero
modulo $\ell$, the monic quadratic $Z^2-TZ+a$ over
$\mathbb F_\ell(Y)$ would have a rational root. It would be
a polynomial dividing the nonzero constant $a$ and hence constant,
inconsistent with nonconstant $T$. If $Q$ reduced to zero then
$P$ would also reduce to zero, excluded by the content condition.
This argument applies also in characteristic two.

Fix an integral root $\lambda_i$ with
$w_i=v_\ell(b^j-\lambda_i)>0$, so that it is a unit.
Write $v=v_\ell$,
\[
 C_i=v(\Delta(\lambda_i)),\qquad
 R_i=\max\big(\{C_i,0\}\cup
              \{v^+(\lambda_i-\lambda_k):k\ne i\}\big).
\]
The branch roots are integral, since $\Delta$ has unit leading
coefficient. The sum of their distances in valuations from
$\lambda_i$ is $C_i$. We claim
\begin{equation}\label{reg-eq:localpull}
 m_i w_i\ll m_i C_i+\sum_{k\ne i}m_i m_k v^+(\lambda_i-\lambda_k).
\end{equation}
For $w_i\le R_i$ this is immediate. Otherwise choose a rational
radius exponent $R_i<u<w_i$. On the closed disk $Y=\lambda_i+X$,
$v(X)\ge u$, both roots of the quadratic are given by convergent
integral analytic functions of Gauss norm at most one. To see this,
start with either root at $\lambda_i$ and use Newton iteration
in the complete algebra of convergent power series on this disk.
The initial error has Gauss valuation at least $u$; the derivative
has Gauss valuation $C_i/2$ and invertible leading constant after
scaling. The inequality $u>C_i$ is precisely the strict Hensel
condition. The two lifts are distinct.

Accordingly $H_1$ on this disk is a product of two analytic
factors $P+ZQ$, $P+Z'Q$ of norms at most one. At the center
exactly one factor vanishes, to order $m_i$. By factorization of
the polynomial over the algebraic closure, the unique term of
least Gauss valuation of $H_1(\lambda_i+X)$ has degree $m_i$.
No other root lies in the disk. The least and greatest indices
attaining the Gauss norm add under multiplication, as follows by
scaling to the unit disk and reducing the series modulo the
maximal ideal. Hence the other analytic factor has its unique
dominant term in degree zero. Its valuation throughout the disk
is its Gauss valuation, at most that of the product. By
primitivity at $\ell$, the latter is at most
\[
   m_i u+\sum_{k\ne i} m_k v^+(\lambda_i-\lambda_k)+C_i.
\]
Indeed the factors at nonintegral roots cancel the leading
coefficient valuation by the Gauss norm identity, and roots at
zero have distance valuation zero. Evaluating at $Y=b^j$,
the equality of the two factor valuations yields
\[
 m_i w_i\le v(H_1(b^j))
   \le 2\left(m_i u+\sum_{k\ne i}m_k v^+(\lambda_i-\lambda_k)+C_i\right).
\]
Let $u$ decrease to $R_i$ to obtain \eqref{reg-eq:localpull}.

Sum as in Lemma~\ref{reg-lem:max}, now using
$h(\Delta(\lambda_i))\le 2s_0 h(\lambda_i)+O(N)$.
This proves \eqref{reg-eq:maxpull}. Lemma~\ref{reg-lem:sum} thus holds
with the right side replaced by
$O(eN+(e+s_0)h_F+eM^2)$. The lower bounds of
Lemma~\ref{reg-lem:lower} are unchanged. If
$h_F\le 4e(H\log b+1)$ then $(e+s_0)h_F\ll eN$.
Otherwise summation over intervals of length $\sqrt N$ costs
\[
 O\big((1+H/\sqrt N)(e+s_0+N/(H+1))\big).
\]
This is $O(\sqrt N)$ when $H\ge\sqrt N$, and shorter ranges
are trivial. The dyadic argument following Lemma~\ref{reg-lem:lower}
in the first case gives the asserted bound.
\end{proof}

\subsection{From several algebraic branches to a rational function}

We use the following archimedean determinant. Its scale is the
logarithmic width of an annulus free of branch values.

\begin{lem}[Laurent interpolation]\label{reg-lem:analytic}
Suppose $L\ge1$ and $f$ is holomorphic on an open neighborhood
of the closed annulus $b^{-L}\le |v|\le b^L$, bounded there by
$\exp(B_*)$, $B_*\ge1$. Consider distinct positive integers
$v_i$ with $1\le v_i\le b^{c_*L}$, and rational
$f(v_i)=a_i/b_i$ with $1\le b_i\le\exp(B_*)$.
There is an absolute sufficiently small $c_*>0$ such that,
for $d\ge C_b(1+B_*/L)$, all rows
\[
 (1,v_i,\ldots,v_i^d,\ f(v_i),v_i f(v_i),\ldots,v_i^d f(v_i))
\]
have rank less than $2(d+1)$.
\end{lem}
\begin{proof}
In the Laurent expansion $f(v)=\sum_{\nu\in\Z}c_\nu v^\nu$
we have $|c_\nu|\le\exp(B_*)b^{-L|\nu|}$. Expand a square
determinant in the last $d+1$ columns. For a nonzero term the
exponents $j+\nu_j$, $0\le j\le d$, are distinct and outside
$[0,d]$. Thus $A=\sum_j|\nu_j|\ge (d+1)^2/4$, by summing the
distances of the nearest $d+1$ integers outside this interval.
The exponent sum of all the positive powers is at most
$d(d+1)+A$. Writing $h=2(d+1)$, the determinant is bounded by
\[
 h!\exp((d+1)B_*) b^{c_* Ld(d+1)}
  \sum_{A\ge (d+1)^2/4} b^{-(1-c_*)LA},
\]
where the sum is over the tuples $(\nu_0,\ldots,\nu_d)$.
Keep half the exponential decay and sum the other half by a
product of convergent geometric series, at most $O_b(1)^h$.
For example $c_*=1/100$ leaves a negative term of size
$\gg_b L(d+1)^2$ in the logarithm. Taking $C_b$ large gives
a bound strictly below $\exp(-hB_*)$, impossible for a nonzero
rational determinant after clearing the row denominators.
\end{proof}

\begin{lem}[An algebraic constraint on a slope]\label{reg-lem:slopes}
Let the indices lie in an interval of length $O(N/I)$ in
$[N,2N)$ with $I,J$ as in Lemma~\ref{reg-lem:bigdet}. For each,
write $x_n=A/B$ as in Lemma~\ref{reg-lem:red}, with $r=f_n$.
Suppose a nonzero $F(X,x)\in\Q[X,x]$ of degrees $O(I),O(J)$
satisfies $F(b^n,x_n)=0$ throughout. Then the number of
these indices is
\begin{equation}\label{reg-eq:slopes}
                    \ll I J^3 \sqrt{KN}(\log(2N))^2.
\end{equation}
\end{lem}
\begin{proof}
We have $\log\max(|A|,|B|)\ll KN$ by \eqref{reg-eq:ab} and
$f_n\le T_n$. Remove the factors depending only on $X$ at a
cost of $O(I)$ indices, remove factors $x$ since $x_n\ne0$,
and take the squarefree part. If only a constant remains we
are done. Keep the name $F$. Its discriminant as a polynomial
in $x$ is nonzero, by characteristic zero and primitivity over
$\Q[X]$. Mark the numbers $\log_b |\xi|$ for every nonzero
complex zero $\xi$ of this discriminant and of each nonzero
coefficient of $F$ as a polynomial in $x$. There are $O(IJ)$
marks by the degree bound for the resultant. Add $N,2N$.

Put $M_0=J^2\sqrt{KN}$. Discard indices within $M_0$ of a mark,
at a cost of $O(IJ M_0)$. Decompose the remaining real intervals
according to dyadic distance $M\le\operatorname{dist}<2M$ from
the marks, with $M\ge M_0$. Within each gap, a given distance
range comprises at most two intervals of length at most $M$.
Split further into intervals of length at most $c_*M/10$
with $c_*$ as in Lemma~\ref{reg-lem:analytic}. There are in total
$O(IJ\log(2N))$ pieces, also after intersecting with the
original interval.

Fix one piece, and let $n_c$ be any index in it. In the annulus
$|\log_b|X|-n_c|<M/2$, the polynomial gives a finite unramified
cover in the $x$ coordinate. Its roots are nonzero and finite
there. Analytic continuation on the universal cover permutes
the roots around the central hole. For a root on a cycle of
length $s_0\ll J$, the substitution $X=b^{n_0}v^{s_0}$
makes that branch single valued. Here first label the branches
along the positive real interval, then group the points according
to branch and residue of $n$ modulo $s_0$, and take $n_0$ to be
the least index in each group. This gives $O(J^2)$ groups per
piece. We obtain a holomorphic function $f(v)$ on a neighborhood
of $|\log_b|v||\le L=M/(4s_0)$ with
\[
                 x_n=f(b^{(n-n_0)/s_0})
\]
in that group. The new arguments are positive integers at most
$b^{c_*L}$, and $L\ge1$.

We give a bound independent of the coefficients of $F$. On this
smaller annulus the logarithm of the absolute value of each
nonzero coefficient, evaluated at $X=b^{n_0}v^{s_0}$, differs
from its value at $X=b^{n_0}$ by $O(IM)$. Indeed, each linear
factor has absolute value comparable to the larger of $|X|$
and the absolute value of its root, since its logarithmic
radius was excluded; roots at zero give the same bound directly.
At any root $x$, two nonzero terms of $F$ have absolute values
within a factor $O(J+1)$ of each other, by choosing the largest
term and one of the remaining terms. Thus $\log|x|$ belongs
to the union of $O(J^2)$ fixed intervals of length $O(IM)$,
centered at the balances of pairs of terms computed at $b^{n_0}$.
By connectedness, $\log|f(v)|$ stays in one component of that union,
and $|\log|f(1)||\ll KN$. We may therefore use
\[
       B_*=C(KN+I J^2 M)
\]
in Lemma~\ref{reg-lem:analytic}, also for the denominators. Take
$d'$ an integer $\asymp J(KN/M+I J^2)$ with a sufficiently
large fixed implied factor. A rational column relation supplies
$x_n=P(v_n)/Q(v_n)$, $v_n=b^{(n-n_0)/s_0}$, with coprime
polynomials of degrees at most $d'$, losing at most $d'$ points
on removing the common factor. As before a zero denominator
polynomial can only give the discarded points.

Substitute this rational function into $F(b^{n_0}v^{s_0},x)$
and clear denominators. Unless the resulting polynomial vanishes
identically it gives $O(IJ+Jd')$ indices. In the identity case,
the rational root theorem over $\Q[v]$ implies
$\deg P,\deg Q\ll I s_0$ by divisibility into the nonzero constant
and leading coefficients. Now $A/B=P(v_n)/Q(v_n)$, so
\eqref{reg-eq:pullreturn} holds and Lemma~\ref{reg-lem:pull} applies.
Indeed the range of $(n-n_0)/s_0$ is $O(N/(I s_0))$,
and $I s_0\ll I J\ll\sqrt N$ by $U_0^{40}K^{11}\le N$.
This costs $O(\sqrt N\log(2N))$ indices per group.

Summing over the groups per piece costs at most
\[
 \ll J^4 KN/M + I J^6+J^2\sqrt N\log(2N)
 \ll J^2\sqrt{KN}\log(2N).
\]
Here $M\ge M_0$ and $I J^4\ll U_0^{12}K^2\ll\sqrt N$.
Summing over the pieces and including the discarded indices gives
\eqref{reg-eq:slopes}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{reg-thm:weak}]
On each set from Lemma~\ref{reg-lem:bigdet} put $x=A/B$.
Substitute $W=(x+Z)/(x+a/Z)$ into $G(Z,W)$.
This is an invertible fractional linear change over $\Q(Z)$,
so clearing denominators gives a nonzero polynomial $G_1(Z,x)$
of degrees $O(I+J),O(J)$. The product
$G_1(Z,x)G_1(a/Z,x)$ is an invariant Laurent polynomial in $Z$,
hence a polynomial in $Z+a/Z$ and $x$. Substituting
$Z+a/Z=a+1+q X$ gives a nonzero $F$ of degrees $O(I),O(J)$.
Its vanishing follows from that of $G$ since $\bar\delta\ne0$.
Lemma~\ref{reg-lem:slopes} and the count of sets now give
\[
  \ll I^2 J^6 K^{3/2}\sqrt N(\log(2N))^2
     \ll U_0^{20}K^{11/2}\sqrt N(\log(2N))^2 .
\]
\end{proof}

\section{Passing to the field}\label{reg-sec:field}

It is useful to isolate exactly what is sufficient for the field
application. Let $\mathcal I(N,\eta)$ be the indices $N\le n<2N$
with $f_n\le T_n^{1/2-\eta}$. The rational polynomial in the following
condition has two distinct nonzero roots.
\begin{equation*}\tag{C}\label{reg-eq:C}
 \log\rad\big((a+1+q b^n)^2-4a\big)
      \ge (3/2+2\eta)n\log b
       \quad\text{for all sufficiently large }n .
\end{equation*}
Here $\rad(k)$ is the product of the distinct prime divisors.
Since $\rad(f_n^2D_n)\le f_nD_n=\Delta_n/f_n$, condition
\eqref{reg-eq:C} implies $\mathcal I(N,\eta)=[N,2N)\cap\Z$ for
large $N$. A lower bound $|\mathcal I(N,\eta)|\gg N$ on a
subsequence would already suffice for the existence results below.

\subsection{A fixed-field \texorpdfstring{$abc$}{abc} input}

For a fixed number field $F$ of degree $d$ write $h$ for the
absolute logarithmic Weil height. For $x\in F\setminus\{0,1\}$ put
\[
 N_F(x)=\frac1d
 \sum_{\substack{\mathfrak l\ {\rm finite}\\
   \ord_{\mathfrak l}x\ne0\ {\rm or}\ \ord_{\mathfrak l}(1-x)\ne0}}
       \log\N\mathfrak l .
\]
For an integer $r\ge0$ consider the hypothesis
\begin{equation*}\tag{$A_F(r)$}\label{reg-eq:abc}
 h(x)\le \frac{r+2}{r+1}N_F(x)+O_{F,r}(1)
 \qquad(x\in F\setminus\{0,1\}).
\end{equation*}
This is the fixed-field case of the inequality stated by
Liu \cite[Theorem 1.1, p.~16]{LiuABC}. We use $r$ for Liu's
parameter $n$ to distinguish it from the trace index.
The term $\log|\disc F|/d$ and the additive constant are fixed.
For $r=3$ the coefficient is $5/4$. Over $\Q$ this is the
integer $abc$ bound of \cite[Corollary 1.4, p.~17]{LiuABC},
as seen by taking $x=A/C$ for coprime positive $A+B=C$
and permuting the three terms for other signs.
We use these statements conditionally throughout. Our argument
does not verify the proof in that preprint.

\begin{prop}[Two factors over one fixed field]\label{reg-prop:height}
Fix $p,q,m$ as in \eqref{reg-eq:family}. Set $F=\Q(\sqrt a)$, so that
$F=\Q(\sqrt b)$ for $m=1$ and $F=\Q$ for $m=2$.
Let $u=qb^n$, let $\sigma\in\{1,-1\}$, and let $s$ be a positive
integer with $s^2\ne a$ and $s\le n^{1/3}$. Suppose that
\[
 T=\frac{u+\sigma(s^2+a)}s\in\Z,\qquad
 \Delta=T^2-4a=f^2D
\]
with $D$ a positive fundamental discriminant.
Under \eqref{reg-eq:abc}, uniformly in $s,\sigma$ as $n\to\infty$,
\begin{align}
 \log\rad(\Delta)&\ge
 \frac{2(r+1)}{r+2}n\log b-O_{p,q,r}(\log(2s)),
 \label{reg-eq:abcrad}\\
 \log f&\le\frac{2}{r+2}\log T+O_{p,q,r}(\log(2s)).
 \label{reg-eq:abccond}
\end{align}
In particular $A_F(3)$ suffices for $f\le T^{1/2-\eta}$ for
fixed $0<\eta<1/10$ and all large $n$.
\end{prop}
\begin{proof}
Write $c_\pm=(s\pm\sqrt a)^2$ and $H_\pm=u+\sigma c_\pm$.
Then
\[
 H_+H_-=s^2\Delta,\qquad H_+-H_-=4\sigma s\sqrt a .
\]
Apply \eqref{reg-eq:abc} at $x_\pm=-\sigma u/c_\pm$.
Both points avoid $0,1$ for large $n$.
Since $h(c_\pm)\ll_{p,q}\log(2s)$ and $h(u)=\log u$,
\[
 h(x_+)+h(x_-)\ge 2n\log b-O_{p,q}(\log(2s)).
\]

Let $S$ consist of the rational primes dividing $2bs(s^2-a)$.
Above $S$, the sum of the two counts is at most
$2\sum_{\ell\in S}\log\ell=O_{p,q}(\log(2s))$. Outside $S$,
$u$ and $c_\pm$ are units locally, since $c_+c_-=(s^2-a)^2$.
Thus a prime ideal contributes exactly when it divides the
corresponding $H_\pm$. It cannot divide both, by the difference
formula. For each $\ell\notin S$ dividing $\Delta$, every
prime above $\ell$ divides the product and $F/\Q$ is unramified
at $\ell$. Consequently the combined contribution is exactly
\[
 \frac1d\sum_{\mathfrak l\mid\ell}\log\N\mathfrak l=\log\ell .
\]
All other primes outside $S$ contribute zero. This gives
$N_F(x_+)+N_F(x_-)\le\log\rad(\Delta)+O_{p,q}(\log(2s))$.
Adding the two height inequalities proves \eqref{reg-eq:abcrad}.
Now use $\rad(\Delta)\le\Delta/f$, $\log\Delta\le2\log T$ and
$\log T=n\log b+O_{p,q}(\log(2s))$ to obtain
\eqref{reg-eq:abccond}. For $r=3$ the exponent is $2/5$
and $\log(2s)=o(\log T)$ uniformly.
\end{proof}

For $s=1$, $\sigma=1$ this is \eqref{reg-eq:family}.
Taking $r=3$ gives $\log\rad(\Delta_n)\ge(8/5)n\log b-O(1)$
and hence \eqref{reg-eq:C} for any $0<\eta<1/20$.
The direct conductor estimate allows the larger range
$\eta<1/10$. If $A_F(r)$ holds for every fixed $r$, then
\begin{equation}\label{reg-eq:asympD}
 f=T^{o(1)},\qquad \log D=(2+o(1))\log T
\end{equation}
uniformly in the proposition. Indeed, first choose $r$ to make
$2/(r+2)$ arbitrarily small, then let $n$ tend to infinity.

\paragraph{An alternative input.}
For either $m$, the truncated height inequality on $\ProjSpace^1_\Q$
with boundary $0,\infty$ and the two roots of $(a+1+qX)^2-4a$
also implies \eqref{reg-eq:C}. The log canonical divisor has degree
two. At $X=b^n$, outside a fixed finite set of primes, the truncated
count is the sum of $\log\ell$ for primes dividing $\Delta_n$.
The exceptional closed set is finite. Taking $\mathcal O(1)$ as
ample bundle and error coefficient $1/4$ gives
$\log\rad(\Delta_n)\ge(7/4)n\log b-O(1)$.
This is an application of the statement of \cite[Theorem A]{Vojta}.
The determinant estimates in Sections~\ref{reg-sec:reduction}--\ref{reg-sec:finish}
use neither height hypothesis.

\begin{lem}[Distinctness]\label{reg-lem:distinct}
For large $N$, if $N\le n<2N$ has $R_{D_n}>N^3$, no other
index in this block defines the same field.
\end{lem}
\begin{proof}
Suppose $\theta_{n'}$ is in this field, with the same choice of
real embedding. Its norm is $a$ and its ideal and conjugate ideal
are coprime. Its valuation differences must be $(\pm m,\pm m)$.
With the orientations of index $n$ this is the vector for
$\theta_n^i\rho^j$ for some $i=\pm1$, $j\in\{0,2,-2\}$.
The ratio, after multiplying by a rational number, is a unit,
since both ideals are supported above $p,q$ and have equal
valuation differences. Its real coordinate is $O(N^2)$ by
\eqref{reg-eq:angles}. Hence it is a sign. A nonzero $j$ would now
give $u(\theta_{n'})$ of absolute size $\asymp N^2$, impossible.
Positivity of the coordinates forces $i=1$, and strict increase
of $u(\theta_n)$ gives $n'=n$.
\end{proof}

\section{Euler factors along the sparse sequence}\label{reg-sec:L}

The treatment of square factors at a small prime $\ell$ will
not require that $f_n=1$. For $\ell$ odd put
\[
 D(X)=(a+1+qX)^2-4a,\qquad
 \psi_\ell(n)=\left(\frac{D(b^n)}{\ell}\right),\qquad
 Z_\ell(n)=\mathbf1_{\ell\mid D(b^n)} .
\]
The letter $D(X)$ denotes a polynomial only in this section.
For odd $\ell$,
\begin{equation}\label{reg-eq:remove}
 |\chi_{D_n}(\ell)-\psi_\ell(n)|\le Z_\ell(n).
\end{equation}
Exclude the fixed finite set of primes dividing $2b(a-1)$ when
considering orders $d_\ell=\ord_\ell b$. We first give an
elementary estimate sufficient for the average over the indices.

\begin{lem}[Orders of $b$]\label{reg-lem:orders}
For every fixed $A>0$ there is $\delta_0>0$ with
\[
 \#\{x<\ell\le2x:\ell\text{ prime},\ \ell\nmid b,\
           d_\ell\le \sqrt x(\log x)^A\}
      \ll_{b,A} x/(\log x)^{1+\delta_0}.
\]
\end{lem}
\begin{proof}
For $d_\ell\le \sqrt x/(\log x)^2$ use the logarithm of
$\prod_{1\le j\le\sqrt x/(\log x)^2}(b^j-1)$ and divide by
$\log x$. The remaining primes have
$\ell-1=uv$ with both factors between
$\sqrt x/(\log x)^{A+4}$ and $\sqrt x(\log x)^{A+4}$.
We bound the number of shifted primes with such a factorization.

Write $\omega(k)$ for the number of distinct prime divisors.
With $z=6/5$,
\begin{equation}\label{reg-eq:omega}
 \sum_{x<\ell\le2x,\ \ell\ {\rm prime}}z^{\omega(\ell-1)}
     \ll \frac{x}{\log x}(\log x)^{z-1}.
\end{equation}
To verify this, in the divisor expansion with squarefree weights
$(z-1)^{\omega(d)}$ at least half the mass has $d\le\sqrt{2x}$.
Indeed under normalization each prime is selected independently
with probability $(z-1)/z=1/6$, so the expected $\log d$ is
at most $\log(2x)/6$. Use Markov's inequality. Brun--Titchmarsh
on $\ell\equiv1\bmod d$ and Mertens' estimate bound the remaining
sum by a constant times
\[
 \frac{x}{\log x}\prod_{r\le\sqrt{2x},\,r\ {\rm prime}}
                 \left(1+\frac{z-1}{r-1}\right).
\]
This proves \eqref{reg-eq:omega}. Since
$(3/2)\log(6/5)>1/5$, the primes with
$\omega(\ell-1)>(3/2)\log\log x$ meet the claimed bound.

Those with $\gcd(u,v)>(\log x)^3$ are
$O(x/(\log x)^3)$ by summing $2x/k^2$ over the corresponding
square divisors $k^2\mid\ell-1$. Otherwise
$\omega(\gcd(u,v))=o(\log\log x)$ by the factorial lower bound
for a product of distinct primes. Thus at least one of the two
factors, say $w$, has $\omega(w)\le(4/5)\log\log x$ for large $x$.

For $s=4/5$ one has
\[
 \sum_{w\le y}s^{\omega(w)}\ll y(\log y)^{s-1}\qquad(y\ge3).
\]
Indeed weight first by $\log w$, write $w=r^k v$ at each
exact prime power, and use
$\sum_{r^k\le t}k\log r\ll t$ over prime powers. This gives
$\ll y\sum_{v\le y}s^{\omega(v)}/v\ll y(\log y)^s$ by the
Euler product. Separate $w\le\sqrt y$ to remove the logarithm.
On each dyadic interval in the range for $w$, using
$w/\varphi(w)\ll\log\log x$ and the last bound shows that the sum
of $1/\varphi(w)$ over the indicated $w$ is
\[
 \ll (\log\log x)(\log x)^{s-1-(4/5)\log s}.
\]
The exponent is negative. There are $O_A(\log\log x)$ intervals.
Brun--Titchmarsh for $\ell\equiv1\bmod w$ finishes the proof.
\end{proof}

\begin{prop}[A short Euler product]\label{reg-prop:euler}
Put $y=N^{1/5}$. Uniformly for the indices in $[N,2N)$ one has
the mean estimate
\begin{equation}\label{reg-eq:mean}
 \frac1N\sum_{N\le n<2N}
  \left|\sum_{\ell\le y,\ \ell\ {\rm prime}}
                   \frac{\chi_{D_n}(\ell)}{\ell}\right|^2\ll_{p,q} 1 .
\end{equation}
\end{prop}
\begin{proof}
The finitely many excluded primes have bounded total contribution.
For each of the two functions $\psi_\ell$ and $Z_\ell$ it suffices
to prove \eqref{reg-eq:mean} with that function in place of
$\chi_{D_n}(\ell)$, by \eqref{reg-eq:remove} and nonnegativity of
$Z_\ell$. Write $g_\ell$ for one of these choices. In the second
moment the average for a pair of primes $r\le\ell$ differs from
the complete average modulo $[d_r,d_\ell]$ by $O(r\ell/N)$.
The total weighted error is $O(y^2/N)$.

For a fixed residue of $n$ modulo $d_r$, the values of $b^n$
modulo $\ell$ are uniform on a coset of the subgroup of order
$d_\ell/(d_r,d_\ell)$ over a common period. The sum of the
quadratic character of $D(x)$ over any multiplicative coset in
$\mathbb F_\ell^\times$ is $O(\sqrt\ell)$. Indeed, expand its
indicator using multiplicative characters trivial on the subgroup.
Each twisted sum has that bound by Weil's estimate
\cite[Theorem 5.41]{LN}, since the quadratic has two distinct
nonzero roots. More explicitly, with a primitive character of order
$\ell-1$ the polynomial inside it is
$x^jD(x)^{(\ell-1)/2}$ for an appropriate $j$; it has at most
three distinct zeros and is not an $(\ell-1)$st power.
For $Z_\ell$ use the bound of two roots. The complete average
of the product is therefore
\[
 \ll \min\left(1,\frac{\sqrt\ell\,(r-1,\ell-1)}{d_\ell}\right).
\]

Group $\ell$ by $x<\ell\le2x$ with $x$ dyadic. The primes with
$d_\ell\le\sqrt x(\log x)^7$ cost
$O((\log\log x)/(\log x)^{1+\delta_0})$ in this block, by
Lemma~\ref{reg-lem:orders} and Mertens' estimate for $r$.
The pairs with $(r-1,\ell-1)>(\log x)^4$ cost at most
\[
 \sum_{(\log x)^4<k\le2x}
 \left(\sum_{\substack{2\le u\le2x\\u\equiv1\bmod k}}\frac1u\right)
 \left(\sum_{\substack{x<v\le2x\\v\equiv1\bmod k}}\frac1v\right)
 \ll\sum_{k>(\log x)^4}\frac{\log x}{k^2}\ll(\log x)^{-3}.
\]
In the two inner sums $u,v$ may be composite. For the remaining
pairs the complete average is $O((\log x)^{-3})$, costing at most
$O((\log x)^{-3}\log\log x)$ even without using a prime-counting
bound for $\ell$. All three estimates are summable over dyadic $x$.
\end{proof}

\section{Class numbers and the critical-line input}\label{reg-sec:classes}

Let (H-dir) denote the Riemann hypothesis for primitive quadratic
Dirichlet $L$-functions. This is the special case over $\Q$ of
the Hecke zeros statement of the arithmetic tensor curve
\cite{ATCII}. We treat it as a hypothesis. The determinant,
the count on the curves and Proposition~\ref{reg-prop:euler}
are independent of (H-dir).

\begin{thm}[Field and class-number bounds]\label{reg-thm:field}
Suppose $|\mathcal I(N,\eta)|\ge\delta N$ for a fixed $\delta>0$.
For all sufficiently large such $N$, at least $\delta N/2$
distinct fields in this block satisfy, with $D=D_n$,
\begin{align}
 R_D&\gg (\log D)^{16/5},
 \label{reg-eq:fieldreg}\\
 h_D&\ll \frac{\sqrt D}{(\log D)^{11/5}\log_2 D}.
 \label{reg-eq:classun}
\end{align}
Under \textup{(H-dir)} the same selection satisfies
\begin{equation}\label{reg-eq:classH}
 h_D\ll \frac{\sqrt D}{(\log D)^{16/5}} .
\end{equation}
The constants may also depend on $\delta$.
Condition \eqref{reg-eq:C} suffices with $\delta=1$.
\end{thm}
\begin{proof}
Take $K=c_\delta N^{1/5}$ in
Theorem~\ref{reg-thm:reg}. Choose $c_\delta>0$ small so that the
exceptional set has at most $\delta N/4$ indices. By
Proposition~\ref{reg-prop:euler} and Chebyshev's inequality one may
discard at most another $\delta N/4$ indices and have
\begin{equation}\label{reg-eq:smalllog}
 \left|\sum_{\ell\le y}\chi_D(\ell)/\ell\right|\ll_\delta1 ,
 \qquad y=N^{1/5}
\end{equation}
with prime indices. On the remaining part of $\mathcal I(N,\eta)$
we have $\log D\asymp N$ and \eqref{reg-eq:fieldreg}.
Lemma~\ref{reg-lem:distinct} applies.

For the unconditional analytic estimate put
$\sigma=1+1/\log D$. The completed real primitive quadratic
$L$-function is increasing on the real interval $s\ge1$. Indeed
its logarithmic derivative there is the sum of
$\Re(1/(s-\rho))$ over the zeros, by the symmetric Hadamard
product and functional equation. These terms are nonnegative.
The gamma and conductor factors have bounded ratio from $1$
to $\sigma$, so $L(1,\chi_D)\ll L(\sigma,\chi_D)$.
The contribution of primes up to $y$ to $\log L(\sigma,\chi_D)$
is bounded by \eqref{reg-eq:smalllog}, since the cost of replacing
$\ell^{-1}$ by $\ell^{-\sigma}$ is
$O((\sigma-1)\log y)$. The rest is bounded above by
\[
 \log\zeta(\sigma)-\sum_{\ell\le y}1/\ell+O(1)
      \le \log\log D-\log\log y+O(1),
\]
including all prime powers with exponent at least two in $O(1)$.
It follows that $L(1,\chi_D)\ll N/\log N$.
Equations \eqref{reg-eq:formula} and \eqref{reg-eq:fieldreg} yield
\eqref{reg-eq:classun}.

Under (H-dir) use the standard explicit formula bound
$\sum_{k\le t}\Lambda(k)\chi_D(k)\ll\sqrt t\log^2(Dt)$
\cite[Chapters 5 and 10]{IK}. Partial summation with
$1/(t\log t)$ beyond $N^{10}$ gives a bounded tail for
$\log L(1,\chi_D)$, since $\log D\asymp N$. Between $y$ and
$N^{10}$ the unrestricted reciprocal prime sum is $O(1)$.
Thus \eqref{reg-eq:smalllog} gives $L(1,\chi_D)\asymp_\delta 1$,
which proves \eqref{reg-eq:classH}.
\end{proof}

\begin{cor}[A weaker condition on the conductor]\label{reg-cor:weaker}
Suppose that for a given $N$, at least $\delta N$ indices in the
block have $\log D_n\ge cN$, for fixed $c,\delta>0$.
For large such $N$ there are at least $\delta N/2$ distinct
fields in that set with
\[
 R_D\gg_{c,\delta}\frac{(\log D)^{3+1/11}}{(\log_2 D)^{4/11}},
 \qquad
 h_D\ll_{c,\delta}
    \frac{\sqrt D}{(\log D)^{2+1/11}(\log_2 D)^{7/11}} .
\]
Under \textup{(H-dir)} the class-number bound becomes
$\ll_{c,\delta}\sqrt D(\log_2 D)^{4/11}/(\log D)^{3+1/11}$.
\end{cor}
\begin{proof}
Apply Theorem~\ref{reg-thm:weak} with $U_0=\max(1,1/c)$ and
$K=\kappa N^{1/11}(\log(2N))^{-4/11}$ with a sufficiently
small fixed $\kappa>0$. The proof of Theorem~\ref{reg-thm:field}
now applies with this new value of $K$.
\end{proof}

We record two elementary facts for using the analytic argument even
when $\log D$ is small compared with $N$. They also give estimates
for the unshifted family without any conductor restriction.

\begin{lem}[The cubic baseline]\label{reg-lem:cubic}
Suppose two distinct fixed primes $p,q$ split in a real quadratic
field of fundamental discriminant $D$, and the $m$th powers of
primes above them are principal, with $m$ fixed. Then
$R_D\gg_{p,q,m}(\log D)^3$.
\end{lem}
\begin{proof}
Choose generators $\xi_p,\xi_q$ for the stated powers, each
supported at only one of the two primes over the corresponding
rational prime. Put $L=\log D$. For integers $0\le i,j\le c L$
consider the coordinates $u(\xi_p^i\xi_q^j)$ on $\R/R_D\Z$.
If two distinct pairs are within $cL$ modulo $R_D$, divide the
elements, multiply by a unit and clear the negative exponents by
replacing inverse powers with conjugate powers up to rational
scalars. This gives a nonrational integer $\alpha$ of absolute
norm at most $(pq)^{mcL}$ with $|u(\alpha)|\le cL$.
Nonrationality follows from the two valuation differences.
But then
\[
 \sqrt D\le |\alpha-\bar\alpha|
       \le 2\exp\big((1+\tfrac m2\log(pq))cL\big),
\]
impossible for small fixed $c$ and large $D$. Packing the
$\gg L^2$ points proves the claim. This is the principal-ideal
argument of \cite{Yam} in the present normalization.
\end{proof}

\begin{lem}[Distinctness in short blocks]\label{reg-lem:shortblock}
Let $T_n=d_0+d_1 b^n$ be integral at the indices considered, with
$N\le n\le 4N/3$. Suppose $a,b$ are fixed integers greater than
one, $d_1>0$, $|d_0|+d_1+d_1^{-1}\le N^{C_0}$, and $d_0,d_1$
are common to the block. Then the fields of discriminant part
$T_n^2-4a$ are pairwise distinct for large $N$.
\end{lem}
\begin{proof}
Write $\theta_n$ for the larger root of $x^2-T_nx+a$.
For $n<n'$ set $v=b^{n'-n}$. If the fields agree, the integer
$\xi=\theta_{n'}-v\theta_n$ has trace $d_0(1-v)$ and conjugate
$a/\theta_{n'}-va/\theta_n<0$ of size $O_a(v/\theta_n)$.
Thus
\[
 0<|\N\xi|\ll_a (1+|d_0|)v^2/\theta_n
     \ll_a N^{2C_0} b^{-N/3},
\]
a contradiction. This comparison is also used in \cite{Two}.
\end{proof}

\begin{cor}[No lower cutoff on $D_n$]\label{reg-cor:nocut}
For each of the two choices of $m$ and every sufficiently large
$N$, there are $\gg N$ distinct fields $K_n$, $N\le n\le4N/3$,
with
\[
 R_D\gg(\log D)^3,\qquad
 h_D\ll\frac{\sqrt D}{(\log D)^2\log(2N)}.
\]
Under \textup{(H-dir)} these fields have
$h_D\ll\sqrt D/(\log D)^3$.
\end{cor}
\begin{proof}
Use Lemma~\ref{reg-lem:shortblock} and discard $D_n<N^{1/2}$ at a
cost of $O(\sqrt N)$ indices. By Proposition~\ref{reg-prop:euler},
\eqref{reg-eq:smalllog} holds on a positive fraction. Now
$\tfrac12\log N\le\log D_n\ll N$. The proof at
$\sigma=1+1/\log D_n$ in Theorem~\ref{reg-thm:field} still costs
$O(1)$ to change the small prime weights. It gives
$L(1,\chi_D)\ll(\log D)/\log N$. The tail under (H-dir) is likewise
uniform since only an upper bound for $\log D$ is needed.
Apply Lemma~\ref{reg-lem:cubic} and \eqref{reg-eq:formula}.
\end{proof}

\subsection{Counting distinct fields up to a discriminant bound}

\begin{cor}[Field counts under fixed-field $abc$]\label{reg-cor:abcfields}
Fix $p,q,m$ in \eqref{reg-eq:family} and let $F=\Q(\sqrt a)$.
Assume $A_F(3)$. For every fixed $0<\rho<1$ and all sufficiently
large $Z$, at least
\[
              (1-\rho)\frac{\log Z}{2\log b}
\]
distinct fields $K_n$ of fundamental discriminant $D=D_n\le Z$ satisfy
\[
 R_D\gg_\rho(\log D)^{16/5},\qquad
 h_D\ll_\rho\frac{\sqrt D}{(\log D)^{11/5}\log_2 D}.
\]
Under \textup{(H-dir)} the same fields satisfy
$h_D\ll_\rho\sqrt D/(\log D)^{16/5}$.
If $A_F(r)$ holds for every fixed $r$, the total number of
distinct fields in this family up to $Z$ is asymptotic to
$\log Z/(2\log b)$.
\end{cor}
\begin{proof}
By Proposition~\ref{reg-prop:height} with $s=1$ and $r=3$,
\begin{equation}\label{reg-eq:abcwindow}
 (6/5)n\log b-O(1)\le\log D_n\le 2n\log b+O(1).
\end{equation}
In particular $\mathcal I(N,1/20)$ is the whole block for large $N$.
Fix $0<\tau<1$. In the proof of Theorem~\ref{reg-thm:field},
take $K=c_\tau N^{1/5}$ with $c_\tau>0$ so small that
Theorem~\ref{reg-thm:reg} removes at most $\tau N/2$ indices.
Increase the constant in \eqref{reg-eq:smalllog} until
Proposition~\ref{reg-prop:euler} removes at most $\tau N/2$ more.
The rest of that proof gives the stated bounds on at least
$(1-\tau)N$ indices of $[N,2N)$. On this selection $R_{D_n}>n^3$
for large $N$, since $c_\tau N^{16/5}>(2N)^3$ eventually.

The fields selected in different blocks are distinct as well.
If $n<n'$ give the same field, \eqref{reg-eq:abcwindow} implies
$n'\le(5/3)n+O(1)<2n$ for large $n$. Apply
Lemma~\ref{reg-lem:distinct} with block starting at $n$.

Take $\tau=\rho/3$ and an integer $M=\log Z/(2\log b)+O(1)$
such that $n<M$ implies $D_n\le Z$, by the upper bound in
\eqref{reg-eq:abcwindow}. For $j=1,\ldots,J$ take the disjoint
blocks with starting points $N_j=\lfloor M/2^j\rfloor$ and
endpoints $2N_j$ excluded. Fix $J$ with $2^{-J}<\rho/3$.
The blocks contain $(1-2^{-J})M+O(J)$ indices altogether.
The claimed lower bound follows.

Finally \eqref{reg-eq:asympD} gives
$\log D_n=(2+o(1))n\log b$ under the full set of hypotheses.
Hence the number of indices with $D_n\le Z$ is at most
$(1+o(1))\log Z/(2\log b)$. Together with the lower bound
for every fixed $\rho$, this proves the asymptotic.
\end{proof}

\section{Translations and the least other noninert prime}\label{reg-sec:translations}

We now prove Theorem~\ref{reg-thm:translated}. The congruence and
sieve construction is adapted from \cite{Two}. There the base is
a prime. Here the base $b=5p$ is divisible by \emph{both} marked
primes. This will also allow us to apply the regulator
determinants to the very same selection. We retain a large number
of translations for a fourth moment instead of fixing just one
translation after the sieve.

\subsection{A supply of translations}

Let $X$ be a large parameter, $B=\lambda\log X$, and
$W_B=4\prod_{3\le\ell\le B}\ell$, over primes. We use a small
fixed $\lambda>0$.

\begin{lem}[Sifted primes]\label{reg-lem:sift}
There are such a $\lambda$ and arbitrarily large integers $X$
with $W_B\le X^{1/100}$ for which every class $a_0\bmod W_B$
meeting
\[
 a_0\equiv3\bmod4,\qquad a_0\not\equiv0,1\bmod\ell
                    \quad(3\le\ell\le B,\ \ell\text{ prime})
\]
contains $\gg X/(\varphi(W_B)\log^2 X)$ primes $s\in(\sqrt X,X]$
such that $(s-1)/2$ has no prime factor at most $X^{1/12}$.
\end{lem}
\begin{proof}
We give the details for the uniformity in the class.
Use Banks--Freiberg--Maynard \cite[Lemma 4.1 and Theorem 4.2]{BFM}
with distribution exponent $5/12$, logarithmic saving $6$ and
a sufficiently small fixed parameter $\epsilon>0$. In its zero
region take $T=X^{2\epsilon}$, $P=T^{1/\log_2 T}$.
For an admissible constant $c_*$ their lemma gives at most one
primitive character of conductor $r\le T$ with $P^+(r)\le P$
and a zero in
\[
 \Re z>1-c_*/\log P,\qquad
 |\Im z|\le\exp(\log P/\sqrt{\log T}).
\]
Such a zero is real and $\log r\gg\log_2 T$.
Use $c_*/4$ in their distribution theorem. For arbitrarily large
integer $X$ there is no exceptional character for this smaller
constant. Otherwise the exceptional character at $X$ still qualifies
at $X+1$ with the wider constant $c_*$, since $P$ is eventually
increasing and its logarithm changes by a factor $1+o(1)$.
Uniqueness then makes the character eventually constant, contrary
to the conductor lower bound.

On these scales take $\lambda$ so small that
$W_B<\min(X^{1/100},X^\epsilon)$. The squarefree integer $W_B/2$
has largest prime factor at most $B<X^{\epsilon/\log_2 X}$.
Writing $\psi$ for the von Mangoldt sum, with optional progression
arguments, the cited theorem gives
\[
 \sum_{\substack{d<X^{5/12}\\ W_B/2\mid d}}
 \max_{(u,d)=1}\left|\psi(X;d,u)-\frac{\psi(X)}{\varphi(d)}\right|
 \ll \frac{X}{\varphi(W_B)\log^6 X}.
\]
Apply the lower linear sieve \cite[Lemma 14]{Mer} with level
$X^{1/3}$ and sifting limit $X^{1/12}$ to the weights
$\Lambda(2j+1)$ for $2j+1\le X$ in the indicated class.
The main mass is $\psi(X)/\varphi(W_B)$ and the local density at
$\ell$ is zero for $\ell\mid W_B$, $1/(\ell-1)$ otherwise.
The moduli $W_B d$ for squarefree $d\le X^{1/3}$ coprime to $W_B$
are distinct and below $X^{5/12}$, so the displayed bound controls
the sum of the absolute remainders. For noncoprime $d$ both the
count and density vanish. Mertens' theorem gives the dimension-one
product condition with error $O(1/\log w)$ for a lower sifting
endpoint $w\ge2$, by comparison with $\prod_{\ell\ge3}(1-1/(\ell-1))$
over the same interval. The lower sieve function at $4$ is positive,
and the product of the local survival factors is $\gg1/\log X$.
The total surviving weight is thus $\gg X/(\varphi(W_B)\log X)$.
Primes up to $\sqrt X$ and proper prime powers contribute only
$O(\sqrt X\log^2 X)$. Divide by $\log X$ to conclude.
\end{proof}

For any nonzero residue $d$ in odd characteristic define
\[
 F_{d}(s)=(s^2+d-5)^2-4d s^2.
\]
The next assertion fixes the prime once for the whole construction.

\begin{lem}[Choice of the base]\label{reg-lem:base}
There is a fixed prime $p\equiv1\bmod20$ such that, on an
unbounded subsequence of the scales in Lemma~\ref{reg-lem:sift},
a single class $a_0\bmod W_B$ contains a set $\mathcal S_X$ of
$\gg X/(\varphi(W_B)\log^2 X)$ primes as in that lemma with
the following properties. Put $b=5p$. For every $s\in\mathcal S_X$,
\begin{enumerate}[label=\textup{(\roman*)}]
\item $b$ generates $\mathbb F_s^\times$ and $5$ is a nonsquare
modulo $s$.
\item $F_b(s)$ is a nonsquare modulo each odd prime $\ell\le B$
other than $5,p$.
\end{enumerate}
\end{lem}

\begin{proof}
For each odd $\ell\ne5$ there is a unit $d$ with $F_d(-1)$ a
nonsquare. Indeed $F_d(-1)=(d-6)^2-20$ has complete quadratic
character sum $-1$, and its value at zero is $16$.
For all sufficiently large $\ell$, any set of at most $200$
nonzero residues $d$ admits a common $s\notin\{0,1\}$ which is a
square and for which all $F_d(s)$ are nonsquares. To see this,
for a nonempty subset of \emph{distinct} residues put
$G(x)=\prod_d(x^2-d)$. The product of the $F_d(x)$ is
$G(x-\sqrt5)G(x+\sqrt5)$. Each factor has simple roots.
If the product were a square up to scaling, the root set of $G$
would be invariant under translation by $2\sqrt5$, impossible for
$0<\deg G<\ell$. Multiplication of any such product, including
the empty one, by $x$ gives odd degree. Expand
\[
 2^{-k-1}(1+\chi_\ell(s))\prod_d(1-\chi_\ell(F_d(s)))
\]
for $k$ residues, where $\chi_\ell$ here denotes the Legendre
symbol modulo $\ell$. The Weil bound \cite[Theorem 5.41]{LN}
gives $\ell/2^{k+1}+O((4k+1)\sqrt\ell)$ for its sum.
Discard the roots and $0,1$. A fixed threshold $H$ works for
every $k\le200$.

Choose $200$ distinct primes $p_i>H$ congruent to $1\bmod20$
so that $5p_i$ has one of the first prescribed residues at each
odd $\ell\le H$ other than $5$. This is possible by Dirichlet's
theorem. Take $B>\max p_i$ and impose
$s\equiv3\bmod4$, $s\equiv2\bmod5$ and $s\equiv-1$ at the
remaining odd primes through $H$. At each prime $H<\ell\le B$
use the simultaneous choice just proved for the nonzero residues
of $5p_i$ with repetitions removed. The resulting class satisfies
Lemma~\ref{reg-lem:sift}. At $\ell=p_i$ the choice of a square for $s$
gives $(p_i/s)=1$ by reciprocity, while $(5/s)=-1$.
Thus all $5p_i$ are nonsquares modulo $s$.

If none of the $5p_i$ generates $\mathbb F_s^\times$, their indices
are odd and each has a prime factor $r>X^{1/12}$ dividing $s-1$.
There are at most twelve such primes. Thus at least thirteen bases
belong to a single subgroup of order at most $Y=X^{11/12}$.
For a fixed choice $b_1,\ldots,b_{13}$ they are multiplicatively
independent by the private prime $p_i$ in each base. Put
$h=\lfloor Y^{1/13}\rfloor$. Among the $(h+1)^{13}>Y$ products
with exponents $0$ through $h$ two coincide modulo $s$.
Hence $s$ divides a nonzero integer
\[
 \prod_{i=1}^{13}b_i^{\max(e_i,0)}
       -\prod_{i=1}^{13}b_i^{\max(-e_i,0)},
       \qquad 0\ne(e_i)\in[-h,h]^{13}\cap\Z^{13}.
\]
The sum of their logarithmic sizes is $O(Y^{14/13})=O(X^{77/78})$.
This bounds the number of bad primes even after the finite union
over choices. It is negligible compared with
$X^{99/100}/\log^2 X$. Pigeonholing the surviving primes among
the $200$ choices and passing to a subsequence proves the lemma.
\end{proof}

\subsection{The fields and their forced local signs}

Keep $p,b$ from Lemma~\ref{reg-lem:base}. Let $N$ be an integer with
$X^3\le N$ and put
\[
 L_B=\operatorname{lcm}_{\ell\le B,\ \ell\ \mathrm{prime}}(\ell-1)
          \le X^{1/100}.
\]
For each $s\in\mathcal S_X$ write $5\equiv b^{j_s}\bmod s$.
The integer $j_s$ is odd. Let $\mathcal A_s$ be the integers
$N\le n\le4N/3$ satisfying
\begin{equation}\label{reg-eq:translateprogression}
 n\equiv0\bmod L_B,\qquad n\equiv1-j_s\bmod(s-1).
\end{equation}
Since $(s-1,L_B)=2$, this is a single compatible class modulo
$M_s=L_B(s-1)/2$. We have
\[
 |\mathcal A_s|\gg N/X^{1+1/100}.
\]

For these $s,n$ use the following notation locally in place of
\eqref{reg-eq:family}:
\begin{equation}\label{reg-eq:translatedfamily}
 T_n=\frac{5b^n-b-s^2}{s},\qquad
 T_n^2-4b=f_n^2D_n,\qquad
 \theta=\frac{T_n+\sqrt{T_n^2-4b}}2,\qquad \beta=\theta+s .
\end{equation}
The trace is an odd integer by \eqref{reg-eq:translateprogression}.
It is positive and grows uniformly with $N$. Again $D_n$ denotes
the fundamental discriminant. Since $T_n^2-4b\equiv5\bmod 8$,
the prime $2$ is inert. Modulo each odd prime $\ell\le B$ other
than $5,p$ we have
\[
 s^2(T_n^2-4b)\equiv F_b(s)\pmod\ell.
\]
The right side is a nonzero nonsquare. In particular
$\ell\nmid s f_n$ and $\ell$ is inert after passage to the field.

We have $\N\theta=b$ and $\N\beta=5 b^n$. At $p,5$ the trace is
$-s$ modulo the respective prime, giving two distinct roots
$0,-s$. Orient as in Section~\ref{reg-sec:reduction}. Then $(\theta)$
is the product of the two oriented primes, whereas $\beta$ is
divisible only by their conjugates, with exponents $n,n+1$.
Thus $(\bar\beta/\theta^n)$ is the chosen prime above $5$ and
both primes split principally. For fixed $s$ the fields are
distinct by Lemma~\ref{reg-lem:shortblock}. In particular their
discriminants below $N^{1/2}$ cost $O(\sqrt N)$ indices.

\subsection{Controlling the remaining small primes}

The roughness of $(s-1)/2$ has a second use. It makes the
averages over the exponent in \eqref{reg-eq:translateprogression}
independent of $s$ at the primes in the next range.
Let $y=X^{1/30}$. For primes $B<\ell\le y$ set
\[
  F(s,n)=(s^2+b-5b^n)^2-4bs^2,\qquad
  g_\ell(s,n)=\left(\frac{F(s,n)}\ell\right)
  \quad\text{or}\quad
  g_\ell(s,n)=\mathbf 1_{\ell\mid F(s,n)}.
\]
The same choice is made throughout a sum.

\begin{lem}[A fourth moment after sifting]\label{reg-lem:fourth}
For either choice of $g_\ell$,
\[
 \frac1{|\mathcal S_X|}\sum_{s\in\mathcal S_X}
 \frac1{|\mathcal A_s|}\sum_{n\in\mathcal A_s}
 \left|\sum_{B<\ell\le y}\frac{g_\ell(s,n)}{\ell}\right|^4
                 =o(1).
\]
The limit is uniform for $N\ge X^3$.
\end{lem}
\begin{proof}
Expand the fourth power. For any tuple of four primes let $P$
be the least common multiple of their $\ell-1$. It is at most
$y^4$, and $(M_s,P)=(L_B,P)$ since every prime of $(s-1)/2$
exceeds $y$. The complete average over $n$ in our progression
modulo $P$ is therefore the complete average over $n=L_B j$
modulo $P$. Indeed both are uniform on the subgroup of residues
divisible by $(P,L_B)$. The error in this replacement for the
fourth moment is
\[
 O\big(y^4 X^{1+1/100}N^{-1}(1+\log\log y)^4\big)=o(1)
\]
by periodicity. These complete averages may all be taken over the
same $j$, uniformly modulo the least common multiple of all the
$\ell-1$ in the range. No estimate for that modulus is needed.
The complete fourth power is nonnegative. We can now enlarge
$\mathcal S_X$ to all positive integers $s\le X$ in the class
$a_0\bmod W_B$, at a cost of $O(\log^2 X)$ for the normalized
average.

Fix $j$ and set $n=L_B j$. Modulo any $\ell$ in the range the
polynomial in $s$ is monic of degree four and is not a square.
In fact, writing $d=5b^n\ne0$, its roots over the algebraic
closure are $\pm\sqrt b\pm\sqrt d$. If $d=b$ its double zero
at zero leaves two simple roots. Otherwise all four are simple.
The mean $\mu_\ell$ of $g_\ell$ over $s\bmod\ell$ is
$O(1/\sqrt\ell)$ for the first choice by Weil's bound and
$O(1/\ell)$ for the second.

For each four-tuple of primes, complete the $s$-average over the
product of the distinct primes in the tuple. This costs at most
$O(y^4 W_B X^{-1}(1+\log\log y)^4)$ in the fourth moment
before the factor $O(\log^2 X)$. In the complete averages the
residues are independent by the Chinese remainder theorem.
After centering, each term containing a prime just once vanishes.
The resulting full fourth moment, before enlargement costs, is
\[
 \ll\left(\sum_{\ell>B}\ell^{-3/2}\right)^4+
       \left(\sum_{\ell>B}\ell^{-2}\right)^2
 \ll \frac1{B^2(\log B)^2}.
\]
Indeed the first term bounds the fourth power of the sum of the
means, and the second bounds the fourth moment of the centered sum.
The estimates for prime sums follow by partial summation. As
$B=\lambda\log X$, multiplication by $O(\log^2 X)$ still gives
$o(1)$. Both completion errors tend to zero as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{reg-thm:translated}]
Take a fixed $J>\max(3,1.01/(1-\alpha))$ and $N=\lceil X^J\rceil$.
By Lemma~\ref{reg-lem:fourth} for both choices and averaging, there
is an $s\in\mathcal S_X$ such that all but $o(|\mathcal A_s|)$
indices have both sums bounded by one in absolute value.
Since $F(s,n)=s^2 f_n^2D_n$, the argument of \eqref{reg-eq:remove}
and the prescribed inertia give
\begin{equation}\label{reg-eq:forcedlog}
       \sum_{\ell\le y}\frac{\chi_{D_n}(\ell)}{\ell}
                  =-\log\log B+O(1)
\end{equation}
on this selection. Discard $D_n<N^{1/2}$, leaving
$\gg N/X^{1.01}$ distinct fields. With $Z=b^{4N}$ we have
$D_n\le Z$, $B\asymp_\alpha\log_2 Z$, and the count is at least
$(\log Z)^\alpha$ for large $X$.

Here $\tfrac12\log N\le\log D_n\ll N$, $\log y\asymp_\alpha\log N$,
and $\log B\asymp_\alpha\log_2 N$. The proof of
Corollary~\ref{reg-cor:nocut} with \eqref{reg-eq:forcedlog} in place of
\eqref{reg-eq:smalllog} gives, writing $D=D_n$,
\begin{equation}\label{reg-eq:translatedL}
 L(1,\chi_D)\ll_\alpha\frac{\log D}{\log N\,\log_2 N},
 \qquad
 L(1,\chi_D)\asymp_\alpha\frac1{\log_2 N}\quad\text{under (H-dir)}.
\end{equation}
In the latter assertion the reciprocal prime sum between $y$ and
$N^{10}$ is $O_\alpha(1)$. Lemma~\ref{reg-lem:cubic} and
\eqref{reg-eq:formula} now give the two bounds claimed, since
$\log_2 D\le\log N+O(1)$ and $\log_3 D\le\log_2 N+O(1)$.
\end{proof}

\section{Larger regulators with the local conditions retained}
\label{reg-sec:supertranslate}

For a fixed prime translation $s\in\mathcal S_X$ use
\eqref{reg-eq:translatedfamily}, with $q=5$, $m=1$ and $X^3\le N$.
We will apply the regulator bounds to the thin progression
$\mathcal A_s$ by bounding the absolute number of exceptions.

\begin{prop}[Uniformity in the translation]\label{reg-prop:shiftreg}
For $n\in\mathcal A_s$, the bounds of Theorems~\ref{reg-thm:reg}
and~\ref{reg-thm:weak} hold with the same right-hand sides, independent
of $X,s$. The index cutoff in \eqref{reg-eq:bad} uses the new $T_n$.
\end{prop}
\begin{proof}
We detail the changes to account for the denominator of the trace.
At $p,5$ the valuations of $\theta,\beta$ are the same as before.
Their real coordinates in \eqref{reg-eq:angles} have error
$O(1+\log s)$, which is $O(\log N)$. The element $\rho$ is again
$\bar\beta/\theta^n$, and the intersection argument and the
reduction in Lemma~\ref{reg-lem:red} are unchanged. At the two finite
places the polynomial for $A/B$ is now
\[
       z^2+\frac{5X-b-s^2}{s}z+b,
\]
with integral coefficients locally and simple roots modulo
$(\ell,X)$, namely $0,s$. The two-place estimate
\eqref{reg-eq:local} is unchanged. In the archimedean estimate of
Proposition~\ref{reg-prop:aux} we lose at most $O((d+1)\log N)$
from $\log T_n=n\log b+O(\log N)$, which is absorbed there.
For the larger determinant the ramification estimate
\eqref{reg-eq:contact} is identical. The two branches still agree
within themselves modulo $\ell^{n_*}$ and the extra archimedean
cost is $O(M I\log N)=O(MN)$ since $I\ll N^{2/11}$ under
$U_0^{40}K^{11}\le N$. Thus Lemma~\ref{reg-lem:bigdet} applies.

For the curve counts put
\[
 T(Y)=\frac{5b^{n_0}Y^{s_0}-b-s^2}{s},\qquad
 \pi(Z)=\frac{(Z+s)(sZ+b)}{5b^{n_0}Z}
                 \quad\text{when }s_0=1.
\]
The boundary points in the $Z$-coordinate are $0,\infty,-s,-b/s$.
The ratio $(Z+s)/(Z'+s)$ replaces the old ratio based at $1$.
Its independence from $Z/Z'$ and the final valuation contradiction
follow as before. The branch roots remain simple and nonzero
since $b$ is nonsquare. For $\ell\notin\{p,5,s\}$ all the unit
and Gauss norm arguments of Lemmas~\ref{reg-lem:max}
and~\ref{reg-lem:pull} hold verbatim, with
$h(\Delta(\lambda_i))\le2s_0 h(\lambda_i)+O(N+\log s)$.
In particular the bounds for the largest valuations hold with
the prime $s$ omitted.

For the rational curve use Lemma~\ref{reg-lem:orbit} with the
variable $sZ$, the roots $-s^2,-b$ and $c=5b^{n_0}$.
Its projection is exactly $\pi(Z)$, and inversion is preserved
in the scaled variable. All constants are uniform since
$s\le N^{1/3}$. Retain $s$ in $W(j)$.
In each of the bounded number of short intervals of the proof
of Proposition~\ref{reg-prop:count}, discard one maximizing index
for each root at the prime $s$. All other positive valuations
there are bounded by $v_s(b^{|j-j_*|}-1)$ using the removed
maximizer $j_*$. Thus in the integral \eqref{reg-eq:rootsecond}
one may take as the cutoff for root $i$ at $s$ the full maximum
on the remaining indices, in place of $2A_i$. Its product by
$\log s$ is at most $H\log b$. The extra diagonal cost
$O(H\sum_i m_i^2)$ is $O(eh_F)$, and the off-diagonal and
index-pair estimates still apply. This proves the linear count
after the extra $O(e)$ deletions.

For Lemma~\ref{reg-lem:pull}, in each interval of length at most
$\sqrt N$ used for summation,
and for each root, discard one maximizing index at the prime $s$.
For every remaining index the positive valuation at $s$ is bounded
by $v_s(b^{|j-j_*|}-1)$ with the discarded maximizer for that root.
The sum bound over the remaining indices therefore holds with
the same $O(eN)$ term as before. More precisely, one can partition
$[0,H]$ into successive intervals of length $\sqrt N$ at the outset.
Discard at most $O(e(1+H/\sqrt N))=O(\sqrt N)$ indices in total.
Use the bounds on each full interval also for its intersections
with the dyadic ranges, by nonnegativity of $W(j)$. The counts
of intervals increase by at most two per range. This recovers
the power-substitution estimate. The complex interpolation is independent
of the coefficients, and the final norm substitution is still
affine in $X$. This proves the proposition.
\end{proof}

\begin{lem}[The translated conductor]\label{reg-lem:three}
Put $E=\Q(\sqrt b)$, with $b=5p$ as in
Section~\ref{reg-sec:translations}. Assume the single inequality
\begin{equation*}\tag{$A_E$}\label{reg-eq:AE}
 h(x)\le \tfrac54 N_E(x)+O_E(1)\qquad(x\in E\setminus\{0,1\}).
\end{equation*}
For every fixed $0<\eta<1/10$ we have $f_n\le T_n^{1/2-\eta}$
uniformly for $s\in\mathcal S_X$, $n\in\mathcal A_s$ and large $X$.
If $A_E(r)$ holds for every fixed $r$, then $f_n=T_n^{o(1)}$
uniformly on the same set.
\end{lem}
\begin{proof}
Use Proposition~\ref{reg-prop:height} with $q=5$, $m=1$ and
$\sigma=-1$. Indeed $s\le X\le N^{1/3}\le n^{1/3}$, the trace
in \eqref{reg-eq:translatedfamily} is integral, and $b$ is nonsquare.
The two points are $5b^n/(s\pm\sqrt b)^2$. The assertion follows
from \eqref{reg-eq:abccond} with $r=3$ and then \eqref{reg-eq:asympD}.
\end{proof}

Here \eqref{reg-eq:AE} is the case $F=E$, $r=3$ of \eqref{reg-eq:abc}.
It follows conditionally from the degree-two case of
\cite[Theorem 1.1]{LiuABC}, or from the three-marked line over
$E$ in \cite[Theorem A]{Vojta}. The auxiliary field $E$ stays
fixed as the translation and the real quadratic field vary.

\begin{thm}[The same fields with a larger regulator]\label{reg-thm:jointsieve}
Fix $0<\alpha<1$ and $0<\eps<1/5$. For the prime $p$ of
Theorem~\ref{reg-thm:translated}, its construction can be made so that
at least $(\log Z)^\alpha$ of the distinct fields there also satisfy
\[
   \log D<(\log Z)^{99/100}
       \qquad\text{or}\qquad R_D\gg(\log Z)^{61/20}.
\]
This alternative is unconditional. Assuming \eqref{reg-eq:AE}, the
construction gives at least $(\log Z)^\alpha$ such fields with
\begin{align}
  R_D&\gg_{\alpha,\eps}(\log D)^{16/5-\eps},\\
  h_D&\ll_{\alpha,\eps}
   \frac{\sqrt D}{(\log D)^{11/5-\eps}\log_2 D\,\log_3 D}.
\end{align}
Under both \eqref{reg-eq:AE} and \textup{(H-dir)} the last estimate improves to
\[
  h_D\ll_{\alpha,\eps}\frac{\sqrt D}{(\log D)^{16/5-\eps}\log_3 D}.
\]
The constant in the range of inert primes can depend on $\eps$
as well as on $\alpha$.
\end{thm}
\begin{proof}
Take $J$ so large that
$1-1.01/J>\max(\alpha,39/40,1-5\eps)$.
With $N=\lceil X^J\rceil$, both exceptional counts in
Proposition~\ref{reg-prop:shiftreg}, first with $U_0=N^{1/100}$ and
$K=N^{1/20}$ for the field, then with $K=N^{1/5-\eps}$ for the
orders, are $o(N/X^{1.01})$. Remove both exceptional sets for
the translation chosen in the proof of Theorem~\ref{reg-thm:translated}.
Here $Z=b^{4N}$. The first estimate gives the alternative.
Lemma~\ref{reg-lem:three} under \eqref{reg-eq:AE} puts the maximal order
within the range of the second estimate. Apply
\eqref{reg-eq:translatedL} and \eqref{reg-eq:formula} to finish.
\end{proof}

\section{Checks and limitations}

For the unshifted family we checked all $338$ quadruples of
distinct primes $p,q<24$, $m\in\{1,2\}$ and $n\ge1$ with
$T_n\le600000$. They give $338$ different fundamental
discriminants. Of the starting orders $75$ are nonmaximal,
and $8$ miss the index cutoff with $\eta=1/10$. In $134$ cases
with $D_n\le3000^2$ we also enumerated the reduced cycles,
finding ordinary class number one in $57$ of them.
In the table $k=[\OO_{K_n}^{\times}:\mathcal A_n^\times]$.

\begin{center}\small
\begin{tabular}{@{}rrrrrrrrr@{}}\toprule
$p$&$q$&$m$&$n$&$T_n$&$D_n$&$f_n$&$k$&$h_{D_n}$\\\midrule
2&3&1&1&25&601&1&1&1\\
13&2&1&1&79&17&19&18&1\\
7&17&1&2&240857&734693&281&141&3\\
3&2&2&7&559909&1355017&481&18&2\\\bottomrule
\end{tabular}
\end{center}

For instance, $58012093973=281^2\cdot734693$ and the corresponding
field regulator is approximately $92.6518$, whereas the starting
order has regulator approximately $13063.9045$. The
script \texttt{check\_two\_place\_regulators.py} multiplies the
continued-fraction matrices for both discriminants. It also
recovers $k$ as the first positive power of the field unit with
vanishing nonrational coordinate modulo $f_n$, and checks the
equality of the units using integer arithmetic. The reduced
element is checked by exact norm, content and sign comparisons.
These tests concern the algebraic reductions and indices. They
do not certify the asymptotic inequalities.

\paragraph{Translations and local determinants.}
A separate script tests seven small instances of
\eqref{reg-eq:translatedfamily}. These illustrate the algebraic
conditions without assuming the sieve parameters of the theorem.
With $\omega=(1+\sqrt D)/2$, one example is
\[
 \begin{gathered}
 p=641,\quad s=2003,\quad n=2,\quad T=23637,\quad
          D=558694949,\qquad h_D=1,\\
 \rho=697313-59\omega,\qquad
 \theta/\rho=3296179651+278915\omega .
 \end{gathered}
\]
Their norms are $5$ and $641$. For $p=73$, $s=19$ and $n=2$
one has $T=35021$, $D=3397421$, $f=19$, $h_D=4$.
Both primes still split principally. The first identity checks
$T^2-4b=D$ and the second illustrates an index divisible by the
translation prime.

For a direct test of \eqref{reg-eq:local} the script also makes
$456$ square matrices of degrees $1$ through $4$ at the ordered
pairs $(2,3),(3,2),(7,17)$. It lifts the two simple roots
modulo the prescribed prime powers, combines them by the Chinese
remainder theorem and varies the representative of each row.
All $456$ determinants are nonzero. All $912$ separate local
bounds hold after clearing $4n_0$ from the denominators.
These rows are constructed to meet the two local hypotheses.
No global unit or small-height assumption is made on them.

\Needspace{16\baselineskip}
\subsection{The two factors at a split prime}
Consider the first row of the table, with $p=2$, $q=3$ and
$m=n=1$. The trace is $25$ and the discriminant of the order
is the prime $601$. The factorization in
Proposition~\ref{reg-prop:height} takes place in $F=\Q(\sqrt6)$.
It reads
\[
    601=(25+2\sqrt6)(25-2\sqrt6).
\]
At the two primes above $601$ the residues of $\sqrt6$ are
$288$ and $-288$, since $288^2=138\cdot601+6$.
The first factor vanishes at the first prime and the second at
the other. Neither denominator $(1\pm\sqrt6)^2$ vanishes there.
Each prime thus contributes $\tfrac12\log601$ to one of the two
counts. The two counts together recover $\log601$ at this rational
prime. The auxiliary field in this calculation is fixed even though
the field $\Q(\sqrt{601})$ under study depends on the index.

\paragraph{Finite verification.}
The script \texttt{check\_abc\_transfer.py} takes the discriminants
and conductors from both sets of examples above. For every index
it checks $H_+H_-=s^2\Delta$ and $f\rad(\Delta)\mid\Delta$.
The last column below counts pairs consisting of one index and one
rational prime $\ell\mid\Delta$ outside the set $S$ in
Proposition~\ref{reg-prop:height}.
\begin{center}\small
\begin{tabular}{@{}lrr@{}}\toprule
Family & Indices & Pairs $(\text{index},\ell)$\\\midrule
Original trace, $m=1$ & 170 & 332\\
Original trace, $m=2$ & 168 & 544\\
Translated trace, $m=1$ & 7 & 12\\\midrule
Total & 345 & 888\\\bottomrule
\end{tabular}
\end{center}
For $m=1$ the script finds both roots of $b$ modulo $\ell$.
For $m=2$ it uses the single value $\sqrt a=b$ over $\Q$.
At every prime ideal so obtained exactly one factor vanishes.
Primes in $S$ are excluded throughout this count, including those
over the translation prime even when it divides the conductor.
These checks concern only the local identities. They give no
evidence for the uniform height inequality.

\begin{rem}[Size of the outstanding gap]
The lower bound \eqref{reg-eq:fieldreg} has logarithmic size.
If $h_D=1$, then \eqref{reg-eq:formula} and Siegel's lower bound
require $R_D\gg_\eps D^{1/2-\eps}$ for every fixed $\eps>0$,
with an ineffective constant. The upper bound in \eqref{reg-eq:classH}
still tends to infinity. In the branch $m=1$ both prescribed
primes split principally, but we have no lower bound tending to
infinity for the number of fields in Corollary~\ref{reg-cor:abcfields}
with odd class number. The factor $1-\rho$ in that corollary
measures coverage of the trace sequence, whose size up to $Z$
is logarithmic under \eqref{reg-eq:asympD}.
\end{rem}

\clearpage
\parthead{V. Short elements of relative norm one}
\part{Short elements of relative norm one}\label{part-rank}
A principal split prime with generator $\alpha$ gives the
norm-one element $\alpha/\bar\alpha$. Multiplying by norm-one
units changes the real coordinate while preserving the finite
valuations. We study the rank of the
group generated by short elements under an explicit height
hypothesis and return to the two-prime problem in
Section~\ref{rank-sec:reg}.

\section{The rank bound and the class-number question}

Let $F$ be a fixed number field and $K/F$ quadratic, with
nonidentity automorphism $\sigma$. Use absolute logarithmic
Weil heights $h$ and put
\[
 d_K=\frac{\log|\disc K|}{[K:\Q]},\qquad
 s_F(S)=\frac{1}{[F:\Q]}\sum_{v\in S}\log\N v ,
\]
where $S$ is a finite set of finite places of $F$. Write
\[
 U^-_{K,S}=\{x\in K^\times:x\sigma x=1,\quad
                 \ord_w x=0\text{ whenever }w\nmid S
                 \text{ is finite}\}.
\]
For one such norm-one element without a prescribed $S$, take
$S(x)$ to be the set of finite places of $F$ below its zeros
or poles. Only split places occur. Multiplicative independence
is understood modulo roots of unity, equivalently no nonzero
integral exponent vector gives the identity after any positive
power.

\begin{thm}[Rank two]\label{rank-thm:rank}
Assume \textup{(V)} in Section~\ref{rank-sec:input}. For each fixed
$C>0$ there are $\eta=\eta(F,C)>0$ and $d_0=d_0(F,C)$
such that if $d_K>d_0$, the group generated by
\begin{equation}\label{rank-eq:short}
 \{x\in K^\times:x\sigma x=1,\quad h(x)\le C d_K,\quad
                          s_F(S(x))\le\eta d_K\}
\end{equation}
has rank at most two.
\end{thm}

No common finite support has to be specified in advance.
In particular this assertion applies if each element has its
own support of weight $o(d_K)$. In this terminology the
following consequences use a common set.

\begin{cor}[Two split primes over the rationals]\label{rank-cor:real}
Assume \textup{(V)} over $\Q$. Let $D$ run to infinity through
positive fundamental discriminants, let $R_D$ denote the ordinary
regulator, and let $p\ne q$ split in $K=\Q(\sqrt D)$ with
$\log(pq)=o(\log D)$. Choose primes $\vp,\mathfrak q$ above
them and put $g_D=|\la[\vp],[\mathfrak q]\ra|\,$ in the ordinary
class group. Then
\begin{equation}\label{rank-eq:real}
         \frac{R_D g_D\log p\log q}{(\log D)^3}\ \longrightarrow\ \infty .
\end{equation}
For fixed $p,q$ whose classes have bounded order this gives
$R_D/(\log D)^3\to\infty$. In particular on every sequence
where they split principally,
\[
              h_D=o\left(\frac{\sqrt D\,L(1,\chi_D)}
                                      {(\log D)^3}\right),
 \qquad \chi_D=(D/\cdot),
\]
where $h_D$ is the ordinary class number.
\end{cor}

For comparison the elementary packing argument of
Yamamoto \cite{Yam} gives a constant lower bound for the
ratio with fixed principal split primes. A separate determinant
argument in Theorem~\ref{reg-thm:reg} and Section~\ref{reg-sec:field}
gives a power improvement on a particular
exponential trace family under weaker hypotheses on heights,
with unconditional estimates for orders. Here there is no trace
condition. Our conclusion concerns maximal orders and gives
no rate of divergence. The usual discriminant lower bounds
for regulators are discussed in \cite{Sil,AV}.

The rank bound also has a converse example, in the sense that
two independent elements really can have height $O(d_K)$.
Section~\ref{rank-sec:sharp} supplies examples with fixed finite
support over $\Q$ and with empty finite support over a fixed
real quadratic base. In the first example we determine all the
short elements up to bounded powers. Section~\ref{rank-sec:reg}
proves Corollary~\ref{rank-cor:real} and a relative version.

\paragraph{The role of the hypothesis.}
The proof uses a height inequality on smooth projective models
in dimensions one through three. Its use on a surface is essential
in our argument. We do not deduce it from a statement about zeros
of Hecke $L$-functions. Theorem A of the manuscript \cite{Vojta}
asserts a stronger form. We isolate the input since that manuscript
has not been independently verified here.

\section{Heights and the ramification term}\label{rank-sec:input}

\paragraph{Hypothesis (V).}
For every smooth projective geometrically integral $F$-variety
$X$ of dimension at most three, reduced simple normal crossings
divisor $B$ and ample line bundle $A$, and for every rational
$\eps>0$, there is a proper closed subset $Z$ such that
\begin{equation}\label{rank-eq:V}
      h_{K_X+B}(P)
          \le d_{F(P)}+N^{(1)}(B,P)+\eps h_A(P)+O(1)
\end{equation}
for $P$ outside $Z\cup B$ with $[F(P):F]\le2$.
Here $K_X$ denotes a canonical divisor. Fix a proper model
outside a finite set of places. In $N^{(1)}$ sum $\log\N w$
over finite places of $F(P)$ outside that set at which the
point reduces into the boundary, and divide by $[F(P):\Q]$.
The fixed field contribution $d_F$ can be absorbed into the
constant. The formulation of \cite[Theorem A]{Vojta} allows
more general pairs, degrees and heights. Only \eqref{rank-eq:V}
is used below.

We use the height machine in the normalization of \cite{HS}.
In particular a fixed rational map has output height bounded
above by a constant times an ample input height plus $O(1)$
on a dense open subset. For a fixed effective Cartier divisor
$E$ and points outside it, $h_E$ is bounded below. Outside
a fixed finite set of places its finite local contributions
are the intersection multiplicities in a proper model with
weights $\log\N w/[F(P):\Q]$. The total lower bound at the
remaining places, including infinity, is $-O(1)$. These
conventions apply to algebraic points as well as rational ones.

\begin{lem}[Cost of the ramified primes]\label{rank-lem:ram}
For quadratic $K/F$ one has
\begin{equation}\label{rank-eq:ram}
      \frac1{[K:\Q]}\sum_{v\ {\rm ramified,\ finite}}
                  \log\N v=d_K+O_F(1).
\end{equation}
If $x\in K^\times$ has norm one and $x\ne\pm1$, then
\begin{equation}\label{rank-eq:min}
                       2h(x)\ge d_K-O_F(1).
\end{equation}
Moreover $x^2$ reduces to $1$ at every finite ramified prime.
\end{lem}
\begin{proof}
The relative discriminant formula gives \eqref{rank-eq:ram},
since outside $2$ each ramified place has discriminant exponent
one, and the possible local quadratic extensions above $2$
are finite in number. At a ramified place $w\mid v$ a norm-one
element is a unit and the residue action of $\sigma$ is trivial.
Thus $x\equiv\sigma x=x^{-1}\bmod w$ and $\N w=\N v$.
As $x-\sigma x\ne0$, summing these divisibilities gives
\[
 d_K-O_F(1)\le h((x-\sigma x)^{-1})
        =h(x-\sigma x)\le 2h(x)+\log 2 .
\]
\end{proof}

\paragraph{A generic sequence.}
Suppose Theorem~\ref{rank-thm:rank} fails. For a fixed $C$ take
$d_K\to\infty$ and, in each field, three independent elements
as in \eqref{rank-eq:short} with the allowed coefficient $\eta$
tending to zero. Replace the elements by their squares and
denote the resulting tuple by $P=(x_1,x_2,x_3)$. It satisfies
\begin{align}
 &F(P)=K,\qquad \sigma P=P^{-1},\qquad
         \sum_i h(x_i)\le 6C d_K,\label{rank-eq:points}\\
 &s_F\left(\bigcup_{i=1}^3 S(x_i)\right)=o(d_K),\qquad
          P\equiv(1,1,1)\pmod{w}
       \quad (w\text{ finite ramified}).\label{rank-eq:cost}
\end{align}
Independence is preserved. Each nonzero integral monomial in
the $x_i$ satisfies \eqref{rank-eq:min}, since it has norm one and is
not a root of unity.

Take an integral closed $F$-subvariety $Y\subset\Gm^3$ of
least dimension containing an infinite subsequence. Pass to
that subsequence. Every proper closed $F$-subset of $Y$ contains
only finitely many terms. The dimension $m$ is positive and
$Y$ is invariant under inversion, since Galois conjugation
sends each point to its inverse. It is geometrically integral.
Indeed any nontrivial finite extension of $F$ inside $F(Y)$
would embed in each $K$ outside finitely many terms by evaluating
a primitive element on an open subset. This is impossible as
the degrees are two and the discriminants tend to infinity.
In characteristic zero relative algebraic closedness of $F$
in $F(Y)$ suffices. These observations let us discard any fixed
proper closed subset, including after finite base change by
taking the union of its conjugates.

\begin{lem}[Upper bound on a model]\label{rank-lem:up}
Take a smooth projective model $X$ with a birational morphism
to the closure of $Y$ in $(\ProjSpace^1)^3$. Let $B$ be the reduced
inverse image of the complement of the torus there and assume
it has simple normal crossings. Lift $P$ to $X$ on a dense
open where the morphism is an isomorphism. Under \textup{(V)}
one has
\begin{equation}\label{rank-eq:up}
                       h_{K_X+B}(P)\le d_K+o(d_K).
\end{equation}
\end{lem}
\begin{proof}
The lifts still have residue field $K$. The inverse rational
map and \eqref{rank-eq:points} give $h_A(P)=O(d_K)$ for any fixed
ample $A$ on $X$. The image of $B$ lies in the coordinate
boundary, also on spreading out away from a fixed finite set.
Thus meeting $B$ in reduction requires a zero or pole of some
$x_i$ outside that set. Summing over all places over $v$ costs
at most $\log\N v/[F:\Q]$, so the truncated count is $o(d_K)$
by \eqref{rank-eq:cost}. For every fixed $\eps$ in \eqref{rank-eq:V}
the exceptional subset misses the tail of the sequence.
Divide by $d_K$, take the upper limit, then let $\eps$ tend
to zero.
\end{proof}

\section{The common zeros of logarithmic forms}\label{rank-sec:forms}

Assume first $m\ge2$. Write $X_i$ for the coordinate functions
on $Y$. On a smooth model consider the rational $m$-forms
\[
          \omega_I=\bigwedge_{i\in I}\frac{\dd X_i}{X_i},
                 \qquad I\subset\{1,2,3\},\quad |I|=m ,
\]
ordered by increasing $i$. Some $\omega_I$ is nonzero since the
coordinates generate the function field in characteristic zero.
Their ratios determine the logarithmic Gauss map
$\g:Y\dashrightarrow\ProjSpace^{\binom3m-1}$. For $m=3$ the target
is a point and its height is zero.

\begin{lem}[Ramification and the Gauss map]\label{rank-lem:forms}
One can choose a model as in Lemma~\ref{rank-lem:up} so that
along the lifted sequence
\begin{equation}\label{rank-eq:forms}
         h_{K_X+B}(P)\ge (m-1)d_K+h(\g(P))-O(1).
\end{equation}
\end{lem}
\begin{proof}
By resolution and principalization in characteristic zero
\cite{Hir}, take a smooth model resolving the coordinate
boundary on which the ideal of the point $\mathbf 1=(1,1,1)$
pulls back to $\OO_X(-E)$ with $E$ effective. We also resolve
the graph of the logarithmic Gauss map so it is a morphism.
All these properties can be obtained on a common model by
resolving the graph, principalizing the ideal, and resolving
the boundary. The final $B$ is only the reduced inverse image
of the coordinate boundary. Exceptional divisors over the
interior of the torus are not added to $B$. In particular
$E$ is disjoint from $B$.

Each $\omega_I$ is a section of $K_X+B$. Indeed near a point
of $B$ each coordinate function is a unit times a monomial in
boundary parameters, with integral exponents. The logarithmic
differentials therefore have at most logarithmic poles, and
the wedge uses each polar parameter at most once.

Let $E_0$ be a component of $E$ of multiplicity $a\ge1$.
At its general point take a local parameter $z$ for $E_0$.
Writing $X_i=1+z^a u_i$ with $u_i$ regular, we have
\[
   \frac{\dd X_i}{X_i}
    =\frac{a z^{a-1}u_i\,\dd z+z^a\,\dd u_i}{1+z^a u_i}.
\]
At most one factor in a nonzero wedge can use the first
summand. Thus each section vanishes to order at least
$ma-1\ge(m-1)a$ along $E_0$. Consequently the same forms,
after removal of $(m-1)E$, give sections of
$K_X+B-(m-1)E$ defining $\g$.
Since $\g$ is now a morphism, these sections differ from
the coordinate sections of $\g^*\OO(1)$ by a common effective
divisor. Locally this follows by dividing by a coordinate of
$\g$ that is a unit. In particular
\[
             h_{K_X+B}(P)\ge (m-1)h_E(P)+h(\g(P))-O(1).
\]
Terms on the fixed divisors can be discarded by genericity.

After spreading out the pullback of the ideal of $\mathbf1$,
\eqref{rank-eq:cost} implies an intersection of multiplicity at least
one with $E$ above every ramified $v$ outside a fixed finite
set. This assertion concerns the ideal, so it also holds when
the torus point on the original closure is singular.
Equations \eqref{rank-eq:ram} and the height lower bound for $E$
give $h_E(P)\ge d_K-O(1)$, proving \eqref{rank-eq:forms}.
\end{proof}

If $m=3$, \eqref{rank-eq:up} and \eqref{rank-eq:forms} contradict each
other. If $m=2$, the coefficient of $d_K$ is exactly one.
What remains is
\begin{equation}\label{rank-eq:gauss}
                           h(\g(P))=o(d_K).
\end{equation}
We next show that this also suffices. In particular no
assumption about the generic finiteness of $\g$ will be needed.

\subsection{A monomial algebraic over the Gauss coordinates}

\begin{lem}\label{rank-lem:monomial}
Let $Y\subset\Gm^3$ be an integral surface over a number field
$F$. Put $L=F(Y)$ and let $E'\subset L$ be the field generated
over $F$ by the ratios of the nonzero $\omega_I$. There is a
fixed nonzero $\mathbf a=(a_1,a_2,a_3)\in\Z^3$ such that
$X^{\mathbf a}=\prod_i X_i^{a_i}$ is algebraic over $E'$.
In particular on a dense open of $Y$,
\begin{equation}\label{rank-eq:mon}
                h(X^{\mathbf a}(P))\ll_Y 1+h(\g(P)).
\end{equation}
\end{lem}
\begin{proof}
The three logarithmic differentials in $\Omega^1_{L/F}$ have
rank two. Their signed minors, divided by a nonzero one, give
a nonzero vector $(c_i)\in(E')^3$ with
\[
                      \sum_i c_i\,\dd X_i/X_i=0.
\]
This equality persists in $\Omega^1_{L/E'}$. If $L/E'$ is
algebraic we are done. Otherwise take a smooth projective
integral model of $L$ over $E'$. At each prime divisor $H$
on it, the residue of the displayed differential is
$\sum_i c_i\ord_H X_i$. Here the $c_i$ are constants over this
base and the residue of $\dd f/f$ is the order of $f$.
The finitely many nonzero rows $(\ord_H X_i)_i$ form an
integer matrix with nonzero kernel over $E'$. It has nonzero
kernel over $\Q$ too. Clearing denominators gives a nonzero
integer vector $\mathbf a$ with $\divi(X^{\mathbf a})=0$.
A rational function without poles on a normal projective
integral variety is algebraic over the ground field.

Clear denominators in an algebraic equation over $E'$ for
$X^{\mathbf a}$. Its coefficients are fixed polynomials in the
ratios of the Gauss coordinates. Away from the locus of
undefined ratios and of vanishing leading coefficient, the
projective height of the coefficient vector is at most
$O_Y(1+h(\g(P)))$. The elementary height bound for a root of
a polynomial proves \eqref{rank-eq:mon}. This includes a constant
Gauss map.
\end{proof}

Apply Lemma~\ref{rank-lem:monomial} to \eqref{rank-eq:gauss}. The
monomial $x^{\mathbf a}$ has height $o(d_K)$, contrary to
Lemma~\ref{rank-lem:ram} and independence. This excludes $m=2$.

\section{Curves and the end of the proof}\label{rank-sec:curve}

For $m=1$ take the smooth projective normalization $X$ of
the closure of $Y$. Write $\iota$ for the involution induced
by simultaneous inversion. It is nontrivial, since the fixed
points of inversion in $\Gm^3$ are finite. The points again
lift on a dense open and now
\[
                              \sigma P=\iota P
\]
on $X$, by uniqueness of the lift. Let $B$ be the coordinate
boundary on $X$, $b=\deg B$, $g$ its genus, and let $T$ be
the reduced fixed divisor of $\iota$. By Riemann--Hurwitz
\[
                 \deg T=2g+2-4g',\qquad g'=g(X/\iota).
\]

\begin{lem}\label{rank-lem:pairs}
Under the independence assumption on the sequence one has
$b\ge6$ and $h_T(P)\ge d_K-O(1)$.
\end{lem}
\begin{proof}
Every boundary point has a nonzero order of at least one $X_i$.
These orders change sign under $\iota$. Thus $B$ consists of
pairs over the algebraic closure, and the three coordinate
divisors belong to the anti-invariant subspace of dimension
$b/2$ on this support. Any integral dependence would make a
nonzero monomial constant, necessarily a sign since inversion
sends it to its reciprocal. Its evaluations contradict the
independence. Hence $b/2\ge3$.

Outside a fixed set of places spread out the smooth projective
curve, the automorphism and its fixed subscheme. The latter
is reduced in characteristic zero, as a nonidentity involution
at a fixed point acts on the tangent by $-1$, and equality
with the model of $T$ persists away from finitely many places.
At every remaining ramified place $P$ and $\sigma P$ have the
same reduction. Hence the reduction is fixed by $\iota$.
Summation gives the asserted lower bound by \eqref{rank-eq:ram}.
It is important here to take the fixed divisor on the
normalization, even if several branches have the same image
in the torus.
\end{proof}

The divisor $K_X+B-T$ has degree
$2g-2+b-(2g+2-4g')=b-4+4g'\ge2$ and is ample.
For any nonconstant coordinate $X_i$, a sufficiently large
fixed multiple of this divisor minus $X_i^*\OO(1)$ still has
positive degree. The height of an ample line bundle is bounded
below. Consequently, by \eqref{rank-eq:min},
\[
 h_{K_X+B-T}(P)\ge c_Y h(x_i)-O(1)\gg_Y d_K .
\]
Together with Lemma~\ref{rank-lem:pairs} this contradicts
\eqref{rank-eq:up}. All possible dimensions have been excluded.
This proves Theorem~\ref{rank-thm:rank}.

\begin{rem}[Scope of the height input]
The cost in \eqref{rank-eq:ram} appears once on the right of (V).
In dimension three it is paid twice by common vanishing.
On a surface it is paid once and the Gauss map supplies the
additional term. On a curve one must count boundary pairs
after subtracting the fixed divisor. Thus applying (V) only
on the ambient threefold, leaving its exceptional set unspecified,
would not give the rank bound.
\end{rem}

\section{Relative regulators and the class group}\label{rank-sec:reg}

Let $S$ contain only finite split places. Include also all
archimedean places of $F$ that split in $K$ and let $r$ be the
total number of places in this enlarged set. At each of the $r$
places choose one of the two places $w$ above it. Use logarithms
\[
  \lambda_w(x)=
 \begin{cases}
      \log|x|_w,& w\text{ real},\\
      2\log|x|_w,& w\text{ complex},\\
      -\ord_w(x)\log\N w,& w\text{ finite},
 \end{cases}
\]
with usual moduli at infinity. The image of $U^-_{K,S}$ is
a lattice $\Lambda^-_{K,S}\subset\R^r$ of rank $r$, with torsion
kernel. This follows from the $S$-unit theorem by subtracting
the $F$ rank from the $K$ rank. The norm image has full rank
over $F$ because it contains the squares. Each nonsplit place
has zero logarithm for norm-one elements, and the two logarithms
above a split place are opposite. Hence
\begin{equation}\label{rank-eq:l1}
                 \|\lambda(x)\|_1=[K:\Q]\,h(x).
\end{equation}
Write $\Reg^-_{K,S}$ for the covolume in these coordinates and
$H_1\le\cdots\le H_r$ for the successive minima in height units,
that is, the successive $\ell^1$ minima divided by $[K:\Q]$.
The convention on complex places and the use of a single
coordinate in each pair fix all factors in the regulator.

\begin{thm}[Relative regulator]\label{rank-thm:reg}
Assume \textup{(V)}. Along any sequence with $d_K\to\infty$,
$s_F(S)=o(d_K)$ and $r\ge3$, even allowing $r$ to vary,
\begin{equation}\label{rank-eq:reg}
   H_3/d_K\longrightarrow\infty,\qquad
   \frac{(r!\,\Reg^-_{K,S})^{1/r}}{\log|\disc K|}
                        \longrightarrow\infty .
\end{equation}
\end{thm}
\begin{proof}
The first assertion is Theorem~\ref{rank-thm:rank}. Lattice
independence in this definition agrees with multiplicative
independence modulo torsion. The first two minima are at least
$d_K/2-O_F(1)$ by Lemma~\ref{rank-lem:ram}. The $\ell^1$ unit ball
has volume $2^r/r!$, so Minkowski's second theorem gives
\[
           r!\,\Reg^-_{K,S}\ge [K:\Q]^r\prod_{i=1}^r H_i .
\]
Since $(r-2)/r\ge1/3$, this implies the second assertion.
\end{proof}

\begin{cor}[Ordinary units]\label{rank-cor:ord}
Assume \textup{(V)}. If at least three archimedean places of
the fixed field $F$ split in $K$ and $a$ is their number,
then the ordinary regulator satisfies
\[
                     R_K/(\log|\disc K|)^a\longrightarrow\infty .
\]
\end{cor}
\begin{proof}
For empty $S$ the product of the units of $F$ and the relative
norm-one units has bounded index in the units of $K$, since
$x^2=(x/\sigma x)\N_{K/F}x$. On the logarithmic spaces the
invariant and anti-invariant subspaces are complementary.
The $F$ units have fixed covolume up to factors depending on
the signatures, and the norm-one units have covolume
$\Reg^-_{K,\varnothing}$ up to such factors, by duplication with
opposite signs. The finitely many signatures thus give
$R_K\asymp_F\Reg^-_{K,\varnothing}$. Apply \eqref{rank-eq:reg}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{rank-cor:real}]
Now $F=\Q$ and $S=\{p,q\}$, so $r=3$. The kernel of the two
finite valuation coordinates consists of norm-one units,
whose real logarithms are $\kappa R_D\Z$ with
$\kappa=1$ or $2$. Let $M\subset\Z^2$ be the image of the
two ordinary valuations on $U^-_{K,S}$. Then
\[
 \ker\left(\Z^2\to\Cl(K),\quad(i,j)\mapsto[\vp]^i[\mathfrak q]^j\right)
                       \subseteq M .
\]
Indeed if $\vp^i\mathfrak q^j=(\alpha)$, then
$\alpha/\sigma\alpha$ has these two valuations. Lifting a
basis of $M$ gives
\[
 \Reg^-_{K,S}
       =\kappa R_D [\Z^2:M]\log p\log q
       \le 2R_Dg_D\log p\log q .
\]
Use \eqref{rank-eq:reg} and the ordinary class number formula
$2h_D R_D=\sqrt D\,L(1,\chi_D)$. This gives all the assertions.
\end{proof}

For any fixed number $s\ge2$ of split rational primes the
same argument bounds the index of their classes in $\Cl(K)$.
When $\sum_{p\in S}\log p=o(\log D)$ and $|S|=s$, it gives
\begin{equation}\label{rank-eq:index}
 [\Cl(K):\la [\vp_p]:p\in S\ra]
    =o\left(\frac{\sqrt D\,L(1,\chi_D)\prod_{p\in S}\log p}
                      {(\log D)^{s+1}}\right).
\end{equation}
If the classes have bounded orders this bounds the full class
number up to a fixed factor. Even for fixed $s$ and fixed primes
the comparison function on the right tends to infinity, by
the classical lower bound of Siegel. No infinitude for class
number one follows.

\section{Sharpness and explicit short elements}\label{rank-sec:sharp}

We give two examples under (V). The height consequence needed
to check their discriminants is just \eqref{rank-eq:V} on the
three-marked projective line. For $z\ne0,1$ of degree at most
two over $F$, with both $z,1-z$ integral units outside fixed
finite places of $F$, it gives
\begin{equation}\label{rank-eq:three}
                 (1-\eps)h(z)\le d_{F(z)}+O_{F,\eps,S}(1).
\end{equation}
The exceptional set on the line is finite. In both examples
we take the height of a root of
\[
              Z^2-(a+1+u)Z+a=0,\qquad
               Z(Z')=a,\quad (Z-1)(Z'-1)=-u,
\]
where $Z'$ denotes the other root. Both roots and their
differences from one have the asserted unit property. In
particular the roots cannot lie in the base for arbitrarily
large indices if their heights tend to infinity.

\subsection{A real quadratic example with two fixed primes}

Fix distinct rational primes $p,q$, set $a=pq$, $u=q a^n$,
$T=a+1+u$, and let $z$ be the larger root. For large $n$,
$T^2-4a$ lies strictly between consecutive squares. Write
$K=\Q(z)$ and $\Delta=T^2-4a=f^2D$ with $D$ fundamental.
As $z\asymp a^n$ and $z'=a/z$, one has
\[
        h(z)=\tfrac12 n\log a+O(1),\qquad
                 n\ll \log D\ll n
\]
by \eqref{rank-eq:three} and $D\le\Delta$. Consider the two
norm-one elements
\begin{equation}\label{rank-eq:yz}
             y=z/z',\qquad t=(z-1)/(z'-1).
\end{equation}
At the primes over $p,q$ where $z$ vanishes, their columns
of valuations are
\[
                  \begin{pmatrix}1&-n\\1&-n-1\end{pmatrix}.
\]
Indeed $z$ reduces to $0$ at those primes and to $1$ at the
others. The norms determine the exponents. Thus $y,t$ are
independent, have fixed support and both have heights
$O(\log D)$. In this example the two primes split principally,
since the ideal of $z$ is the product of the two chosen primes
and that of $(z'-1)/z^n$ is the chosen prime over $q$.

\begin{cor}[Classification in the example]\label{rank-cor:classification}
Assume \textup{(V)} over $\Q$. For every fixed $C$, for
sufficiently large $n$, each element $x$ of norm one and height
at most $C\log D$ with $s_\Q(S(x))\le\eta_C\log D$ is of the
form
\[
                   x=\pm y^i t^j,\qquad |i|+|j|\ll_{C,p,q}1 ,
\]
where $\eta_C>0$ is sufficiently small. In particular the
allowed individual support in this assertion need not be
restricted to $\{p,q\}$ in advance.
\end{cor}
\begin{proof}
By Theorem~\ref{rank-thm:rank} the three elements $x,y,t$ are
dependent, taking the height constant sufficiently large.
Independence of $y,t$ forces a nonzero power of $x$ to be a
monomial in $y,t$ up to sign. The valuation matrix has
determinant $-1$, so there are integers $i,j$ with $y^it^j$
matching both valuations of $x$. The stated dependence forces
$x/(y^it^j)$ to be a root of unity, hence a sign.
The valuation at $p$ bounds $|i-nj|\ll n$. In the chosen real
embedding $\log y=2n\log a+O(1)$ and
$\log|t|=n\log a+O(1)$. Thus $|i\log y+j\log|t||\ll n$.
Dividing the latter inequality by $\log y$ and combining
with the former gives $|j|\ll1$ and then $|i|\ll1$.
\end{proof}

\subsection{Sharpness for units without finite support}

Let $F$ be real quadratic, and fix a totally positive unit
$a$ with $a>1$ in the first embedding and $a'=a^{-1}<1$ in
the second. Take $u=a^n$ and $T=a+1+u$. For each embedding
the polynomial $Z^2-TZ+a$ is negative at $1$ and positive
at $0$. Its larger root is greater than $1$, the other is in
$(0,1)$. Choose the root $z$ that is large at the first place.
Then
\[
          \tfrac12 n\log a-O(1)=h(T)-O(1)
                       \le 2h(z)+O(1),\qquad h(z)\ll n,
\]
by $T=z+a/z$ and the elementary root height bound. Both $z$
and $z-1$ are algebraic units since their respective norm
products are units. Equation \eqref{rank-eq:three} implies that
$K=F(z)$ is quadratic for large $n$ and $d_K\gg n$.
The relative discriminant divides the ideal $(T^2-4a)$, giving
$d_K\ll n$. Both real places split and the relative rank is
two.

Use the same $y,t$ as in \eqref{rank-eq:yz}, choosing the large
root at each real place for the two logarithmic coordinates.
With $L=n\log a$, the columns of their logarithms are
\[
                 \begin{pmatrix}
                 2L+O(1)& L+O(1)\\
                 O(1)&-L+O(1)
                 \end{pmatrix}.
\]
Indeed at the second place the larger root tends to $1$,
the smaller to $a'$, and the product of their differences
from one is $-(a')^n$. Thus the determinant has absolute value
$2L^2+O(L)$. These are two independent norm-one units of
height $O(d_K)$. Minkowski's second theorem and
\eqref{rank-eq:min} bound the full relative regulator below by
a constant times $d_K^2$. The displayed determinant gives
the matching upper bound. Thus the restriction $r\ge3$ in
\eqref{rank-eq:reg} is necessary under the same hypothesis.

\subsection{A cyclic quartic specialization}

For $F=\Q(\sqrt5)$ put $\phi=(1+\sqrt5)/2$ and $a=\phi^2$.
Write $F_j=(\phi^j-(-1/\phi)^j)/\sqrt5$ for the Fibonacci
numbers and $c_n=F_{2n-1}+2$. Direct expansion gives
\[
          T^2-4a=c_n\sqrt5\,\phi^{2n+1},\qquad
          K_n=F\left(\sqrt{c_n(5+\sqrt5)/2}\right).
\]
Indeed $T=\sqrt5\,\phi+\phi^{2n}$, and for $j=2n-1$ one
has $\sqrt5 F_j=\phi^j+\phi^{-j}$.
Put $v=c_n(5+\sqrt5)/2$. Its norm is $5c_n^2$, not a square,
so the extension is quadratic for every $n$. A lift of the
nontrivial automorphism of $F$ sends $\sqrt v$ to
$c_n\sqrt5/\sqrt v$. Its square sends $\sqrt v$ to $-\sqrt v$.
Thus $K_n/\Q$ is cyclic quartic. Its absolute discriminant $D'_n$
has odd part
\begin{equation}\label{rank-eq:odd}
              125 \prod_{\substack{\ell\ne2,5\\
                   \ord_\ell(c_n)\ {\rm odd}}}\ell^2.
\end{equation}
At the prime of $F$ above $5$ the order of $v$ is
$1+2\ord_5 c_n$. At other odd primes it is $\ord_\ell c_n$.
Apply tame quadratic ramification and include $\disc(F)^2$.
Thus the field discriminant need not grow monotonically. By
\eqref{rank-eq:three} its logarithm is nevertheless comparable to
$n$ under (V). The preceding example and the ordinary regulator
comparison show, under (V), that
$R_{K_n}\asymp(\log D'_n)^2$ in this cyclic quartic family.

For a finite check the minimal polynomial is
$X^4-5c_n X^2+5c_n^2$. Computing its maximal order by the
Round 2 algorithm in SymPy gives the following sample.
\begin{center}
\begin{tabular}{rrrrrrr}
\toprule
$n$&1&2&3&4&6&9\\
\midrule
$c_n$&3&4&7&15&91&1599\\
$D'_n$&1125&2000&6125&1125&1035125&319600125\\
\bottomrule
\end{tabular}
\end{center}
The script checks \eqref{rank-eq:odd} for $1\le n\le14$.
In fact $T>2$ at the first place and $T<2$ at the second,
since the small image of $a$ is less than $1/2$.
The real logarithms of $y$ are both positive, whereas those
of $|t|$ have opposite signs, verifying independence without
floating point arithmetic. These checks do not test the height
hypothesis.

\paragraph{Dependence on heights.}
The argument is conditional on \eqref{rank-eq:V}. In particular
neither the rank bound nor its regulator consequences are
presented as unconditional theorems. The boundary examples
use the height hypothesis to compare the discriminant with
the indexing parameter.

\section*{What remains for class number one}
\addcontentsline{toc}{section}{What remains for class number one}
The integer in Theorem~A works across discriminants, but the
presentation alone gives no lower bound for the frequency of
index one. To make the counting issue precise,
let $\mathcal P_X$ consist of the primes $D\equiv1\bmod4$ in
$(X,2X]$. Let $N_X(P)$ count those for which the integer rows
in Theorem~A have gcd one, using zero if their rank is deficient.
For the stated random choice of $P$, with probability $1-o(1)$,
\[
 \left|N_X(P)-\#\{D\in\mathcal P_X:h_D=1\}\right|
                  \ll X^\theta .
\]
Indeed all these fields have odd class number and each exceptional
field changes the count by at most one. Thus a lower bound for
$N_X(P)$ exceeding the exceptional contribution on arbitrarily
large blocks would suffice. The distribution in Part~II leaves
the underlying class group fixed. Even in the $m=1$ family of
Corollary~\ref{reg-cor:abcfields}, the upper bound for $h_D$ grows
with $D$. Counting fields with large regulators there leaves the
frequency of index one undetermined.

\paragraph{Computations and use of AI.}
The calculations in Sections~\ref{paper-sec:checks},
\ref{rand-sec:checks} and~\ref{pois-sec:checks} and at the ends
of Parts~IV and~V check finite examples. They do not certify
the asymptotic statements. OpenAI GPT-6 via Codex was used
extensively to develop the results, propose and revise proofs,
search the literature, write the text and generate the Python
verification scripts. The manuscript is primarily AI-generated.
No independent peer review or formal verification is claimed.

\clearpage
\parthead{References}
\phantomsection
\end{document}